\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,enumitem,booktabs}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Haibo Lu},pdftitle={Airy delay and sharp Galerkin resolution for first exit at a reaction-diffusion fold}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}\pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}\pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}\pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}\pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}\pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{bracketleftBig}{005B}\pdfglyphtounicode{bracketrightBig}{005D}
  \pdfglyphtounicode{braceleftBig}{007B}\pdfglyphtounicode{bracerightBig}{007D}
  \pdfglyphtounicode{braceleftBigg}{007B}\pdfglyphtounicode{bracerightBigg}{007D}
  \pdfglyphtounicode{parenlefttp}{239B}\pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenleftbt}{239D}\pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracelefttp}{23A7}\pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}\pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{summationtext}{2211}\pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{integraltext}{222B}\pdfglyphtounicode{integraldisplay}{222B}
  \pdfglyphtounicode{intersectiontext}{22C2}\pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{hatwide}{005E}\pdfglyphtounicode{tildewide}{02DC}
  \pdfglyphtounicode{radicalbig}{221A}\pdfglyphtounicode{radicalBig}{221A}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\ep}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\lin}{\mathcal L}
\newcommand{\U}{\mathcal U}
\newcommand{\cB}{\mathcal B}
\newcommand{\cR}{\mathcal R}
\newcommand{\cT}{\mathcal T}
\newcommand{\cE}{\mathcal E}
\newcommand{\cV}{\mathcal V}
\newcommand{\cP}{\mathcal P}
\newcommand{\cI}{\mathcal I}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\mean}{\mathsf m}
\newcommand{\st}{\mathrm s}
\newcommand{\step}[2]{\par\noindent\textbf{Step #1. #2.}\enspace}
\newcommand{\partlabel}[1]{\par\noindent\textbf{(#1)}\enspace}
\DeclareMathOperator{\Ai}{Ai}
\allowdisplaybreaks[1]
\setlist[enumerate]{label=\textup{(\arabic*)}}
\title[First exit at a reaction--diffusion fold]{Airy delay and sharp Galerkin resolution for first exit at a reaction--diffusion fold}
\author[Haibo Lu]{Haibo Lu}
\thanks{Shanghai Institute of Technology.}
\date{December 24, 2026}
\begin{document}
\begin{abstract}
How many modes resolve first exit at a reaction--diffusion fold?
We study smooth mean-subtracted slow feedback on a fixed Neumann
interval with time-scale ratio $\ep$. Near the attracting branch,
initial fields vary independently in small spectral Sobolev balls
of integer order $h\ge1$, with fixed initial slow mean.
At rank $N$ the fast mean first reaches a fixed positive level
at slow time $T_N+\ep^{2/3}D_N+o(\ep^{2/3})$, with reduced fold
time $T_N$ and Airy coefficient $D_N>0$.
We expand this time and both $H^1$ exit fields through order
$\ep$, including logarithms, with $O(\ep^{17/16})$ remainders
uniform for the PDE and all Galerkin ranks.
Unless the scalar feedback at $\ep=0$ equals $a_0+a_1v$ near
homogeneous entry ($a_0,a_1$ constant, $v$ slow),
the worst-case Galerkin error in slow exit time has order
$R=N^{-2h-2}(N^{-2d}+\ep)$, with reaction-dependent $d\in\{0,1,2\}$.
Along any sequence $N\to\infty$, $\ep\downarrow0$, $\tau\to0^+$,
uniform error $o(\tau)$ is then equivalent to $R=o(\tau)$.
Error $o(\tau)$ for every fixed input is equivalent to $R=O(\tau)$.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

When a parameter drifts slowly through a fold, a trajectory
can stay near the end of the attracting branch after the
equilibrium has disappeared. At a generic planar fold the
leading displacement in the slow variable has order $\ep^{2/3}$
with a nonzero coefficient, where $\ep$ is the ratio of time
scales \cite[Theorem~2.1 and Remark~2.11]{KS}.

If the slow variable is a diffusing field, its short waves may
have decayed long before the trajectory reaches the fold.
How many must we retain to predict the jump to within the delay?
Two short waves can generate a long wave before they decay.
We show that this interaction can shift the exit by the full
order of the delay, even when the spatial mean of the slow
field is known exactly.

Our starting point is the system of Engel, Hummel, Kuehn,
Popovi\'c, Ptashnyk and Zacharis \cite[(6)--(7), pp.~4--6]{E}.
On a fixed interval $I=(-L/2,L/2)$ we impose homogeneous
Neumann boundary conditions on both fields and consider
\begin{equation}\label{pde}
 \begin{aligned}
 u_t&=\Delta u+f(u,v,\ep),&
 f(u,v,\ep)&=u^2-v+H^u(u,v,\ep),\\
 v_t&=\ep\{\Delta v-1+Q g(u,v,\ep)\},&
 Qw&=w-\av w .
 \end{aligned}
\end{equation}
Here $\Delta=\partial_{xx}$ and $\av w=L^{-1}\int_I w\,\dd x$.
The scalar reactions are smooth near the origin, with
$H^u=O(\ep+|uv|+v^2+|u|^3)$. Following the prescription on
p.~6 of \cite{E}, we subtract the spatial average after evaluating
the slow feedback. A pointwise reaction with zero mean for every
input would vanish on every constant pair and hence identically.
We allow any smooth scalar $g$ followed by $Q$.

Write $\theta=\ep t$ for slow time, $a=\av u$ and $b=\av v$
for the means and $b_0=b(0)$. Then
\begin{equation}\label{clock}
 a_t=\av{f(u,v,\ep)},\qquad b=b_0-\theta .
\end{equation}
Fix small $b_0,\rho>0$. We perturb the two initial fields
independently near the homogeneous attracting equilibrium for
$v=b_0$, keeping the slow mean fixed. We stop when $a$ first
reaches $\rho$ and record both fields. By \eqref{clock} the
slow mean at this hit determines the elapsed slow time.

Engel et al.\ \cite[Theorem~4.3]{E} state a transition between
sections at fixed Galerkin rank, with $O(\ep^{4/3})$ bounds on
the higher slow coefficients at entry. How well do the retained
modes predict the PDE exit as the rank grows and $\ep$ decreases?

At finite rank $N$ we evolve the Galerkin equations for modes
$0,\ldots,N-1$ of each field, with mode zero the mean.
We write $N=\infty$ for the PDE. The entrance balls have small
fixed radii in the Neumann spectral Sobolev space of integer
order $h\ge1$, with slow mean $b_0$.
We record the slow exit time $\theta_{e,N}$ and both fields
in $E_N^\ep=(\theta_{e,N},v_{e,N},u_{e,N})$, measuring field
errors in $H^1$.

\subsection{How the proofs fit together}
Figure~\ref{fig:geometry} shows the two spatial means.
Along the dashed curve the fast field stays at its attracting equilibrium as
the slow field evolves. At slow time $T_N$ this reduced path
reaches the fold. With the slow field frozen at its possibly
nonconstant value there, the outgoing fast orbit meets $a=\rho$
at the open square. The solid curve starts with the same slow
input but possibly a different fast mean. By \eqref{clock}
the vertical gap from the square to the first hit is the delay
$\theta_{e,N}-T_N$.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    axis/.style={black!75,thin,->},
    guide/.style={black!55,densely dotted},
    pathA/.style={river,line width=1.18pt},
    pathB/.style={clay,line width=1.02pt,dash pattern=on 4pt off 2pt},
    pathC/.style={pine,line width=1.1pt,dash pattern=on 5pt off 2pt on 1pt off 2pt}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,112,103}
 \coordinate (F) at (4.92,2.08);
 \coordinate (R) at (7.72,2.08);
 \coordinate (E) at (7.72,.66);
 \draw[axis] (0,0) -- (9.83,0) node[right] {$a$};
 \draw[axis] (0,0) -- (0,5.85) node[above] {$b$};
 \draw[guide] (0,5.22) node[left,black] {$b_0$} -- (3.14,5.22);
 \draw[guide] (0,2.08) node[left,black] {$b_0-T_N$} -- (F);
 \draw[guide] (0,.66) node[left,black] {$b_0-\theta_{e,N}$} -- (E);
 \draw[black!75,line width=.72pt] (7.72,0) node[below] {$\rho$}
    -- (7.72,3.03) node[above,black] {Exit section};
 \draw[black!65,->] (8.61,5.27) -- (8.61,3.88)
    node[midway,left,black] {Increasing $\theta$};
 \draw[pathB,->] (2.23,5.22) .. controls (2.39,4.57) and (2.66,3.85) .. (2.99,3.28);
 \draw[pathB] (2.99,3.28) .. controls (3.46,2.52) and (4.05,2.08) .. (F);
 \draw[pathC,->] (F) -- (6.58,2.08);
 \draw[pathC] (6.58,2.08) -- (R);
 \draw[pathA,->] (.79,5.22) .. controls (1.63,5.17) and (1.65,4.08) .. (2.08,3.35);
 \draw[pathA,->] (2.08,3.35) .. controls (2.63,2.34) and (3.61,1.34) .. (4.86,1.03);
 \draw[pathA] (4.86,1.03) .. controls (5.65,.83) and (6.70,.72) .. (E);
 \fill[river] (.79,5.22) circle (.069);
 \draw[clay,line width=.85pt,fill=white] (2.23,5.22) circle (.070);
 \draw[black,line width=.9pt,fill=white] (F) circle (.080);
 \draw[pine,line width=.9pt,fill=white] (R) ++(-.072,-.072) rectangle ++(.144,.144);
 \fill[river] (E) circle (.083);
 \node[anchor=south] at (1.49,5.34) {Entrance};
 \draw[thin] (2.72,4.00) -- (3.10,4.40) node[right] {Attracting equilibria};
 \node[river] at (1.02,2.91) {Actual};
 \draw[river,thin] (1.60,2.91) -- (2.31,2.91);
 \node[above] at (4.92,2.20) {Fold};
 \node[above,pine] at (6.48,2.20) {Frozen};
 \draw[guide] (7.83,2.08) -- (8.50,2.08);
 \draw[guide] (7.83,.66) -- (8.50,.66);
 \draw[<->,line width=.6pt] (8.26,.66) -- (8.26,2.08)
    node[midway,right] {Delay};
 \node[river,anchor=north east] at (7.62,.63) {First hit};
\end{tikzpicture}
 \caption{Schematic passage for the PDE or a single
 Galerkin rank. The solid curve ends at the first hit for
 $\ep>0$. The dashed and dash-dotted curves show the reduced
 path and the frozen fast orbit.}
 \label{fig:geometry}
\end{figure}

\noindent\hyperref[geometry]{\emph{What determines the delay?}}
We solve a stationary elliptic equation to locate the fold.
Only one fast direction loses stability there. After rescaling,
a scalar Riccati equation describes the leading motion in this
direction. By tracking the attracting branch we select the
solution expressed through the logarithmic derivative of the
Airy function. The first pole of this solution predicts the
leading delay. The approximation holds on fixed intervals short
of the pole, while the exit level recedes to infinity in the
rescaled coordinates. To reach $a=\rho$, we solve for time as
a function of the increasing fast mean $a$ on the last segment
(Figure~\ref{fig:inverse}).

\noindent\hyperref[spectral]{\emph{How far can truncation move the hit?}}
Truncation can shift the fold itself, so we compare the PDE
and Galerkin exit times measured from entry. Their difference
can be smaller than the remainder bounds in separate expansions.
To estimate how much of the error persists after the initial
diffusion, we solve the adjoint equations backwards to entry.
We then compare the trajectories at equal times. During the jump a small time
shift can give a large field difference (Figure~\ref{fig:clocks}).
We use the fast mean again, now to pair the orbits at equal
levels. At $a=\rho$ we can compare times and profiles at the
respective hits.

\noindent\hyperref[sensitivity]{\emph{Can the same modes give a better prediction?}}
Two inputs that agree in every retained mode give the same
prediction under any rule based on these modes. One error is at
least half the gap between the PDE exit times
(Figure~\ref{fig:projection}). For a matching lower bound we
seek such a gap by adding modes $N$ and $N+m$ to a suitable
background. Both are omitted, yet their product contains mode
$m$, which survives mean subtraction for fixed $m\ge1$
(Figure~\ref{fig:modes}). We differentiate the exit map,
including the change in hitting time, to compute the response
to the pair. Two slow modes can decay before or after the fast
field relaxes. Thus the leading error can depend on the order
of limits even when the exits converge.

\subsection{First exit in the two limits}
The projection in Figure~\ref{fig:geometry} hides the spatial
variation at exit. For instance, when the mean of $u$ first
reaches $0.12$ in the rank-24 computation in Figure~\ref{fig:fields},
its values at the left and right endpoints are about $0.1583$
and $0.0786$.

\par\noindent\textbf{Delay past the fold.}
For the PDE and every Galerkin rank, Theorem~\ref{thm:passage}
states that the first hit exists and is transverse, with
\begin{equation}\label{introexit}
 \theta_{e,N}=T_N+\ep^{2/3}D_N+
      \ep\log(\ep^{-1/3})J_N+\ep C_{T,N}+O(\ep^{17/16}).
\end{equation}
The coefficient $D_N>0$ is determined by the first Airy zero,
the fast curvature and the reduced velocity at the fold.
The lag on approach to the fold and the cubic term in the
outgoing velocity contribute separately to $J_N$.
In physical time the logarithmic correction is
$J_N\log(\ep^{-1/3})$. The initial fast transient can affect
$C_{T,N}$, as we show after Proposition~\ref{prop:derivative}.

The outgoing fast orbit approaches the fold in backward time.
Its profile at the open square in Figure~\ref{fig:geometry} gives
the leading fast field at exit. The time and field expansions are
uniform over the entrance balls and all ranks.

Spatial variation can also shift $T_N$
away from $b_0$, the time when the slow mean vanishes.
For slow inputs $b_0+\delta z$ with fixed mean-zero $z$ of
spectral Sobolev norm at most one, we obtain
\[
 T_N-b_0=-\delta^2 B_2(z,N)+O(\delta^3)
\]
in the proof of Proposition~\ref{prop:amplitude}.
The quadratic form $B_2$ depends on the fold curvature and on
the decay of each mode before contact. For fixed $N$ with
$B_2(z,N)\ne0$, the shift and the Airy delay $\ep^{2/3}D_N$
have the same order at $\delta\asymp\ep^{1/3}$.

\par\noindent\textbf{Accuracy of the Galerkin approximation.}
We now measure exit times from the common entrance, without
subtracting $T_N$. Unless $g(u,v,0)=a_0+a_1v$ near the
homogeneous entrance for some constants $a_0,a_1$,
there is a reaction-dependent index $d$ for which
Theorem~\ref{thm:sharp} gives
\begin{equation}\label{introrate}
 \sup|\theta_{e,N}-\theta_{e,\infty}|
 \ \asymp\ \sup\nm{E_N^\ep-E_\infty^\ep}
 \ \asymp\ N^{-2h-2}(N^{-2d}+\ep).
\end{equation}
Both suprema range over the independent entrance balls.
By \eqref{clock}, with the mean-normalized $H^1$ norm and
the sum norm on triples,
\[
 |\theta_{e,N}-\theta_{e,\infty}|
 =|\av{v_{e,N}-v_{e,\infty}}|
 \le\nm{v_{e,N}-v_{e,\infty}}\le\nm{E_N^\ep-E_\infty^\ep}.
\]
Thus the worst slow field error has the same order.

For fixed small positive $\ep$ the errors in \eqref{introrate}
eventually fall below the $\ep^{17/16}$ scale of the remainder
bound in \eqref{introexit}.

The term $N^{-2h-2-2d}$ comes from the omitted slow data.
In a quadratic interaction of two such modes, each factor is
either a slow perturbation or its first-order fast response.
The index $d$ counts the fast responses in the leading interaction.
The entire quadratic source may subsequently pass through
an elliptic inverse. For example, $g=v^2$ gives $d=0$,
as does any $g$ with $g_{vv}$ nonzero arbitrarily close to
the entrance at $\ep=0$. Definition~\ref{def:d} distinguishes
$d=0,1,2$ even for smooth functions flat at the entrance.
For $d=1,2$, varying the fast data alone can produce the term
$\ep N^{-2h-2}$, which can dominate at high resolution.

For finite $d$, write $R=N^{-2h-2}(N^{-2d}+\ep)$.
Along any sequence $N\to\infty$, $\ep\downarrow0$, $\tau\to0^+$,
Theorem~\ref{thm:targets} gives, for time, slow field and triple alike,
\[
 \begin{aligned}
  \text{uniform error }o(\tau)
     &\quad\Longleftrightarrow\quad R=o(\tau),\\
  \text{error }o(\tau)\text{ for every fixed input}
     &\quad\Longleftrightarrow\quad R=O(\tau).
 \end{aligned}
\]
For the slow exit time, Theorem~\ref{thm:sharp} also gives
\eqref{introrate} as the optimal worst-case order among
deterministic predictors with the same two projections.

For each finite $d$ we find a nonconstant background and a
frequency difference $m$ for which the omitted pair changes the
contact time to leading order. When the index is positive we also
use a pair in the fast input for the lower bound at high resolution.

\par\noindent\textbf{Order of limits.}
The unscaled exit triple converges to the reduced PDE exit in
every joint limit, even when $g(u,v,0)=a_0+a_1v$ locally at
the homogeneous entrance. To detect the effect of the relative
rates, we scale the error for one input using its omitted modes.

For $f=u^2-v$, $g=uv^2$,
Theorem~\ref{thm:limits} gives a smooth input and a sequence of
ranks such that, with $w_{\ge N}$ the omitted slow tail,
\[
 \frac{E_\infty^\ep-E_N^\ep}{\Omega_N},\qquad
 \Omega_N=\frac{\av{w_{\ge N}^2}}{2(N\pi/L)^2}>0,
\]
converges whenever $\ep(N\pi/L)^2$ has a limit in $[0,\infty]$.
The two iterated limits differ both in time and in the first
nonconstant mode of the slow exit field.

The free heat factor for slow mode $N$ is
$\exp(-\ep(N\pi/L)^2t)$. In this example the response depends
on the initial fast field if we take the rank limit first and
on the relaxed fast field in the reverse order
(Figure~\ref{fig:sampling}).

\subsection{Related results}
At a simple planar fold, van Gils, Krupa and Szmolyan
\cite[Theorem~2.2, (2.5)]{VKS} obtained expansions in powers
and logarithms by blow-up. Kalyakin \cite[\S6, pp.~131--133]{Kal}
describes a logarithmic time shift in matching a Riccati solution
to a fast jump. For spatial problems, stability exchange has been
studied in transcritical Galerkin systems \cite{EK} and scalar
reaction--diffusion equations \cite[Theorems~3.2--3.3]{JKM}.
Avitabile et al.\ \cite[Theorem~4.5, Corollary~4.6 and Lemma~5.3]{ADVW}
obtained a centre reduction and fold normal form with infinitely
many fast and finitely many slow variables. Here the slow equation
itself has an unbounded diffusion generator.

Away from the fold, Hummel and Kuehn \cite[\S5]{HK}
split the slow spectrum to construct invariant graphs.
Engel, Hummel and Kuehn recall this construction in
\cite[Theorem~2.4]{EHK} and compare the graphs with Galerkin
graphs under a coupling of rank and time scales
\cite[Theorem~3.1, (3.4)]{EHK}. We retain all slow directions
at each rank and the full slow space for the PDE.
We parametrize an invariant graph for the frozen fast
equation by the fast mean and estimate the deviation from
this graph as the slow field evolves.

In \cite[Theorem~4.3]{E} the upper bound on the time-scale
ratio may depend on the rank. Section~6 of \cite{E} discusses a
rescaled Riccati limit and asks whether the extended Galerkin slow
manifolds converge as the rank increases. We prove convergence
of the first-exit maps for \eqref{pde}, leaving the question
about the extended graphs unresolved.

We interpret the quadratic order in \cite[(7b)]{E} in a field
norm. For instance, if $g=v^2r(u,v,\ep)$ with $r$ smooth, then
$\|Qg\|_{H^1}\le C\|v\|_{H^1}^2$ locally. In the indexing
of \cite[(15)]{E}, the bound for $H^v_k$, $2\le k\le k_0$,
involves only $v_1v_k$ and $v_i v_j$ with $i,j\ge2$.
For $v=b$ constant this bound gives $H^v_k=0$ for every such $k$.
Yet $g=uv^2$ satisfies the field estimate and gives $Qg=b^2Qu$,
which can have nonzero higher modes.

\par\noindent\textbf{Organization.}
Section~\ref{main} states the results. We prove Theorem~\ref{thm:passage}
in Sections~\ref{geometry}--\ref{outgoing} and use the same
estimates to bound the Galerkin error in Section~\ref{spectral}.
We use the response to omitted modes
(Sections~\ref{sensitivity}--\ref{waves}) both to prove optimality
in Section~\ref{optimal} and to distinguish the iterated limits in
Section~\ref{limits}. The appendices compare the bounded corrections,
prove Lemma~\ref{lem:detect} and describe the computations.

\par\noindent\textbf{Conventions and notation.}
We normalize the $L^2$ pairing by $\av{uv}$. The Neumann
eigenvalues of $-\Delta$ are $\mu_j=(j\pi/L)^2$, $j\ge0$.
We write $q_j=1+\mu_j$ and use the orthonormal basis
\[
 e_0=1,\quad e_j=\sqrt2\cos(j\pi(x+L/2)/L)\quad(j\ge1).
\]
The real spectral spaces $X^s$ have norms
$\nm w_s^2=\sum_{j\ge0}q_j^s|\av{w e_j}|^2$,
with the usual dual interpretation for $s<0$.
Equivalently, we reflect at the endpoints and use even periodic
Sobolev spaces. For example, $X^4$ requires both the first and
third derivatives to vanish at the endpoints. A smooth spatial
profile will mean an element of $\bigcap_{j\ge1}X^j$.
We set $X=X^1=H^1(I)$ and $\nm w=\nm w_1$, with sum norms on products.

For each integer $N\ge1$ let $P_N$ retain $0\le j<N$ and
$P_\infty=\id$. A finite-rank function is identified with its
inclusion in the full space. Constants in estimates may depend
on fixed parameters and regularity indices. We write $p\asymp q$
when $c q\le p\le C q$ with uniform positive constants. Generic
constants in inequalities may change from line to line.
\section{The first-exit map and its spectral accuracy}\label{main}

To compare first exits we use the same time origin, interval
length and sections at every rank. We first relate these choices
to the conventions in \cite{E}. Our $L$ is twice the half-length
there, and our mode $j$ has index $j+1$. Under the rescaling in
\cite[(32)]{E} the first coordinates are $\sqrt2\,a,\sqrt2\,b$.
Thus the sections in \cite[(42)--(44)]{E} with parameter $p$
correspond to $b_0=p^2/\sqrt2$, $\rho=p/\sqrt2$ and fast entrance
centre $-\sqrt{b_0}$. We choose the levels independently and centre
the fast ball at the actual homogeneous root. We keep $L$ fixed
throughout. The estimates need not be uniform under the length
rescaling of \cite[(47), (50)]{E}.

\subsection{The entrance and the reduced contact}
Fix $L>0$, an integer $h\ge1$ and the reactions in \eqref{pde}.
We assume that $H^u,g$ are $C^\infty$ on a neighborhood of
$(0,0,0)$ and, for $\ep\ge0$ there,
\begin{equation}\label{assum}
 |H^u(u,v,\ep)|\le C(\ep+|uv|+v^2+|u|^3).
\end{equation}
Fix sufficiently small $b_0,\rho>0$.
For small $b>0$ write $u_-(b)$ for the negative local root of
$f(u,b,0)=0$. Setting $u=\sqrt b\,x$ near $x=-1$ and using
the implicit function theorem gives $u_-(b)=-\sqrt b+O(b)$.
Put $u_-(0)=0$ and $u_b=u_-(b_0)$.
The entrance set $\cA_h$ consists of pairs $(u_i,w)\in X^h\times X^h$
with
\begin{equation}\label{ball}
 w=b_0+z_i,\quad Qz_i=z_i,\qquad
 \nm{u_i-u_b}_h\le r_0,\qquad \nm{z_i}_h\le\delta .
\end{equation}
We fix positive radii $r_0,\delta$ independently of $N,\ep$.
We impose no elliptic constraint relating $u_i$ and $w$.

At rank $N$ we write $P=P_N$ and set
\[
 F^\ep(u,v)=P f(u,v,\ep),\qquad G^\ep(u,v)=-1+P Qg(u,v,\ep).
\]
We use $F,G$ for the values at zero parameter and $F_1,G_1$
for the partial derivatives in $\ep$ there. The equations are
\begin{equation}\label{rank}
 u_t=\Delta u+F^\ep(u,v),\qquad
 v_t=\ep(\Delta v+G^\ep(u,v)),\qquad
 (u,v)(0)=(P u_i,Pw).
\end{equation}
In particular the nonlinearities are evaluated before projection.
We use mild solutions continuous in $X$, with the Neumann conditions
imposed by the heat semigroup even when $h=1$.
At the first hit we record the slow time and both fields,
\begin{equation}\label{event}
 \begin{gathered}
 t_e=\inf\{t>0:\av{u(t)}=\rho\},\qquad \theta_e=\ep t_e,\\
 E_N^\ep(u_i,w)=(\theta_e,v_e,u_e):=(\theta_e,v(t_e),u(t_e)).
 \end{gathered}
\end{equation}
In a construction at a single rank we suppress $N$. Unless
otherwise indicated, operator norms at that rank are taken on
the retained spaces.

For fixed small $v=b+z\in PX$ with $Qz=z$, the fast equation at $\ep=0$
has a local invariant graph with mean coordinate $a$,
\begin{equation}\label{graph}
 \U(a,v)=a+B(a,v),\qquad \av B=0,\qquad
 A(a,v)=\av{F(\U(a,v),v)}.
\end{equation}
The equation on the graph is $a_t=A(a,v)$.
Section~\ref{geometry} constructs the graph and shows that the
equilibrium condition $A(a,b+z)=0$ defines $b=\cB(a,z)$ with a
unique local minimum. We write
\begin{equation}\label{height}
 a_f(z)=\arg\min_a\cB(a,z),\quad b_f(z)=\cB(a_f(z),z),
 \qquad H(v)=b-b_f(z).
\end{equation}
For $H(v)>0$, let $a_-(v)<a_f(z)$ be the lower root,
$U(v)=\U(a_-(v),v)$, and set
\begin{equation*}\tag{2.6a}\label{velocities}
 \begin{aligned}
 S(a,v)&=G(\U(a,v),v),& V(a,v)&=\Delta v+S(a,v),\\
 S_-(v)&=G(U(v),v),& V_-(v)&=\Delta v+S_-(v).
 \end{aligned}
\end{equation*}
For $v\in PX$ the diffusion term in $V,V_-$ belongs to $PX^{-1}$.
At such inputs we use the mild form of the slow equation.
The reduced solution and its first contact are defined by
\begin{equation}\label{red}
 \begin{gathered}
 \bar v_\theta=V_-(\bar v),\quad \bar v(0)=Pw,\quad
 T=\inf\{\theta>0:H(\bar v(\theta))=0\},\\
 v_*=\bar v(T),\qquad a_*=a_f(Qv_*),\qquad u_*=\U(a_*,v_*).
 \end{gathered}
\end{equation}
A subscript $*$ denotes evaluation at $(a_*,v_*)$.
At contact we freeze $v$ at $v_*$ and follow the outgoing
fast orbit to $a=\rho$. This defines the reduced exit
\begin{equation}\label{E0}
 E_N^0(w)=(T,v_*,\U(\rho,v_*)).
\end{equation}
The outgoing segment takes no slow time in this definition, since
the slow field is constant in the layer equation.

\par\noindent\textbf{A passage in space and time.}
In Figure~\ref{fig:fields} we plot $u(x,\theta/\ep)$ and
$v(x,\theta/\ep)$ from \eqref{rank} at rank 24. We take
$L=\pi$, $b_0=0.04$, $\rho=0.12$ and $\ep=8\cdot10^{-6}$.
The reactions in \eqref{coupled} are $f=u^2+0.8u^3-v$ and
$g=(1+60u)v^2$. In Figures~\ref{fig:fields},
\ref{fig:amplitudes}, \ref{fig:profiles} and \ref{fig:resolution}
we project a single pair of initial fields,
\[
 w=0.04-0.023e_1+0.006e_2,\qquad u_i=U_{12}(w).
\]
We compute the attracting equilibrium $u_i$ once at rank 12.
At higher ranks its additional coefficients are initially zero.
For $h=1$ the two distances in \eqref{ball} are about $0.02475$
and $0.03519$, respectively. Theorem~\ref{thm:passage}
gives no numerical thresholds for these distances.

The reduced contact time is $T_{24}\simeq0.0395333540$.
We also locate the zero $\theta_H$ of
$H(v(\theta/\ep))$ near $T_{24}$, using the evolving slow field
in place of $\bar v$ in \eqref{red}. We find
$\theta_H-T_{24}\simeq1.60\cdot10^{-8}$, below the resolution
of the plot. At $\theta_H$ the frozen fast equation has a fold.
The evolving fast mean still lies below the mean of the fold
equilibrium (Figure~\ref{fig:profiles}(c)). The first hit
occurs at $\theta_e\simeq0.0403980070$.

\begin{figure}
 \centering

 \caption{Rank 24 solution from $u_i=U_{12}(w)$, with a common
 colour scale in each row. Solid curves mark zeros of the field,
 dashed lines mark $T_{24}$ and the right edge of each panel
 marks the first hit of $a=\rho$.}
 \label{fig:fields}
\end{figure}

The value of $u$ changes sign at the left endpoint before
$T_{24}$ and at the right endpoint afterwards. Over the same
short interval the zero of $v$ moves very little.

The delay $\theta_e-T_{24}\simeq0.000865$ in slow time
corresponds to about $108.1$ units of fast time. During
this delay, at $\theta=0.04$, $b=0$ although $v$ still
takes both signs.

\subsection{Passage at a fixed section}
The speed at which the reduced solution reaches the fold enters
the inner scalar equation through $V_*$, including its diffusion
term $\Delta v_*$. We set
\begin{equation}\label{coef}
 \begin{gathered}
 \phi=\U_{a,*},\qquad \kappa=\tfrac12 A_{aa,*},\qquad
 \nu=A_{v,*}[V_*],\qquad c=\tfrac16 A_{aaa,*},\qquad \psi=S_{a,*},\\
 \beta=(\kappa\nu)^{1/3},\qquad D=\zeta/\beta,\qquad
 J_-=\frac{A_{v,*}[\psi]}{2\kappa\nu},\\
 J=J_--\frac{c}{\kappa^2},\qquad Y=J V_*+\frac{\psi}{2\kappa}.
 \end{gathered}
\end{equation}
Here $\zeta=2.338107\ldots$ is the first positive zero of
$s\mapsto\Ai(-s)$ \cite[Table~9.9.1]{DLMF}. Write
$\eta=\ep^{1/3}$, $\ell=\log(1/\eta)$ and
$B_v^\rho=B_v(\rho,v_*)$. To state the field expansions together
with the time expansion, set
\begin{equation}\label{vectors}
 E_N^2=D(1,V_*, B_v^\rho[V_*]),\qquad
 E_N^\ell=(J,Y,B_v^\rho[Y]),\qquad
 E_N^3=(C_T,C_v,C_u).
\end{equation}
The superscripts $2$ and $3$ refer to powers of $\eta$,
and $\ell$ marks the coefficient of $\ep\ell$. The superscript
$\ep$ in \eqref{event} denotes the actual positive parameter.
Equations \eqref{ct}, \eqref{cv} and \eqref{cu} define
$C_T$, $C_v$ and $C_u$, respectively.
Our first theorem gives one remainder estimate for the triple
at the first hit, including the case $P=\id$.

\begin{theorem}\label{thm:passage}
Fix $L,h$ and the reactions as in \eqref{pde}, \eqref{assum}.
For all sufficiently small fixed $b_0,\rho>0$ there are
$r_*,\delta_*,\ep_0>0$ such that for $0<r_0\le r_*$ and
$0<\delta\le\delta_*$ the following conclusions hold for
every $(u_i,w)\in\cA_h$, $1\le N\le\infty$ and $0<\ep<\ep_0$.
All estimates are uniform in rank, parameter and input.

\begin{enumerate}
\item The reduced solution reaches a simple elliptic fold
transversely, with $b_0/2<T<2b_0$ and $\kappa,\nu\asymp1$.
For sufficiently large fixed $M$ and $0\le\theta\le T-M\eta^2$,
put $r=T-\theta$. Then
\begin{equation}\label{track}
 \nm{u-U(v)}\le C(e^{-\gamma t}+\ep/r),\qquad
 \nm{v-\bar v}\le C\ep(1+|\log r|)
\end{equation}
for some $\gamma>0$.
\item On every fixed bounded inner interval
$-R\le \tau=(\theta-T)/\eta^2\le D-\sigma$, $R,\sigma>0$,
\begin{equation}\label{inner}
 \begin{aligned}
 u&=u_*+\eta\phi W(\tau)+O_X(\eta^2\ell),&
 W(\tau)&=\frac{\beta}{\kappa}\frac{\Ai'(-\beta\tau)}{\Ai(-\beta\tau)},\\
 v&=v_*+\eta^2\tau V_*+O_X(\ep\ell).
 \end{aligned}
\end{equation}
In this assertion the constants and the upper bound on $\ep$
may depend on $R,\sigma$.
\item The solution of \eqref{rank} exists through its first hit
\eqref{event}, with $a_t(t_e)\ge c_\rho>0$. There are uniformly
bounded coefficients independent of $\ep$ such that
\begin{equation}\label{expansion}
 \nm{E_N^\ep-E_N^0-\eta^2 E_N^2-\ep\ell E_N^\ell-\ep E_N^3}
       _{\R\times X\times X}\le C\ep^{17/16}.
\end{equation}
Of the two inputs, only $w$ enters $E_N^0,E_N^2,E_N^\ell$.
The initial fast field can affect $E_N^3$.
\end{enumerate}
\end{theorem}

In physical time \eqref{expansion} reads
\[
 t_e=T/\ep+D/\eta+\ell J+C_T+O(\ep^{1/16}).
\]
Even for $f=u^2-v$ and constant data, the bounded term depends
on the observation level. In this case $J=0$ and $C_T=-1/\rho$
by \eqref{ct}.

Figure~\ref{fig:passage} illustrates why we measure delay from
$T_N$. In panel~(a) the reduced branch ends at the open circle.
The first hits occur $0.224$ and $0.865$ units to its right on
the plotted scale. The slow mean vanishes between them, at
$0.467$. Thus even a hit at positive $b$ can be delayed.
Panel~(b) compares the six delays in Table~\ref{tab:dynamic}
with the expansion on a logarithmic $\eta$ axis. The coefficients
are computed independently of the hits. In these runs the
logarithmic and bounded corrections account for most of the
difference from $D_{12}$.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 axis/.style={draw=black!75,thin},guide/.style={draw=black!55,densely dotted},
 first/.style={draw=river,line width=1.1pt},
 second/.style={draw=clay,line width=1.15pt,dash pattern=on 5pt off 2pt},
 reduced/.style={draw=black,line width=.9pt,dash pattern=on 1.6pt off 1.6pt},
 track/.style={line cap=round,line join=round}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,103,96}
 \node[anchor=west] at (-.32,4.93) {\textbf{(a)}\quad Fast mean near the fold};
 \draw[axis] (0,4.45) -- (0,0) -- (10.45,0);
 \draw[axis] (0.00000,0.00000) -- ++(0,-.07) node[below] {\(-0.5\)};
 \draw[axis] (1.74167,0.00000) -- ++(0,-.07) node[below] {\(-0.25\)};
 \draw[axis] (3.48333,0.00000) -- ++(0,-.07) node[below] {\(0\)};
 \draw[axis] (5.22500,0.00000) -- ++(0,-.07) node[below] {\(0.25\)};
 \draw[axis] (6.96667,0.00000) -- ++(0,-.07) node[below] {\(0.5\)};
 \draw[axis] (8.70833,0.00000) -- ++(0,-.07) node[below] {\(0.75\)};
 \draw[axis] (10.45000,0.00000) -- ++(0,-.07) node[below] {\(1\)};
 \draw[axis] (0.00000,0.89000) -- ++(-.07,0) node[left] {\(0\)};
 \draw[axis] (0.00000,1.90714) -- ++(-.07,0) node[left] {\(0.04\)};
 \draw[axis] (0.00000,2.92429) -- ++(-.07,0) node[left] {\(0.08\)};
 \draw[axis] (0.00000,3.94143) -- ++(-.07,0) node[left] {\(0.12\)};
 \node[rotate=90] at (-1.36,2.22) {$a=\av u$};
 \node at (5.225,-.85) {$10^3(\theta-T_{12})$};
 \draw[guide] (3.48333,0.00000) -- ++(0,3.94143);
 \draw[guide] (6.73430,0.00000) -- ++(0,3.94143);
 \draw[black!60,thin] (0.00000,3.94143) -- ++(10.45,0);
 \node[anchor=west] at (.02,4.18) {Section $a=\rho$};
 \node[fill=white,inner sep=1.2pt] at (6.734,2.60) {$b=0$};
 \draw[second,track] plot coordinates {
   (0.00000,0.20145) (0.39613,0.22843) (0.79226,0.25632) (1.18839,0.28522)
   (1.58451,0.31524) (1.98064,0.34651) (2.37677,0.37916) (2.77290,0.41337)
   (3.16903,0.44937) (3.56516,0.48740) (3.96128,0.52779) (4.35741,0.57094)
   (4.75354,0.61738) (5.14967,0.66777) (5.34773,0.69472) (5.54580,0.72301)
   (5.74386,0.75283) (5.94193,0.78435) (6.13999,0.81782) (6.33806,0.85352)
   (6.53612,0.89180) (6.73418,0.93310) (6.93225,0.97794) (7.13031,1.02703)
   (7.22934,1.05343) (7.32838,1.08125) (7.42741,1.11064) (7.52644,1.14179)
   (7.62547,1.17490) (7.72450,1.21023) (7.82354,1.24808) (7.92257,1.28880)
   (8.02160,1.33282) (8.12063,1.38065) (8.17015,1.40620) (8.21967,1.43295)
   (8.26918,1.46101) (8.31870,1.49049) (8.36821,1.52154) (8.41773,1.55430)
   (8.46725,1.58894) (8.51676,1.62566) (8.56628,1.66467) (8.61579,1.70623)
   (8.66531,1.75065) (8.71483,1.79825) (8.76434,1.84946) (8.81386,1.90474)
   (8.83862,1.93408) (8.86337,1.96466) (8.88813,1.99657) (8.91289,2.02990)
   (8.93765,2.06477) (8.96241,2.10129) (8.98716,2.13959) (9.01192,2.17982)
   (9.03668,2.22214) (9.06144,2.26673) (9.08620,2.31380) (9.11095,2.36357)
   (9.13571,2.41631) (9.16047,2.47231) (9.18523,2.53189) (9.20999,2.59545)
   (9.23474,2.66343) (9.24712,2.69922) (9.25950,2.73632) (9.27188,2.77479)
   (9.28426,2.81472) (9.29664,2.85621) (9.30902,2.89933) (9.32140,2.94421)
   (9.33378,2.99095) (9.34616,3.03969) (9.35853,3.09055) (9.37091,3.14370)
   (9.38329,3.19929) (9.39567,3.25750) (9.40805,3.31855) (9.42043,3.38264)
   (9.43281,3.45003) (9.44519,3.52098) (9.45757,3.59581) (9.46995,3.67486)
   (9.47614,3.71609) (9.48232,3.75852) (9.48851,3.80220) (9.49470,3.84721)
   (9.50089,3.89359) (9.50708,3.94143)
 };
 \draw[first,track] plot coordinates {
   (0.00000,0.26853) (0.21022,0.28547) (0.42044,0.30290) (0.63066,0.32084)
   (0.84088,0.33935) (1.05110,0.35848) (1.26133,0.37830) (1.47155,0.39888)
   (1.68177,0.42032) (1.89199,0.44273) (2.10221,0.46624) (2.31243,0.49102)
   (2.52265,0.51729) (2.73287,0.54533) (2.94309,0.57549) (3.15331,0.60829)
   (3.36353,0.64443) (3.46864,0.66407) (3.57375,0.68497) (3.67886,0.70736)
   (3.78398,0.73155) (3.88909,0.75790) (3.99420,0.78694) (4.09931,0.81939)
   (4.15186,0.83721) (4.20442,0.85631) (4.25697,0.87690) (4.30953,0.89925)
   (4.36208,0.92371) (4.41464,0.95073) (4.46719,0.98088) (4.51975,1.01497)
   (4.54603,1.03382) (4.57230,1.05411) (4.59858,1.07604) (4.62486,1.09987)
   (4.65114,1.12594) (4.67741,1.15464) (4.70369,1.18647) (4.72997,1.22208)
   (4.74311,1.24157) (4.75625,1.26233) (4.76939,1.28452) (4.78252,1.30832)
   (4.79566,1.33393) (4.80880,1.36159) (4.82194,1.39159) (4.83508,1.42426)
   (4.84822,1.46004) (4.86136,1.49941) (4.87450,1.54301) (4.88107,1.56662)
   (4.88763,1.59161) (4.89420,1.61808) (4.90077,1.64620) (4.90734,1.67613)
   (4.91391,1.70805) (4.92048,1.74220) (4.92705,1.77882) (4.93362,1.81822)
   (4.94019,1.86072) (4.94676,1.90675) (4.95333,1.95677) (4.95661,1.98345)
   (4.95990,2.01136) (4.96318,2.04057) (4.96647,2.07120) (4.96975,2.10334)
   (4.97304,2.13712) (4.97632,2.17268) (4.97961,2.21015) (4.98289,2.24971)
   (4.98618,2.29154) (4.98946,2.33586) (4.99275,2.38289) (4.99603,2.43291)
   (4.99931,2.48621) (5.00260,2.54315) (5.00588,2.60412) (5.00917,2.66959)
   (5.01081,2.70417) (5.01245,2.74007) (5.01410,2.77739) (5.01574,2.81621)
   (5.01738,2.85661) (5.01902,2.89872) (5.02067,2.94263) (5.02231,2.98847)
   (5.02395,3.03637) (5.02559,3.08649) (5.02723,3.13898) (5.02888,3.19402)
   (5.03052,3.25181) (5.03216,3.31257) (5.03380,3.37653) (5.03545,3.44397)
   (5.03709,3.51520) (5.03873,3.59053) (5.04037,3.67037) (5.04119,3.71210)
   (5.04202,3.75512) (5.04284,3.79950) (5.04366,3.84529) (5.04448,3.89258)
   (5.04530,3.94143)
 };
 \draw[reduced] plot coordinates {
   (-0.00000,0.28099) (0.09519,0.28893) (0.18908,0.29686) (0.28167,0.30480)
   (0.37298,0.31273) (0.46298,0.32067) (0.55169,0.32860) (0.63910,0.33654)
   (0.72520,0.34447) (0.81001,0.35241) (0.89352,0.36035) (0.97572,0.36828)
   (1.05662,0.37622) (1.13621,0.38415) (1.21450,0.39209) (1.29147,0.40002)
   (1.36715,0.40796) (1.44151,0.41589) (1.51456,0.42383) (1.58630,0.43176)
   (1.65672,0.43970) (1.72583,0.44763) (1.79363,0.45557) (1.86011,0.46350)
   (1.92528,0.47144) (1.98912,0.47937) (2.05165,0.48731) (2.11286,0.49524)
   (2.17274,0.50318) (2.23131,0.51111) (2.28855,0.51905) (2.34446,0.52698)
   (2.39905,0.53492) (2.45231,0.54285) (2.50425,0.55079) (2.55486,0.55872)
   (2.60413,0.56666) (2.65208,0.57459) (2.69869,0.58253) (2.74397,0.59046)
   (2.78792,0.59840) (2.83053,0.60634) (2.87181,0.61427) (2.91175,0.62221)
   (2.95034,0.63014) (2.98760,0.63808) (3.02352,0.64601) (3.05810,0.65395)
   (3.09133,0.66188) (3.12323,0.66982) (3.15377,0.67775) (3.18297,0.68569)
   (3.21082,0.69362) (3.23733,0.70156) (3.26248,0.70949) (3.28629,0.71743)
   (3.30874,0.72536) (3.32984,0.73330) (3.34959,0.74123) (3.36799,0.74917)
   (3.38502,0.75710) (3.40070,0.76504) (3.41503,0.77297) (3.42799,0.78091)
   (3.43959,0.78884) (3.44984,0.79678) (3.45872,0.80471) (3.46623,0.81265)
   (3.47239,0.82058) (3.47717,0.82852) (3.48060,0.83645) (3.48265,0.84439)
   (3.48333,0.85233)
 };
 \draw[black,line width=.9pt,fill=white] (3.48333,0.85233) circle (.075);
 \draw[black!75,thin] (3.48333,0.85233) ++(-.055,.085) -- (2.85,1.49) -- (2.53,1.49);
 \node[anchor=east] at (2.56,1.49) {Fold};
 \filldraw[draw=river,fill=river] (5.04530,3.94143) circle (.078);
 \filldraw[draw=clay,fill=clay] (9.50708,3.94143) ++(0,.115)
   -- ++(.115,-.115) -- ++(-.115,-.115) -- ++(-.115,.115) -- cycle;
 \node[river] at (5.045,4.19) {$0.224$};
 \node[clay] at (9.50,4.19) {$0.865$};
 \node at (6.734,4.19) {$0.467$};
 \draw[reduced] (.16,3.28) -- (.86,3.28);
 \node[anchor=west] at (.92,3.28) {Reduced};
 \draw[first] (.16,2.79) -- (.86,2.79);
 \node[anchor=west] at (.92,2.79) {$\eta=0.01$};
 \draw[second] (.16,2.30) -- (.86,2.30);
 \node[anchor=west] at (.92,2.30) {$\eta=0.02$};
 \begin{scope}[yshift=-4.83cm]
 \node[anchor=west] at (-.32,3.03) {\textbf{(b)}\quad Delay to the section};
 \draw[axis] (0,2.55) -- (0,0) -- (10.45,0);
 \draw[axis] (0.00000,0.00000) -- ++(0,-.07) node[below] {\(0.0005\)};
 \draw[axis] (1.96357,0.00000) -- ++(0,-.07) node[below] {\(0.001\)};
 \draw[axis] (3.92715,0.00000) -- ++(0,-.07) node[below] {\(0.002\)};
 \draw[axis] (6.52285,0.00000) -- ++(0,-.07) node[below] {\(0.005\)};
 \draw[axis] (8.48643,0.00000) -- ++(0,-.07) node[below] {\(0.01\)};
 \draw[axis] (10.45000,0.00000) -- ++(0,-.07) node[below] {\(0.02\)};
 \draw[axis] (0.00000,0.23182) -- ++(-.07,0) node[left] {\(2.16\)};
 \draw[axis] (0.00000,0.69545) -- ++(-.07,0) node[left] {\(2.20\)};
 \draw[axis] (0.00000,1.15909) -- ++(-.07,0) node[left] {\(2.24\)};
 \draw[axis] (0.00000,1.62273) -- ++(-.07,0) node[left] {\(2.28\)};
 \draw[axis] (0.00000,2.08636) -- ++(-.07,0) node[left] {\(2.32\)};
 \node[rotate=90] at (-1.36,1.27) {$(\theta_e-T_{12})/\eta^2$};
 \node at (5.225,-.86) {$\eta=\ep^{1/3}$};
 \draw[black!70,dashed] (0.00000,2.26099) -- ++(10.45,0);
 \node[above,inner sep=1.8pt] at (8.85,2.26) {Airy term $D_{12}$};
 \draw[pine,line width=1.06pt,track] plot coordinates {
   (0.00000,2.19292) (0.08708,2.19094) (0.17417,2.18891) (0.26125,2.18682)
   (0.34833,2.18467) (0.43542,2.18246) (0.52250,2.18018) (0.60958,2.17784)
   (0.69667,2.17542) (0.78375,2.17294) (0.87083,2.17039) (0.95792,2.16777)
   (1.04500,2.16507) (1.13208,2.16229) (1.21917,2.15943) (1.30625,2.15649)
   (1.39333,2.15346) (1.48042,2.15035) (1.56750,2.14715) (1.65458,2.14386)
   (1.74167,2.14047) (1.82875,2.13698) (1.91583,2.13340) (2.00292,2.12971)
   (2.09000,2.12591) (2.17708,2.12201) (2.26417,2.11799) (2.35125,2.11386)
   (2.43833,2.10961) (2.52542,2.10524) (2.61250,2.10074) (2.69958,2.09611)
   (2.78667,2.09135) (2.87375,2.08645) (2.96083,2.08142) (3.04792,2.07624)
   (3.13500,2.07091) (3.22208,2.06543) (3.30917,2.05979) (3.39625,2.05399)
   (3.48333,2.04802) (3.57042,2.04188) (3.65750,2.03557) (3.74458,2.02908)
   (3.83167,2.02240) (3.91875,2.01553) (4.00583,2.00846) (4.09292,2.00119)
   (4.18000,1.99372) (4.26708,1.98603) (4.35417,1.97812) (4.44125,1.96998)
   (4.52833,1.96161) (4.61542,1.95301) (4.70250,1.94415) (4.78958,1.93505)
   (4.87667,1.92568) (4.96375,1.91605) (5.05083,1.90615) (5.13792,1.89596)
   (5.22500,1.88548) (5.31208,1.87470) (5.39917,1.86362) (5.48625,1.85222)
   (5.57333,1.84049) (5.66042,1.82844) (5.74750,1.81603) (5.83458,1.80328)
   (5.92167,1.79016) (6.00875,1.77668) (6.09583,1.76280) (6.18292,1.74854)
   (6.27000,1.73386) (6.35708,1.71878) (6.44417,1.70326) (6.53125,1.68730)
   (6.61833,1.67089) (6.70542,1.65402) (6.79250,1.63666) (6.87958,1.61881)
   (6.96667,1.60046) (7.05375,1.58159) (7.14083,1.56218) (7.22792,1.54223)
   (7.31500,1.52171) (7.40208,1.50061) (7.48917,1.47891) (7.57625,1.45660)
   (7.66333,1.43365) (7.75042,1.41006) (7.83750,1.38580) (7.92458,1.36086)
   (8.01167,1.33521) (8.09875,1.30884) (8.18583,1.28172) (8.27292,1.25384)
   (8.36000,1.22517) (8.44708,1.19569) (8.53417,1.16538) (8.62125,1.13422)
   (8.70833,1.10218) (8.79542,1.06924) (8.88250,1.03537) (8.96958,1.00055)
   (9.05667,0.96475) (9.14375,0.92794) (9.23083,0.89009) (9.31792,0.85118)
   (9.40500,0.81118) (9.49208,0.77006) (9.57917,0.72778) (9.66625,0.68431)
   (9.75333,0.63962) (9.84042,0.59368) (9.92750,0.54646) (10.01458,0.49790)
   (10.10167,0.44799) (10.18875,0.39668) (10.27583,0.34394) (10.36292,0.28971)
   (10.45000,0.23397)
 };
 \foreach \pt in {(0.00000,2.19291),(1.96357,2.13136),(3.92715,2.01477),(6.52285,1.68861)}{
    \draw[black,line width=.9pt,fill=white] \pt circle (.072);
 }
 \filldraw[river] (8.48643,1.18294) circle (.078);
 \filldraw[clay] (10.45000,0.25074) ++(0,.115) -- ++(.115,-.115)
   -- ++(-.115,-.115) -- ++(-.115,.115) -- cycle;
 \draw[pine,line width=1.06pt] (.55,1.03) -- (1.23,1.03);
 \node[anchor=west] at (1.29,1.03) {$D_{12}+\eta(\ell J_{12}+C_{T,12})$};
 \draw[black,line width=.9pt,fill=white] (.89,.51) circle (.072);
 \node[anchor=west] at (1.29,.51) {Computed first hits};
 \end{scope}
\end{tikzpicture}
 \caption{Computed first hits and scaled delays at rank 12
 for \eqref{coupled} with $L=\pi$, $b_0=0.04$ and $\rho=0.12$.}
 \label{fig:passage}
\end{figure}

\subsection{Which entrance modes must be resolved?}
The sharp bounds in Theorems~\ref{thm:sharp} and~\ref{thm:targets}
concern spectral resolution for finite $d$.
Equation~\eqref{expansion} gives an upper bound for the remainder
at each rank. We determine $d$ in \eqref{introrate} at the
entrance, whereas \eqref{coef} uses values at contact.
All derivatives in the following test are derivatives of the
scalar reactions at $\ep=0$.

\begin{definition}\label{def:d}
Call a function locally zero if it vanishes on some open
neighborhood of $(u_b,b_0)$. Write
$\partial_0=\partial_{vv}$, $\partial_1=\partial_{uv}$ and
$\partial_2=\partial_{uu}$. Let $d$ be the least $i\in\{0,1,2\}$
such that
\begin{equation}\label{test}
 \begin{aligned}
 &\partial_i g\text{ is not locally zero},\qquad\text{or}\\
 &\partial_i f\text{ and }g_u\text{ are both not locally zero}.
 \end{aligned}
\end{equation}
Set $d=\infty$ if there is no such $i$.
\end{definition}

In the second alternative of \eqref{test}, the sets where the two
derivatives are nonzero may be disjoint. Since $f_{uu}>0$ near
entry, $d=\infty$ precisely when $g(u,v,0)=a_0+a_1v$ locally for
constants $a_0,a_1$.
If $g(u,v,0)=v^2 r(u,v)$ is analytic on a connected neighborhood
of the origin and the entrance, either it vanishes there or $d=0$.
Indeed, if $g_{vv}$ vanishes on an open subset, it vanishes
throughout the neighborhood. Divisibility by $v^2$ then gives $g=0$.

To realize all three indices, let $f=u^2-v$ and let $\chi$ be
smooth, zero near $0$ and one near $b_0$. The reactions
\begin{equation}\label{three}
 g=v^2,\qquad g=uv\chi(v),\qquad g=u\chi(v)
\end{equation}
give $d=0,1,2$ respectively. All three are divisible by $v^2$
near zero.
One can first choose a small $b_0$ and use a cutoff in $v/b_0$,
multiplying the reaction by a positive constant as small as
necessary to control the finitely many derivative bounds in the
local estimates.

For finite $d$ and $N<\infty$ put
\begin{equation}\label{rates}
 r_{N,d}=q_N^{-h-d-1},\qquad
 R_{N,\ep}=r_{N,d}+\ep q_N^{-h-1}.
\end{equation}
An exit error $\mathfrak e$ will mean any one of
\[
 |\theta_{e,N}-\theta_{e,\infty}|,\qquad
 \nm{v_{e,N}-v_{e,\infty}},\qquad \nm{E_N^\ep-E_\infty^\ep}.
\]
We also compare solutions at identical times up to the earlier
hit. For $j=0,1$ let
\begin{equation}\label{sync}
 \cD_{N,j}^\ep=
 \sup_{0\le t\le\min(t_{e,N},t_{e,\infty})}
 \big(\nm{u_N(t)-u_\infty(t)}_j+\nm{v_N(t)-v_\infty(t)}_j\big).
\end{equation}
The supremum in \eqref{sync} includes $t=0$ and hence detects
the initial tails. For the exit time we also ask how accurately
one can predict the hit from the two projections alone.

\begin{theorem}\label{thm:sharp}
Under the hypotheses of Theorem~\ref{thm:passage} fix
sufficiently small positive radii $r_0,\delta$ in \eqref{ball}.
They may depend on the neighborhoods of local vanishing in
Definition~\ref{def:d}. Suppose $d<\infty$.
For all sufficiently large $N$ and sufficiently small $\ep>0$,
independently,
\begin{equation}\label{sharp}
 \sup_{\cA_h}\mathfrak e\asymp R_{N,\ep},\qquad
 \sup_{\cA_h}\cD_{N,j}^\ep
 \asymp q_N^{(j-h)/2}+\min\{1,R_{N,\ep}/\ep\}.
\end{equation}
Optimizing over all deterministic predictors of the exit time
from the same projections gives
\begin{equation}\label{minimax}
 \inf_{\mathcal P}\ \sup_{(u_i,w)\in\cA_h}
 \left|\mathcal P(P_N u_i,P_N w)-\theta_{e,\infty}(u_i,w)\right|
 \asymp R_{N,\ep}.
\end{equation}
The rule may depend on $N,\ep$ and the problem parameters and
receives exact coefficients. In addition,
$\sup_{\cA_h}|T_N-T_\infty|\asymp r_{N,d}$.
\end{theorem}

For $0<d<\infty$ the two terms in \eqref{rates} agree at
$\ep q_N^d=1$. Although $\ep q_N^{-h-1}=o(\ep)$ in every
joint limit, this term dominates $r_{N,d}$ when
$\ep q_N^d\to\infty$. The next theorem distinguishes a uniform
accuracy requirement from one imposed on each fixed input.

\begin{theorem}\label{thm:targets}
Assume the hypotheses of Theorem~\ref{thm:sharp}. Along any
sequence $N\to\infty$, $\ep\downarrow0$, $\tau\to0^+$, let
$\mathfrak s=R_{N,\ep}$ for an exit error. For this theorem one
may also take $\mathfrak e=\cD_{N,j}^\ep$ and
$\mathfrak s=q_N^{(j-h)/2}+R_{N,\ep}/\ep$. Then
\begin{align}
 \sup_{\cA_h}\mathfrak e=o(\tau)
      &\quad\Longleftrightarrow\quad\mathfrak s=o(\tau),
                                                   \label{uniform}\\
 \mathfrak e=o(\tau)\ \text{for every fixed input in }\cA_h
      &\quad\Longleftrightarrow\quad\mathfrak s=O(\tau).
                                                   \label{fixed}
\end{align}
When $\mathfrak s=O(\tau)$, convergence in \eqref{fixed} is
uniform on each compact subset of $\cA_h$ in $X^h\times X^h$.
If $\mathfrak s/\tau$ is unbounded,
then $\limsup\mathfrak e/\tau=\infty$ on a residual subset of
a nonempty relatively open set of inputs. Here residual means
containing a countable intersection of relatively open dense
sets in that open set.
\end{theorem}

For exit accuracy $o(\ep^\gamma)$, $\gamma>0$, set
\[
 p_1(\gamma)=N\ep^{\gamma/[2(h+d+1)]},\qquad
 p_2(\gamma)=N\ep^{(\gamma-1)/[2(h+1)]}.
\]
The necessary and sufficient conditions in \eqref{uniform} and
\eqref{fixed} become, respectively,
\begin{equation}\label{powers}
 \min_{i=1,2}p_i(\gamma)\longrightarrow\infty,\qquad
 \liminf\min_{i=1,2}p_i(\gamma)>0 .
\end{equation}
Since $p_2(\gamma)\to\infty$
for $\gamma\le1$, only $p_1(\gamma)$ matters for resolving the
Airy delay ($\gamma=2/3$) or achieving $o(1)$ error in physical
time ($\gamma=1$). For $d=1,2$ the second product gives the
stricter threshold when $\gamma>1+(h+1)/d$.

Figure~\ref{fig:powers} shows the distinction between the
two accuracy requirements. For $h=1$, $d=2$ and
$N\asymp\ep^{-p}$, the terms in \eqref{rates} have orders
$\ep^{8p}$ and $\ep^{1+4p}$. The smaller exponent traces the
solid boundary. The dashed segments extend the larger exponent.
Below the boundary the target holds uniformly. Above it some
inputs miss the target, while for constant data even the
rank-one prediction is exact.

To resolve the Airy delay we need $p>1/12$ in \eqref{uniform} and $p\ge1/12$
in \eqref{fixed}. For $o(1)$ error in physical time the threshold
is $1/8$ with the same strict and weak inequalities.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 axis/.style={draw=black!75,thin},guide/.style={draw=black!60,densely dotted}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{tint}{RGB}{222,239,236}
 \coordinate (B) at (5.20000,3.30000);
 \coordinate (A) at (1.73333,1.10000);
 \coordinate (P) at (2.60000,1.65000);
 \coordinate (F) at (10.40000,4.95000);
 \fill[tint] (0,0) -- (B) -- (F) -- (10.4,0) -- cycle;
 \draw[axis] (0,5.61) -- (0,0) -- (10.4,0);
 \foreach \x/\s in {0/0,1.73333/{\tfrac1{12}},2.6/{\tfrac18},5.2/{\tfrac14},
                    7.8/{\tfrac38},10.4/{\tfrac12}}{
   \draw[axis] (\x,0) -- ++(0,-.075) node[below] {$\s$};
 }
 \foreach \y/\s in {1.1/{\tfrac23},1.65/1,3.30/2,4.95/3}{
   \draw[axis] (0,\y) -- ++(-.075,0) node[left] {$\s$};
 }
 \node at (5.2,-.97) {Rank exponent $p$ in $N\asymp\ep^{-p}$};
 \node[rotate=90] at (-1.03,2.77) {Target exponent $\gamma$};
 \foreach \pt in {A,P,B}{
   \draw[guide] (0,0 |- \pt) -- (\pt) -- (\pt |- 0,0);
 }
 \draw[clay,dashed,line width=.7pt] (0.00000,1.65000) -- (B);
 \draw[river,dashed,line width=.7pt] (B) -- (8.84000,5.61000);
 \draw[river,line width=1.6pt] (0,0) -- (B);
 \draw[clay,line width=1.6pt] (B) -- (F);
 \foreach \pt in {A,P}{
   \draw[line width=.8pt,fill=white] (\pt) circle (.076);
 }
 \fill (B) circle (.085);
 \node[anchor=west] at (.25,5.12) {Some inputs miss the target};
 \node[anchor=west,river] at (2.60,4.17) {Slow input $8p$};
 \draw[river,thin] (4.98,4.17) -- (5.65,4.17) -- (6.24,3.96);
 \node[clay] at (8.45,3.55) {Fast input $1+4p$};
 \draw[clay,thin] (8.65,3.80) -- (8.65,4.3947);
 \node at (7.21,2.09) {Uniform $o(\ep^\gamma)$};
 \node at (7.21,1.61) {over the entrance balls};
 \node[anchor=west] at (5.32,2.91) {Balance $(\tfrac14,2)$};
\end{tikzpicture}
 \caption{Exit accuracy $o(\ep^\gamma)$ in Theorem~\ref{thm:targets}
 for $h=1$, $d=2$, $N\asymp\ep^{-p}$ and $p,\gamma>0$.
 On the solid boundary the target holds for each fixed input
 but fails as a uniform bound on the entrance balls. Open
 circles mark the Airy and physical time thresholds. The two
 exponents in \eqref{rates} agree at the filled point.}
 \label{fig:powers}
\end{figure}

The next comparison separates the error of the reduced arrival
from the error of passage past the fold. It also covers the
exceptional class $d=\infty$.

\begin{proposition}\label{prop:coeff}
With the entrance choices of Theorem~\ref{thm:sharp} and finite
$d$, uniformly on $\cA_h$,
\begin{equation}\label{coeff}
 \sum_{i\in\{0,2,\ell\}}\nm{E_N^i-E_\infty^i}
     \le C r_{N,d},\qquad
 \nm{E_N^3-E_\infty^3}\le C q_N^{-h}.
\end{equation}
Consequently
\begin{equation}\label{quantjoint}
 \begin{aligned}
 &\nm{(E_N^\ep-E_\infty^\ep)-(E_N^0-E_\infty^0)}\\
 &\qquad\le C(\eta^2 r_{N,d}+\ep q_N^{-h}+\ep^{17/16})
       \le C'(r_{N,d}+\ep)^{17/16}.
 \end{aligned}
\end{equation}
If $d=\infty$, for sufficiently small fixed entrance radii and
every fixed $m>0$,
\begin{equation}\label{exception}
 \sum_{i\in\{0,2,\ell\}}\nm{E_N^i-E_\infty^i}\le C_m q_N^{-m},\qquad
 \nm{E_N^\ep-E_\infty^\ep}\le C_m(q_N^{-m}+\ep q_N^{-h-1}).
\end{equation}
The second bound in \eqref{coeff} for $E_N^3-E_\infty^3$
also holds for $d=\infty$. If $g(u,v,0)=0$ and $f(u,v,0)$ is
analytic on a neighborhood of the local passage, the sum over
$i=0,2,\ell$ in \eqref{exception} is $O(e^{-cN})$ for some $c>0$.
\end{proposition}

Under the zero-parameter analyticity and vanishing assumptions
of Proposition~\ref{prop:coeff}, \eqref{expansion} gives $o(\ep)$
exit accuracy when $N\ge C_1\log(1/\ep)$ for sufficiently large
$C_1$. Proposition~\ref{prop:analytic} refines the upper bounds at
positive parameter.

For a particular input we can test the accuracy of the exit
prediction by solving two finite reduced problems. The input
may even vary with the rank and parameter. Suppose $N\to\infty$,
$\ep\downarrow0$ and $\gamma\in\{2/3,1\}$. If the finite reference
rank $M$ satisfies $M\ep^{\gamma/[2(h+1)]}\to\infty$, then
\begin{equation}\label{finitetest}
 \begin{gathered}
 E_N^\ep-E_\infty^\ep=\cR_N-\cR_M+o(\ep^\gamma),\\
 \cR_n=
 \begin{cases}
 E_n^0,&\gamma=2/3,\\
 E_n^0+\eta^2 E_n^2+\ep\ell E_n^\ell,&\gamma=1 .
 \end{cases}
 \end{gathered}
\end{equation}
Indeed, by \eqref{coeff} and \eqref{exception},
$\cR_M-\cR_\infty=o(\ep^\gamma)$. When we subtract
\eqref{expansion} at $N$ and $\infty$, the difference of the
bounded corrections is $o(1)$. For $\gamma=2/3$ the difference
of the Airy coefficients is also $o(1)$, and $\ep\ell=o(\ep^{2/3})$.
All these estimates are uniform on $\cA_h$, which proves
\eqref{finitetest}. Writing $[\cdot]_\theta$ for the time component,
we see that the time error is $o(\ep^\gamma)$ if and only if
$[\cR_N-\cR_M]_\theta=o(\ep^\gamma)$. This test allows cancellation
among the terms in \eqref{finitetest}.

\subsection{Dependence on the order of limits}
For all $d$, the unscaled exit maps converge uniformly on the
entrance balls of Proposition~\ref{prop:coeff}. In fact,
\[
 \lim_{\substack{N\to\infty\\\ep\downarrow0}} E_N^\ep
 =\lim_{N\to\infty}\lim_{\ep\downarrow0} E_N^\ep
 =\lim_{\ep\downarrow0}\lim_{N\to\infty} E_N^\ep
 = E_\infty^0 .
\]
The joint limit and the first iterated limit follow from
\eqref{expansion}, \eqref{coeff} and \eqref{exception}.
For the second iterated limit we first let $N\to\infty$ at fixed
small $\ep>0$ in \eqref{sharp} or \eqref{exception}. We then apply
\eqref{expansion} at infinite rank. Furthermore,
\[
 \frac{\theta_{e,N}-T_N}{\ep^{2/3}}\longrightarrow D_\infty
\]
in every joint limit. Indeed, the time component of $E_N^2$ is
$D_N$ by \eqref{vectors}, so \eqref{coeff} or \eqref{exception}
gives $D_N\to D_\infty$ in \eqref{introexit}. For finite $d$, the
resolution conditions in \eqref{powers} at $\gamma=2/3$ apply
when the times are compared from the same entrance.

To examine the effect of a pair of omitted slow frequencies,
we normalize the error by a quantity that depends on the input,
\begin{equation}\label{omega}
 \Omega_N(w)=\frac{\nm{(\id-P_N)w}_0^2}{2\mu_N}.
\end{equation}
For $(\id-P_N)w=c e_N$ this is the integrated energy of the
freely diffusing tail in slow time,
\[
 \int_0^\infty\nm{e^{\theta\Delta}c e_N}_0^2\dd\theta
   =\frac{c^2}{2\mu_N}.
\]
The next theorem uses \eqref{omega} for a single fixed input.

\begin{theorem}\label{thm:limits}
Take $f=u^2-v$, $g=uv^2$ and fix $L,h,b_0,\rho,r_0,\delta$
as in Theorem~\ref{thm:sharp}. For every constant $a_i\ne u_b$
sufficiently close to $u_b$ there exist a slow input
$w\in\bigcap_{j\ge1}X^j$ with $(a_i,w)\in\cA_h$ and ranks
$N_k\uparrow\infty$ with $\Omega_{N_k}(w)>0$ having the following
property. For
\[
 Z_k^\ep=\frac{E_\infty^\ep(a_i,w)-E_{N_k}^\ep(a_i,w)}{\Omega_{N_k}(w)},
\]
both iterated limits
$\lim_{k\to\infty}\lim_{\ep\downarrow0}Z_k^\ep$ and
$\lim_{\ep\downarrow0}\lim_{k\to\infty}Z_k^\ep$ exist. They differ
in the time component and in the $e_1$ coefficient of the slow
exit field. Along each joint sequence with
$\ep\mu_{N_k}\to\lambda\in[0,\infty]$ the limit is given by
\eqref{limitformula}. The same $w$ works for all these limits
and can be chosen arbitrarily close to $b_0$ in $X^h$.
\end{theorem}

Here $\Omega_{N_k}(w)$ decays faster than every inverse power
of $N_k$. The dependence on the order of limits concerns the
coefficient of this small error. Section~\ref{limits} first
computes it for two omitted frequencies and then places a
sequence of such pairs in a single profile.

We turn to the proof of Theorem~\ref{thm:passage}.
The first question is how long the solution tracks the attracting
root. In the range of \eqref{lag}, the distance from this root
to the fold in the fast mean has scale $\sqrt{T-\theta}$,
whereas the lag has scale $\ep/(T-\theta)$. Balancing the two
suggests the scale $T-\theta\asymp\eta^2$ for the Airy
approximation in \eqref{inner}. Figure~\ref{fig:lag} illustrates
this balance.

\section{The fast graph and the elliptic fold}\label{geometry}

The passage law requires two descriptions of the fast equation.
A stationary equation locates the fold, while an invariant graph
gives the velocity of the fast mean away from equilibrium. We
construct both and relate their derivatives at the fold. The
estimates are uniform in rank because the first eigenvalue of
$-\Delta$ on the mean-zero subspace is the fixed number $\mu_1>0$.

\subsection{Estimates on the Neumann scale}
We use three heat estimates for $s>0$, $j\in\R$ and $r\ge0$.
\begin{equation}\label{heat}
 \begin{aligned}
 \nm{e^{s\Delta}Q}_{X^j\to X^{j+r}}&
   \le C_r(1+s^{-r/2})e^{-\mu_1s/2},\\
 \nm{e^{s\Delta}(\id-P_N)}_{X^j\to X^j}&\le e^{-\mu_Ns},\\
 \nm{(e^{s\Delta}-\id)y}_j&\le C\sqrt s\,\nm y_{j+1}.
 \end{aligned}
\end{equation}
Each inequality follows by taking the supremum of the corresponding
Fourier multiplier.
For integers $k\ge1$ and $-k\le j\le k$,
\begin{equation}\label{product}
 \nm{uv}_j\le C_k\nm u_k\nm v_j,\qquad
 \nm{uv}_{-1}\le C\nm u_0\nm v_0.
\end{equation}
For nonnegative integer $j$ the first estimate follows from the
product rule and $X\hookrightarrow L^\infty$. Duality gives the
negative indices and interpolation gives the intermediate ones.
For the second estimate we test $uv$ against functions in $X$.

On bounded $X$ sets with values in a compact subset of the domain
of a smooth scalar function $D_1$, we have, also for vector inputs,
\begin{equation}\label{compose}
 \nm{D_1(u)}_k\le C_k(1+\nm u_k).
\end{equation}
Indeed, in each product of positive-order derivatives of total
order $j\le k$, we estimate one factor in $L^2$ and the others
in $L^\infty$. A derivative of order $i$ requires an $X^i$ bound
in the first case and an $X^{i+1}$ bound in the second. For
$k>1$, interpolation between $X$ and $X^k$ therefore gives a total
power $(j-1)/(k-1)\le1$ of the high norm.
For $k=1$ we use the chain rule. The integral Taylor formula and
\eqref{product} also give smooth dependence in $X^k$ on bounded
$X^k$ sets. All these estimates apply before projecting.

The integral equations of \eqref{rank} are locally contractive
on continuous $X$ paths after the time interval is shortened.
The solution continues as long as the $X$ bounds and the distance
of the ranges from the boundary of the reaction domain are
controlled. Boundedness in $X$ up to a fixed slow time implies
bounds in every fixed $X^j$ at a positive slow distance from
zero, uniformly for $0<\ep\le1$. To see this, we integrate the
slow equation in $\theta$ and the fast equation in $t$. Each
application of \eqref{heat} to the nonconstant parts gains one
derivative because
$\int_0^\infty(1+s^{-1/2})e^{-\mu_1s/2}\dd s<\infty$.
The means are already bounded. Starting the integral at zero at
each stage, we propagate the initial bounds through index $h$.
For higher indices we start at slow time $\theta/2$ and use
\eqref{compose} to obtain
\begin{equation}\label{smoothing}
 \nm{(u,v)}_{h+j}+\nm{(F^\ep,G^\ep)(u,v)}_{h+j}
       \le C_j(1+\theta^{-j/2})\qquad(j\ge0\text{ an integer}).
\end{equation}
For the fast initial term the elapsed fast time is at least
$\theta/2$. This proves the estimates by induction. The equations
then hold strongly at positive times, by applying the mild
equations two derivatives higher. In particular $v_\theta$ is
bounded in $X^{-1}$ down to the initial time and in $X^j$ at
positive slow distance from it.

\subsection{An invariant graph with prescribed fast mean}
We now freeze $v$ and construct the fast graph \eqref{graph}.
Write $\mean y=\av y$. Since $\U_a=1+B_a$, the projection
of a perturbation $p$ onto the mean-zero subspace along the
graph tangent is $p-\U_a\mean p=(Q-B_a\mean)p$. We will use
the same projection to estimate the deviation from the graph.

\begin{lemma}\label{lem:graph}
On a common neighborhood of $(0,0)$ in $\R\times PX$ the graph
\eqref{graph} has uniformly bounded derivatives through order five
into $X$. It contains all small equilibria and satisfies
\begin{equation}\label{inv}
 \Delta\U+F(\U,v)=\U_a A,\quad
 \Delta B+QF(\U,v)=B_a A,\quad B(a,b)=0
\end{equation}
for constant $b$ in the last equality. For every continuous path
$(a(t),v(t))$ there the evolution on $QPX$ generated by
\begin{equation}\label{stable}
 \lin_{\st}(a,v)=\Delta+(Q-B_a \mean)F_u(\U,v)
\end{equation}
is bounded in $X$ by $e^{-\gamma(t-s)}$, $t\ge s$, with
$\gamma>0$ independent of the path and rank.
\end{lemma}

\begin{proof}
We first cut off the nonlinearity to obtain a small Lipschitz
constant in the fast variable. We then construct and differentiate
the histories in weighted spaces and restrict the graph to the
original vector field.

\step{1}{Histories}
We multiply $f(u,v,0)+v$ by a smooth cutoff in $\nm u^2/R^2$
equal to one on $\nm u\le R$ and zero for $\nm u\ge2R$.
Let $n(u,v)$ denote the resulting extension. For $\nm v\le R$ it is
$O_X(R^2)$ and its Lipschitz constant in $u$ is $O(R)$ by
\eqref{assum} and \eqref{product}, including differentiation of
the cutoff. We fix $0<8\omega<\mu_1$ and prescribe $\alpha(0)=a$.
For $t\le0$ we seek the mean $\alpha$ and fluctuation $y$ satisfying
\begin{equation}\label{history}
 \begin{aligned}
 \alpha(t)&=a+\int_0^t[-b+\mean n(\alpha(s)+y(s),v)]\dd s,\\
 y(t)&=\int_{-\infty}^t e^{(t-s)\Delta}
       [-z+QP n(\alpha(s)+y(s),v)]\dd s .
 \end{aligned}
\end{equation}
In the norms $\sup_{t\le0}e^{j\omega t}(|\alpha(t)|+\nm{y(t)})$,
$1\le j\le7$, the right side has Lipschitz constant at most
\[
 C R\big((j\omega)^{-1}+(\mu_1-j\omega)^{-1}\big).
\]
For sufficiently small $R$ all seven constants are below $1/2$.
Since the spaces are nested, their unique fixed points agree.

\step{2}{Parameter derivatives}
A parameter increment of size $l=|\delta a|+\nm{\delta v}$
changes the solution by $O(l)$ in weight $\omega$.
The linearized equations have the same contraction bound for
their unknowns. The remainder after subtracting the linearized
solution is $O(l^2)$ in weight $2\omega$, by the integral Taylor
formula. In general the inhomogeneity for a derivative of order
$j$ consists of products of lower variations of total order $j$,
where a direct parameter derivative counts as order one.
A product of factors bounded in weights $i_\alpha\omega$ is
bounded in weight $(\sum i_\alpha)\omega$. Inductively, the
variation of order $j$ is thus bounded in weight $j\omega$.
Taking a difference increases the weight by $\omega$ and
introduces a factor $l$. In the first-order Taylor remainder
for the variation of order $j-1$, each nonlinear product contains
a quadratic remainder or at least two first differences. In
either case the bound gains a factor $l^2$ at the expense of
an additional $2\omega$ in the weight. The remaining factors
retain their original weights. At each stage we absorb the
linear term using the contraction estimate. Evaluating at time
zero after induction through $j=5$ gives the asserted continuous
derivatives.

\step{3}{Invariance and stability}
We set $B(a,v)=y(0)$. A time translate of a history solves
\eqref{history} with the new terminal mean. For a forward shift
we first continue the solution briefly by the extended equation.
Uniqueness therefore gives invariance. Every small equilibrium
is an admissible constant history. When $v$ is constant, $y=0$
solves the fluctuation equation.
Since $B(\alpha(t),v)$ is differentiable in $X$, the difference
quotient of the mild equation gives $B\in D(\Delta|_X)$ and
\eqref{inv} on a smaller neighborhood where the cutoff equals
one. By \eqref{inv} and closedness of $\Delta$, derivatives
through order four of $B$ are bounded into $X^3$.
Finally $f_u(0,0,0)=0$ and the perturbation of $\Delta$ in
\eqref{stable} has $X$ operator norm below $\mu_1/2$ after a
further restriction. The evolution estimate follows from the
integral equation and Gronwall's inequality.
\end{proof}

At positive slow time we compare the graphs on smooth spatial
inputs. We take $(a,v)$ in the common small neighborhood in
$\R\times X$ from Lemma~\ref{lem:graph}, projecting $v$ at finite
rank. The higher spatial norms of the inputs and directions
need only be bounded.

\begin{lemma}\label{lem:smoothgraph}
Suppose $v$ and the field components of the directions of
differentiation are bounded in every $X^k$, $k\ge1$, and the
scalar components are bounded. On a slightly smaller neighborhood,
for $0\le i\le4$ and any fixed $j\ge1$, $m_0>0$,
\[
 \begin{aligned}
 \nm{D^i[B_N(a,P_N v)-B_\infty(a,v)]}_j&\le C q_N^{-m_0},\\
 |D^i[A_N(a,P_N v)-A_\infty(a,v)]|&\le C q_N^{-m_0}.
 \end{aligned}
\]
Here the derivatives act on the given directions, so the finite-rank
terms use their projected field components. Each estimate uses
only finitely many of the indicated bounds.
\end{lemma}

\begin{proof}
We first compare the graphs in $X$, then use higher spatial
bounds to interpolate.

\step{1}{Comparison in $X$}
The fluctuation $y$ in \eqref{history} is bounded in $X$ without
a weight, and $\alpha$ is bounded wherever the cutoff is nonzero.
Consequently \eqref{heat} and induction give unweighted bounds
in all fixed spatial norms for $y$. Thus the high modes of the
forcing along a full history decay faster than any inverse power
of the rank. Replacing $v$ by $P_Nv$ and projecting the forcing
in \eqref{history} changes the right side by $O(q_N^{-m_0})$
in the first history norm for every $m_0$. We can compare both
fixed point maps on the full space because the projected forcing
already yields a projected fluctuation. By contraction the same
bound holds for the difference of the fixed points, hence also
for the graph values in $X$.
For $1\le i\le4$ we approximate the derivative of order $i$ by
mixed differences in the given directions with step $q_N^{-m_0}$.
The error is $O(q_N^{-m_0})$ by Lemma~\ref{lem:graph}.
In comparing the differences at the two ranks, the denominators
contribute a factor $q_N^{im_0}$. We therefore use the value
estimate with exponent $(i+1)m_0$.

\step{2}{Higher spatial norms}
For $1\le i\le5$ we estimate the differentiated histories in
weight $i\omega$. Since $\mu_1-i\omega>0$, the integral for $y$
still gains one spatial derivative at a time. More precisely,
for inputs and directions bounded in $X^k$, $k\ge1$, we bound
the differentiated sources in the same weight at each index
below $k$. Derivatives of the cutoff contribute scalar factors
bounded in their respective weights. We estimate the other
factors by \eqref{product} and \eqref{compose} at the current
index. Iteration gives bounds in $X^k$ through variation order
five. Integrating along segments then gives Lipschitz dependence
in $X^k$ through order four on these bounded sets. We interpolate
the bounds at higher indices with the $X$ comparison of Step~1,
choosing the exponent there sufficiently large.
\end{proof}

\subsection{Stationary reduction and the null direction}
To locate equilibria we may solve directly for the stationary
fluctuation $Z$. The residual $R$ in the mean equation is then
a scalar function of $(a,v)$,
\begin{equation}\label{stationary}
 \Delta Z+QF(a+Z,v)=0,\qquad \mean Z=0,\qquad
 R(a,v)=\mean F(a+Z,v).
\end{equation}
We use the subscript $b$ for the derivative in $v$ along $e_0$.
The term $B_a A$ in \eqref{inv} distinguishes $B$ from $Z$
away from equilibria. The zeros of $R$ and $A$ coincide.
The next lemma fixes the normalization at a zero where the
linearization ceases to be invertible.

\begin{lemma}\label{lem:elliptic}
The functions in \eqref{height} exist on a common small
neighborhood, with
\begin{equation}\label{smallheight}
 |a_f|+|b_f|\le C\nm z^2,\qquad
 \nm{D a_f}+\nm{D b_f}\le C\nm z .
\end{equation}
The lower root is smooth in $(\sqrt H,z)$ up to $H=0$ and
\begin{equation}\label{root}
 a_-(v)=a_f(z)-k(z)\sqrt H+O(H),\qquad
 k(z)=\sqrt{-2 A_b/A_{aa}}\big|_{(a_f(z),b_f(z)+z)} .
\end{equation}
It is attracting. At the fold the selfadjoint fast linearization
$\lin=\Delta+F_u$ has simple kernel spanned by $\phi=\U_a$ with
$\mean\phi=1$. Its other eigenvalues are bounded above by a fixed
negative number. At contact,
\begin{equation}\label{intrinsic}
 A_{v,*}[p]=\frac{\av{\phi f_v p}}{\av{\phi^2}},\qquad
 \kappa=\frac{\av{f_{uu}\phi^3}}{2\av{\phi^2}},
\end{equation}
where the scalar derivatives are evaluated at $(u_*,v_*,0)$.
\end{lemma}

\begin{proof}
We first locate the two branches of equilibria and then
identify the critical direction of the fast linearization.

\step{1}{The minimum and the lower root}
On $QPX$ we have $\nm{(-\Delta)^{-1}}\le1/\mu_1$. Since $f_u$
is small, applying $(-\Delta)^{-1}$ to the first equation of
\eqref{stationary} gives a contraction. Its fixed point $Z$
is smooth, with uniform bounds at each fixed order. At the origin
\[
 R_b=A_b=-1,\qquad R_a=A_a=0,\qquad R_{aa}=A_{aa}=2 .
\]
For $A$ these identities follow also from $B(a,b)=0$ for constant
$b$. The equivalence of the zeros follows from \eqref{inv} and
the inclusion of all small equilibria in the graph. We solve
$R=0$ for $b=\cB(a,z)$. Since $\cB_{aa}$ is positive and bounded
away from zero, we can solve $\cB_a=0$ for $a=a_f(z)$.
At constant $v$, the derivative of $R$ in every mean-zero field
direction vanishes for all $a$, because $Z$ has zero mean and
the scalar coefficients are spatially constant. Thus the first
derivatives of both $a_f$ and $b_f$ vanish at $z=0$, which
gives \eqref{smallheight}. Taylor's formula yields
\begin{equation*}\tag{3.11a}\label{minimumfactor}
 \cB(a,z)-b_f(z)=(a-a_f(z))^2
 \int_0^1 (1-s)\cB_{aa}(a_f(z)+s(a-a_f(z)),z)\dd s .
\end{equation*}
Taking the square root with the sign of $a-a_f$ and inverting
proves \eqref{root}. Here $\cB_{aa}=-A_{aa}/A_b$ at a fold.

\step{2}{The spectrum and the normalization}
In coordinates $(a,u-\U(a,v))$ the fast linearization at a root
is upper triangular with diagonal blocks $A_a$ and $\lin_{\st}$.
On the lower branch $A_a=-A_b\cB_a<0$, and $A_a=0$ at the
minimum. The block $\lin_{\st}$ is uniformly stable by
Lemma~\ref{lem:graph}. On $PX^0$ the operator $\Delta+F_u$
is selfadjoint with compact resolvent, since $P$ is orthogonal,
the potential is real and bounded and the Laplacian has compact
resolvent. Its eigenfunctions are in $X$ by their Fourier
equations. Hence the spectral conclusions hold also on $PX^0$.
Differentiating \eqref{inv} in $a$ at the fold, where $A=A_a=0$,
gives $\lin\phi=0$. Differentiating once in $v$ and twice in $a$
gives, respectively,
\[
 \lin\U_v[p]+F_v p=\phi A_v[p],\qquad
 \lin\U_{aa}+F_{uu}[\phi,\phi]=\phi A_{aa}.
\]
When we pair each identity with $\phi$, the terms containing
$\lin$ vanish by selfadjointness. This proves \eqref{intrinsic}.
\end{proof}

For later use we record the mapping properties of the inverses.
When $v$ is bounded in $X^j$, $j\ge1$, and small in $X$,
$Z$ and its derivatives on bounded $X^j$ directions have bounds
in $X^{j+2}$. Starting with the $X$ bound, we iterate
\eqref{stationary} and its differentiated equations. When $H$
has a fixed positive lower bound, the same estimates hold for
$U$. At the two lower indices needed below we have
\begin{equation}\label{DU}
 \begin{gathered}
 \lin(v)=\Delta+F_u(U(v),v),\qquad
 DU(v)=-\lin(v)^{-1} F_v(U(v),v),\\
 \nm{\lin(v)^{-1}}_{PX^j\to PX^{j+2}}
 +\nm{DU(v)}_{PX^j\to PX^{j+2}}\le C,\qquad j=-1,0 .
 \end{gathered}
\end{equation}
Indeed, on the mean-zero subspace the contraction
argument for \eqref{stationary} applies at indices $0,-1$ by
\eqref{product}, and the equation gains two derivatives.
The remaining scalar equation has coefficient $R_a$, separated
from zero. Both maps depend smoothly on $v$ in $X$ as operators
$PX^{-1}\to PX$.

On the initial interval $0\le\theta\le\theta_b:=b_0/3$ we also
need negative indices down to $-h$. Here $b=b_0-\theta$ and
$m(b)=f_u(u_-(b),b,0)\le-c\sqrt{b_0}$. For a real potential
$p$ sufficiently close to $m(b)$ in $X^h$,
\begin{equation}\label{shiftinverse}
 \nm{(\Delta+P(p\,\cdot))^{-1}}_{PX^j\to PX^{j+2}}\le C,
 \qquad -h\le j\le h .
\end{equation}
Indeed $(\Delta+m(b))^{-1}$ has this bound by its Fourier
multipliers. By \eqref{product} the perturbation on $PX^j$ has
norm at most $C_h\nm{p-m(b)}_h$, so a Neumann series gives
\eqref{shiftinverse}.

\subsection{The reduced path up to contact}
We next show that the reduced solution reaches the fold while
it remains in the neighborhood just constructed. First we take
$b_0,\rho$ so small that the scalar ranges contain
$-2\sqrt{b_0}\le a\le\rho$, $|b|\le b_0$ in their interior, with
room for small fluctuations. We then choose the radii in
\eqref{ball} and the upper bound on $\ep$. We may decrease these
bounds subsequently, always independently of rank. In particular
we can take the slow radius small compared with both $b_0$ and $\rho$.

Since $S(a,b)=-1$ on constant profiles, the variation of constants
formula for \eqref{red} gives $\nm{Q\bar v}\le C\delta$
up to $2b_0$ as long as the lower root exists. Using
\eqref{stationary} at fixed bounded $a$ gives the same estimate
through index $h$ by continuation. On every interval at positive
slow distance from zero it holds at each fixed higher index by
\eqref{heat} and induction. There is no derivative of $a_-$ in
this argument. Thus
\begin{equation}\label{heightdrift}
 H(\bar v)=b_0-\theta+O(\delta^2),\qquad
 \frac{\dd}{\dd\theta}H(\bar v)=-1+O(\delta^2)
       \quad(\theta\ge b_0/4)
\end{equation}
by \eqref{smallheight}, with the value estimate valid from zero.
The mild solution is locally unique while $H>0$. Away from
$\theta=0$ its velocity is uniformly bounded in each fixed
spatial norm. Hence the field has a limit in each such norm
at a finite endpoint of the attracting branch. The root extends
continuously to $H=0$ by \eqref{root}, so $V_-$ has a limit
there as well. By continuation and \eqref{heightdrift} there
is a unique first contact in $(b_0/2,2b_0)$.

Write $r=T-\theta$ and $d_*=-DH(v_*)[V_*]$. Differentiation of
$A(a_f(z),b_f(z)+z)=0$ gives $A_{v,*}=A_{b,*}DH(v_*)$, so
$\nu=-A_{b,*}d_*>0$ and both $\kappa$ and $\nu$ are close to one.
In all fixed positive spatial norms for the field,
\begin{equation}\label{redexp}
 \begin{aligned}
 H(\bar v(T-r))&=d_* r+O(r^{3/2}),\\
 a_-(\bar v(T-r))&=a_*-\sqrt{\nu/\kappa}\sqrt r+O(r),\\
 \bar v(T-r)&=v_*-r V_*+
       \tfrac23\sqrt{\nu/\kappa}\,\psi\, r^{3/2}+O(r^2).
 \end{aligned}
\end{equation}
Indeed, $\bar v-v_*=O(r)$ and \eqref{root} first give
$\bar v_\theta-V_*=O(\sqrt r)$. Integrating $DH[\bar v_\theta]$
gives the expansion of $H$. Substitution into \eqref{root},
with $k(Qv_*)\sqrt{d_*}=\sqrt{\nu/\kappa}$, gives the expansion
of $a_-$. Expanding \eqref{velocities} at $(a_*,v_*)$ gives
\[
 V_-(\bar v(T-r))=V_*-\sqrt{\nu/\kappa}\,\psi\sqrt r+O(r).
\]
Integrating back from $T$ gives
the field expansion in \eqref{redexp} and completes the reduced
part of Theorem~\ref{thm:passage}(1).
\section{Tracking the attracting equilibria}\label{incoming}

The reduced solution reaches the fold at $\theta=T$. To match
the actual solution to the Airy approximation we need the slow
displacement accumulated before contact. The initial fast
relaxation contributes a convergent integral in fast time. As
$r=T-\theta$ decreases, the fast mean lags behind the moving
root by a term proportional to $\ep/r$. Integrating in slow time
gives a logarithm whose finite part we must also determine.

From $T_{24}$ to the first hit in Figure~\ref{fig:amplitudes},
$|\av{u e_1}|$ grows from about $0.0210$ to $0.0282$ while
$|\av{v e_1}|$ changes by less than $2\cdot10^{-5}$. The
reaction also generates a third slow mode before contact.
Under diffusion alone its coefficient would remain zero.

\begin{figure}
 \centering

 \caption{Neumann amplitudes of the solution in
 Figure~\ref{fig:fields}. The columns meet at $T_{24}$.
 The scale factor on the right applies to both panels in
 each row. The symbols mark the first hit.}
 \label{fig:amplitudes}
\end{figure}

\subsection{Continuation and fast relaxation}
We begin by controlling the spatial fluctuations until the fast
mean reaches the exit section or slow time reaches $2b_0$.
As long as $-2\sqrt{b_0}\le a\le\rho$, $\theta\le2b_0$ and
the fluctuations remain in the local neighborhood, we have
\begin{equation}\label{fluct}
 \begin{aligned}
 \nm{Qu(t)}&\le C r_0 e^{-\gamma t}
    +C\int_0^t e^{-\gamma(t-s)}\nm{Qv(s)}\dd s,\\
 \sup_{0\le s\le t}\nm{Qv(s)}&\le C(\delta+\ep r_0).
 \end{aligned}
\end{equation}
Indeed the fast reaction with its mean removed has arbitrarily
small derivative in $Qu$ and bounded derivative in $Qv$ on
a small neighborhood. This gives the first line by \eqref{heat}.
In the slow integral equation we have
$\nm{G^\ep+1}\le C(\nm{Qu}+\nm{Qv})$.
The time integral of the first line in \eqref{fluct} satisfies
\[
 \ep\int_0^t\nm{Qu(s)}\dd s
 \le C\ep r_0+C\ep\int_0^t\nm{Qv(s)}\dd s .
\]
Combining these estimates and applying Gronwall's inequality
in slow time gives the bound on $Qv$ in \eqref{fluct}. For small
radii neither fluctuation can reach the boundary of the
neighborhood. Moreover, $a_t>0$ at $a=-2\sqrt{b_0}$ by
\eqref{assum} and \eqref{fluct}. The solution therefore continues
up to the upper section or $\theta=2b_0$, whichever comes first.

On $[0,\theta_b]$ we first use the negative shift $m(b)$ from
\eqref{shiftinverse} at index $1$. By \eqref{fluct} the potential
$f_u(U(v),v,0)$ is close to $m(b)$ in $X$. Thus the evolution
generated by $\lin(v)$ decays exponentially in fast time by
variation of constants about $\Delta+m(b)$. Also
$\nm{DU(v)[v_\theta]}\le C$ by the bound $DU(v):PX^{-1}\to PX$
in \eqref{DU} and $\nm{v_\theta}_{-1}\le C$. The chain rule at
positive times therefore integrates down to zero by continuity.
The equation for $u-U(v)$ has linear part $\lin(v)$ and a source
bounded by $C(\nm{u-U(v)}^2+\ep)$. Absorbing the quadratic
term while the difference stays small gives
\begin{equation}\label{strip}
 \nm{u-U(v)}\le C e^{-\gamma t}\nm{Pu_i-U(Pw)}+C\ep,\qquad
 \nm{v-\bar v}\le C\ep.
\end{equation}
The second inequality follows by integrating the first in
the slow equation and using the bounded derivative of $S_-$.
The initial radii can be chosen to close the smallness
assumption and keep $a<\rho$ on this interval.

We record the corresponding evolution bound over the full range
of indices needed for projection errors. In fast time let $S_p(t,s)$
be the evolution of $z_t=\Delta z+P(p(t)z)$ on the retained
space for a continuous $X^h$ potential $p$. If
$\nm{p(t)-m(b(t))}_h$ is sufficiently small throughout the
interval, with $2b_0/3\le b(t)\le b_0$, then
\begin{equation}\label{fastdecay}
 \nm{S_p(t,s)}_{PX^j\to PX^j}\le C e^{-\gamma(t-s)},
 \qquad -h\le j\le h,\quad t\ge s .
\end{equation}
For $\Delta+m(b)$ the heat evolution carries the scalar factor
$\exp(\int_s^t m(b(l))\dd l)$. We estimate the perturbation as
in \eqref{shiftinverse} and apply Gronwall's inequality to obtain
\eqref{fastdecay} both for $P=P_N$ and for $P=\id$. The argument
also applies at fixed $b$ and when we reverse the time dependence
of the potential. For real $p$ this last evolution represents the
backward adjoint in the $X^0$ pairing, since $P$ is orthogonal.

For two solutions $(u_k,v_k)$, $k=1,2$, on $[0,\theta_b]$ the
potential we use is
\[
 p(t)=\int_0^1 f_u\big((1-\lambda)(u_1,v_1)(t)
                   +\lambda(u_2,v_2)(t),\ep\big)\dd\lambda .
\]
To check the smallness condition without assuming it for the
pair, we compare each solution first with the homogeneous solution
starting at $(u_b,b_0)$. By \eqref{strip} the latter stays
within $O(\ep)$ of $(u_-(b),b)$. As long as the difference is
small in $X^h$, smooth composition bounds the variation of $f_u$
along the segment to the homogeneous solution. We can therefore
use \eqref{fastdecay} to bound the fast difference by its decaying
initial value plus a stable convolution of the slow difference.
Integrating in slow time and applying Gronwall's inequality gives
an $X^h$ bound of $C(r_0+\delta)$ for both differences. For small
radii this justifies the smallness assumption and gives
\begin{equation}\label{homclose}
 \nm{u(t)-u_-(b)}_h + \nm{v(t)-b}_h\le C(r_0+\delta+\ep)
 \qquad(0\le\ep t\le\theta_b).
\end{equation}
Thus $p-m(b)$ is small also on segments between solutions at
different ranks.

Closer to contact the fast equilibrium loses stability, but
the fluctuations transverse to the graph still decay. For
$\theta\ge b_0/4$ we set $y=u-\U(a,v)$. Subtracting
\eqref{inv} from the equation for $u$ gives
\begin{equation}\label{yexact}
 y_t=\Delta y+(Q-B_a \mean)\{F^\ep(\U+y,v)-F(\U,v)\}
            -\ep B_v[\Delta v+G^\ep(\U+y,v)].
\end{equation}
Here $B$ and $\U$ are evaluated at $(a,v)$. Set
\begin{equation}\label{source}
 B_1(a,v)=(Q-B_a \mean)F_1(\U,v)-B_v[V(a,v)] .
\end{equation}
The linearization of \eqref{yexact} yields
\begin{equation}\label{ystable}
 y_t=\lin_{\st}y+\ep B_1+
        O_X(\nm y^2+\ep\nm y+\ep^2).
\end{equation}
At $b_0/4$ we have $y=O_X(\ep)$ by \eqref{strip}.
The velocity $v_\theta$ is now bounded in all fixed spatial
norms. Lemma~\ref{lem:graph} and continuation keep
$y=O_X(\ep)$ until the end of the region in \eqref{fluct}.
In fact for every fixed integer $j\ge1$,
\begin{equation}\label{ystrong}
 \nm y_{j+2}+\nm{y_t}_j\le C_j\ep
       \qquad(\theta\ge\theta_b).
\end{equation}
Indeed, at each available index $k$ we bound the terms other
than $\Delta y$ in \eqref{yexact} by $C_k(\nm y_k+\ep)$, using
\eqref{smoothing} and Step~2 of the proof of
Lemma~\ref{lem:smoothgraph}. On successive subintervals between
$b_0/4$ and $\theta_b$ we gain one derivative at a time by
\eqref{heat}. Once we have the bound in $X^{j+2}$, \eqref{yexact}
gives the bound for $y_t$ in $X^j$. The mean and slow equations
now take the form
\begin{equation}\label{effective}
 \begin{aligned}
 a_t&=A(a,v)+\mean(F_u(\U,v)y)+\ep \mean F_1(\U,v)+O(\ep^2),\\
 v_\theta&=\Delta v+S(a,v)+O_X(\ep).
 \end{aligned}
\end{equation}

\subsection{The lag near contact}
As contact approaches, the linear decay rate of the mean drops
to order $\sqrt r$, where $r=T-\theta$. We need the leading
coefficient of the lag behind the attracting root.

At the current fluctuation $z=Qv(t)$, the horizontal line in
Figure~\ref{fig:lag}(a) lies at height $H=b-b_f(z)>0$ above
the minimum. It cuts the equilibrium curve at two points.
We measure $\xi$ from the attracting root on the left to
$a(t)$. By \eqref{root}, the distance $a_f(z)-a_-(v)$ from
that root to the fold in the mean coordinate is of order
$\sqrt H$.

On the interval in Lemma~\ref{lem:lag} we have $H\asymp r$.
Panel~(b) compares the factors $\sqrt r$ and $\ep/r$ on
logarithmic axes. They agree at $r=\eta^2$, beyond the range
$r\ge M_0\eta^2$ of \eqref{lag}. This balance explains the
choice of slow time unit in \eqref{scales}.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    axis/.style={black!75,thin},guide/.style={black!55,densely dotted}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \node[anchor=west] at (-.44,4.02) {\textbf{(a)}\quad Fixed $z=Qv$};
 \draw[axis,->] (0,0) -- (4.96,0) node[right] {$a$};
 \draw[axis,->] (0,0) -- (0,3.48) node[left] {$b$};
 \draw[guide] (0,.56) node[left,black] {$b_f$} -- (4.32,.56);
 \draw[guide] (2.60,.56) -- (2.60,0) node[below,black] {$a_f$};
 \draw[axis] (0,2.08) node[left,black] {$b$} -- (4.58,2.08);
 \draw[clay,line width=1.0pt,dashed] (1.04,3.2436)
      parabola bend (2.60,.56) (4.16,3.2436);
 \draw[<->,line width=.63pt] (4.30,.56) -- (4.30,2.08)
      node[midway,right] {$H$};
 \draw[guide] (1.426,2.08) -- (1.426,0) node[below,black] {$a_-$};
 \draw[guide] (1.426,2.14) -- (1.426,2.52);
 \draw[guide] (2.60,.56) -- (2.60,2.52);
 \draw[<->,line width=.63pt] (1.426,2.39) -- (2.60,2.39);
 \node[above] at (2.02,2.41) {$\asymp\sqrt H$};
 \draw[black,fill=white,line width=.8pt] (2.60,.56) circle (.074);
 \fill[clay] (1.426,2.08) circle (.077);
 \draw[clay,fill=white,line width=.8pt] (3.774,2.08) circle (.072);
 \fill[river] (.46,2.08) circle (.073);
 \draw[river,->,line width=.72pt] (1.34,2.08) -- (.55,2.08);
 \node[river,above] at (.78,2.16) {$\xi$};
 \node[anchor=south] at (3.19,2.83) {$\mathcal B(a,z)$};
 \draw[river,thin] (.46,2.01) -- (.46,1.67);
 \node[below,river] at (.46,1.66) {$a(t)$};
 \begin{scope}[shift={(6.62,0)}]
   \node[anchor=west] at (-.57,4.02) {\textbf{(b)}\quad Sizes in units of $\eta$};
   \draw[axis] (0,3.53) -- (0,0) -- (4.92,0);
   \foreach \x/\s in {0/100,1.64/10,3.28/1,4.92/{0.1}}{
     \draw[axis] (\x,0) -- ++(0,-.06) node[below] {$\s$};
   }
   \foreach \y/\s in {0/{10^{-2}},1.14/{10^{-1}},2.28/1,3.42/10}{
     \draw[axis] (0,\y) -- ++(-.06,0) node[left] {$\s$};
   }
   \draw[guide] (0,2.28) -- (3.28000,2.28000) -- (3.28,0);
   \draw[clay,dashed,line width=1.1pt] (0.00000,3.42000) -- (4.92000,1.71000);
   \draw[river,line width=1.05pt] (0.00000,0.00000) -- (4.92000,3.42000);
   \draw[black,fill=white,line width=.84pt] (3.28000,2.28000) circle (.078);
   \node[clay,above] at (1.93,2.83) {$\sqrt r/\eta$};
   \node[river,below] at (2.70,1.70) {$\varepsilon/(\eta r)$};
   \node at (2.46,-.83) {$r/\eta^2$};
   \draw[->,black!80] (3.17,-.83) -- (4.40,-.83)
        node[midway,above,black] {$\theta$};
 \end{scope}
\end{tikzpicture}
 \caption{The incoming lag. (a) A schematic slice of
 \eqref{height} with $\xi=a-a_-(v)<0$. (b) The root and lag
 scales in units of $\eta=\ep^{1/3}$ as contact approaches.}
 \label{fig:lag}
\end{figure}

\begin{lemma}\label{lem:lag}
Let $L_r=1+|\log r|$. There is $M_0$ independent of rank and
data such that on $\theta_b\le\theta\le T-M_0\eta^2$ the solution
has $a<\rho$, $H(v)\asymp r$ and
\begin{equation}\label{lag}
 \begin{aligned}
 \xi:=a-a_-(v)&=-\frac{\ep}{4\kappa r}
       +O\left(\frac{\ep}{\sqrt r}+\frac{\ep^2}{r^{5/2}}\right),\\
 \nm{v-\bar v}&\le C\ep L_r .
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We first bound $|\xi|$ and then subtract its leading term.

\step{1}{A growing barrier}
Suppose $\nm{v-\bar v}\le c_0 r$ for small $c_0$. By
\eqref{heightdrift} and \eqref{root}, the height is comparable
to $r$ also on the segment joining the two slow fields.
By \eqref{effective},
\begin{equation}\label{xi}
 \xi_t=A_a(a_-(v),v)\xi-\ep D a_-(v)[v_\theta]
                             +O(\xi^2+\ep).
\end{equation}
Here $A_a\le-c_1\sqrt r$ and $\nm{D a_-}\le C/\sqrt r$.
At $|\xi|=K\ep/r$ the upper right derivative of $|\xi|$ is
at most
\[
 \big(-c_1 K+C+CK^2 M_0^{-3/2}\big)\ep/\sqrt r .
\]
We choose $K$ large enough to dominate the constant term and
to cover the initial bound \eqref{strip}. We then increase $M_0$
until the derivative is negative. Since the barrier increases,
$|\xi|\le K\ep/r$ as long as the assumed slow bound holds.
Substitution in the slow equation gives
\[
 \nm{(v-\bar v)(\theta)}
 \le C\ep L_r+C\int_{\theta_b}^\theta
         (T-s)^{-1/2}\nm{(v-\bar v)(s)}\dd s .
\]
By Gronwall's inequality we obtain the slow estimate in
\eqref{lag}. This improves the hypothesis $\nm{v-\bar v}\le c_0r$,
since $\sup_{r\ge M_0\eta^2}\ep L_r/r\to0$ on this interval.
The lower root stays separated from $\rho$ by \eqref{smallheight},
while $K\ep/r=O(\eta)$. Thus we may continue to $T-M_0\eta^2$.
Combining these estimates with \eqref{strip} and $\nm y=O(\ep)$
gives \eqref{track}.

\step{2}{Leading coefficient}
Interpolation between $X$ and $X^5$ gives
$\nm{v-\bar v}_3\le C(\ep L_r)^{1/2}=O(\sqrt r)$.
By \eqref{redexp} and \eqref{effective} the velocity and the
derivatives at $(a_-(v),v)$ satisfy
\begin{equation}\label{rootspeed}
 \begin{aligned}
 v_\theta&=V_*+O_X(\sqrt r),\\
 A_a&=-2\sqrt{\kappa\nu r}+O(r+\ep L_r/\sqrt r),\\
 D a_-(v)[v_\theta]&=-A_v[v_\theta]/A_a
 =\frac{\sqrt{\nu/\kappa}}{2\sqrt r}
           +O(1+\ep L_r/r^{3/2}).
 \end{aligned}
\end{equation}
For the last two lines we use \eqref{root} and
$H(v)=d_*r+O(r^{3/2}+\ep L_r)$. On the reduced path $(\bar v,
\bar v_\theta)$ the same formulas hold up to contact for $r>0$
with the terms involving $\ep$ omitted.
The leading balance in \eqref{xi} is
\[
 (-2\sqrt{\kappa\nu r})\left(-\frac{\ep}{4\kappa r}\right)
       =\ep\frac{\sqrt{\nu/\kappa}}{2\sqrt r}.
\]
Thus when we subtract $-\ep/(4\kappa r)$ from $\xi$, the terms
of order $\ep/\sqrt r$ cancel. The derivative of the subtracted
term in fast time is $O(\ep^2/r^2)$. Since $\sqrt r L_r$ is
bounded, the source in the error equation is $O(\ep+\ep^2/r^2)$.
As $r$ decreases, the propagator from $s$ to $t$ is bounded
by $\exp(-c_1\sqrt{r(t)}(t-s))$. Integration therefore costs
at most a factor $1/(c_1\sqrt{r(t)})$. Together with the
$O(\ep)$ initial error this gives the expansion of $\xi$ in
\eqref{lag}.
\end{proof}

\subsection{The finite part of the slow displacement}
We first isolate the effect of the fast transient by freezing
the slow field at entry. Let $u^{\fr}$ solve
$u_t^{\fr}=\Delta u^{\fr}+F(u^{\fr},Pw)$ with
$u^{\fr}(0)=Pu_i$. At fixed $b=b_0$ we can apply \eqref{fastdecay}
to the average of $f_u(\cdot,Pw,0)$ along the segment from $U(Pw)$
to $u^{\fr}(t)$. The distance to $U(Pw)$ decays exponentially in
$X^h$, so this segment remains in the required neighborhood.
In units of $\ep$ the resulting slow displacement is
\begin{equation}\label{memory}
 I_0=\int_0^\infty \{G(u^{\fr}(s),Pw)-G(U(Pw),Pw)\}\dd s .
\end{equation}
The first-order correction on the attracting branch also involves
the drift of its equilibrium. With $V_-$ as in \eqref{velocities}
and $\lin$ as in \eqref{DU}, put
\begin{equation}\label{r1}
 \begin{aligned}
 R_1(v)&=\lin(v)^{-1}\{DU(v)[V_-(v)]-F_1(U(v),v)\},\\
 K(v)&=G_u(U(v),v)R_1(v)+G_1(U(v),v).
 \end{aligned}
\end{equation}
Let $p$ be the mild solution for $\theta<T$ of
\begin{equation}\label{p}
 p_\theta=\Delta p+DS_-(\bar v)p+K(\bar v),\qquad p(0)=I_0.
\end{equation}
At entry $\Delta v$ need only belong to $PX^{-1}$, since
$DU(v)$ in \eqref{DU} maps this space into $PX$. In particular
$R_1,K$ and their first derivatives are bounded in an $X$
neighborhood of the reduced path on $[0,\theta_b]$.

To match \eqref{p} with the inner solution, we need a quantitative
estimate where $r$ tends to zero with $\ep$. Write
$p^\ep=(v-\bar v)/\ep$. The cutoff $r_c$ below is a distance
in slow time.

\begin{lemma}\label{lem:finite}
The limit
\begin{equation}\label{pstar}
 p_*=\lim_{r\downarrow0}
   \left(p(T-r)-\frac{\psi}{4\kappa}\log r\right)
\end{equation}
exists in every fixed positive spatial norm with uniform error
$O(\sqrt r L_r)$. On $\theta_b\le\theta\le T-M_0\eta^2$,
\begin{equation}\label{plog}
 \nm{p^\ep-\frac{\psi}{4\kappa}\log r}\le C .
\end{equation}
For $M_0\eta^2\le r\le r_c=\eta^{1/2}$,
\begin{equation}\label{pcompare}
 \nm{p^\ep(T-r)-\frac{\psi}{4\kappa}\log r-p_*}
 \le C\left(\sqrt{r_c}L_{r_c}+\ep r^{-3/2}\right).
\end{equation}
\end{lemma}

\begin{proof}
We first isolate the singularity of the linear equation, then
compare the nonlinear displacement with $p$ through the initial
layer and up to $r_c$. We finish by integrating the remaining
error closer to contact.

\step{1}{The pole in the source}
At $(a_-(\bar v),\bar v)$ split $R_1=\U_a \sigma+z$ with $\mean z=0$.
Applying $Q-B_a \mean$ to the equation for $R_1$ gives
\[
 \lin_{\st} z=B_v[\bar v_\theta]-(Q-B_a \mean)F_1 .
\]
Here $\lin\U_a=\U_a A_a$ by \eqref{inv}. Lemma~\ref{lem:graph}
on a constant path gives
\begin{equation}\label{stableinverse}
 \lin_{\st}^{-1}=-\int_0^\infty e^{t\lin_{\st}}\dd t,\qquad
 \nm{\lin_{\st}^{-1}}_{QPX\to QPX}\le 1/\gamma .
\end{equation}
The right side of the equation for $z$ is spatially smooth near
contact. Thus $z$ is bounded there in all fixed spatial norms
by the elliptic equation. The mean equation is
\[
 A_a\sigma+\mean(F_u z)=D a_-(\bar v)[\bar v_\theta]-\mean F_1 .
\]
By \eqref{rootspeed} along $\bar v$, the right side has leading
term $\sqrt{\nu/\kappa}/(2\sqrt r)$, while $\mean(F_u z)$ is
bounded. Dividing by $A_a=-2\sqrt{\kappa\nu r}+O(r)$ gives
$\sigma=-1/(4\kappa r)+O(r^{-1/2})$. Therefore
\begin{equation}\label{Ksing}
 K(\bar v)=-\frac{\psi}{4\kappa r}+O(r^{-1/2}),\qquad
 \nm{DS_-(\bar v)}_{X^j\to X^j}\le C_j r^{-1/2}
\end{equation}
at positive slow distance from the entrance for every fixed
integer $j\ge1$. The second bound follows by differentiating
\eqref{root} and \eqref{stationary}.
Subtracting $\psi\log r/(4\kappa)$ in \eqref{p} leaves an
inhomogeneity of norm at most $C_j L_r/\sqrt r$, including
the Laplacian of the subtracted term. Gronwall gives boundedness
of the difference in every $X^j$ near contact. Its change over
the remaining interval is $O(\sqrt r L_r)$ by integration and
the last estimate in \eqref{heat} at the next index. This proves
\eqref{pstar}.

\step{2}{The initial layer}
The initial value of $p^\ep$ is zero. Along the solution set
\begin{equation*}\tag{4.20a}\label{actualsource}
 K^\ep=\frac{G^\ep(u,v)-G(U(v),v)}{\ep}.
\end{equation*}
On $[0,\theta_b]$ the equation for $p^\ep$ has the linear part
of \eqref{p} and source $K^\ep+O_X(\ep)$ by Taylor expansion of
$S_-$ and \eqref{strip}. Both $p^\ep$ and $p$ are bounded in $X$. Set
$\theta_2=\ep^{1/4}$ and $t_L=C_0\log(1/\ep)$ with $C_0$ large.
For every fast time $0\le t\le t_L$,
\begin{equation}\label{layerenergy}
 \nm{v(t)-Pw}_0\le C\sqrt{\ep t},\qquad
 \nm{u(t)-u^{\fr}(t)}_0\le C(\ep+\sqrt{\ep t}).
\end{equation}
The first bound follows from \eqref{heat} and the slow integral
equation. For the second, the $X^0$ energy inequality for the
difference has a strictly negative potential and forcing bounded
by $C(\ep+\nm{v-Pw}_0)$. Integration against the decaying
exponential gives the stated dependence on $t$.

On $[0,t_L]$ we use $DU:PX^0\to PX^2$ from \eqref{DU}
and \eqref{layerenergy} in \eqref{actualsource}.
Then $\ep K^\ep$ differs from the integrand of \eqref{memory} by
$O_{X^0}(\ep+\sqrt{\ep t_L})$. Propagation from this interval
to $\theta_2$ by the heat semigroup has norm $O(\theta_2^{-1/2})$
from $X^0$ to $X$. For the frozen integrand we replace
$e^{(\theta_2-\ep t)\Delta}$ by $e^{\theta_2\Delta}$. The
integrated error in $X$ is $O(\ep t_L/\theta_2)$ because
$\nm{\Delta e^{s\Delta}}_{X\to X}\le C/s$ and the $X$ norm of
the integrand is integrable. The frozen tail decays exponentially.
By \eqref{strip} and boundedness of the linear terms, all remaining
contributions total $O_X(\theta_2+e^{-\gamma t_L})$. Hence
\begin{equation}\label{initialp}
 \begin{aligned}
 \nm{p^\ep(\theta_2)-p(\theta_2)}
 &\le C\left(\theta_2+e^{-\gamma t_L}
       +\frac{t_L\sqrt{\ep t_L}}{\sqrt{\theta_2}}
       +\frac{\ep t_L}{\theta_2}\right)
 \le C'\ep^{1/4}.
 \end{aligned}
\end{equation}

For $\theta_2/2\le\theta\le T-M_0\eta^2$ write
$e=u-U(v)-\ep R_1(v)$. Subtracting \eqref{r1} gives
\begin{equation}\label{eouter}
 \begin{aligned}
 e_t-\lin(v)e={}&-\ep DU(v)[v_\theta-V_-(v)]
                 -\ep^2 DR_1(v)[v_\theta]\\
 &+O_X\big(\nm{u-U(v)}^2+\ep\nm{u-U(v)}+\ep^2\big).
 \end{aligned}
\end{equation}
On $[\theta_2/2,\theta_b]$ the source is $O_X(\ep^2/\theta_2)$
by \eqref{strip} and $\nm{v_\theta}\le C/\theta$ from
\eqref{smoothing}. By \eqref{fastdecay} the initial contribution
at $\theta_2$ has a factor $O(e^{-\gamma\theta_2/(2\ep)})$.
Thus $\nm e\le C\ep^2/\theta_2$ on $[\theta_2,\theta_b]$.
Expanding the numerator of \eqref{actualsource} at $(U(v),v,0)$
gives $K^\ep=K(v)+O_X(\ep/\theta_2)$ there, with $K$ as in
\eqref{r1}. Also $K(v)-K(\bar v)=O_X(\ep)$ by \eqref{strip}. Applying Gronwall's
inequality with the initial estimate \eqref{initialp}, we obtain
$\nm{(p^\ep-p)(\theta_b)}\le C\ep^{1/4}$. On $[b_0/4,\theta_b]$
the velocity is uniformly bounded in $X$. Restarting
\eqref{eouter} at $b_0/4$ therefore gives the stronger bound
$\nm{e(\theta_b)}\le C\ep^2$.

\step{3}{The comparison up to $T-r_c$}
On the segments between $v$ and $\bar v$ for
$\theta_b\le\theta\le T-M_0\eta^2$, the height is comparable
to $r$. By the triangular decomposition with blocks $A_a$ and
$\lin_{\st}$ in Step~2 of the proof of Lemma~\ref{lem:elliptic}
and by \eqref{root},
\begin{equation}\label{rootbounds}
 \begin{aligned}
 \nm{\lin^{-1}}_{X\to X}+\nm{DU}_{X\to X}&\le C r^{-1/2},\\
 \nm{D^2U}_{X\times X\to X}+\nm{D^2S_-}_{X\times X\to X}
              &\le C r^{-3/2}.
 \end{aligned}
\end{equation}
For now we use \eqref{rootbounds} only up to $T-r_c$.
Differentiating \eqref{r1}, using
$D\lin^{-1}=-\lin^{-1}(D\lin)\lin^{-1}$, yields
\begin{equation*}\tag{4.24a}\label{Kderivative}
 \nm{R_1}\le C r_c^{-1},\qquad
 \nm{DR_1}_{X^3\to X}+\nm{DK}_{X^3\to X}\le C r_c^{-2}.
\end{equation*}
In \eqref{eouter} the velocity is bounded in $X^3$ and
$\nm{u-U(v)}\le C\ep/r_c$ by Lemma~\ref{lem:lag}. The source is
therefore $O_X(\ep^2 r_c^{-2})$.
For the time-dependent linear part, the selfadjoint $L^2$
energy estimate gives decay at rate $c\sqrt{r_c}$ by
Lemma~\ref{lem:elliptic}. On the last unit of fast time we use
heat smoothing $X^0\to X$ in the mild equation with bounded
potential. On shorter intervals we use boundedness of the
multiplier on $X$. The evolution on $X$ is thus bounded by
$C\exp(-c\sqrt{r_c}(t-s))$. Its integral contributes a factor
$O(r_c^{-1/2})$, so $\nm e\le C\ep^2 r_c^{-5/2}$.

There are three errors in the equation for $p^\ep-p$.
Replacing $K^\ep$ from \eqref{actualsource} by $K(v)$ costs
$O_X(\ep r_c^{-5/2})$. To bound $K(v)-K(\bar v)$ we use
\eqref{Kderivative} and the interpolation inequality
$\nm{v-\bar v}_3\le C(\ep L_{r_c})^{1/2}$. Finally, the Taylor
remainder for $S_-$ involves $\nm{D^2 S_-}\le C r_c^{-3/2}$
by \eqref{rootbounds}. Since the linear term has an integrable
bound by \eqref{Ksing}, Gronwall's inequality gives
\begin{equation}\label{matchouter}
 \begin{aligned}
 &\nm{(p^\ep-p)(T-r_c)}\\
 &\quad\le C\big(\ep^{1/4}+\ep r_c^{-5/2}
     +r_c^{-2}\sqrt{\ep L_{r_c}}+\ep r_c^{-3/2} L_{r_c}^2\big)
 \le C'\eta^{1/2}(1+\ell).
 \end{aligned}
\end{equation}

\step{4}{Approach to the inner region}
By \eqref{effective} and \eqref{lag}, the heat equation for
$p^\ep-\psi\log r/(4\kappa)$ has source bounded in $X$ by
\begin{equation}\label{prem}
 C\left(\frac{L_r}{\sqrt r}+\frac{\ep}{r^{5/2}}\right).
\end{equation}
Indeed, the difference quotient of $S_-$ is $O_X(L_r/\sqrt r)$.
Since $S_a(a_-(v),v)=\psi+O_X(\sqrt r)$, the leading term in
$S_a\xi/\ep$ is $-\psi/(4\kappa r)$. This is precisely
$\partial_\theta(\psi\log r/(4\kappa))$. The quadratic
remainder is $O_X(\ep/r^2)$.
Integrating \eqref{prem} from $\theta_b$ proves \eqref{plog}.
Starting instead at $T-r_c$ and using \eqref{pstar} and
\eqref{matchouter} gives \eqref{pcompare}, since the heat
evolution of $p_*$ changes it by $O_X(\sqrt{r_c})$.
\end{proof}
\section{The Airy solution and its first variation}\label{innersec}

When $r$ is comparable to $\eta^2$, the logarithmic term
$\psi\log r/(4\kappa)$ in \eqref{pstar} is
$-\ell\psi/(2\kappa)+O_X(1)$. Its contribution to the fast
mean equation through $A_{v,*}$ shifts the inner time by a
multiple of $\eta\ell$. We first account for this shift and
then compute the bounded correction.

\subsection{Time translation and matching data}
To compare the two time coordinates, we retain $\tau$ from
\eqref{inner} alongside the translated time $s$. We rescale
the fast mean and the slow displacement as follows.
\begin{equation}\label{scales}
 \begin{gathered}
 \tau=(\theta-T)/\eta^2,\qquad s=\tau-\eta\ell J_-,
       \qquad x=(a-a_*)/\eta,\\
 \cP^\ep(s)=\frac{v-v_*-\eta^2\tau V_*}{\ep}
                                  +\frac{\ell\psi}{2\kappa}.
 \end{gathered}
\end{equation}
With these choices the linear term in the slow displacement becomes
\begin{equation}\label{translation}
 \eta^{-2} A_{v,*}[v-v_*]=\nu s+\eta A_{v,*}[\cP^\ep(s)] .
\end{equation}
Indeed $\nu J_-=A_{v,*}[\psi]/(2\kappa)$ by \eqref{coef}.
To approximate $y/\ep$, we freeze the linear part and the
forcing in \eqref{ystable} at the reduced contact. With $B_1$
from \eqref{source} and the inverse in \eqref{stableinverse}, set
\begin{equation}\label{chi}
 Y_{\st}=-\lin_{\st,*}^{-1}B_{1,*},\qquad
 \chi_*=\mean(F_{u,*}Y_{\st}+F_{1,*}) .
\end{equation}
The reaction derivatives with a star are taken at $(u_*,v_*)$.

Let $y_A(s)=\Ai(-\beta s)$. For $s<D$ the function $W$ of
\eqref{inner} satisfies $W=-y_A'/(\kappa y_A)$ and
$W'=\kappa W^2+\nu s$. We seek corrections to the slow field
and the rescaled fast mean along this Riccati solution. Define
\begin{equation}\label{correction}
 \begin{aligned}
 P_A(s)&=p_*-\frac{\psi}{\kappa}
         \log\big(2\sqrt\pi\,\beta^{1/4}y_A(s)\big),\\
 R_A(s)&=cW(s)^3+sW(s)A_{av,*}[V_*]+A_{v,*}[P_A(s)]+\chi_*,\\
 Z_A(s)&=y_A(s)^{-2}\int_{-\infty}^s y_A(r)^2 R_A(r)\dd r .
 \end{aligned}
\end{equation}
Differentiating gives $P_A'=\psi W$ and $Z_A'=2\kappa W Z_A+R_A$.
To see why $P_A$ has this normalization, consider large negative
times. The decaying Airy function and its derivative have leading
factors $z^{-1/4}e^{-2z^{3/2}/3}/(2\sqrt\pi)$ and
$-z^{1/4}e^{-2z^{3/2}/3}/(2\sqrt\pi)$ as $z\to+\infty$.
The first two terms of their expansions
\cite[(9.7.5)--(9.7.6)]{DLMF} give
\begin{equation}\label{airyminus}
 \begin{aligned}
 W(-M)&=-\sqrt{\nu/\kappa}\sqrt M-\frac{1}{4\kappa M}
            +O(M^{-5/2}),\\
 P_A(-M)&=p_*+\tfrac23\sqrt{\nu/\kappa}\,\psi M^{3/2}
          +\frac{\psi}{4\kappa}\log M+O_X(M^{-3/2}).
 \end{aligned}
\end{equation}
In particular the integral in \eqref{correction} converges and
$|Z_A(s)|\le C(1+|s|^3)$ for $s\le-1$, uniformly since
$\kappa,\nu$ stay in a compact subinterval of $(0,\infty)$.

\subsection{Selection by the attracting orbit}
The first variation must remain accurate enough to invert $x(s)$
near the pole. We match the two approximations on a growing
interval, with length scale $M$ and error exponent $q$ given by
\begin{equation}\label{overlap}
 M=\eta^{-1/8},\qquad q=3/16 .
\end{equation}
The contribution $M^{-3/2}$ in \eqref{airyminus} is precisely
$\eta^q$. The use of $M$ in this part of the proof is independent
of the fixed constant $M_0$ in Lemma~\ref{lem:lag}.

\begin{lemma}\label{lem:inner}
For every fixed $R,\sigma>0$ and all sufficiently small
$\ep>0$ depending on $R,\sigma$, the solution exists up to
$s=D-\sigma$ without hitting $a=\rho$. On $-R\le s\le D-\sigma$,
\begin{equation}\label{stronginner}
 \left|\frac{x-W}{\eta}-Z_A\right|
   +\nm{\cP^\ep-P_A}+\nm{y/\ep-Y_{\st}}\le C_{R,\sigma}\eta^q .
\end{equation}
\end{lemma}

\begin{proof}
On a growing interval of negative times we first show that the
attracting orbit selects $W$. We then estimate the slow and
stable components before solving for the first variation of
the mean.

\step{1}{Selection and continuation}
Take $M_1$ fixed and sufficiently large. On $-2M\le s\le-M_1$
we have $r=-\eta^2(s+\eta\ell J_-)$, and \eqref{lag},
\eqref{redexp}, \eqref{plog} give
\begin{equation}\label{trap}
 -C\sqrt{|s|}\le x(s)\le-c_1\sqrt{|s|},\qquad
 \nm{\cP^\ep(s)}\le C(1+|s|^{3/2}).
\end{equation}
Indeed, replacing $\bar v$ by $v$ changes the lower root by
$O(\ep L_r/\sqrt r)$. The lag is $O(\ep/r)$, a small fraction
of $\sqrt r$ for large $M_1$. For the slow estimate we use
$\log r=-2\ell+\log(-s-\eta\ell J_-)$ in \eqref{scales}.
The terms proportional to $\ell$ cancel. After division by $\ep$
the remainder $O_X(r^2)$ in \eqref{redexp} contributes at most
$C\eta M^2$. We also have
\begin{equation}\label{innerstrongv}
 \nm{v-v_*}_3\le C\eta^2(1+|s|).
\end{equation}
Indeed, interpolating \eqref{lag} with the uniform $X^9$ bounds
gives $\nm{v-\bar v}_3\le C(\ep L_r)^{3/4}=o(\eta^2)$.
The reduced field differs from $v_*$ by $O_{X^3}(r)$.

Since $\dd s/\dd t=\eta$, Taylor expansion of \eqref{effective}
using \eqref{translation} gives
\begin{equation}\label{riccati}
 x'=\kappa x^2+\nu s+\eta R^\ep(s),\qquad
 |R^\ep(s)|\le C(1+|s|^3).
\end{equation}
Here the term linear in $v-v_*$ is accounted for exactly by
\eqref{translation}. The other terms after division by $\eta^3$
are bounded by \eqref{trap}, \eqref{innerstrongv} and $\nm y\le C\ep$.
The coefficient of $x-W$ is $\kappa(x+W)\le-c_2\sqrt{|s|}$.
For $-2M\le r'\le s\le-M_1$ the propagator is at most
$\exp(-c_3(|r'|^{3/2}-|s|^{3/2}))$. From $-2M$ to $-M$
the initial error $O(\sqrt M)$ is therefore exponentially
damped. Convolution against the polynomial bound in
\eqref{riccati} yields
\begin{equation}\label{xW}
 |x-W|\le C\eta(1+|s|^3)\qquad(-M\le s\le-M_1).
\end{equation}

For bounded $s$ beyond $-M_1$, \eqref{innerstrongv} persists
while the solution is in the continuation region, by the bound
on $v_\theta$ in $X^3$. More generally, on the negative interval
and for bounded $x,s$ on the subsequent interval,
\begin{equation}\label{Pprime}
 (\cP^\ep)'=\frac{v_\theta-V_*}{\eta}
           =\psi x+O_X(\eta(1+|s|+x^2)).
\end{equation}
This follows from \eqref{effective} and \eqref{innerstrongv}.
Suppose $|x-W|$ first reaches one on the fixed interval
from $-M_1$ to $D-\sigma$. Up to that time $x$ is bounded,
so $\cP^\ep$ and $R^\ep$ remain bounded as well. Gronwall's
inequality then gives $|x-W|\le C\eta$, a contradiction for
small $\eta$. Together with \eqref{trap} and Lemma~\ref{lem:lag}
this proves the claimed continuation.

\step{2}{The slow and stable fields}
At $s=-M$ we substitute $r=\eta^2(M-\eta\ell J_-)$ into
\eqref{pcompare} and \eqref{redexp}. Comparison with
\eqref{airyminus} gives
\[
 \nm{\cP^\ep(-M)-P_A(-M)}
 \le C\big(\sqrt{r_c}L_{r_c}+M^{-3/2}
            +\eta M^2+\eta\ell\sqrt M\big)\le C'\eta^q .
\]
The last term bounds the change from $M$ to $M-\eta\ell J_-$
in the power and the logarithm.
By \eqref{Pprime}, $P_A'=\psi W$ and \eqref{xW},
\[
 \int_{-M}^{-M_1}\nm{(\cP^\ep-P_A)'(s)}\dd s
 \le C\eta\int_{-M}^{-M_1}(1+|s|^3)\dd s\le C'\eta M^4 .
\]
On the fixed interval the corresponding integral is $O(\eta)$.
Since $\eta M^4=\eta^{1/2}$, the total error in the slow
component is still $O_X(\eta^q)$.

For the stable component we divide \eqref{ystable} by $\ep$ and
subtract the equation $\lin_{\st,*}Y_{\st}+B_{1,*}=0$.
By \eqref{trap} and \eqref{innerstrongv}, the variation of the
operator applied to $Y_{\st}$ and the change in the source are
both $O_X(\eta\sqrt M)$. From $-2M$ to $-M$ the elapsed fast time
is $M/\eta$, so the initial error decays by a factor
$e^{-\gamma M/\eta}$. Thus
\begin{equation}\label{fieldsinner}
 \nm{\cP^\ep-P_A}\le C\eta^q,\qquad
 \nm{y/\ep-Y_{\st}}\le C\eta\sqrt M
 \quad(-M\le s\le D-\sigma).
\end{equation}

\step{3}{The scalar correction}
We expand the scalar equation one order further. The leading
terms of $R^\ep$ in \eqref{riccati} are
\[
 c x^3+s x A_{av,*}[V_*]+A_{v,*}[\cP^\ep]
      +\mean(F_{u,*}y/\ep+F_{1,*})
\]
up to the following errors. The mixed derivative term incurs
an error $O(\eta M^2+\eta\ell\sqrt M)$, using \eqref{scales}
in $x A_{av,*}[v-v_*]/\eta^2$. The pure fourth-order fast
term and the quadratic slow term are both $O(\eta M^2)$.
By \eqref{xW}, \eqref{fieldsinner} and \eqref{correction},
\[
 |R^\ep-R_A|\le C\big(\eta^q+\eta M^4+\eta\ell M\big)
                  \le C'\eta^q\quad(-M\le s\le D-\sigma).
\]
For $z=(x-W)/\eta-Z_A$ the equation is
\[
 z'=\kappa(x+W)z+\kappa(x-W)Z_A+R^\ep-R_A.
\]
The additional product is bounded by $C\eta M^6=O(\eta^q)$.
By the propagator estimate in Step~1, the polynomial initial
bound at $-M$ contributes only an exponentially small error on
each fixed interval. We integrate on the negative interval
and then apply Gronwall's inequality on the remaining bounded
interval to obtain \eqref{stronginner}.
\end{proof}

The estimate \eqref{stronginner} stops a fixed distance before
the pole. At the section, $x=(\rho-a_*)/\eta$ grows without
bound as $\eta\to0$.

\section{From the Riccati pole to the first hit}\label{outgoing}

On the final increasing part of the passage we solve for time
as a function of $x$. This inverse remains regular even as the
Airy approximation approaches its pole. Subtracting the travel
time along the frozen orbit isolates the logarithm due to the
cubic term and allows us to estimate the remaining integral all
the way to the fixed section.

\subsection{Inverse times}
We first invert the leading solution. For large $x$ let $s_A(x)$
be the inverse of $W$ on its last increasing interval before $D$.
The zero $y_A(D)=\Ai(-\zeta)=0$ is simple by uniqueness for
$y_A''=-\kappa\nu s y_A$, which also gives $y_A''(D)=0$.
Taylor expansion and the Riccati equation give
\begin{equation}\label{pole}
 s_A(x)=D-\frac1{\kappa x}+O(x^{-3}),\qquad
 s_A'(x)=\frac1{\kappa x^2+\nu s_A(x)}.
\end{equation}
The first variation of this inverse is
$l_A(x)=-Z_A(s_A(x))/W'(s_A(x))$, with
\begin{equation}\label{lA}
 l_A'=-\frac{\nu l_A+R_A(s_A(x))}
                  {(\kappa x^2+\nu s_A(x))^2}.
\end{equation}
Indeed, the terms containing $2\kappa W$ cancel when we
differentiate the quotient, since $W''=2\kappa W W'+\nu$ and
$Z_A'=2\kappa W Z_A+R_A$. By \eqref{correction},
$R_A(s_A(x))=cx^3+O(x+1+\log x)$. Gronwall's inequality
first gives $l_A=O(1+\log x)$. Substituting this bound in
\eqref{lA} yields $l_A'+c/(\kappa^2 x)=O((1+\log x)x^{-3})$.

For the remaining travel time we use the frozen orbit that
approaches $a_*$ in backward time and reaches $\rho$.
Let $p_\rho=\rho-a_*$, which is bounded below by a positive
constant. For $0\le z\le p_\rho$ put
\begin{equation*}\tag{6.2a}\label{outvel}
 A_o(z)=A(a_*+z,v_*),\qquad S_o(z)=S(a_*+z,v_*).
\end{equation*}
Here $S$ is the reaction term in \eqref{velocities}.
By \eqref{coef} and a small choice of $\rho,\delta$,
$A_o(z)=\kappa z^2+c z^3+O(z^4)$, $A_o(z)\asymp z^2$
and $A_o'(z)\ge0$. We can therefore define
\begin{equation}\label{ct}
 \begin{aligned}
 C_A&=\lim_{R\to\infty}\big(l_A(R)+(c/\kappa^2)\log R\big),\\
 C_T&= C_A-\frac1{\kappa p_\rho}-\frac c{\kappa^2}\log p_\rho\\
    &\qquad+\int_0^{p_\rho}
       \left(\frac1{A_o(z)}-\frac1{\kappa z^2}
                                      +\frac{c}{\kappa^2 z}\right)\dd z .
 \end{aligned}
\end{equation}
The integrand is bounded at zero. The error of evaluating the
first limit at $R$ is $O((1+\log R)/R^2)$.

In Figure~\ref{fig:inverse}(a) we set $\hat s=\beta s$ and
$\hat x=\kappa W(s)/\beta$. The Airy profile in \eqref{inner}
then reads $\hat x=\Ai'(-\hat s)/\Ai(-\hat s)$. Its pole at
$\hat s=\zeta$ becomes a horizontal asymptote in panel~(b).
The circles identify a common point at $\hat x=2$.

Panel~(c) shows how we compare the actual inverse time
$s_\ep(x)$ with $s_A(x)$ for $x=(a-a_*)/\eta$.
Up to $M=\eta^{-1/8}$ we need the first variation of the
inverse, starting at a fixed large $R_0$. We then use
\eqref{regularized} to subtract the frozen travel time
correction and integrate up to the section at $x=p_\rho/\eta$.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    axis/.style={black!72,thin},guide/.style={black!60,densely dotted}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,112,103}
 \node[anchor=west] at (-.40,4.70) {\textbf{(a)}\quad Airy profile};
 \draw[axis] (0,4.14) -- (0,0) -- (5.12,0);
 \foreach \x/\s in {0/-4,1.52/-2,3.04/0,4.56/2}{
   \draw[axis] (\x,0) -- ++(0,-.06) node[below] {$\s$};
 }
 \foreach \y/\s in {.345/-2,1.725/0,3.105/2}{
   \draw[axis] (0,\y) -- ++(-.06,0) node[left] {$\s$};
 }
 \draw[guide] (3.04,0) -- (3.04,1.725) -- (0,1.725);
 \draw[black!80,densely dotted,line width=.72pt] (4.81696,0) -- (4.81696,4.23)
    node[above,black] {$\zeta$};
 \draw[clay,dashed,line width=.93pt] plot coordinates {
   (0.00000,0.34500) (0.12038,0.37260) (0.23834,0.40020) (0.35386,0.42780)
   (0.46694,0.45540) (0.57760,0.48300) (0.68582,0.51060) (0.79162,0.53820)
   (0.89498,0.56580) (0.99590,0.59340) (1.09440,0.62100) (1.19046,0.64860)
   (1.28410,0.67620) (1.37530,0.70380) (1.46406,0.73140) (1.55040,0.75900)
   (1.63430,0.78660) (1.71578,0.81420) (1.79482,0.84180) (1.87142,0.86940)
   (1.94560,0.89700) (2.01734,0.92460) (2.08666,0.95220) (2.15354,0.97980)
   (2.21798,1.00740) (2.28000,1.03500) (2.33958,1.06260) (2.39674,1.09020)
   (2.45146,1.11780) (2.50374,1.14540) (2.55360,1.17300) (2.60102,1.20060)
   (2.64602,1.22820) (2.68858,1.25580) (2.72870,1.28340) (2.76640,1.31100)
   (2.80166,1.33860) (2.83450,1.36620) (2.86490,1.39380) (2.89286,1.42140)
   (2.91840,1.44900) (2.94150,1.47660) (2.96218,1.50420) (2.98042,1.53180)
   (2.99622,1.55940) (3.00960,1.58700) (3.02054,1.61460) (3.02906,1.64220)
   (3.03514,1.66980) (3.03878,1.69740) (3.04000,1.72500)};
 \draw[river,line width=1.1pt] plot coordinates {
   (0.00000,0.30475) (0.06333,0.31842) (0.12667,0.33222) (0.19000,0.34615)
   (0.25333,0.36021) (0.31667,0.37440) (0.38000,0.38873) (0.44333,0.40321)
   (0.50667,0.41783) (0.57000,0.43260) (0.63333,0.44753) (0.69667,0.46262)
   (0.76000,0.47788) (0.82333,0.49330) (0.88667,0.50891) (0.95000,0.52469)
   (1.01333,0.54066) (1.07667,0.55683) (1.14000,0.57320) (1.20333,0.58978)
   (1.26667,0.60657) (1.33000,0.62359) (1.39333,0.64085) (1.45667,0.65834)
   (1.52000,0.67609) (1.58333,0.69410) (1.64667,0.71238) (1.71000,0.73095)
   (1.77333,0.74982) (1.83667,0.76899) (1.90000,0.78850) (1.96333,0.80834)
   (2.02667,0.82855) (2.09000,0.84913) (2.15333,0.87011) (2.21667,0.89150)
   (2.28000,0.91334) (2.34333,0.93564) (2.40667,0.95844) (2.47000,0.98175)
   (2.53333,1.00563) (2.59667,1.03010) (2.66000,1.05520) (2.72333,1.08098)
   (2.78667,1.10749) (2.85000,1.13477) (2.91333,1.16290) (2.97667,1.19195)
   (3.04000,1.22198) (3.06123,1.23229) (3.08247,1.24272) (3.10370,1.25328)
   (3.12493,1.26397) (3.14617,1.27480) (3.16740,1.28577) (3.18863,1.29689)
   (3.20987,1.30816) (3.23110,1.31958) (3.25233,1.33116) (3.27357,1.34291)
   (3.29480,1.35484) (3.31603,1.36694) (3.33727,1.37923) (3.35850,1.39170)
   (3.37973,1.40438) (3.40097,1.41727) (3.42220,1.43037) (3.44343,1.44369)
   (3.46467,1.45724) (3.48590,1.47104) (3.50713,1.48509) (3.52837,1.49940)
   (3.54960,1.51399) (3.57083,1.52887) (3.59207,1.54404) (3.61330,1.55953)
   (3.63453,1.57535) (3.65577,1.59151) (3.67700,1.60803) (3.69823,1.62494)
   (3.71947,1.64224) (3.74070,1.65997) (3.76193,1.67814) (3.78317,1.69678)
   (3.80440,1.71592) (3.82563,1.73558) (3.84686,1.75579) (3.86810,1.77660)
   (3.88933,1.79803) (3.91056,1.82013) (3.93180,1.84294) (3.95303,1.86651)
   (3.97426,1.89090) (3.99550,1.91616) (4.01673,1.94236) (4.03796,1.96956)
   (4.05920,1.99785) (4.08043,2.02732) (4.10166,2.05807) (4.12290,2.09021)
   (4.14413,2.12385) (4.16536,2.15915) (4.18660,2.19626) (4.20783,2.23537)
   (4.22906,2.27668) (4.25030,2.32042) (4.27153,2.36688) (4.29276,2.41638)
   (4.31400,2.46928) (4.33523,2.52603) (4.35646,2.58714) (4.37770,2.65323)
   (4.39893,2.72505) (4.42016,2.80349) (4.44140,2.88966) (4.46263,2.98494)
   (4.48386,3.09103) (4.48649,3.10500) (4.50510,3.21012) (4.52633,3.34503)
   (4.54756,3.49947) (4.56880,3.67842) (4.59003,3.88871) (4.61126,4.14000)};
 \draw[pine,line width=1pt,fill=white] (4.48649,3.10500) circle (.074);
 \node[river] at (3.27,2.76) {$\hat x(\hat s)$};
 \node[clay] at (1.53,1.22) {$-\sqrt{-\hat s}$};
 \node at (2.56,-.73) {$\hat s=\beta s$};
 \begin{scope}[shift={(6.83,0)}]
   \node[anchor=west] at (-.47,4.70) {\textbf{(b)}\quad Inverse time};
   \draw[axis] (0,4.14) -- (0,0) -- (4.88,0);
   \foreach \x/\s in {0/1,.69/2,2.07/4,3.45/6,4.83/8}{
     \draw[axis] (\x,0) -- ++(0,-.06) node[below] {$\s$};
   }
   \foreach \y/\s in {0/{1.2},1.22/{1.6},2.44/{2.0}}{
     \draw[axis] (0,\y) -- ++(-.06,0) node[left] {$\s$};
   }
   \draw[black!80,densely dotted,line width=.72pt] (0,3.47123)
      node[left,black] {$\zeta$} -- (4.83,3.47123);
   \draw[clay,dashed,line width=.93pt] plot coordinates {
   (0.00000,0.42123) (0.01533,0.48753) (0.03067,0.55101) (0.04600,0.61185)
   (0.06133,0.67021) (0.07667,0.72623) (0.09200,0.78005) (0.10733,0.83180)
   (0.12267,0.88160) (0.13800,0.92956) (0.15333,0.97577) (0.16867,1.02033)
   (0.18400,1.06333) (0.19933,1.10485) (0.21467,1.14496) (0.23000,1.18373)
   (0.24533,1.22123) (0.26067,1.25752) (0.27600,1.29266) (0.29133,1.32670)
   (0.30667,1.35969) (0.32200,1.39168) (0.33733,1.42272) (0.35267,1.45285)
   (0.36800,1.48210) (0.38333,1.51051) (0.39867,1.53813) (0.41400,1.56498)
   (0.42933,1.59109) (0.44467,1.61650) (0.46000,1.64123) (0.47533,1.66531)
   (0.49067,1.68876) (0.50600,1.71161) (0.52133,1.73389) (0.53667,1.75560)
   (0.55200,1.77678) (0.56733,1.79745) (0.58267,1.81761) (0.59800,1.83730)
   (0.61333,1.85652) (0.62867,1.87530) (0.64400,1.89364) (0.65933,1.91157)
   (0.67467,1.92909) (0.69000,1.94623) (0.73140,1.99065) (0.77280,2.03255)
   (0.81420,2.07215) (0.85560,2.10962) (0.89700,2.14514) (0.93840,2.17885)
   (0.97980,2.21090) (1.02120,2.24139) (1.06260,2.27044) (1.10400,2.29815)
   (1.14540,2.32461) (1.18680,2.34990) (1.22820,2.37411) (1.26960,2.39728)
   (1.31100,2.41950) (1.35240,2.44082) (1.39380,2.46129) (1.43520,2.48097)
   (1.47660,2.49989) (1.51800,2.51810) (1.55940,2.53564) (1.60080,2.55255)
   (1.64220,2.56886) (1.68360,2.58460) (1.72500,2.59980) (1.76640,2.61449)
   (1.80780,2.62869) (1.84920,2.64242) (1.89060,2.65572) (1.93200,2.66860)
   (1.97340,2.68107) (2.01480,2.69317) (2.05620,2.70490) (2.09760,2.71628)
   (2.13900,2.72733) (2.18040,2.73805) (2.22180,2.74848) (2.26320,2.75861)
   (2.30460,2.76846) (2.34600,2.77805) (2.38740,2.78737) (2.42880,2.79645)
   (2.47020,2.80529) (2.51160,2.81390) (2.55300,2.82229) (2.59440,2.83047)
   (2.63580,2.83845) (2.67720,2.84623) (2.71860,2.85382) (2.76000,2.86123)
   (2.80140,2.86846) (2.84280,2.87552) (2.88420,2.88242) (2.92560,2.88917)
   (2.96700,2.89576) (3.00840,2.90220) (3.04980,2.90850) (3.09120,2.91466)
   (3.13260,2.92069) (3.17400,2.92658) (3.21540,2.93236) (3.25680,2.93801)
   (3.29820,2.94355) (3.33960,2.94897) (3.38100,2.95428) (3.42240,2.95948)
   (3.46380,2.96458) (3.50520,2.96958) (3.54660,2.97448) (3.58800,2.97929)
   (3.62940,2.98401) (3.67080,2.98863) (3.71220,2.99317) (3.75360,2.99763)
   (3.79500,3.00200) (3.83640,3.00629) (3.87780,3.01050) (3.91920,3.01464)
   (3.96060,3.01871) (4.00200,3.02270) (4.04340,3.02662) (4.08480,3.03048)
   (4.12620,3.03426) (4.16760,3.03799) (4.20900,3.04165) (4.25040,3.04525)
   (4.29180,3.04879) (4.33320,3.05227) (4.37460,3.05570) (4.41600,3.05907)
   (4.45740,3.06238) (4.49880,3.06564) (4.54020,3.06885) (4.58160,3.07201)
   (4.62300,3.07512) (4.66440,3.07819) (4.70580,3.08120) (4.74720,3.08417)
   (4.78860,3.08710) (4.83000,3.08998)};
   \draw[river,line width=1.1pt] plot coordinates {
   (0.00000,1.36524) (0.01533,1.39059) (0.03067,1.41543) (0.04600,1.43979)
   (0.06133,1.46368) (0.07667,1.48710) (0.09200,1.51007) (0.10733,1.53260)
   (0.12267,1.55470) (0.13800,1.57638) (0.15333,1.59764) (0.16867,1.61851)
   (0.18400,1.63898) (0.19933,1.65907) (0.21467,1.67879) (0.23000,1.69815)
   (0.24533,1.71715) (0.26067,1.73580) (0.27600,1.75411) (0.29133,1.77210)
   (0.30667,1.78975) (0.32200,1.80710) (0.33733,1.82413) (0.35267,1.84086)
   (0.36800,1.85730) (0.38333,1.87345) (0.39867,1.88932) (0.41400,1.90491)
   (0.42933,1.92024) (0.44467,1.93530) (0.46000,1.95010) (0.47533,1.96466)
   (0.49067,1.97897) (0.50600,1.99304) (0.52133,2.00688) (0.53667,2.02048)
   (0.55200,2.03386) (0.56733,2.04703) (0.58267,2.05998) (0.59800,2.07271)
   (0.61333,2.08525) (0.62867,2.09758) (0.64400,2.10972) (0.65933,2.12166)
   (0.67467,2.13342) (0.69000,2.14499) (0.73140,2.17535) (0.77280,2.20446)
   (0.81420,2.23240) (0.85560,2.25924) (0.89700,2.28502) (0.93840,2.30981)
   (0.97980,2.33366) (1.02120,2.35662) (1.06260,2.37873) (1.10400,2.40004)
   (1.14540,2.42059) (1.18680,2.44041) (1.22820,2.45954) (1.26960,2.47802)
   (1.31100,2.49587) (1.35240,2.51313) (1.39380,2.52981) (1.43520,2.54596)
   (1.47660,2.56159) (1.51800,2.57673) (1.55940,2.59139) (1.60080,2.60560)
   (1.64220,2.61939) (1.68360,2.63275) (1.72500,2.64573) (1.76640,2.65832)
   (1.80780,2.67055) (1.84920,2.68244) (1.89060,2.69399) (1.93200,2.70522)
   (1.97340,2.71614) (2.01480,2.72676) (2.05620,2.73710) (2.09760,2.74717)
   (2.13900,2.75697) (2.18040,2.76652) (2.22180,2.77583) (2.26320,2.78490)
   (2.30460,2.79375) (2.34600,2.80237) (2.38740,2.81079) (2.42880,2.81900)
   (2.47020,2.82702) (2.51160,2.83485) (2.55300,2.84249) (2.59440,2.84996)
   (2.63580,2.85726) (2.67720,2.86439) (2.71860,2.87136) (2.76000,2.87818)
   (2.80140,2.88484) (2.84280,2.89137) (2.88420,2.89775) (2.92560,2.90400)
   (2.96700,2.91011) (3.00840,2.91610) (3.04980,2.92196) (3.09120,2.92771)
   (3.13260,2.93334) (3.17400,2.93885) (3.21540,2.94425) (3.25680,2.94955)
   (3.29820,2.95475) (3.33960,2.95984) (3.38100,2.96484) (3.42240,2.96974)
   (3.46380,2.97455) (3.50520,2.97927) (3.54660,2.98390) (3.58800,2.98845)
   (3.62940,2.99291) (3.67080,2.99729) (3.71220,3.00160) (3.75360,3.00583)
   (3.79500,3.00998) (3.83640,3.01406) (3.87780,3.01808) (3.91920,3.02202)
   (3.96060,3.02590) (4.00200,3.02971) (4.04340,3.03345) (4.08480,3.03714)
   (4.12620,3.04076) (4.16760,3.04433) (4.20900,3.04783) (4.25040,3.05128)
   (4.29180,3.05468) (4.33320,3.05802) (4.37460,3.06131) (4.41600,3.06455)
   (4.45740,3.06773) (4.49880,3.07087) (4.54020,3.07396) (4.58160,3.07701)
   (4.62300,3.08001) (4.66440,3.08296) (4.70580,3.08587) (4.74720,3.08874)
   (4.78860,3.09156) (4.83000,3.09434)};
   \draw[pine,line width=1pt,fill=white] (0.69000,2.14499) circle (.074);
   \node[river] at (1.14,3.02) {$\hat s(\hat x)$};
   \draw[clay,thin] (.40,1.53) -- (1.69,1.02) node[right] {$\zeta-1/\hat x$};
   \node at (2.41,-.73) {$\hat x=\kappa W/\beta$};
 \end{scope}
 \node[anchor=west] at (-.40,-1.43) {\textbf{(c)}\quad Actual inverse $s_\varepsilon(x)$};
 \node[anchor=east] at (11.62,-1.43) {Schematic intervals};
 \draw[black!65,->] (.26,-2.43) -- (11.22,-2.43) node[right,black] {$x$};
 \draw[river,line width=1.15pt] (.55,-2.43) -- (5.43,-2.43);
 \draw[pine,dashed,line width=1.15pt] (5.43,-2.43) -- (10.58,-2.43);
 \foreach \x/\s in {.55/R_0,5.43/M,10.58/{p_\rho/\eta}}{
   \draw[line width=.75pt] (\x,-2.30) -- (\x,-2.56) node[below] {$\s$};
 }
 \node[river,above] at (2.99,-2.34) {First variation};
 \node[pine,above] at (8.01,-2.34) {Frozen travel time};
\end{tikzpicture}
 \caption{The Airy profile (a) and its inverse (b) are solid.
 The dashed curves give the negative root and the first two
 terms of \eqref{pole} in rescaled coordinates. Panel (c) shows
 the intervals used for the actual first hit, schematically.}
 \label{fig:inverse}
\end{figure}

\begin{lemma}\label{lem:inverse}
There is a fixed large $R_0$ such that the first crossing of
$x=R_0$ is followed by strictly increasing motion up to the first
hit of $a=\rho$. Let $s_\ep(x)$ denote the actual inverse time
there, and let $B_\eta(x)=\eta^{-2} A_o(\eta x)$. Uniformly on
$R_0\le x\le p_\rho/\eta$,
\begin{align}
 \frac{\dd x}{\dd s}&\asymp x^2,\qquad
    |s_\ep-s_A|\le C\eta(1+\log x),                  \label{increasing}\\
 \left|s_\ep'-s_A'-\left(\frac1{B_\eta}-\frac1{\kappa x^2}\right)\right|
    &\le C\eta(1+x+\log x)x^{-4}.                   \label{regularized}
\end{align}
With $M,q$ from \eqref{overlap},
\begin{equation}\label{inverseM}
 \left|\frac{s_\ep(M)-s_A(M)}{\eta}-l_A(M)\right|
      +\nm{\cP^\ep(s_\ep(M))-P_A(s_A(M))}\le C\eta^q .
\end{equation}
\end{lemma}

\begin{proof}
We establish monotonicity first, estimate the derivatives on the
whole outgoing interval, and then improve the comparison up to $M$.

\step{1}{First crossing}
For $r=T-\theta$ bounded away from zero, comparison with
$u_-(b)$ gives $a_-(\bar v)\le a_*-c$ for some $c>0$
if the entrance radii are sufficiently small.
Near contact \eqref{redexp} gives a gap of order $\sqrt r$.
By \eqref{strip} and \eqref{lag} this gap persists through
$r=M_0\eta^2$ if we increase $M_0$ as needed. On the overlapping
interval in \eqref{trap} we have $x<0$.

We choose $R_0$ so large that $W$ first reaches $R_0$ on the
increasing branch in \eqref{pole}. Rescaling $W$ with
$\kappa,\beta$ allows a uniform choice of $R_0$ and a uniform
positive lower bound on $D-s_A(R_0)$. By Lemma~\ref{lem:inner},
$x$ stays below $R_0$ until a small fixed neighborhood of
$s_A(R_0)$. There \eqref{riccati} gives $x'>0$, so the first
crossing occurs at $s=s_A(R_0)+O(\eta)$.

Up to $s=D+1$ or the section, the bound
$\nm{v-v_*}_3\le C\eta^2$ persists by the bounded velocity at
positive slow times. Therefore \eqref{effective} gives
$\dd x/\dd s=B_\eta(x)+O(1)\asymp x^2$ for $x\ge R_0$.
The $O(1)$ bound is uniform because we can estimate the slow
displacement starting at a fixed negative $s$. Integrating
$\dd s/\dd x\le C x^{-2}$ from $R_0$ gives a remaining time
of at most $C/R_0$ in $s$. The solution therefore reaches the
section within the continuation region, with
$a_t(t_e)\ge c_1 p_\rho^2>0$. The elapsed fast time from
$R_0$ to the section is comparable to $1/\eta$.

\step{2}{Subtracting the frozen time}
By \eqref{effective},
$\nm{(\cP^\ep)'(s)}\le C(x+\eta)$, so
$\nm{\cP^\ep(s_\ep(x))}\le C(1+\log x)$. We expand $A(a,v)$
in $v$ about $v_*$ and use \eqref{translation} for the
linear term at $a=a_*$. The error in freezing this derivative
is bounded by
\[
 \eta^{-2}\big|(A_v(a,v_*)-A_{v,*})[v-v_*]\big|
 \le C\eta^{-2}|a-a_*|\,\nm{v-v_*}\le C'\eta x.
\]
It follows that
\begin{equation}\label{inverse}
 s_\ep'=(B_\eta+\nu s_\ep+r_\eta)^{-1},\qquad
 |r_\eta|\le C\eta(1+x+\log x).
\end{equation}
Both denominators in \eqref{pole} and \eqref{inverse}
are comparable to $x^2$. Since
$|B_\eta-\kappa x^2|\le C\eta x^3$, we obtain
\[
 |s_\ep'-s_A'|\le C x^{-4}|s_\ep-s_A|+C\eta/x .
\]
Gronwall gives \eqref{increasing} and hence
$|s_\ep'-s_A'|\le C\eta/x$.
To subtract the frozen contribution, consider
$(B+r)^{-1}-B^{-1}$ for $B\asymp x^2$ and bounded $r$.
Its $B$-derivative is $B^{-2}-(B+r)^{-2}=O(x^{-6})$,
and its $r$-derivative is $O(x^{-4})$. We evaluate it at
$(B_\eta,\nu s_\ep+r_\eta)$ and $(\kappa x^2,\nu s_A)$.
The first coordinates differ by $O(\eta x^3)$ and the second
by $O(\eta(1+x+\log x))$. The two derivative estimates now
give \eqref{regularized}.

\step{3}{Control on $[R_0,M]$}
At $R_0$ we can invert \eqref{stronginner} because the crossing
is transverse. The first correction to the inverse time is
$-Z_A(s_A(R_0))/W'(s_A(R_0))$, so \eqref{inverseM} holds with
$R_0$ in place of $M$. Since $\nm{v-v_*}_3\le C\eta^2$
and $\eta x\le\eta M$, the Taylor estimate in \eqref{Pprime}
continues to hold up to $M$. The derivative of
$\cP^\ep(s_\ep(x))$ is
$(\psi x+O_X(\eta(1+x^2)))s_\ep'$.
Its difference from $\psi x s_A'$ is $O_X(\eta)$ by the
estimate $|s_\ep'-s_A'|\le C\eta/x$ in Step~2. Integrating
from $R_0$ gives
\[
 \nm{\cP^\ep(s_\ep(x))-P_A(s_A(x))}\le C(\eta^q+\eta M)
 \qquad (R_0\le x\le M).
\]
Equations \eqref{ystable} and \eqref{fieldsinner} also give
$\nm{y/\ep-Y_{\st}}\le C\eta M$ since $|a-a_*|\le\eta M$.

Write $l_\ep=(s_\ep-s_A)/\eta$, $F_A=\kappa x^2+\nu s_A$
and $F_\ep=1/s_\ep'$. The Taylor expansion of
\eqref{effective} at fixed $x$ now reads
\begin{equation}\label{Finv}
 F_\ep=F_A+\eta\{\nu l_\ep+R_A(s_A)\}
                +O\big(\eta^{1+q}+\eta^2(x^4+\ell x)\big).
\end{equation}
Indeed, by \eqref{translation} the contribution of the slow
field error is $\eta A_{v,*}[\cP^\ep(s_\ep(x))-P_A(s_A(x))]$.
The mixed derivative
contributes $\eta x s_A A_{av,*}[V_*]$ up to
$O(\eta^2 x(1+\log x+\ell))$. The fourth-order term in $a-a_*$
comes with $\eta^2 x^4$. These bounds give \eqref{Finv} since
$\log M\le\ell$. We have $|F_\ep-F_A|\le C\eta x^3$. Inverting
\eqref{Finv} and using \eqref{lA} gives
\[
 |l_\ep'-l_A'|\le C x^{-4}|l_\ep-l_A|
       +C\big(\eta^q x^{-4}+\eta+\eta\ell x^{-3}\big).
\]
Here the quadratic remainder from taking the reciprocal is bounded
by $C|F_\ep-F_A|^2/(\eta x^6)\le C\eta$ after division by $\eta$.
Since $\eta M+\eta\ell=O(\eta^q)$, Gronwall's inequality on
$[R_0,M]$ proves \eqref{inverseM}.
\end{proof}

\subsection{The two fields at exit}
With $S_o,A_o$ as in \eqref{outvel}, the time integral for the
slow field contains $(S_o(z)-S_o(0))/A_o(z)$. Since
$S_o(z)-S_o(0)=\psi z+O_X(z^2)$, its singular part is
$\psi/(\kappa z)$. The resulting logarithm combines with the
one accumulated on the attracting branch. We define
\begin{equation}\label{cv}
 \begin{aligned}
 p_A&=p_*-\frac{\psi}{\kappa}
  \log\left(2\sqrt\pi\,\beta^{1/4}|\Ai'(-\zeta)|\frac\beta\kappa\right),\\
 C_v&=C_T V_*+p_A+\frac{\psi}{\kappa}\log p_\rho\\
 &\qquad+\int_0^{p_\rho}
 \left(\frac{S_o(z)-S_o(0)}{A_o(z)}-\frac{\psi}{\kappa z}\right)\dd z .
 \end{aligned}
\end{equation}
By \eqref{pole} and $y_A''(D)=0$,
$P_A(s_A(M))=(\psi/\kappa)\log M+p_A+O_X(M^{-2})$.

For the fast field we need the stable variation along the frozen
outgoing orbit. We measure fast time from the hit and let $z_o$
solve $\dot z_o=A_o(z_o)$, $z_o(0)=p_\rho$, on $-\infty<t\le0$.
Then $z_o(t)\to0$ as $t\to-\infty$. Write $a_o=a_*+z_o$ and
let $\cT_o(t,s)$ denote the evolution of $\lin_{\st}(a_o(t),v_*)$.
With $B_1$ from \eqref{source}, we set
\begin{equation}\label{cu}
 C_u=B_v^\rho[C_v]
     +\int_{-\infty}^0 \cT_o(0,t) B_1(a_o(t),v_*)\dd t .
\end{equation}
The integral is absolutely convergent in $X$ by
Lemma~\ref{lem:graph}. Thus $C_T,C_v,C_u$ in \eqref{ct},
\eqref{cv} and \eqref{cu}, respectively, are specified by the
input, the reduced and frozen evolutions and the Airy solution.

\begin{proof}[Proof of Theorem~\ref{thm:passage}]
\partlabel{1}
The contact, the bounds on $\kappa,\nu$ and the leading reduced
expansion follow from \eqref{heightdrift} and \eqref{redexp}.
Equation \eqref{strip} and Lemma~\ref{lem:lag} give \eqref{track}.

\partlabel{2}
By \eqref{scales}, $s-\tau=O(\eta\ell)$. We use
\eqref{stronginner} of Lemma~\ref{lem:inner} on a slightly
larger interval, still a fixed distance before $D$.
There $W(s)-W(\tau)=O(\eta\ell)$ and $\cP^\ep$ is bounded.
Substitution in \eqref{scales} gives the slow field in
\eqref{inner}. Expanding $u=\U(a,v)+y$ gives the coefficient
$\phi W(\tau)$ of $\eta$ in the fast field.

\partlabel{3}
By Lemma~\ref{lem:inverse} the solution reaches the section for
the first time with positive speed. Local existence there gives
continuation through the hit. We integrate the inverse-time
estimates to recover the time and slow field, then compute the
stable correction to the fast field on the final segment.

\step{1}{Time}
Integrating \eqref{regularized} from $M$ to $p_\rho/\eta$,
using \eqref{inverseM} and dividing by $\eta$, we obtain
\[
 \begin{aligned}
 \frac{s_\ep(p_\rho/\eta)-s_A(p_\rho/\eta)}{\eta}
     &=l_A(M)+\int_{\eta M}^{p_\rho}
         \left(\frac1{A_o(z)}-\frac1{\kappa z^2}\right)\dd z\\
     &\quad+O\big(\eta^q+(1+\log M)M^{-2}\big).
 \end{aligned}
\]
The logarithm in $l_A(M)$ combines with that in the integral,
since
\[
 -\frac c{\kappa^2}\log M
 -\frac c{\kappa^2}\log\frac{p_\rho}{\eta M}
 =-\frac c{\kappa^2}(\log p_\rho+\ell).
\]
The regularized integrand in \eqref{ct} contributes $O(\eta M)$
on $[0,\eta M]$. Since $\eta M+(1+\log M)M^{-2}=O(\eta^q)$,
\eqref{pole} and \eqref{ct} give
\[
 s_\ep(p_\rho/\eta)=D-\eta\ell c/\kappa^2+\eta C_T+O(\eta^{1+q}).
\]
Returning to slow time adds $\ep\ell J_-$ in \eqref{scales}.
This proves \eqref{introexit} since $\eta^{3+q}=\ep^{17/16}$.

\step{2}{Slow field}
From \eqref{effective} and $\nm{v-v_*}_3=O(\eta^2)$,
\[
 \frac{\dd}{\dd x}\cP^\ep(s_\ep(x))=
   \left(\frac{S_o(\eta x)-S_o(0)}{\eta}+O_X(\eta)\right)s_\ep'(x).
\]
By \eqref{inverse}, replacing $s_\ep'$ by $1/B_\eta$ in the
leading term introduces an integrated error of at most
$C\int_M^\infty x x^{-4}\dd x=O(M^{-2})$. The integrated
remainder is $O_X(\eta/M)$. Changing variables to $z=\eta x$
and using the bound on $\cP^\ep(s_\ep(M))-P_A(s_A(M))$
in \eqref{inverseM}, we obtain
\[
 \begin{aligned}
 \cP^\ep(s_\ep(p_\rho/\eta))
 &=P_A(s_A(M))+
     \int_{\eta M}^{p_\rho}\frac{S_o(z)-S_o(0)}{A_o(z)}\dd z
      +O_X(\eta^q)\\
 &=C_v-C_T V_*+\ell\psi/\kappa+O_X(\eta^q).
 \end{aligned}
\]
To recover $v$ from \eqref{scales}, we subtract
$\ell\psi/(2\kappa)$ from $\cP^\ep$ before multiplying by $\ep$.
The remaining logarithmic term combines with the time shift
to give $Y=JV_*+\psi/(2\kappa)$. Hence
$v_e=v_*+\eta^2 D V_*+\ep\ell Y+\ep C_v+O_X(\ep^{17/16})$.

\step{3}{Fast field}
We measure fast time $t\le0$ from the section back to $x=R_0$.
On this interval the mean velocity differs from $A_o(a-a_*)$
by $O(\eta^2)$. Since $A_o'\ge0$, the scalar flow is
nonexpanding backwards. With equal terminal means we obtain
\[
 |a(t_e+t)-a_o(t)|\le C\eta^2|t|.
\]
In \eqref{ystable} divided by $\ep$, the bounded part of the
linear operator and the source differ from their frozen values
by $O(\eta^2(1+|t|))$ in operator norm on $X$ and in $X$,
respectively. Here the $X^3$ estimate on $v-v_*$ controls the
Laplacian in $B_1$. Integrating against the stable kernel gives
an error $O_X(\eta^2)$ in $y(t_e)/\ep$ relative to the integral
in \eqref{cu}. The omitted past and the initial value at $R_0$
cost $O(e^{-\gamma'/\eta})$ since the fast length is comparable
to $\eta^{-1}$. Finally
\[
 u_e=\U(\rho,v_*)+B_v^\rho[v_e-v_*]+y(t_e)+O_X(\eta^4).
\]
Together with \eqref{cu} this proves \eqref{expansion}.
\end{proof}

The coefficients in \eqref{expansion} are independent of the
cutoff extension in \eqref{history}. The backward frozen orbit
from the section stays local and approaches $u_*$, so it is
an admissible history for every such extension. To see independence
for all the coefficients at once, observe that the actual exit
is the same and its expansion in the ordered scales
$1,\eta^2,\ep\ell,\ep$ is unique.

For the spatially homogeneous solution with $f=u^2-v$, $g=0$, one has
$\kappa=\nu=1$, $c=\psi=0$, $R_A=0$ and $A_o(z)=z^2$.
Then \eqref{ct} gives $C_T=-1/\rho$.
In general the means obey $\mean C_v=-C_T$, $\mean C_u=0$, as required
by \eqref{clock} and \eqref{event}.

Figure~\ref{fig:profiles} shows how $u$ leaves the fold in
the example of Figure~\ref{fig:fields}. At $\theta_H$ the
frozen fold equilibrium has mean $-0.00148$ to five decimal
places, while $a\simeq-0.01615$. When $b=0$, the values of
$u$ at the endpoints still have opposite signs. Both are
positive at the hit.

\begin{figure}
 \centering

 \caption{Spatial profiles at rank 24. In (a) and (b) dotted
 lines give the means at the three indicated times. In (c)
 the circles show the frozen equilibrium at $\theta_H$.
 Panel (d) shows both fields at $\theta=0.04$.}
 \label{fig:profiles}
\end{figure}

\subsection{When does a spatial perturbation change the leading exit?}
We have measured the delay in \eqref{introexit} from the fold
reached by each reduced orbit. If we use the time at which
$b=0$ as our reference, the shift of the fold due to spatial
variation can be as large as the Airy delay. We compute the
quadratic term of this shift.

For $z\in QX$ write $z_j=\av{z e_j}$.
With the derivatives of $f$ taken at $(0,0,0)$ we have
\begin{equation}\label{curv}
 b_f(Pz)=\sum_{1\le j<N}k_j z_j^2+O(\nm z^3),\qquad
 k_j=\mu_j^{-2}-f_{uv}\mu_j^{-1}+\tfrac12 f_{vv}.
\end{equation}
Indeed, $|a_f(Pz)|+|b_f(Pz)|=O(\nm z^2)$ by \eqref{smallheight},
so $Z=\Delta^{-1}Pz+O_X(\nm z^2)$ at the fold by
\eqref{stationary}. The linear part of $Z$ has coefficients
$-z_j/\mu_j$ for $1\le j<N$. Taking the mean of
$f(a_f(Pz)+Z,b_f(Pz)+Pz,0)$ through second order therefore
gives \eqref{curv}. By smoothness the derivative of the remainder
is $O(\nm z^2)$.

Each incoming slow frequency has also undergone diffusion and
reaction before contact. For $j\ge1$ set
\begin{equation}\label{mult}
 l_j=\exp\int_0^{b_0}
 \left(-\mu_j+g_v-\frac{g_u f_v}{f_u-\mu_j}\right)\dd b ,
 \qquad \Lambda_N z=\sum_{1\le j<N} l_j z_j e_j ,
\end{equation}
with reaction derivatives now evaluated at $(u_-(b),b,0)$.
In particular $l_j>0$ and $l_j\asymp e^{-b_0\mu_j}$.
For the quadratic term of the fold displacement, we combine
the weights in \eqref{curv} with the propagated amplitudes
$l_j z_j$. We also need the cubic coefficient of
$A(a,0)=f(a,0,0)$ at $a=0$. Write
\[
 B_2(z,N)=\sum_{1\le j<N} k_j(l_j z_j)^2,\qquad
 c_0=f_{uuu}(0,0,0)/6 .
\]

\begin{proposition}\label{prop:amplitude}
Under the hypotheses of Theorem~\ref{thm:passage}, take
$w=b_0+\delta z$ with $Qz=z$, $\nm z_h\le1$. Uniformly in
the inputs and ranks as $\delta,\ep\downarrow0$,
\begin{equation}\label{amplitude}
 \begin{aligned}
 Qv_*&=\delta\Lambda_N z+O_X(\delta^2),\\
 \av{v_e}&=\delta^2 B_2(z,N)-\eta^2\zeta+\ep\ell c_0\\
    &\qquad +O(\delta^3+\eta^2\delta^2+\ep\ell\delta+\ep),\\
 Qu_e&=\delta B_v(\rho,0)[\Lambda_N z]
                         +O_X(\delta^2+\eta^2\delta+\ep).
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
We compute the fluctuation at contact first, then evaluate
its contribution to the two exit fields.

\step{1}{Propagation to contact}
By \eqref{heightdrift}, $|T-b_0|\le C\delta^2$. We first stop
at $\theta=b_0-C_0\delta^2$ with $C_0$ sufficiently large.
Up to this time
\[
 |a_-(\bar v)-u_-(b)|\le C\delta^2/\sqrt b,\qquad b=b_0-\theta .
\]
Indeed $\cB(a,Q\bar v)-\cB(a,0)=O(\delta^2)$ at fixed $a$,
since its first variation in a mean-zero direction vanishes
at a homogeneous input. Both $a_-(\bar v)$ and $u_-(b)$ are
lower roots at the same mean $b$. For $b\ge C_0\delta^2$,
\eqref{root} and \eqref{smallheight} place both below
$-c\sqrt b$. Thus $|\cB_a(a,0)|\ge c'\sqrt b$ on the interval
between them.

We expand $S(a,b+Q\bar v)$ in its slow argument at fixed $a$.
The constant term is $-1$. Since $\nm{Q\bar v}=O(\delta)$,
replacing $a$ by $u_-(b)$ in the linear term introduces an
error of order $\delta^3/\sqrt b$ in $X$.
At the homogeneous equilibrium, $D a_-[e_j]=0$ for $1\le j<N$,
and $DU$ in \eqref{DU} has multiplier $-f_v/(f_u-\mu_j)$. Hence the
linearized fluctuation equation is diagonal, with the integrand
of \eqref{mult} as its growth rate. Its evolution is uniformly
bounded. The integrated error is
\[
 C\int_{C_0\delta^2}^{b_0}
               (\delta^2+\delta^3/\sqrt b)\dd b=O(\delta^2).
\]
We advance the fluctuation to $T$ and the linear prediction to
$b_0$. Both remaining intervals have length $O(\delta^2)$.
Each change is $O_X(\delta^3)$ since the two velocities are
$O_X(\delta)$ by smoothing.
This proves the estimate for $Qv_*$ in \eqref{amplitude}.

\step{2}{The mean and the fast fluctuation at exit}
At contact $\phi=1+O_X(\delta)$, $V_*=-1+O_X(\delta)$, with
means $1,-1$, and the means of $u_*,v_*$ are $O(\delta^2)$.
In \eqref{intrinsic} all linear terms in the fluctuations
therefore have zero mean. Thus $|\kappa-1|+|\nu-1|=O(\delta^2)$
and $D=\zeta+O(\delta^2)$. Also $c=c_0+O(\delta)$,
$\psi=O_X(\delta)$ and $B_v(\rho,0)[1]=0$ since $B(a,b)=0$
on constants. Since $H(v_*)=0$, Step~1 and \eqref{curv} give
\begin{equation*}\tag{6.13a}\label{foldshift}
 T_N-b_0=-b_f(Qv_*)=-\delta^2 B_2(z,N)+O(\delta^3).
\end{equation*}
Substituting \eqref{foldshift} in the time component of
\eqref{expansion} and using $\av{v_e}=b_0-\theta_e$ from
\eqref{clock} gives the asserted slow mean. In the fast field
the constant part of the leading slow displacement contributes
zero because $B_v(\rho,0)[1]=0$. This gives the bound for $Qu_e$.
\end{proof}

As $\delta,\ep\downarrow0$, suppose $B_2(z,N)\to B_2^*$.
By \eqref{amplitude},
\[
 \begin{aligned}
 \delta/\eta\to r\in[0,\infty)
     &\quad\Longrightarrow\quad \av{v_e}/\eta^2\to r^2 B_2^*-\zeta,\\
 \delta/\eta\to\infty,\quad B_2^*\ne0
     &\quad\Longrightarrow\quad \av{v_e}/\delta^2\to B_2^*.
 \end{aligned}
\]
When $\delta=o(\eta)$, the limit $\av{v_e}/\eta^2\to-\zeta$
requires only the uniform bound $B_2(z,N)=O(1)$ from
\eqref{curv}--\eqref{mult}. Indeed,
$(\delta/\eta)^2 B_2=o(1)$ and $\ep\ell/\eta^2=\eta\ell\to0$
in \eqref{amplitude}.

For example, $f=u^2-v+\alpha uv$ gives
$k_j=\mu_j^{-2}(1-\alpha\mu_j)$, so different frequencies can
move the fold in opposite directions. When the quadratic terms
cancel, we can use $T_N=b_0-b_f(Qv_*)$ from \eqref{foldshift}
in \eqref{expansion}.
\section{Propagation of the Galerkin error to the section}\label{spectral}

For fixed $\ep>0$ the remainder estimate in \eqref{expansion}
is independent of $N$. To resolve smaller errors, we compare
the two trajectories directly at positive $\ep$. The key is to
estimate, at a fixed positive slow time, the effect of interactions
between modes near the entrance. We then propagate the estimate
through the fold. By comparing the two solutions at their own
hits we avoid a loss of order $1/\ep$ in the exit error.

\subsection{Two diffusion times at the entrance}\label{twotimes}
The two initial tails decay on different time scales. In this
section let $P=P_N$, $\Pi=\id-P$ and $M=\mu_N$ with $N$ large.
We write $\delta u=u_N-u_\infty$ and use $\delta$ in the same
way for the other fields. On $[0,\theta_b]$ each omitted PDE
component is the sum of the freely diffusing initial tail and
the heat integral of the tail of a bounded $X^h$ source. For
$j=0,1$ and $s_j=q_N^{(j-h)/2}$ we obtain
\begin{equation}\label{early}
 \begin{aligned}
 \nm{\delta u(t)}_j&\le C s_j(e^{-Mt}+M^{-1})
       +C\int_0^t e^{-\gamma(t-l)}\nm{\delta v(l)}_j\dd l,\\
 \nm{\delta v(t)}_j&\le C s_j(e^{-M\ep t}+M^{-1})
       +C\ep\int_0^t(\nm{\delta u(l)}_j+\nm{\delta v(l)}_j)\dd l .
 \end{aligned}
\end{equation}
By \eqref{homclose} the segment average of $f_u$ is close to
$m(b)$ in $X^h$. We can therefore apply \eqref{fastdecay}
to the retained fast difference.
In particular the omitted initial fast tail contributes at most
\[
 C s_j\int_0^t e^{-\gamma(t-l)}e^{-M l}\dd l\le C s_j/M .
\]
The second line of \eqref{early} follows by subtracting the slow
mild equations. Gronwall bounds both differences by $C s_j$.
For every compact $\mathcal K\subset\cA_h$ in $X^h\times X^h$,
\begin{equation}\label{earlycompact}
 \sup_{\mathcal K}\sup_{0\le\ep t\le\theta_b}
   \big(\nm{\delta u(t)}_j+\nm{\delta v(t)}_j\big)=o(s_j),
 \qquad j=0,1 .
\end{equation}
Indeed the initial tails are uniformly $o(s_j)$ there and
the integrated tails already have the factor $1/M$.

To gain further powers of $M$ at positive slow times we estimate
the retained differences by duality. For this argument we need
the local identities at $\ep=0$ along the segments joining the
two pairs of field values. By \eqref{homclose} and
$0\le b_0-b\le B_0$, these segments stay in the entrance
neighborhood of Definition~\ref{def:d} for $0\le\theta\le B_0$
if $B_0\in(0,\theta_b]$ and the radii are sufficiently small.
We may decrease $B_0$ further, allowing constants to depend on it.

\begin{lemma}\label{lem:restart}
For each fixed integer $j\ge1$, uniformly on closed subintervals
of $(0,\theta_b]$, the differences $\delta u,\delta v$ at equal
times satisfy
\begin{equation}\label{restart}
 \nm{\delta u}_j+\nm{\delta v}_j\le
 \begin{cases}
 C_j R_{N,\ep},&d<\infty,\\
 C_{j,k}(q_N^{-k}+\ep q_N^{-h-1}),&d=\infty,\quad k>0 .
 \end{cases}
\end{equation}
For finite $d$ the first estimate is $o(R_{N,\ep})$ on compact
subsets of $\cA_h$, uniformly in $\ep$. For inputs bounded in
all spatial norms it is $O_{j,k}(q_N^{-k})$ for every fixed
$k>0$, for any $d$, with smallness required only in \eqref{ball}.
\end{lemma}

\begin{proof}
We first estimate the two high-frequency tails, then integrate
their pairings with solutions of the adjoint equation. We finish
with the improvements for compact and smooth sets.

\step{1}{Tails of the fields and the multipliers}
Put $\cT_N(z)=\nm{\Pi z}_h$. For every fixed integer $l\ge2$,
\begin{equation}\label{tails}
 \begin{aligned}
 \cT_N(v)&\le C_l(1+M\theta)^{-l},\\
 \cT_N(u)&\le C_l\big(e^{-Mt/2}+M^{-1}(1+M\theta)^{-l}\big).
 \end{aligned}
\end{equation}
We may replace the cutoff $N$ in a tail by any fixed fraction
of $N$, rounded down, using the corresponding eigenvalue.
Applying \eqref{smoothing} at $j=0,2l$ gives the estimate for
$v$ and the same bound for both reaction terms. For $u$ we
integrate the fast equation on the tail from $t/2$. The initial
term then has the factor $e^{-Mt/2}$, while the integral of
the fast heat kernel is at most $M^{-1}$. These estimates hold
for either solution and for their convex combinations.

If $D_1$ is a smooth function of $u$ alone, then
\begin{equation}\label{fasttail}
 \cT_N(D_1(u))\le C\big((1+Mt)^{-2}+M^{-1}\big).
\end{equation}
Indeed $\nm{D_1(u)-D_1(P_Nu)}_h\le C\cT_N(u)$.
We split the retained nonconstant modes into blocks
$2^i\le j<2^{i+1}$ and write $M_i=\mu_{2^i}$. By \eqref{tails},
\[
 \nm{P_Nu}_{h+4}
 \le C\left(1+\sum_{2^i<N}(M_i^2 e^{-M_it/2}+M_i)\right)
 \le C'(1+t^{-2}+M).
\]
The last estimate follows by geometric summation below
$M_i t=1$ and exponential decay above it. For $Mt\ge1$ we
apply \eqref{compose} at index $h+4$ and multiply by $q_N^{-2}$.
For $Mt<1$ boundedness in $X^h$ suffices. This proves \eqref{fasttail}.

\step{2}{The adjoint equations}
Let $a_1,b_1,c_1,e$ denote the multipliers obtained by averaging
$f_u,f_v,g_u,g_v$, respectively, along the segment between the
two solutions at the current parameter. To test the retained
differences at $\theta'\in[B_0/2,B_0]$, we solve the adjoint
equations on the retained space,
\begin{equation}\label{dual}
 \begin{aligned}
 -\ep p_\theta&=\Delta p+P(a_1 p+c_1 z),\\
 -z_\theta&=\Delta z+P Q(b_1 p+e z),\qquad
 (p,z)(\theta')=(p_1/\ep,z_1),
 \end{aligned}
\end{equation}
where $\nm{p_1}_h+\nm{z_1}_h\le1$ and $Qz_1=z_1$.
By \eqref{fastdecay} at $j=h$ with potential $a_1$ run in
reverse fast time,
\[
 \nm p_h\le C\ep^{-1}e^{-\gamma(\theta'-\theta)/\ep}
   +C\int_\theta^{\theta'}\ep^{-1}e^{-\gamma(s-\theta)/\ep}\nm{z(s)}_h\dd s.
\]
In the slow integral the exponential divided by $\ep$ has
bounded mass. Thus Gronwall gives
\begin{equation}\label{dualbound}
 \nm z_h\le C,\qquad
 \nm p_h\le C(1+\ep^{-1}e^{-\gamma(\theta'-\theta)/\ep}).
\end{equation}
Both fields are bounded in $X^h$ on $[0,B_0/3]$ by
\eqref{dualbound}. Integrating \eqref{dual} back from $B_0/3$
on modes $j\ge\lfloor N/2\rfloor$ gives
\begin{equation}\label{adjtail}
 \cT_{\lfloor N/2\rfloor}(p)+\cT_{\lfloor N/2\rfloor}(z)
       \le C/M,\qquad 0\le\theta\le B_0/4 .
\end{equation}
Indeed $\mu_{\lfloor N/2\rfloor}\asymp M$, and the integrals of
both heat kernels against the bounded sources cost $O(M^{-1})$
in their respective time variables.

We differentiate $\av{\ep p P\delta u+z P\delta v}$ in
$\theta$. By \eqref{dual} the terms involving retained
differences cancel. The initial pairing vanishes, and
$\Pi\delta u=-\Pi u_\infty$, $\Pi\delta v=-\Pi v_\infty$.
Thus the terminal pairing with $(p_1,z_1)$ is the negative
integral of
\begin{equation}\label{dualpair}
 \av{(a_1p+c_1z)\Pi u_\infty}
       +\av{(b_1p+e z)\Pi v_\infty}.
\end{equation}
On $[B_0/4,\theta']$ the integral is $O_k(q_N^{-k})$ for every
$k$ by \eqref{smoothing} and the time integral of
\eqref{dualbound}. On $[0,B_0/4]$ we estimate both pairings by
\[
 |\av{D_1\Pi w_1}|\le q_N^{-h}\cT_N(D_1)\cT_N(w_1).
\]
For $u,v$ in a bounded subset of $X^h$,
\begin{equation*}\tag{7.9a}\label{halftail}
 \cT_N(uv)\le C\big(\cT_{\lfloor N/2\rfloor}(u)
                  +\cT_{\lfloor N/2\rfloor}(v)\big).
\end{equation*}
Indeed, $P_{\lfloor N/2\rfloor}u\,P_{\lfloor N/2\rfloor}v$
has frequencies below $N$ by the cosine product rule.
Every remaining term contains a tail, so \eqref{product}
gives \eqref{halftail}.

\step{3}{The powers from local vanishing}
We distinguish the four possibilities in Definition~\ref{def:d}.

\par\noindent\textbf{Case $d=0$.}
Both multipliers in \eqref{dualpair} are bounded in $X^h$ on
$[0,B_0/4]$. By \eqref{tails}, the integral of \eqref{dualpair}
over this interval is $O(q_N^{-h}/M)$.

\par\noindent\textbf{Cases $d=1,2$.}
Here $g_u$ is not locally zero. Indeed, if it vanished locally,
then so would $g_{uv}$ and $g_{uu}$, excluding both indices.
Since $d>0$, both $f_{vv}$ and $g_{vv}$ therefore vanish locally.
At zero parameter the multipliers $b_1,e$ depend only on the
fast fields. Restoring $\ep$ at fixed fields changes each of
the four multipliers by $O_{X^h}(\ep)$.
Applying \eqref{halftail} with \eqref{fasttail} at half the
cutoff and \eqref{adjtail}, we obtain on $[0,B_0/4]$
\begin{equation}\label{pairtails}
 \cT_N(b_1p+ez)\le C\big((1+Mt)^{-2}+M^{-1}+\ep\big).
\end{equation}
For $d=1$ we need only boundedness of $a_1p+c_1z$.
Since $t=\theta/\ep$, the integrals of $(1+Mt)^{-2}$ and
$e^{-Mt/2}$ in slow time are $O(\ep/M)$. The other terms in
the pairings contribute $O((M^{-1}+\ep)/M)$ before multiplication
by $q_N^{-h}$. This gives $C q_N^{-h}(\ep/M+M^{-2})$.

For $d=2$, $f_{uv}=g_{uv}=0$ as well. Thus $b_1,e$ are constants
at zero parameter, and their products with $p,z$ are orthogonal
to $\Pi v_\infty$. Only the $O(\ep)$ changes contribute to that
pairing. Now $a_1,c_1$ at zero parameter depend only on $u$.
Thus \eqref{pairtails} also holds with $(b_1,e)$ replaced by
$(a_1,c_1)$. Pairing $a_1p+c_1z$ with the fast tail in
\eqref{tails} gives the bound
\[
 \begin{aligned}
 & C q_N^{-h}\int_0^{B_0/4}
   \big((1+Mt)^{-2}+M^{-1}+\ep\big)\\
 &\qquad\qquad{}\cdot\big(e^{-Mt/2}+M^{-1}(1+M\theta)^{-2}\big)\dd\theta\\
 &\qquad\le C' q_N^{-h}(\ep/M+M^{-3}).
 \end{aligned}
\]

\par\noindent\textbf{Case $d=\infty$.}
Write $g(u,v,0)=a_0+a_{\mathrm{aff}}v$ near the entrance.
Then $c_1=O_{X^h}(\ep)$ and $e=a_{\mathrm{aff}}+O_{X^h}(\ep)$.
By the first equation of \eqref{dual} and \eqref{dualbound},
$\nm p_h\le C\ep$ on $[0,B_0/4]$, since the terminal exponential
is smaller than any power of $\ep$ there. Since $P_N z=z$,
the term $a_{\mathrm{aff}}z$ is orthogonal to $\Pi v_\infty$.
Both multipliers in \eqref{dualpair} are therefore
$O_{X^h}(\ep)$ after dropping this term. Integration with
\eqref{tails} gives the bound $C\ep q_N^{-h}/M$.

\par\noindent\textbf{Passage to positive spatial indices.}
In all four cases duality gives the required bounds for the
retained differences in $X^{-h}$ on $[B_0/2,B_0]$. The omitted
parts already have tails of arbitrarily high order there.
The means are controlled in $X^{-h}$. For both nonconstant
components we apply \eqref{heat} on successively shorter
intervals, gaining one index at a time. At each index smooth
multiplication and the estimates on the omitted tails give the
same bound for the reaction differences. The mean-zero heat
estimate bounds the fast integral uniformly in its length.

We choose all intermediate starting times between $B_0/2$ and
$3B_0/4$, so the higher norm bounds hold on $[3B_0/4,B_0]$.
We then propagate the $X$ bound on $[3B_0/4,\theta_b]$ by
the stable comparison in \eqref{early}, with omitted source
tails of arbitrarily high order. Repeating the smoothing argument
gives the $X^j$ bound on $[B_0,\theta_b]$. Since we may choose
$B_0$ arbitrarily small, this proves \eqref{restart}.

\step{4}{Compact and smooth sets}
On compact sets of inputs, the full solution ranges on the
interval $[0,\theta_b]$ have compact closure in $X^h$ uniformly in
$\ep$. Indeed their tails are bounded by the initial tails
plus $C/M$ from the two heat integrals. A finite-dimensional
projection followed by a finite covering proves the assertion.
The reaction ranges are then relatively compact too. Taking
the geometric mean of the uniform $o(1)$ tail estimate and
\eqref{tails} with exponent $2l$ gives
$o(1)(1+M\theta)^{-l}$ for the slow field and both sources.
For the fast field we integrate again from $t/2$, using the
$o(1)$ tail there. Each term of \eqref{dualpair} contains one
of these improved tails, so the improvement persists through
the smoothing argument.
For a set of smooth data bounded at every index, \eqref{heat}
and induction give uniform bounds on the solutions at each
index from the initial time onwards. The omitted
terms in \eqref{dualpair} then have bounds of arbitrary algebraic
order, without requiring the high norms to be small.
\end{proof}

\subsection{The displacement of the reduced fold}
We first transfer the estimate of Lemma~\ref{lem:restart} to
the reduced flow by letting $\ep\downarrow0$ at each fixed rank
in \eqref{restart}. By \eqref{strip} and interpolation with
\eqref{smoothing}, the slow fields converge to the reduced
fields at every fixed index on closed subintervals of
$(0,\theta_b]$. Thus
\begin{equation}\label{redrestart}
 \nm{\bar v_N-\bar v_\infty}_j\le C_j r_{N,d}
\end{equation}
there for finite $d$, with an $o(r_{N,d})$ bound on compact
sets. The constants remain independent of rank. For $d=\infty$
or bounded smooth inputs this estimate holds with $q_N^{-k}$
for any fixed $k>0$.

We show that the same estimates hold for the contact data and the
first three coefficients of the exit. In the following argument
let $r_N=r_{N,d}$ or $q_N^{-k}$ as appropriate.
On bounded smooth sets at equal fast mean, for $j\ge1$ and
arbitrary $p>0$,
\begin{equation}\label{smoothZ}
 \begin{aligned}
 &\nm{Z_N(a,v_N)-Z_\infty(a,v)}_j
       +|R_N(a,v_N)-R_\infty(a,v)|\\
 &\qquad\le C_{j,p}\big(\nm{v_N-v}_j+q_N^{-p}\big).
 \end{aligned}
\end{equation}
We first subtract the projected stationary equations
\eqref{stationary} in $X$. By smoothness the omitted terms are
$O(q_N^{-p})$, and we absorb the contribution involving $f_u$.
The elliptic equation and the product rule then give the higher
norms by induction. Differentiation in $a,b$ leaves the linear
equation on the mean-zero subspace unchanged, so the same
estimate holds for these derivatives. At the fold the Jacobian
of $(R,R_a)$ with respect to $(b,a)$ is uniformly invertible.
The comparison thus extends to the height and minimizer. For
derivatives in smooth directions we use the differentiated
stationary equations.

Let $T_m=\min(T_N,T_\infty)$. Up to $T_m$ both lower roots exist.
For $\theta_b\le\theta<T_m$ their difference is bounded by
\begin{equation}\label{sqrtcomp}
 \frac{C_j}{\sqrt{T_m-\theta}}
        \big(\nm{\bar v_N-\bar v_\infty}_j+q_N^{-p}\big).
\end{equation}
We first compare the lower roots at equal values of $\sqrt H$
in \eqref{root}. For this comparison we use the exact factorization
\eqref{minimumfactor} in the proof of Lemma~\ref{lem:elliptic}
and \eqref{smoothZ}. The additional error from changing
$\sqrt H$ is bounded by
\[
 C\,\frac{|H_N(\bar v_N)-H_\infty(\bar v_\infty)|}
              {\sqrt{H_N(\bar v_N)}+\sqrt{H_\infty(\bar v_\infty)}} .
\]
By \eqref{heightdrift} the denominator is at least
$c\sqrt{T_m-\theta}$. We thus obtain \eqref{sqrtcomp} without
continuing either root past its own fold. Since
$(T_m-\theta)^{-1/2}$ is integrable, we can apply Gronwall's
inequality to the slow equation starting with \eqref{redrestart}.
This gives
\begin{equation}\label{comred}
 \sup_{\theta_b\le\theta\le T_m}
       \nm{\bar v_N-\bar v_\infty}_j\le C_j r_N.
\end{equation}
At the first contact the remaining height is $O(r_N)$. Bounded
velocities and transversality then give
\begin{equation}\label{contactcomp}
 |T_N-T_\infty|+\nm{v_{*,N}-v_{*,\infty}}_j
                  +|a_{*,N}-a_{*,\infty}|\le C_j r_N .
\end{equation}
To compare the velocities $V_*$ in $X^j$ we use
\eqref{contactcomp} at index $j+2$ for the diffusion term.
For the frozen quantities we first project a given smooth input.
The projection error is of arbitrarily high order by
Lemma~\ref{lem:smoothgraph}. For changes of the arguments
we use Lemma~\ref{lem:graph} in $X$ and the Lipschitz bounds
in Step~2 of the proof of Lemma~\ref{lem:smoothgraph} at higher
indices. In particular the differences of $\kappa,\nu,\beta$
in \eqref{coef} are $O(r_N)$. Consequently
\begin{equation}\label{coeflow}
 \sum_{i\in\{0,2,\ell\}}\nm{E_N^i-E_\infty^i}
       +|D_N-D_\infty|+\nm{u_{*,N}-u_{*,\infty}}
       +\nm{\phi_N-\phi_\infty}\le C r_N.
\end{equation}
This proves the first bounds in \eqref{coeff} and
\eqref{exception}. All the estimates from \eqref{comred}
to \eqref{coeflow} improve to $o(r_{N,d})$ on compact sets
for finite $d$ by taking $p>h+d+1$. Appendix~\ref{app:coeff}
compares $E_N^3$, whose initial integral includes the rough
entrance data.

\subsection{Transport past a moving fold}
We now return to the actual trajectories. Let $\sigma>0$ be a
common upper bound, up to constant factors, for the errors in
\eqref{restart} at $\theta_b$ and in \eqref{comred},
\eqref{contactcomp} and \eqref{coeflow} at the finitely many
indices used below. We take
\begin{equation}\label{sig}
 \sigma=R_{N,\ep}\quad(d<\infty),\qquad
 \sigma=q_N^{-k}+\ep q_N^{-h-1}\quad(d=\infty).
\end{equation}
On compact sets with finite $d$, we add $q_N^{-h-d-2}$ to the
sum of the improved bounds for \eqref{restart}, \eqref{comred},
\eqref{contactcomp} and \eqref{coeflow}. For smooth data bounded
at every index we may choose any fixed $k>0$. This gives
\begin{equation}\label{sigsmall}
 \begin{aligned}
 q_N^{-h-d-2}\le\sigma=o(R_{N,\ep})&\quad
        \text{on compact sets, }d<\infty,\\
 \sigma=q_N^{-k}&\quad\text{on bounded smooth sets.}
 \end{aligned}
\end{equation}
In both \eqref{sig} and \eqref{sigsmall}, $\sigma$ has a
polynomial lower bound in $q_N$. Thus smooth source tails at
positive slow distance from entry are bounded by $C\sigma^2$.

\begin{proposition}\label{prop:propagation}
For $\sigma$ as in \eqref{sig} or \eqref{sigsmall},
\begin{equation}\label{positive}
 \nm{E_N^\ep-E_\infty^\ep}\le C\sigma .
\end{equation}
From $\theta_b$ up to the earlier hit the simultaneous field
error in $X\times X$ is at most $C\min(1,\sigma/\ep)$.
\end{proposition}

\begin{proof}
We distinguish errors larger than a small multiple of the Airy
scale from errors on or below that threshold. If
$\sigma>c_0\eta^2$, with $c_0>0$ fixed below, \eqref{expansion}
and \eqref{coeflow} give \eqref{positive} because
$\ep\le C\sigma^{3/2}$ and $E_N^3$ is bounded. Boundedness of
the fields gives the simultaneous estimate in this case.

Suppose henceforth that $\sigma\le c_0\eta^2$. In the following
four steps we compare the solutions at equal times up to a common
positive level of the inner mean and then at equal means up to
$\rho$.

\step{1}{A common graph}
We measure both fluctuations relative to the same graph.
For $i\in\{N,\infty\}$ put
\[
 y_i(t)=u_i(t)-\U_\infty(a_i(t),v_i(t)).
\]
In this comparison the subscript $i$ distinguishes the two
solutions.
In the full equations the finite solution has extra sources
$-\Pi f(u_N,v_N,\ep)$ and $-\Pi g(u_N,v_N,\ep)$ in the respective
fast and slow time units. Their norms at any fixed index are
$O(\sigma^2)$, and $\sigma^2=O(\eta^4)=o(\ep)$.
Thus \eqref{ystrong} holds for both $y_i$ in the common
coordinates. Indeed, at $(a_N,v_N)$ the difference
$B_N-B_\infty$ and its derivatives along the smooth directions
in \eqref{yexact} are $O(\sigma^2)$ at each required spatial
index by Lemma~\ref{lem:smoothgraph}. The extra sources also
contribute $O(\sigma^2)$ there, by the bounds on $B_a,B_v$
in Step~2 of its proof. The equations then give the estimates
for $(y_i)_t$.

At equal times put $A_0=|\delta a|$,
$W_0=\nm{\delta y}_2$, $V_0=\nm{\delta v}_3$. A superscript
$*$ denotes the running supremum from the start of the
comparison interval. Starting at $\theta_b$,
\begin{equation}\label{vw}
 \begin{aligned}
 W_0^*&\le C\big(\sigma+\ep(A_0^*+V_0^*)\big),\\
 V_0(\theta)&\le C\sigma+C\int_{\theta_b}^\theta(A_0+V_0)(s)\dd s\\
 &\quad+C\int_{\theta_b}^\theta
    (1+(\theta-s)^{-1/2})\big(W_0+\ep(A_0+V_0)\big)(s)\dd s.
 \end{aligned}
\end{equation}
For the first estimate in \eqref{vw} we subtract the two
equations \eqref{yexact}, keeping $\lin_{\st}$ along one solution
as the linear part. The other terms differ in $X$ by at most
$C(\sigma^2+\ep(A_0+V_0+W_0))$, since each change in a graph
coefficient multiplies $y_i=O_X(\ep)$ or an explicit $\ep$.
The stable propagator maps $X$ to $X^2$ with norm at most
$C(1+t^{-1/2})e^{-\gamma t/2}$ over a lag $t$ by smoothing
over the last fast unit, and is bounded on $X^2$ over short
intervals. The first bound in \eqref{vw} now follows from
\eqref{restart} after absorption of $C\ep W_0^*$.
For the second inequality we use $S$ on the full graph of
\eqref{inv}. By \eqref{velocities}, the $X^3$ Lipschitz estimate
in Step~2 of the proof of Lemma~\ref{lem:smoothgraph} and
smooth composition in \eqref{compose},
\[
 \nm{S(a_N,v_N)-S(a_\infty,v_\infty)}_3\le C(A_0+V_0).
\]
The change in $G^\ep(\U+y,v)-S(a,v)$ is
$O(W_0+\ep(A_0+V_0))$ in $X^2$ by \eqref{ystrong}.
One heat smoothing step proves \eqref{vw}.

\step{2}{Equal times before the inner region}
We take $T=T_\infty$, $a_*=a_{*,\infty}$ and $r=T-\theta$.
For $r\ge M_2\eta^2$ with $M_2$ large and fixed we have
\begin{equation}\label{amean}
 D_t^+ A_0\le-c\sqrt r\, A_0+C(V_0+W_0+\sigma^2).
\end{equation}
Here $D_t^+$ denotes the upper right Dini derivative.
To check the negative coefficient, use \eqref{lag},
\eqref{redexp} and \eqref{contactcomp}. When $r$ is small,
$T_N-\theta=r+O(\sigma)$ and both means are
\[
 a_*-\sqrt{\nu_\infty/\kappa_\infty}\sqrt r+
 O\left(r+\frac{\sigma+\ep L_r}{\sqrt r}+\frac{\ep}{r}\right).
\]
The slow fields are within $O_X(r)$ of $v_{*,\infty}$.
Since $\sigma\le c_0\eta^2$, taking $M_2$ large gives the
negative bound on $A_{\infty,a}$ throughout the segment of
graph coordinates between the solutions. The derivative of the
actual mean equation differs by $O(\ep)$ from this one at fixed
$y_i$. For $r$ bounded away from zero we use \eqref{comred},
\eqref{track} and strict negativity at the root. This proves
\eqref{amean}.

Since $r$ is decreasing, integration in fast time and
\eqref{vw} give, after absorbing a term $C\ep A_0^*/\sqrt r$,
\[
 A_0^*\le C(\sigma+V_0^*)/\sqrt r,\qquad
 W_0^*\le C\sigma+C\ep V_0^*/\sqrt r.
\]
In the integral with the heat kernel in \eqref{vw} we use
the suprema at the right endpoint and absorb the resulting
term $C\ep V_0^*/\sqrt r$. In the other integral we use the
bound on $A_0^*$ at the integration time. Gronwall's inequality
with the integrable weight $r^{-1/2}$ now gives
\begin{equation}\label{common}
 V_0^*+W_0^*\le C\sigma,\qquad A_0\le C\sigma/\sqrt r.
\end{equation}

\step{3}{Crossing a common level}
Let $R_c=2R_0$ with $R_0$ from Lemma~\ref{lem:inverse}, and take
$a_c=a_*+\eta R_c$. Since the two fold means differ by
$O(\sigma)=o(\eta)$, this level is on the increasing part for
each solution.
From $T-M_2\eta^2$ to the later crossing of $a_c$ both solutions
remain on compact inner intervals. Indeed, by \eqref{contactcomp}
the differences of the centres in scaled time and scaled mean
are $O(\sigma/\eta^2)$ and $O(\sigma/\eta)$, respectively.
The parameters $\kappa,\nu,\beta$ of $W$ in \eqref{coef}
and \eqref{inner} differ by $O(\sigma)$ by the comparison
leading to \eqref{coeflow}. The limiting crossings lie a distance
of order $1/R_c$ before the poles by \eqref{pole}.
With $R_c$ fixed, choose $c_0$ small enough for
both intervals to contain both crossings. In the inner variables
of each rank, \eqref{inner} and \eqref{effective} give
\[
 a_t=\eta^2\big(\kappa W(\tau)^2+\nu\tau+O(\eta\ell)\big).
\]
Thus both speeds exceed $c\eta^2$ between crossings, since
$W'$ is positive near $W=R_c$.

On the whole interval from $T-M_2\eta^2$ to the later crossing,
the derivative of the mean velocity in $a$ at fixed $(y,v)$
is $O(\eta)$ by $A_{a,*}=0$ and \eqref{inner}. The fast length
is $O(\eta^{-1})$. Starting with \eqref{common} at $r=M_2\eta^2$
gives
\[
 A_0^*\le C(\sigma+V_0^*+W_0^*)/\eta .
\]
In \eqref{vw} started at this same point, the slow interval has
length $O(\eta^2)$, so the coefficient of $V_0^*+W_0^*$ after
this substitution is $O(\eta+\ep/\eta)$. Absorption gives
$V_0^*+W_0^*\le C\sigma$ and $A_0^*\le C\sigma/\eta$.
Let $t_1\le t_2$ be the fast crossing times, numbering the two
solutions accordingly. At $t_1$ the second mean is within
$C\sigma/\eta$ of $a_c$. Its speed is at least $c\eta^2$
until $t_2$, so $t_2-t_1\le C\sigma/\eta^3=C\sigma/\ep$.
Comparing at $t_1$ and advancing the second solution to $t_2$
gives
\[
 \begin{aligned}
 &\nm{y_2(t_2)-y_1(t_1)}_2+\nm{v_2(t_2)-v_1(t_1)}_3\\
 &\quad\le W_0(t_1)+V_0(t_1)+C\ep(t_2-t_1)\le C'\sigma .
 \end{aligned}
\]
Here $\nm{(y_2)_t}_2+\nm{(v_2)_t}_3\le C\ep$ by
\eqref{ystrong} in the common coordinates and boundedness of
$(v_2)_\theta$ in $X^3$.

\step{4}{Equal fast means}
After the crossing of $a_c$, let $\tilde t(t)$ be the fast time
at which $a_N(\tilde t)=a_\infty(t)$. We now set
$W_0=\nm{y_N(\tilde t)-y_\infty(t)}_2$ and
$V_0=\nm{v_N(\tilde t)-v_\infty(t)}_3$, taking suprema over these
pairs of times. For $z=a_\infty(t)-a_*$ both speeds are comparable
to $z^2$ by \eqref{increasing} and \eqref{contactcomp}. At equal
mean the speeds differ by $O(V_0+W_0+\sigma^2)$. Since
$\tilde t'=a_{\infty,t}(t)/a_{N,t}(\tilde t)$, we obtain, with
$t_c$ the PDE crossing time,
\begin{equation}\label{reparam}
 \begin{aligned}
 |\tilde t'-1|&\le C(V_0+W_0+\sigma^2)/z^2,\\
 \int_{t_c}^{t_{e,\infty}}\frac{\ep}{z(t)^2}\dd t
       &\le C\ep\int_{\eta R_c}^{p_\rho}z^{-4}\dd z\le C'.
 \end{aligned}
\end{equation}
The comparison equations in $t$ now contain the additional
source $(\tilde t'-1)$ times each finite-rank velocity.
These velocities are $O(\ep)$ in $X^2$ for $y$ and in $X^3$
for $v$. Since $\ep/z^2\le C\eta$, the stable estimate gives
$W_0^*\le C\sigma+C\eta V_0^*$ after absorption. In the
estimate for $V_0$ the original integrals in \eqref{vw}
contribute at most $C\eta(V_0^*+W_0^*)$ because $A_0=0$ and the slow
interval has length $O(\eta^2)$. The added velocity source is
already in $X^3$, hence
\[
 V_0^*(t)\le C\sigma+C\int_{t_c}^t
           \frac{\ep}{z(l)^2} V_0^*(l)\dd l .
\]
By \eqref{reparam} and Gronwall both suprema are $O(\sigma)$.
Integrating the first inequality of \eqref{reparam} gives
$\ep|\tilde t-t|\le C\sigma$. At the section the fast field is
recovered from $\U_\infty(\rho,v)+y$, proving \eqref{positive}.

It remains to compare the fields at equal physical times up to
the earlier hit. We use \eqref{common} and the estimate in Step~3
until the later crossing of $a_c$. Thereafter we compare the
finite solution at $\tilde t(t)$ and $t$. Since $(u_N)_t$
and $(v_N)_t$ are bounded in $X$ at positive slow distance
from entry, this last change is $O(\sigma/\ep)$. Combining
with the uniform field bounds proves the simultaneous estimate.
\end{proof}

Equation \eqref{sync} compares the PDE and its truncation
at equal times. In \eqref{reparam} we compare them at equal
fast means. Figure~\ref{fig:clocks} illustrates the distinction
with two finite ranks. For \eqref{coupled} we take $L=\pi$,
$b_0=0.04$, $\rho=0.12$ and $\eta=0.02$ and project the same
entrance $(U_{12}(w),w)$ to each rank.
At $\theta_{e,12}$ the rank-one mean is still about $-0.00057$.
At $a=\rho$ we find $\theta_{e,1}-\theta_{e,12}\simeq0.00046678$,
close to the shift $T_1-T_{12}\simeq0.00046665$ in reduced
contact time.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    axis/.style={black!75,thin},guide/.style={black!60,densely dotted}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,112,103}
 \coordinate (A) at (9.52000,5.37686);
 \coordinate (B) at (9.52000,3.78982);
 \coordinate (P) at (1.32106,3.78982);
 \coordinate (U) at (4.08000,5.02365);
 \coordinate (V) at (4.08000,3.45251);
 \draw[axis] (0,5.81) -- (0,0) -- (9.84,0);
 \foreach \x/\s in {0/{-0.02},1.36/0,4.08/{0.04},6.80/{0.08},9.52/{0.12}}{
   \draw[axis] (\x,0) -- ++(0,-.07) node[below] {$\s$};
 }
 \node at (4.76,-.83) {Fast mean $a$};
 \node[rotate=90] at (-1.60,2.93) {$10^3(\theta-T_{12})$};
 \draw[guide] (0,.85) node[left,black] {$0$} -- (9.52,.85);
 \draw[guide] (0,2.43660) node[left,black] {$0.467$} -- (9.52,2.43660);
 \node[above] at (7.68,.86) {$\theta=T_{12}$};
 \node[above] at (7.68,2.43660) {$\theta=T_1$};
 \draw[guide] (0,0 |- A) node[left,black] {$1.331$} -- (A);
 \draw[guide] (0,0 |- B) node[left,black] {$0.865$} -- (P);
 \draw[axis] (9.52,0) -- (9.52,5.69) node[above,black] {$a=\rho$};
 \draw[river,dashed,line width=1.12pt] plot coordinates {
   (0.00000,1.70086) (0.03188,1.77223) (0.06375,1.84245) (0.09562,1.91151)
   (0.12750,1.97944) (0.15937,2.04623) (0.19125,2.11189) (0.22312,2.17643)
   (0.25500,2.23987) (0.28687,2.30220) (0.31875,2.36343) (0.35063,2.42358)
   (0.38250,2.48265) (0.41437,2.54066) (0.44625,2.59760) (0.47812,2.65350)
   (0.51000,2.70836) (0.54187,2.76219) (0.57375,2.81501) (0.60563,2.86681)
   (0.63750,2.91762) (0.66937,2.96744) (0.70125,3.01629) (0.73312,3.06418)
   (0.76500,3.11111) (0.79688,3.15711) (0.82875,3.20217) (0.86063,3.24633)
   (0.89250,3.28958) (0.92437,3.33194) (0.95625,3.37342) (0.98813,3.41403)
   (1.02000,3.45380) (1.05187,3.49272) (1.08375,3.53082) (1.14750,3.60459)
   (1.21125,3.67522) (1.27500,3.74281) (1.32106,3.78982) (1.33875,3.80747)
   (1.40250,3.86931) (1.46625,3.92842) (1.53000,3.98493) (1.59375,4.03893)
   (1.65750,4.09053) (1.72125,4.13982) (1.78500,4.18692) (1.84875,4.23190)
   (1.91250,4.27488) (1.97625,4.31594) (2.04000,4.35516) (2.10375,4.39265)
   (2.16750,4.42847) (2.23125,4.46271) (2.29500,4.49544) (2.35875,4.52675)
   (2.42250,4.55669) (2.48625,4.58534) (2.55000,4.61276) (2.61375,4.63901)
   (2.67750,4.66415) (2.74125,4.68824) (2.80500,4.71132) (2.86875,4.73346)
   (2.93250,4.75469) (2.99625,4.77506) (3.06000,4.79461) (3.18750,4.83142)
   (3.31500,4.86543) (3.44250,4.89689) (3.57000,4.92606) (3.69750,4.95313)
   (3.82500,4.97831) (3.95250,5.00176) (4.08000,5.02365) (4.25000,5.05061)
   (4.42000,5.07532) (4.59000,5.09801) (4.76000,5.11891) (4.93000,5.13820)
   (5.10000,5.15605) (5.27000,5.17261) (5.44000,5.18799) (5.61000,5.20232)
   (5.78000,5.21570) (6.12000,5.23990) (6.46000,5.26121) (6.80000,5.28008)
   (7.14000,5.29690) (7.48000,5.31196) (7.82000,5.32552) (8.16000,5.33778)
   (8.50000,5.34891) (8.84000,5.35906) (9.52000,5.37686)};
 \draw[clay,line width=1.12pt] plot coordinates {
   (0.00000,0.32309) (0.03188,0.39128) (0.06375,0.45834) (0.09562,0.52426)
   (0.12750,0.58905) (0.15937,0.65272) (0.19125,0.71528) (0.22312,0.77674)
   (0.25500,0.83711) (0.28687,0.89639) (0.31875,0.95459) (0.35063,1.01173)
   (0.38250,1.06781) (0.41437,1.12284) (0.44625,1.17684) (0.47812,1.22981)
   (0.51000,1.28177) (0.54187,1.33273) (0.57375,1.38269) (0.60563,1.43167)
   (0.63750,1.47968) (0.66937,1.52673) (0.70125,1.57283) (0.73312,1.61800)
   (0.76500,1.66225) (0.79688,1.70559) (0.82875,1.74803) (0.86063,1.78959)
   (0.89250,1.83028) (0.92437,1.87011) (0.95625,1.90910) (0.98813,1.94725)
   (1.02000,1.98459) (1.08375,2.05686) (1.14750,2.12602) (1.21125,2.19218)
   (1.27500,2.25544) (1.33875,2.31592) (1.40250,2.37372) (1.46625,2.42894)
   (1.53000,2.48171) (1.59375,2.53210) (1.65750,2.58024) (1.72125,2.62621)
   (1.78500,2.67012) (1.84875,2.71206) (1.91250,2.75212) (1.97625,2.79038)
   (2.04000,2.82694) (2.10375,2.86188) (2.16750,2.89526) (2.23125,2.92718)
   (2.29500,2.95770) (2.35875,2.98689) (2.42250,3.01482) (2.48625,3.04156)
   (2.55000,3.06715) (2.61375,3.09166) (2.67750,3.11514) (2.74125,3.13764)
   (2.80500,3.15922) (2.86875,3.17992) (2.93250,3.19978) (3.06000,3.23716)
   (3.18750,3.27166) (3.31500,3.30356) (3.44250,3.33311) (3.57000,3.36053)
   (3.69750,3.38601) (3.82500,3.40973) (3.95250,3.43185) (4.08000,3.45251)
   (4.25000,3.47800) (4.42000,3.50138) (4.59000,3.52289) (4.76000,3.54271)
   (4.93000,3.56104) (5.10000,3.57802) (5.27000,3.59378) (5.44000,3.60844)
   (5.61000,3.62212) (5.78000,3.63488) (6.12000,3.65803) (6.46000,3.67844)
   (6.80000,3.69655) (7.14000,3.71270) (7.48000,3.72719) (7.82000,3.74024)
   (8.16000,3.75206) (8.50000,3.76280) (8.84000,3.77260) (9.52000,3.78982)};
 \node[river] at (2.46,5.03) {Rank $1$};
 \node[clay] at (2.60,1.71) {Rank $12$};
 \draw[pine,line width=.72pt] (P) -- (B);
 \draw[pine,line width=.72pt] (U) -- (V);
 \node[pine,above] at (6.90,3.85) {Equal times};
 \node[pine,anchor=west] at (4.20,4.58) {Equal means};
 \foreach \pt in {A,P,U}{
   \draw[river,fill=white,line width=.9pt] (\pt) circle (.077);
 }
 \foreach \pt in {B,V}{
   \fill[clay] (\pt) ++(0,.11) -- ++(.10,-.11) -- ++(-.10,-.11)
      -- ++(-.10,.11) -- cycle;
 }
 \draw[guide] (A) -- ++(.67,0);
 \draw[guide] (B) -- ++(.67,0);
 \draw[<->,line width=.62pt] (10.00,0 |- B) -- (10.00,0 |- A);
\end{tikzpicture}
 \caption{Computed passages for \eqref{coupled} at $\eta=0.02$
 with a common input projected to ranks 1 and 12. The segments
 pair points at the earlier hit and at $a=0.04$. The double
 arrow measures the difference in exit times.}
 \label{fig:clocks}
\end{figure}

Combining Proposition~\ref{prop:propagation} with \eqref{early}
gives the upper bounds in \eqref{sharp}, including $j=h=1$,
where the uniform initial error in $X$ need not tend to zero.
It also gives the actual exit estimate in \eqref{exception}.
For finite $d$ and every compact subset $\mathcal K\subset\cA_h$
in $X^h\times X^h$, \eqref{sigsmall} gives
\begin{equation}\label{compact}
 \sup_{(u_i,w)\in\mathcal K}
 \nm{E_N^\ep-E_\infty^\ep}=o(R_{N,\ep}).
\end{equation}
For bounded smooth families the error is of arbitrary algebraic
order uniformly down to $\ep=0$. This last estimate will allow
us to distinguish a prescribed pair of high frequencies from
the truncation error of its background.
\section{Differentiation at the moving exit}\label{sensitivity}

To show that the bounds in Section~\ref{spectral} are sharp,
we must follow the displacement due to two omitted modes all the
way to the exit section. The resulting change can be smaller
than every term retained in \eqref{expansion}. We therefore
differentiate the exit map directly, allowing the hitting time
to vary with the input.

\subsection{Derivative of the reduced exit}
Let $D_z$ denote differentiation in $w$ at fixed mean $b_0$.
We work on a small open ball about $b_0$ in the affine space
$b_0+QX$ with the $X$ norm. By decreasing $\delta$ in
\eqref{ball} if necessary, we include all admissible slow
inputs in this open ball, since $\nm{z_i}\le\nm{z_i}_h$.
At finite rank we project the directions.
Let $\cE(\theta,s)$ be the evolution of
\begin{equation}\label{varred}
 y_\theta=\Delta y+DS_-(\bar v(\theta))y\qquad(\theta<T).
\end{equation}
The derivative at fixed time has a limit at contact because the
singularity of $DS_-$ is integrable.

\begin{lemma}\label{lem:stop}
The maps $T,v_*,E_N^0$ are continuously differentiable on the
open neighborhood of slow inputs just specified. For $e\in PQX$,
\begin{equation}\label{stop}
 \begin{gathered}
 P_*=\cE(T,0)e,\quad c_T=-A_{v,*}[P_*]/\nu,\quad Z_*=P_*+c_T V_*,\\
 D_z E_N^0[e]=(c_T,Z_*,B_v^\rho[Z_*]),\qquad A_{v,*}[Z_*]=0 .
 \end{gathered}
\end{equation}
Their derivatives are bounded uniformly in rank. The same
formulas apply to the remaining time and fields when restarting
at any slow time $s\in[0,\theta_b]$, with
$P_*=\cE(T,s)e$ for the perturbation $e$ at the restart.
\end{lemma}

\begin{proof}
We first stop short of contact and then pass to the limit in
the derivative of the stopped solution.

\step{1}{Stopping at positive height}
At a level $H=\delta_1>0$ near the fold, the integral equation
still depends smoothly on the input. If $\theta_1$ is the hitting
time of this level, implicit differentiation of
$H(\bar v(\theta_1))=\delta_1$ gives the derivative of $\theta_1$
in direction $e$ as
\[
 -\frac{DH(\bar v(\theta_1))[\cE(\theta_1,0)e]}
         {DH(\bar v(\theta_1))[\bar v_\theta(\theta_1)]}.
\]
The derivative of the field at the hit equals
$\cE(\theta_1,0)e$ plus this scalar times $\bar v_\theta(\theta_1)$.
The denominator stays separated from zero by \eqref{heightdrift}.

\step{2}{Passage to contact}
By \eqref{Ksing}, the evolution of \eqref{varred} is bounded
in $X$ through contact. It also maps $X$ boundedly into every
fixed positive spatial norm at positive slow times. Indeed,
for $0<\theta\le T$ we first apply repeated smoothing up to
$\theta/2$, then use the integrable bound in that norm up to
$\theta$. In particular the remaining source integral in $X$ is
$O(\sqrt{T-\theta_1})$ for $\nm e\le1$, and so is the heat
increment on the bounded $X^2$ values. Thus as $\delta_1\downarrow0$
the fixed-time derivatives converge in operator norm, uniformly
in the inputs. The fields and velocities converge uniformly by
\eqref{redexp}. The stopped maps and their derivatives therefore
converge uniformly as well. Integrating along line segments
proves continuous differentiability of the limits.

Since $A_{v,*}=A_{b,*}DH(v_*)$ and $A_{v,*}[V_*]=\nu$, the
limit of the derivatives of $\theta_1$ in direction $e$ is $c_T$.
In particular
$A_{v,*}[P_*+c_T V_*]=0$. Differentiating \eqref{E0} now
gives the field components in \eqref{stop}. A restart at $s$
replaces $\cE(T,0)$ by $\cE(T,s)$ and changes only the length
of the interval before $\theta_b$.
\end{proof}

For the PDE we write $\mathfrak T(w)=T_\infty(w)$ and
$\mathfrak z(w)=Qv_{*,\infty}(w)$. Since
$\mathfrak T(w)=b_0-b_f(\mathfrak z(w))$, we have
\begin{equation}\label{DT}
 D\mathfrak T(w)e=-D b_f(\mathfrak z(w))[D\mathfrak z(w)e] .
\end{equation}
At the constant entrance $D\mathfrak T(b_0)=0$ by \eqref{curv}.
The fixed-time variation in \eqref{stop} is the diagonal
evolution computed in the proof of
Proposition~\ref{prop:amplitude}. Consequently
\begin{equation}\label{Dmult}
 D\mathfrak z(b_0)e_j=l_j e_j,\qquad j\ge1 ,
\end{equation}
where $l_j$ is given by \eqref{mult}.

\subsection{How an initial fast perturbation reaches the slow field}
The dependence of the order-$\ep$ term on the fast entrance can
already be seen for $f=u^2-v$, $g=uv^2$. Take $N\ge2$, including
$N=\infty$, and $w=b_0$, $u_i=a_i+\delta_2 e_1$ with $a_i$ near
$u_b$. The reduced trajectory is homogeneous, $K(\bar v)=0$,
$\psi=0$ and $S_o$ is constant. Thus \eqref{p}, \eqref{cv}
and \eqref{expansion} give
\begin{equation}\label{fastmemory}
 Qv_e=\ep\Lambda_N I_0+O_X(\ep^{17/16}),\qquad
 I_0=b_0^2\int_0^\infty Q u^{\fr}(t)\dd t .
\end{equation}
For $\delta_2=0$ the frozen solution $a^{\fr}$ satisfies
$\dot a^{\fr}=(a^{\fr})^2-b_0$, $a^{\fr}(0)=a_i$. By exponential
decay of the frozen variation we can differentiate under the
integral to find
\[
 \left.\frac{\partial}{\partial\delta_2}\av{I_0 e_1}\right|_0
 =b_0^2\int_0^\infty
  \exp\left(-\mu_1 t+2\int_0^t a^{\fr}(s)\dd s\right)\dd t .
\]
By uniqueness for the scalar equation, two solutions with distinct
initial means remain strictly ordered. The integral is therefore
strictly increasing in $a_i$. For two distinct nearby means and
a common sufficiently small nonzero $\delta_2$, the change in
$\av{v_e e_1}$ has a nonzero term of order $\ep$, since $l_1>0$.
In both cases $\av{w e_1}=0$ at entry.

To quantify this transfer for general inputs, we differentiate
the full passage. Let $R^{\fr}(t,s)$ denote the evolution of the
linearized frozen equation along $u^{\fr}$. At any rank we set
\begin{equation}\label{inject}
 \cI_N(s)p=\int_s^\infty G_u(u^{\fr}(t),Pw)
                           R^{\fr}(t,s)Pp\dd t .
\end{equation}
This defines a bounded operator $X\to QPX$ by \eqref{fastdecay}
with the slow field fixed.
Write $D_u$ for differentiation in $u_i$ at fixed $w$.
Then $\cI_N(0)=D_u I_0$ by \eqref{memory}.
We next show that a fast perturbation $p$ at entry contributes
to the leading exit variation through the slow perturbation
$\ep\cI_N(0)p$.

\begin{proposition}\label{prop:derivative}
With the choices of Theorem~\ref{thm:passage}, for $p\in X$ and
$z\in QX$, uniformly in rank, parameter and input,
\begin{equation}\label{derivative}
 \begin{aligned}
 &\ep^{-1}D_u E_N^\ep[p]+D_z E_N^\ep[z]\\
 &\qquad=D_z E_N^0[Pz+\cI_N(0)p]+O\big(\eta(\nm p+\nm z)\big).
 \end{aligned}
\end{equation}
In particular, at a common rank,
\begin{equation}\label{lip}
 \nm{E_N^\ep(u_i,w)-E_N^\ep(\tilde u_i,\tilde w)}
     \le C\big(\ep\nm{u_i-\tilde u_i}+\nm{w-\tilde w}\big).
\end{equation}
\end{proposition}

\begin{proof}
By linearity we may assume $\nm p+\nm z\le1$. Let $(\xi,\omega)$
denote the fast and slow variations at fixed time with initial
values $(Pp/\ep,Pz)$. They exist by differentiation of the mild
equation. Transversality and smoothing at positive time give
differentiability of the exit. We set
\[
 e=Pz+\cI_N(0)p,\qquad
 \bar\omega(\theta)=\cE(\theta,0)e,
\]
and take $P_*,c_T,Z_*$ in \eqref{stop} for this $e$.
We estimate the initial response first, follow the variation
to the inner region, and use the cancellation in \eqref{stop}
to control the change of time at matched means.

\step{1}{The initial response}
With the derivatives evaluated on the actual solution, the
linearized equations in the respective time units are
\begin{equation}\label{var}
 \xi_t=(\Delta+F_u^\ep)\xi+F_v^\ep\omega,\qquad
 \omega_\theta=(\Delta+G_v^\ep)\omega+G_u^\ep\xi .
\end{equation}
On $0\le\theta\le\theta_b$, \eqref{homclose} allows us to use
\eqref{fastdecay} for $f_u$ along the solution. Applying
Gronwall's inequality in slow time gives $\nm\omega\le C$
and $\nm\xi\le C(1+\ep^{-1}e^{-\gamma t})$. To compare this
variation with the tangent to the attracting branch, we set
$l=\xi-DU(v)\omega$. We claim that
\begin{equation}\label{regularvar}
 \nm l\le C(\ep+\ep^{-1}e^{-\gamma' t}).
\end{equation}
Indeed the equation with linear part $\Delta+F_u^\ep$ has
source
\[
 \big((\Delta+F_u^\ep)DU(v)+F_v^\ep\big)\omega
      -D^2U(v)[v_t,\omega]-DU(v)\omega_t .
\]
Its norm in $X$ is at most $C(\ep+e^{-\gamma t})$
by \eqref{DU}, \eqref{strip},
$\nm{v_t}_{-1}\le C\ep$ and
$\nm{\omega_t}_{-1}\le C(\ep+e^{-\gamma t})$.
For the second derivative we use symmetry at positive times.
We differentiate $DU:X^{-1}\to X$ in the $X$ direction $\omega$
and apply the resulting operator to $v_t$. The stable convolution
then gives \eqref{regularvar} with a smaller $\gamma'>0$.
Consequently the source in the slow equation beyond
$\Delta\omega+DS_-(\bar v)\omega$ is bounded in $X$ by
$C(\ep+\ep^{-1}e^{-\gamma't})$.

We now evaluate the contribution of the initial exponential.
Let $\xi_f=R^{\fr}(t,0)Pp$ and take $t_L=C_0\log(1/\ep)$ with
$C_0$ sufficiently large. We compare $\xi$ in \eqref{var} with
$\xi_f/\ep$ on $0\le t\le t_L$. By \eqref{layerenergy} at time
$t$, the difference equation has sources bounded in $X^0$ by
\[
 C+C(\ep+\sqrt{\ep t})e^{-\gamma t}/\ep,
\]
since $\xi_f$ decays in $X$. Thus
\[
 \ep\int_0^{t_L}\nm{\xi-\xi_f/\ep}_0\dd t
       \le C(\ep t_L+\sqrt\ep)
\]
by fast convolution. The same integrated error applies to the
replacement of $G_u^\ep\xi+G_v^\ep\omega$ by
$G_u(u^{\fr},Pw)\xi_f/\ep$ on this interval.
Comparing the mild slow equations at $\theta=\eta$, we obtain
\begin{equation}\label{injecterror}
 \nm{\omega(\eta)-\bar\omega(\eta)}
 \le C\left(\frac{\ep t_L+\sqrt\ep}{\sqrt\eta}
          +\frac{\ep t_L}{\eta}+\eta+e^{-\gamma' t_L}\right)
 \le C'\eta .
\end{equation}
In \eqref{injecterror} the first term comes from heat smoothing
$X^0\to X$. The second estimates the change in the time argument
of the heat semigroup on the frozen integrand in \eqref{inject}.
The last two bound the regular terms and the remaining exponential
integral. With \eqref{regularvar}, Gronwall's inequality propagates
the error to $\theta_b$. Smoothing from an earlier positive slow
time gives bounds in every fixed spatial norm for the variations
on $[b_0/4,\theta_b]$.

\step{2}{Loss of attraction}
We follow the orbit to $a_c=a_*+\eta R_c$ with $R_c=2R_0$ as
in Step~3 of the proof of Proposition~\ref{prop:propagation}.
Denote the fast and slow times at this crossing by $t_c$ and
$\theta_c=\ep t_c$. Put
\[
 m_r=\sqrt{(T-\theta)_++\eta^2},\qquad
 D_1=\mean\xi,\qquad Y_1=\xi-\U_a D_1-B_v[\omega],
\]
where $s_+=\max(s,0)$. Thus $Y_1$ is the fixed-time variation
of the graph error $y$. On the interval from $\theta_b$ through
$a_c$,
\begin{equation}\label{linapproach}
 \nm{\omega}_3+\nm{Y_1}_2\le C,\qquad
 |D_1|+\nm\xi+\nm{\omega_\theta}\le C/m_r .
\end{equation}
To prove these bounds we linearize \eqref{yexact} and the mean
and slow equations along a single trajectory. With
$W_0=\nm{Y_1}_2$, $V_0=\nm{\omega}_3$, $A_0=|D_1|$,
we obtain \eqref{vw} with initial bound $C$ in place of
$C\sigma$ and no projection source. Inequality \eqref{amean}
holds without the $\sigma^2$ term. The proof of \eqref{common}
thus bounds $V_0^*+W_0^*$ by $C$ and $A_0$ by $C/\sqrt r$
until $r=M_2\eta^2$. On the compact inner interval of fast
length $O(\eta^{-1})$ the scalar coefficient is $O(\eta)$,
so the same substitution as in Step~3 of the proof of
Proposition~\ref{prop:propagation} gives $A_0\le C/\eta$ and
$V_0^*+W_0^*\le C$. We recover $\xi$ from the definition of
$Y_1$ and $\omega_\theta$ from \eqref{var}.

Starting with \eqref{regularvar} at $\theta_b$, we obtain
$\nm l\le C\ep/r^2$ for $\theta_b\le\theta\le T-M_2\eta^2$.
Indeed the equation for $l$ with linear part $\lin(v)$ has source
\[
 (F_u^\ep-F_u(U(v),v))\xi+(F_v^\ep-F_v(U(v),v))\omega
   -D^2 U(v)[v_t,\omega]-DU(v)\omega_t .
\]
Its $X$ norm is at most $C\ep/r^{3/2}$ by \eqref{track},
\eqref{linapproach} and the bounds for $DU,D^2U$ in
\eqref{rootbounds}. The decay rate up to the current time is
at least $c\sqrt r$ by the energy and smoothing argument of
Lemma~\ref{lem:finite}, Step~3. Convolution gives the asserted
bound for $l$. Substituting
$\xi=DU(v)\omega+l$ into the slow equation, we compare the
result with \eqref{varred}. The source for $\omega-\bar\omega$ besides
the reduced linear part has norm at most
$C\ep(r^{-2}+L_r r^{-3/2})$ by \eqref{lag} and the $D^2S_-$
bound in \eqref{rootbounds}. Gronwall gives
$\nm{\omega-\bar\omega}\le C(\eta+\ep/r)\le C'\eta$.
The remaining inner interval has slow length $O(\eta^2)$,
so \eqref{linapproach} gives an additional change $O_X(\eta)$.
Since $\nm{\bar\omega(T-r)-P_*}\le C\sqrt r$ by \eqref{varred},
we conclude that from $\theta_b$ through $a_c$
\begin{equation}\label{varnear}
 \nm{\omega-P_*}+\nm{v_\theta-V_*}\le C m_r .
\end{equation}
For $v_\theta$ we used \eqref{rootspeed} on the incoming
part and \eqref{Pprime} on the inner interval.

\step{3}{Variation of the time to reach the fixed level $a_c$}
To compute the variation $\delta\theta_c$ with respect to the
input, we first bound $a_\theta=a_t/\ep$. On the incoming
segment for $M_2\eta^2\le r\le r_1$, with $r_1$ small and fixed,
\eqref{lag} in \eqref{effective} gives
\[
 a_t=\frac{\ep}{2\sqrt r}\sqrt{\nu/\kappa}
       \big(1+O(\sqrt r+\ep/r^{3/2})\big).
\]
Indeed \eqref{rootspeed} gives the coefficient $A_a$ of the lag,
and the remaining terms contribute $O(\ep+\ep^2/r^2)$.
On the compact inner interval we have $W'>0$. Indeed, $W'$ is
positive at large negative times by \eqref{airyminus} and the
Riccati equation. At a first zero of $W'$ we would have
$W''\le0$, whereas differentiation gives $W''=\nu>0$ there.
Thus \eqref{riccati} and \eqref{stronginner} give
\begin{equation}\label{speed}
 c_1\le m_r a_\theta\le C
 \qquad(T-r_1\le\theta\le\theta_c).
\end{equation}
Earlier, from $\theta_b$ to $T-r_1$, we have $|a_\theta|\le C$
by \eqref{track} and \eqref{effective}.

After any fixed positive slow distance from $\theta_b$ and up
to $a_c$, we also have
\begin{equation}\label{stablevar}
 \nm{Y_1}_2+\nm{y_\theta}_2\le C\ep/m_r .
\end{equation}
Indeed the linearization of \eqref{yexact} in $y$ differs from
$\lin_{\st}$ by $O(\ep)$ on $X$. The source from the other
variables is bounded in $X$ by $C\ep(|D_1|+\nm\omega_3)$,
since coefficient changes multiply $y=O_X(\ep)$ or an explicit
$\ep$. For $y_\theta$ we use the same variational equation in
the time direction, replacing $D_1,\omega$ by $a_\theta,v_\theta$.
We obtain \eqref{stablevar} from \eqref{linapproach},
\eqref{speed} and the stable $X\to X^2$ convolution in
\eqref{vw}. The factor $1/m_r$
is nondecreasing, and initial values bounded by \eqref{ystrong}
and \eqref{linapproach} are exponentially damped.

We now add $c_T$ times the derivative along the trajectory
in slow time to the fixed-time input variation. The resulting
mean is $D_c=D_1+c_Ta_\theta$, and the slow
component $\omega+c_Tv_\theta$ equals $Z_*+O_X(m_r)$ by
\eqref{varnear}. The leading term in its contribution to the
mean equation vanishes because $A_{v,*}[Z_*]=0$ by \eqref{stop}.
In the coordinates $(a,v,y)$ we thus obtain
\[
 (D_c)_t=(A_a(a,v)+O(\ep))D_c+O(m_r).
\]
Here $|a-a_*|+\nm{v-v_*}\le C m_r$ near contact, and the
stable variation is $O(\ep/m_r)=O(m_r)$ by \eqref{stablevar}.
Up to $r=M_2\eta^2$ the coefficient is at most $-c_2\sqrt r$,
with source $O(\sqrt r)$. A constant barrier gives $|D_c|\le C$
from $r=r_1$. During the remaining fast length $O(1/\eta)$
both coefficient and source are $O(\eta)$, so this bound persists.

As we vary the input, we keep $a_c$ fixed at the level chosen
for the unperturbed solution. Implicit differentiation at this
hit gives the variation in slow time,
\[
 \delta\theta_c=-D_1/a_\theta=c_T-D_c/a_\theta=c_T+O(\eta),
\]
since $D_c$ is bounded and $a_\theta\asymp\eta^{-1}$ by
\eqref{speed}. The variations of $v,y$ there are
$Z_*+O_X(\eta)$ and $O_{X^2}(\eta^2)$, respectively,
by \eqref{varnear} and \eqref{stablevar}.

\step{4}{Variation along the increasing mean}
For this step only, write $x=a-a_*$ and let $\Theta,Z,Y$
denote the variations in slow time, $v$ and $y$ at a common
fast mean on the last segment. We use the fast time $t$ of the
reference trajectory. Thus $Z=\omega+\Theta v_\theta$ and
$Y=Y_1+\Theta y_\theta$. Differentiating the change of time at
equal means as in \eqref{reparam} gives
\begin{equation}\label{Theta}
 |\Theta_t|\le C\ep x^{-2}\big(x+\nm{Z-Z_*}+\nm Y\big).
\end{equation}
Indeed differentiating $\dd\theta/\dd a=\ep/a_t$ in the input
and multiplying by $a_t$ gives $\Theta_t=-(\ep/a_t)\,\delta_a a_t$,
where $\delta_a$ denotes variation at fixed mean. The contribution
of $Z_*$ to $\delta_a a_t$ is $O(x)$ because
$A_{v,*}[Z_*]=0$ and $\nm{v-v_*}_3=O(\eta^2)$.
The contributions of $Z-Z_*$ and $Y$ are bounded by their
$X$ norms times a constant. Since $a_t\asymp x^2$, this proves
\eqref{Theta}. In fast time, the equations for $Z,Y$ at fixed
$a$ now contain the additional sources $\Theta_t v_\theta$
and $\Theta_t y_\theta$, respectively.

On each initial subinterval from the crossing time $t_c$, write
$V^*=\sup\nm Z_3$, $W^*=\sup\nm Y_2$. At $t_c$ the $X^3$ norm
of $Z$ is bounded by \eqref{linapproach} and the bound on
$v_\theta$ in $X^3$. Using $\nm{Y(t_c)}_2=O(\eta^2)$ from Step~3
in the stable equation gives
$W^*\le C\eta^2+C\eta(1+V^*)$, after absorbing a term
$C\eta W^*$, since $\nm{y_\theta}_2\le C$ by \eqref{ystrong}
and $\ep/x^2\le C\eta$. In the slow equation the integral of
the ordinary reaction terms in the $X^3$ estimate contributes
at most
$C\eta(V^*+W^*)$ as in \eqref{vw}. The extra term has norm
at most $C\int_{t_c}^t|\Theta_t(l)|\dd l$ there.
Substitution of \eqref{Theta} and
$\int_{t_c}^{t_e}\ep x^{-2}\dd t\le C$ from \eqref{reparam}
give $V^*\le C$ by Gronwall, hence $W^*\le C\eta$.

In $X$, the terms of $Z_t$ other than $\Theta_t v_\theta$
are now $O_X(\ep)$, including $\ep\Delta Z$. Hence
\[
 \nm{Z(t)-Z_*}\le C\eta+C\int_{t_c}^t|\Theta_t(l)|\dd l .
\]
To estimate the time variation in this inequality, we use
\eqref{Theta} once more, observing that
\[
 \int_{t_c}^{t_e}\ep x^{-1}\dd t
     \le C\ep\int_{\eta R_c}^{p_\rho}x^{-3}\dd x\le C'\eta .
\]
Gronwall's inequality gives
$\sup\nm{Z-Z_*}+\int_{t_c}^{t_e}|\Theta_t|\dd t\le C\eta$.
Thus $\Theta(t_e)=c_T+O(\eta)$. Since the mean at the section
is fixed, the fast variation there is $B_v(\rho,v_e)[Z]+Y$.
Together with the estimates for $Z$ and $Y$ this proves
\eqref{derivative}. Integrating the derivative bound along an
input segment gives \eqref{lip}.
\end{proof}

The fast input can also affect $C_T$ in \eqref{introexit}.
For the PDE with $f=u^2-v$ and $g=u$, take $w=b_0+s e_1$
with $s$ small and nonzero. By \eqref{curv}, \eqref{DT} and
\eqref{Dmult},
\[
 D\mathfrak T(w)e_1=-2s\mu_1^{-2}l_1^2+o(s)\ne0 .
\]
Choose $u_i=U(w)$ and $p=-\lin(w)e_1$, with $\lin(w)$ from
\eqref{DU}. The frozen orbit is constant in time and
$G_u=Q$, so \eqref{inject} gives
$\cI_\infty(0)p=-Q\lin(w)^{-1}p=e_1$.
For small $s$ the segment from $u_i$ to $u_i+\alpha p$ is
admissible for all sufficiently small $|\alpha|$.
We integrate the time component of \eqref{derivative} with
$z=0$ along this segment and then let $\ep\downarrow0$.
By \eqref{expansion}, the first three coefficients cancel
at the two endpoints. By \eqref{fastdecay} the tails in
\eqref{inject} are uniformly exponentially small. Continuous
dependence on bounded intervals therefore gives continuity of
$\cI_\infty(0)p$ in the initial fast field. Thus
we obtain, as $\alpha\to0$,
\[
 C_T(u_i+\alpha p,w)-C_T(u_i,w)
     =\alpha D\mathfrak T(w)e_1+o(\alpha).
\]

\section{The response to two omitted frequencies}\label{waves}

We now use the exit derivative to compute the effect of adding
two high frequencies to one initial field. Throughout this
section we work with the PDE and write $E^\ep=E_\infty^\ep$,
$E^0=E_\infty^0$ and $\cI=\cI_\infty$.
For entrance data $(u_i,w)$ we consider a perturbation
with fixed frequency difference $m\ge1$,
\begin{equation}\label{pair}
 \begin{gathered}
 M=\mu_N,\quad \alpha_N=\alpha q_N^{-h/2},\quad
 h_N=\alpha_N(e_N+e_{N+m}),\\
 \omega_N=\alpha_N^2/M,\qquad d_m=1+e_m/\sqrt2 .
 \end{gathered}
\end{equation}
For $N>m$, both input modes disappear under $P_N$, yet
\[
 P_N Q(e_N e_{N+m})=e_m/\sqrt2.
\]
Thus multiplication before projection can transmit a low
frequency to the slow equation. Even a perturbation confined
to the fast field can produce a slow response at this frequency
through \eqref{inject}. Figure~\ref{fig:modes}(a) shows the
input divided by $\alpha_N$ and the cross product alone,
$e_6 e_8=(e_2+e_{14})/\sqrt2$. Shading marks the retained modes.
In panel~(b) a unit coefficient at frequency $N$ diffusing freely
in the fast or slow field falls to $e^{-1}$ at fast time $1/M$
or $1/(\ep M)$, respectively. The time axis is logarithmic.
For the slow pair, squaring the diffused perturbation gives
the factor $e^{-2x}$ in \eqref{pairlimit} at $x=M\theta$
in the limit $N\to\infty$ with $m$ fixed.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 axis/.style={draw=black!75,thin},guide/.style={draw=black!60,densely dotted},
 stem/.style={draw=river,line width=1.2pt}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,103,96}
 \definecolor{tint}{RGB}{222,239,236}
 \node[anchor=west] at (-.26,4.40) {\textbf{(a)}\quad Spatial coefficients};
 \node[anchor=west] at (5.72,4.40) {\textbf{(b)}\quad Free heat factors};
 \fill[tint] (0,0) rectangle (1.8975,3.91);
 \draw[black!65,dashed] (1.89750,0.00000) -- ++(0,3.91);
 \node at (.949,3.59) {Kept};
 \node at (3.46,3.59) {Omitted};
 \draw[axis] (0,1.24) -- (0,0) -- (5.02,0);
 \draw[axis] (0,2.11) -- ++(5.02,0);
 \draw[axis] (0,3.35) -- (0,2.11);
 \draw[axis] (0,3.24) -- ++(-.07,0) node[left] {$1$};
 \draw[axis] (0,.79903) -- ++(-.07,0) node[left] {$\tfrac1{\sqrt2}$};
 \begin{scope}[yshift=2.11cm]
 \node[anchor=west] at (2.94,.71) {$h_6/\alpha_6$};
 \foreach \pt in {(2.07000,1.13000),(2.76000,1.13000)}{
   \draw[stem] \pt -- ++(0,-1.13);
   \fill[river] \pt circle (.077);
 }
 \end{scope}
 \foreach \j in {0,2,6,8,14}{
   \draw[axis] (.345*\j,0) -- ++(0,-.07) node[below] {$\j$};
   \draw[axis] (.345*\j,2.11) -- ++(0,-.07) node[below] {$\j$};
 }
 \draw[pine,line width=1.3pt] (0.69000,0.79903) -- ++(0,-.79903);
 \fill[pine] (0.69000,0.79903) ++(-.079,-.079) rectangle ++(.158,.158);
 \draw[stem] (4.83000,0.79903) -- ++(0,-.79903);
 \fill[river] (4.83000,0.79903) circle (.077);
 \node at (3.29,.63) {$e_6 e_8$};
 \node at (2.51,-.90) {Mode $j$};
 \begin{scope}[xshift=6.54cm]
 \draw[axis] (0,3.34) -- (0,0) -- (4.64,0);
 \foreach \x/\s in {0/0.1,1.16/1,2.32/10,3.48/100,4.64/1000}{
   \draw[axis] (\x,0) -- ++(0,-.07) node[below] {$\s$};
 }
 \draw[axis] (0,0) -- ++(-.07,0) node[left] {$0$};
 \draw[axis] (0,3.19) -- ++(-.07,0) node[left] {$1$};
 \draw[axis] (0,1.17354) -- ++(-.07,0) node[left] {$e^{-1}$};
 \draw[guide] (0,1.17354) -- (3.48000,1.17354) -- (3.48,0);
 \draw[guide] (1.16000,1.17354) -- (1.16,0);
 \draw[river,line width=1.15pt,line join=round] plot coordinates {
   (0.00000,2.88643) (0.02900,2.86938) (0.05800,2.85143) (0.08700,2.83253)
   (0.11600,2.81265) (0.14500,2.79175) (0.17400,2.76978) (0.20300,2.74669)
   (0.23200,2.72245) (0.26100,2.69700) (0.29000,2.67031) (0.31900,2.64232)
   (0.34800,2.61299) (0.37700,2.58228) (0.40600,2.55014) (0.43500,2.51654)
   (0.46400,2.48142) (0.49300,2.44476) (0.52200,2.40652) (0.55100,2.36667)
   (0.58000,2.32517) (0.60900,2.28201) (0.63800,2.23716) (0.66700,2.19062)
   (0.69600,2.14237) (0.72500,2.09243) (0.75400,2.04079) (0.78300,1.98748)
   (0.81200,1.93254) (0.84100,1.87599) (0.87000,1.81790) (0.89900,1.75832)
   (0.92800,1.69734) (0.95700,1.63506) (0.98600,1.57157) (1.01500,1.50701)
   (1.04400,1.44151) (1.07300,1.37524) (1.10200,1.30835) (1.13100,1.24105)
   (1.16000,1.17354) (1.18900,1.10602) (1.21800,1.03873) (1.24700,0.97192)
   (1.27600,0.90583) (1.30500,0.84072) (1.33400,0.77684) (1.36300,0.71447)
   (1.39200,0.65385) (1.42100,0.59524) (1.45000,0.53888) (1.47900,0.48499)
   (1.50800,0.43377) (1.53700,0.38540) (1.56600,0.34004) (1.59500,0.29779)
   (1.62400,0.25876) (1.65300,0.22297) (1.68200,0.19045) (1.71100,0.16116)
   (1.74000,0.13503) (1.76900,0.11196) (1.79800,0.09180) (1.82700,0.07440)
   (1.85600,0.05954) (1.88500,0.04703) (1.91400,0.03663) (1.94300,0.02811)
   (1.97200,0.02124) (2.00100,0.01578) (2.03000,0.01152) (2.05900,0.00826)
   (2.08800,0.00580) (2.11700,0.00399) (2.14600,0.00269) (2.17500,0.00177)
   (2.20400,0.00113) (2.23300,0.00071) (2.26200,0.00043) (2.29100,0.00025)
   (2.32000,0.00014) (2.34900,0.00008) (2.37800,0.00004) (2.40700,0.00002)
   (2.43600,0.00001) (2.46500,0.00001) (2.49400,0.00000) (2.52300,0.00000)
   (2.55200,0.00000) (2.58100,0.00000) (2.61000,0.00000) (2.63900,0.00000)
   (2.66800,0.00000) (2.69700,0.00000) (2.72600,0.00000) (2.75500,0.00000)
   (2.78400,0.00000) (2.81300,0.00000) (2.84200,0.00000) (2.87100,0.00000)
   (2.90000,0.00000) (2.92900,0.00000) (2.95800,0.00000) (2.98700,0.00000)
   (3.01600,0.00000) (3.04500,0.00000) (3.07400,0.00000) (3.10300,0.00000)
   (3.13200,0.00000) (3.16100,0.00000) (3.19000,0.00000) (3.21900,0.00000)
   (3.24800,0.00000) (3.27700,0.00000) (3.30600,0.00000) (3.33500,0.00000)
   (3.36400,0.00000) (3.39300,0.00000) (3.42200,0.00000) (3.45100,0.00000)
   (3.48000,0.00000) (3.50900,0.00000) (3.53800,0.00000) (3.56700,0.00000)
   (3.59600,0.00000) (3.62500,0.00000) (3.65400,0.00000) (3.68300,0.00000)
   (3.71200,0.00000) (3.74100,0.00000) (3.77000,0.00000) (3.79900,0.00000)
   (3.82800,0.00000) (3.85700,0.00000) (3.88600,0.00000) (3.91500,0.00000)
   (3.94400,0.00000) (3.97300,0.00000) (4.00200,0.00000) (4.03100,0.00000)
   (4.06000,0.00000) (4.08900,0.00000) (4.11800,0.00000) (4.14700,0.00000)
   (4.17600,0.00000) (4.20500,0.00000) (4.23400,0.00000) (4.26300,0.00000)
   (4.29200,0.00000) (4.32100,0.00000) (4.35000,0.00000) (4.37900,0.00000)
   (4.40800,0.00000) (4.43700,0.00000) (4.46600,0.00000) (4.49500,0.00000)
   (4.52400,0.00000) (4.55300,0.00000) (4.58200,0.00000) (4.61100,0.00000)
   (4.64000,0.00000)
 };
 \draw[clay,line width=1.15pt,dash pattern=on 5pt off 2pt,line join=round] plot coordinates {
   (0.00000,3.18681) (0.02900,3.18662) (0.05800,3.18642) (0.08700,3.18621)
   (0.11600,3.18599) (0.14500,3.18575) (0.17400,3.18550) (0.20300,3.18523)
   (0.23200,3.18495) (0.26100,3.18465) (0.29000,3.18433) (0.31900,3.18400)
   (0.34800,3.18364) (0.37700,3.18327) (0.40600,3.18287) (0.43500,3.18244)
   (0.46400,3.18200) (0.49300,3.18152) (0.52200,3.18102) (0.55100,3.18049)
   (0.58000,3.17993) (0.60900,3.17933) (0.63800,3.17870) (0.66700,3.17803)
   (0.69600,3.17733) (0.72500,3.17658) (0.75400,3.17578) (0.78300,3.17494)
   (0.81200,3.17405) (0.84100,3.17311) (0.87000,3.17211) (0.89900,3.17105)
   (0.92800,3.16994) (0.95700,3.16875) (0.98600,3.16750) (1.01500,3.16617)
   (1.04400,3.16476) (1.07300,3.16327) (1.10200,3.16170) (1.13100,3.16003)
   (1.16000,3.15826) (1.18900,3.15639) (1.21800,3.15441) (1.24700,3.15231)
   (1.27600,3.15009) (1.30500,3.14774) (1.33400,3.14526) (1.36300,3.14263)
   (1.39200,3.13984) (1.42100,3.13689) (1.45000,3.13377) (1.47900,3.13047)
   (1.50800,3.12698) (1.53700,3.12329) (1.56600,3.11938) (1.59500,3.11524)
   (1.62400,3.11087) (1.65300,3.10624) (1.68200,3.10135) (1.71100,3.09617)
   (1.74000,3.09070) (1.76900,3.08492) (1.79800,3.07880) (1.82700,3.07233)
   (1.85600,3.06550) (1.88500,3.05828) (1.91400,3.05064) (1.94300,3.04258)
   (1.97200,3.03406) (2.00100,3.02506) (2.03000,3.01556) (2.05900,3.00553)
   (2.08800,2.99494) (2.11700,2.98377) (2.14600,2.97197) (2.17500,2.95953)
   (2.20400,2.94641) (2.23300,2.93258) (2.26200,2.91799) (2.29100,2.90262)
   (2.32000,2.88643) (2.34900,2.86938) (2.37800,2.85143) (2.40700,2.83253)
   (2.43600,2.81265) (2.46500,2.79175) (2.49400,2.76978) (2.52300,2.74669)
   (2.55200,2.72245) (2.58100,2.69700) (2.61000,2.67031) (2.63900,2.64232)
   (2.66800,2.61299) (2.69700,2.58228) (2.72600,2.55014) (2.75500,2.51654)
   (2.78400,2.48142) (2.81300,2.44476) (2.84200,2.40652) (2.87100,2.36667)
   (2.90000,2.32517) (2.92900,2.28201) (2.95800,2.23716) (2.98700,2.19062)
   (3.01600,2.14237) (3.04500,2.09243) (3.07400,2.04079) (3.10300,1.98748)
   (3.13200,1.93254) (3.16100,1.87599) (3.19000,1.81790) (3.21900,1.75832)
   (3.24800,1.69734) (3.27700,1.63506) (3.30600,1.57157) (3.33500,1.50701)
   (3.36400,1.44151) (3.39300,1.37524) (3.42200,1.30835) (3.45100,1.24105)
   (3.48000,1.17354) (3.50900,1.10602) (3.53800,1.03873) (3.56700,0.97192)
   (3.59600,0.90583) (3.62500,0.84072) (3.65400,0.77684) (3.68300,0.71447)
   (3.71200,0.65385) (3.74100,0.59524) (3.77000,0.53888) (3.79900,0.48499)
   (3.82800,0.43377) (3.85700,0.38540) (3.88600,0.34004) (3.91500,0.29779)
   (3.94400,0.25876) (3.97300,0.22297) (4.00200,0.19045) (4.03100,0.16116)
   (4.06000,0.13503) (4.08900,0.11196) (4.11800,0.09180) (4.14700,0.07440)
   (4.17600,0.05954) (4.20500,0.04703) (4.23400,0.03663) (4.26300,0.02811)
   (4.29200,0.02124) (4.32100,0.01578) (4.35000,0.01152) (4.37900,0.00826)
   (4.40800,0.00580) (4.43700,0.00399) (4.46600,0.00269) (4.49500,0.00177)
   (4.52400,0.00113) (4.55300,0.00071) (4.58200,0.00043) (4.61100,0.00025)
   (4.64000,0.00014)
 };
 \fill[river] (1.16000,1.17354) circle (.074);
 \fill[clay] (3.48000,1.17354) ++(0,.105) -- ++(.105,-.105)
   -- ++(-.105,-.105) -- ++(-.105,.105) -- cycle;
 \node[river] at (1.52,2.31) {$e^{-Mt}$};
 \node[clay] at (3.85,2.89) {$e^{-\ep Mt}$};
 \node at (2.32,-.90) {Scaled fast time $Mt$};
 \end{scope}
\end{tikzpicture}
 \caption{Neumann mode products and free diffusion for
 $N=6$, $m=2$ in \eqref{pair} and $\ep=0.01$.}
 \label{fig:modes}
\end{figure}

\subsection{The effective slow perturbations}
To determine how much of the initial fast transient contributes
to the response, we need $\cI(s)$ for all fast times, including
the limit as $s\to\infty$. Since $u^{\fr}(s)\to U(w)$, we set
$u^{\fr}(\infty)=U(w)$. The corresponding limit of $\cI(s)$ is
\begin{equation}\label{stationaryI}
 \cI(\infty)p=-Q\big(g_u\lin_b^{-1}p\big),\qquad
 \lin_b=\Delta+f_u(U(w),w,0).
\end{equation}
Here and in stationary expressions the scalar derivatives are
evaluated at $(U(w),w,0)$. The inverse acts on the entire fast
field, including its mean. Equation \eqref{stationaryI} follows
by integrating the stable semigroup at the equilibrium. Continuity
at infinity follows by convergence on bounded fast intervals
after translation and a common exponential bound on the tails.

There are two contributions to the slow perturbation. The slow
reaction produces one directly, while the fast reaction contributes
through $\cI(s)$. For $s\in[0,\infty]$ and $\partial_i$ as in
Definition~\ref{def:d}, evaluated at $(u^{\fr}(s),w,0)$, we set
\begin{equation}\label{Bms}
 B_{m,i}(s)=Q((\partial_i g)d_m)+\cI(s)[(\partial_i f)d_m] .
\end{equation}
For $\lambda\in[0,\infty]$ and $i=0,1,2$, put
\begin{align}
 \mathcal J_m(\lambda)
   &=\int_0^\infty e^{-2x} B_{m,0}(x/\lambda)\dd x,           \label{Jm}\\
 I_m^{(i)}(w)
   &=\frac12\binom{2}{i} Q\left\{
         (\partial_i g) f_v^i d_m
          - g_u\lin_b^{-1}\big((\partial_i f) f_v^i d_m\big)\right\}.
                                                               \label{Im}
\end{align}
For $x>0$ we use $x/0=\infty$ and $x/\infty=0$.
The derivatives in \eqref{Im} are stationary. In particular
$\mathcal J_m(0)=I_m^{(0)}(w)$. If $u_i=U(w)$, the frozen
orbit is constant in time and the equality holds at every
$\lambda$.

The two diffusion times give different limits. For a slow pair
we obtain a finer estimate when the leading derivatives vanish.
Here the small radii for Lemma~\ref{lem:restart} are those chosen
with $B_0$ just before that lemma in Section~\ref{twotimes}.
They ensure that the local identities at $\ep=0$ hold along
the segments between the two solutions on $[0,B_0]$.

\begin{theorem}\label{thm:waves}
Use the small radii of Lemma~\ref{lem:restart}. Fix a smooth
$(u_i,w)$ in the interior of \eqref{ball} in $X^h\times X^h$
relative to $\av w=b_0$, an integer $m\ge1$ and a sufficiently
small fixed $\alpha>0$ in \eqref{pair} so that the perturbed
inputs remain in the ball. The following limits hold in
$\R\times X\times X$ along the indicated sequences
$N\to\infty$, $\ep\downarrow0$.
\begin{enumerate}
\item If $\ep M\to\lambda\in[0,\infty]$, then
\begin{equation}\label{slowpair}
 \frac{E^\ep(u_i,w+h_N)-E^\ep(u_i,w)}{\omega_N}
       \longrightarrow D_z E^0(w)[\mathcal J_m(\lambda)] .
\end{equation}
Here one may replace $h$ in $\alpha_N$ by any fixed $H\ge h$,
with the same change in $\omega_N$.
\item Without a restriction on the relative rates,
\begin{equation}\label{fastpair}
 \frac{E^\ep(u_i+h_N,w)-E^\ep(u_i,w)}{\ep\omega_N}
       \longrightarrow D_z E^0(w)[B_{m,2}(0)/2] .
\end{equation}
\item If $d=1,2$ and $\ep M^d\to0$, then
\begin{equation}\label{higherpair}
 \frac{E^\ep(u_i,w+h_N)-E^\ep(u_i,w)}{\omega_N M^{-d}}
       \longrightarrow D_z E^0(w)[I_m^{(d)}(w)] .
\end{equation}
\end{enumerate}
\end{theorem}

All three limits allow $u_i\ne U(w)$. In \eqref{higherpair},
$\ep M\to0$, so the initial fast transient has already decayed
at each fixed $M\theta>0$. For a nonconstant background the
multipliers $f_v^d$ in \eqref{Im} must remain inside the inverse
where they occur.

\subsection{Transport from a short initial interval}
Throughout this subsection the unperturbed solution starts
from the smooth entrance data $(u_i,w)$ fixed in
Theorem~\ref{thm:waves}. The constants $C_j$ may depend on the
higher Sobolev norms of $u_i$ and $w$ needed at index $j$.
Each of the three limits involves a source
concentrated near the initial time. We first study the linear
propagation of such a source to the fixed slow time $B_0>0$
chosen in Section~\ref{twotimes} before Lemma~\ref{lem:restart}.
Along the unperturbed actual solution let
$\cP_\ep(\vartheta,s)(p,z)$ be the solution of \eqref{var}
at slow time $\vartheta$ with initial values $(p/\ep,z)$
at slow time $s$, where $Qz=z$ and $0\le s<\vartheta\le B_0$.
The factor $1/\ep$ converts a fast source to slow time in
\eqref{duhamel}.

\begin{lemma}\label{lem:kernel}
For every fixed integer $j$, writing $(\xi,\omega)=
\cP_\ep(\vartheta,s)(p,z)$, we have
\begin{equation}\label{kernelbd}
 \begin{aligned}
 \nm\omega_j&\le C_j(\nm p_j+\nm z_j),\\
 \nm\xi_j&\le C_j\big((1+\ep^{-1}e^{-\gamma(\vartheta-s)/\ep})\nm p_j+\nm z_j\big).
 \end{aligned}
\end{equation}
If $\vartheta-s$ is bounded below by a positive constant, the estimates
hold into any fixed higher norm. If $s\to0$, $\ep\to0$ and
$s/\ep\to t_0\in[0,\infty]$, then
\begin{equation}\label{kernel}
 [\cP_\ep(B_0,s)(p,z)]_v
     \longrightarrow\cE(B_0,0)(z+\cI(t_0)p)
\end{equation}
in $X$ uniformly on the unit balls of $X^0\times QX^0$.
The subscript $v$ indicates the slow component.
\end{lemma}

\begin{proof}
We first establish the uniform bounds and then identify the
limit of the slow component.

\step{1}{Propagation and smoothing}
For the fixed smooth background, induction using \eqref{heat}
gives uniform bounds at every fixed index from the initial time.
The potential in the linear fast equation is uniformly negative
pointwise, so the evolution decays exponentially on $X^0$.
At positive indices we obtain the same decay by smoothing over
the last fast unit and using bounded multipliers on shorter
intervals. For negative indices we apply duality to the evolution
with the potentials in reversed time order. The forward version
of the argument for \eqref{dualbound} gives \eqref{kernelbd}.
If $\vartheta-s$ has a positive lower bound, then
$\ep^{-1}e^{-\gamma(\vartheta-s)/(2\ep)}$ is uniformly bounded.
Starting at the midpoint, we obtain the higher norms by successive
interior smoothing in the two time variables.

\step{2}{The limiting slow component}
Under the limiting assumptions of \eqref{kernel}, the background
at slow time $s$ satisfies
\[
 (u(s/\ep),v(s/\ep))\longrightarrow(u^{\fr}(t_0),w)
\]
in every fixed spatial norm. For finite $t_0$ this follows from
continuous dependence on bounded fast intervals. For $t_0=\infty$
we use \eqref{strip} and continuity of $\bar v$ at zero. In both
cases interpolation gives convergence in the higher norms.

For smooth directions $(p,z)$, Step~1 of the proof of
Proposition~\ref{prop:derivative} applies starting at $s$, since
$B_0-s$ stays bounded below. Exponential decay gives convergence
of the frozen integral to $\cI(t_0)p$ by \eqref{inject} and
\eqref{stationaryI}. The reduced evolutions converge by their
mild equations. This proves \eqref{kernel} on smooth directions.
By \eqref{kernelbd} with smoothing and the corresponding frozen
and reduced estimates, both sides of \eqref{kernel} extend by
density to bounded maps $X^{-1}\times QX^{-1}\to X$ with
uniform norms. Finite projections approximate the $X^0$ unit balls
uniformly in $X^{-1}$. On each such finite-dimensional range
convergence is uniform on the unit ball, so we obtain the
asserted operator norm convergence.
\end{proof}

We next apply this linear estimate to nonlinear differences.
For the rest of the section $(p,z)$ denotes the perturbed
solution minus the unperturbed one in the fast and slow fields.
Taylor expansion about the actual unperturbed solution gives
the nonlinear source
\begin{equation}\label{pairsource}
 \mathcal N(\theta)=\int_0^1(1-s)
 \begin{pmatrix}
       D^2 f[(p,z),(p,z)]\\
       Q\big(D^2 g[(p,z),(p,z)]\big)
     \end{pmatrix}_{(u+sp,v+sz,\ep)}\dd s,
\end{equation}
where derivatives are in the two fields. In particular
\begin{equation}\label{duhamel}
 \begin{aligned}
 (p,z)(B_0)
 &=\cP_\ep(B_0,0)(\ep p(0),z(0))\\
 &\quad+\int_0^{B_0}\cP_\ep(B_0,s)\mathcal N(s)\dd s .
 \end{aligned}
\end{equation}
The initial term in \eqref{duhamel} is negligible in both
fields. For a slow pair of amplitude $\alpha q_N^{-H/2}$ and
$i\in\{0,1,2\}$ we apply \eqref{kernelbd} with $j<-H-2-2i$ to
obtain $o_{X^h}(\omega_N M^{-i})$. For a fast pair the initial
term contains the extra factor $\ep$, and $j<-h-2$ gives
$o_{X^h}(\ep\omega_N)$.

For a source error $R=(R_u,R_v)$ in \eqref{duhamel}
with $QR_v=R_v$, Lemma~\ref{lem:kernel} gives
\begin{equation*}\tag{9.12a}\label{sourcenorms}
 \begin{aligned}
 &\left\|\int_0^{B_0}\cP_\ep(B_0,s)R(s)\dd s\right\|_h\\
 &\qquad\le C\big(
   \nm R_{L^1(0,B_0/2\,;X^{-1})}
   +\nm R_{L^\infty(B_0/2,B_0\,;X^h)}\big).
 \end{aligned}
\end{equation*}
We use the sum of the two component norms. On the first half
we have a positive time for smoothing. On the second half the
exponential divided by $\ep$ in \eqref{kernelbd} has bounded mass.

Let $\sigma>0$ tend to zero as $N\to\infty$ and $\ep\downarrow0$
along the sequence under consideration. If for $e\in QX$
\begin{equation}\label{restartwave}
 \nm{(p,z)(B_0)}_h=O(\sigma),\qquad
 z(B_0)/\sigma\longrightarrow\cE(B_0,0)e\quad\text{in }X,
\end{equation}
then the exit difference divided by $\sigma$ tends to
$D_z E^0(w)[e]$. Indeed, both inputs at $B_0$ have slow
mean $b'=b_0-B_0$ by \eqref{clock}. By \eqref{homclose},
after shrinking the original radii and $\ep_0$ if necessary,
both satisfy \eqref{ball} with centre $(u_-(b'),b')$
and admissible radii for Proposition~\ref{prop:derivative}.
Their segment shrinks by \eqref{restartwave}. Its unperturbed
endpoint tends to $(U(\bar v(B_0)),\bar v(B_0))$ by
\eqref{strip} and smoothing. Integrating \eqref{derivative}
along the segment and dividing by $\sigma$, we obtain a fast
contribution of order $O(\ep)$. For the slow contribution we
apply Lemma~\ref{lem:stop} at the restart to $\cE(B_0,0)e$.
The composition law for $\cE$ gives the stated exit variation,
since the elapsed time $B_0$ is common to both solutions.

\subsection{Evaluation of the three quadratic sources}
The same low frequencies occur in all three parts of
Theorem~\ref{thm:waves}. For a slow pair let
$H_N=e^{\theta\Delta}h_N$. At each fixed $x=M\theta>0$ the
two heat multipliers are $e^{-x}$ and $e^{-(\mu_{N+m}/M)x}$.
Since $\mu_{N+m}/M\to1$, we have
\begin{equation}\label{pairlimit}
 \frac{H_N^2}{2\alpha_N^2}\longrightarrow e^{-2x}d_m\quad\text{in }X^{-1},
 \qquad
 \nm{H_N^2/(2\alpha_N^2)}_0\le C e^{-2x}.
\end{equation}
In fact $e_j^2=1+e_{2j}/\sqrt2$ and
$e_N e_{N+m}=(e_m+e_{2N+m})/\sqrt2$.
Only the fixed modes remain in $X^{-1}$. The same formulas
hold for a fast pair with $\theta$ replaced by $t$.

\begin{proof}[Proof of Theorem~\ref{thm:waves}]
\partlabel{1}
We first compare the nonlinear difference with free slow
diffusion, then evaluate the resulting quadratic source.

\step{1}{Approximation by the heat evolution}
On $[0,B_0]$ the difference solves a linear equation with
coefficients averaged between the two PDE solutions. The initial
fast difference vanishes. For $j=0,-1$, stable fast convolution
and integration of the slow equation give
\begin{equation}\label{waveactual}
 \begin{aligned}
 \nm z_j&\le C \alpha_N q_N^{j/2}(e^{-M\theta}+M^{-1}),\\
 \sup\nm{z-H_N}_j&\le C \alpha_N q_N^{j/2}/M .
 \end{aligned}
\end{equation}
Indeed, by \eqref{homclose} and the segment estimate following
it, the average of $f_u$ differs from $m(b)$ by a small
quantity in $X^h$. Thus \eqref{product} and \eqref{fastdecay}
apply at $j=-1,0$. Over every initial interval in slow time
the integral of $\nm p_j$ is bounded by a constant times
that of $\nm z_j$. Applying
Gronwall's inequality with the exponential inside the integral
gives the estimate for $z$. Substitution in the slow equation
gives the bound for $z-H_N$.

The fast propagator gains one derivative from $X^{-1}$ to $X^0$
with integrable kernel $C(1+t^{-1/2})e^{-\gamma t}$ in fast
units. This follows by heat smoothing on the last unit as for
\eqref{vw}. Young's inequality for convolution therefore gives
\begin{equation}\label{gain1}
 \int_0^{B_0}\nm p_0^2\dd\theta
   \le C\int_0^{B_0}\nm z_{-1}^2\dd\theta
   \le C q_N^{-1}\omega_N,\qquad
 \int_0^{B_0}\nm z_0^2\dd\theta\le C\omega_N.
\end{equation}
Both differences tend uniformly to zero in spatial supremum
norm by their $X^0$ bounds and boundedness in $X$. On
$[B_0/2,B_0]$ both are $O_{X^h}(\alpha_N/M)$.
For $z$ we have the $X^0$ bound away from zero by
\eqref{waveactual}. For $p$ we split the fast convolution
at $t/2$, using
\[
 \int_0^t e^{-\gamma(t-l)}e^{-M\ep l}\dd l
 \le C\big(e^{-\gamma t/2}/(\ep M)+e^{-M\theta/2}\big).
\]
Both terms are $O(1/M)$ at a fixed positive slow distance
from zero. Interior smoothing gives the bound in $X^h$.

\step{2}{The contribution of the slow pair}
On $[0,B_0/2]$, \eqref{product}, \eqref{waveactual} and
\eqref{gain1} give the following source in \eqref{duhamel},
\begin{equation}\label{source0}
 \mathcal N=\tfrac12(f_{vv}H_N^2,Q(g_{vv}H_N^2))
              +o_{L^1_\theta X^{-1}}(\omega_N).
\end{equation}
The derivatives here are on the unperturbed actual solution.
Indeed, by Cauchy--Schwarz, the terms involving $p$ contribute
$O(q_N^{-1/2}\omega_N)$. The $L^2_\theta X^0$ difference of $z$
and $H_N$ is $O(\alpha_N/M)=o(\sqrt{\omega_N})$. The change in the
Taylor coefficients tends to zero in supremum norm. The late
source is $O_{X^h}(\alpha_N^2/M^2)=o_{X^h}(\omega_N)$.

By \eqref{sourcenorms} the source errors contribute
$o_{X^h}(\omega_N)$ at $B_0$. We divide the leading contribution
of \eqref{source0} by $\omega_N$ and set $x=M\theta$.
For fixed $x>0$ the fast time $x/(\ep M)$ tends to $x/\lambda$.
By Step~2 of the proof of Lemma~\ref{lem:kernel}, the coefficients
therefore converge in $X$ to the frozen values in \eqref{Bms}.
We discard the high harmonics by \eqref{pairlimit} and the
uniform $X^{-1}$ to $X$ bound in that step. By \eqref{kernel}
the integrand for the slow component converges to
\[
 e^{-2x}\cE(B_0,0)B_{m,0}(x/\lambda).
\]
It is bounded in norm by $Ce^{-2x}$, and the fast component
satisfies the same bound without taking its limit.
Dominated convergence gives \eqref{restartwave} with
$\sigma=\omega_N$ and $e=\mathcal J_m(\lambda)$.
This proves \eqref{slowpair}, including the stated change
in the amplitude exponent.

\partlabel{2}
For a fast pair the free evolution is $H_N=e^{t\Delta}h_N$.
We compare $p$ with $H_N$ and obtain
\begin{equation}\label{fastcomp}
 \sup\nm z_0\le C\ep \alpha_N/M,\qquad
 \nm{p-H_N}_0\le C(\alpha_N/M)(e^{-\gamma t}+\ep).
\end{equation}
Indeed, the source for $p-H_N$ beyond the stable linear part
is bounded by $C(\alpha_N e^{-Mt}+\nm z_0)$. Convolution with
the fast propagator bounds the first contribution by
$C\alpha_N e^{-\gamma t}/M$. Integrating the slow equation and
applying Gronwall's inequality to the remaining contribution
gives \eqref{fastcomp}. The integrated squares of the two
remainders in \eqref{fastcomp} are $O(\ep\alpha_N^2/M^2)$ in
slow time, whereas $\int\nm{H_N}_0^2\dd\theta=O(\ep\omega_N)$.
On $[B_0/2,B_0]$ both differences are $O_{X^h}(\ep\alpha_N/M)$
by interior smoothing. As for the slow pair, the spatial supremum
norms tend to zero. The early source in \eqref{pairsource} is
therefore
\[
 \tfrac12(f_{uu}H_N^2,Q(g_{uu}H_N^2))
                      +o_{L^1_\theta X^{-1}}(\ep\omega_N).
\]
The late source is $o_{X^h}(\ep\omega_N)$.
Here the change of variables $x=Mt$ gives $\dd\theta=\ep\dd x/M$.
For every fixed $x$ the fast time $t=x/M$ tends to zero,
independently of $\ep$. Equations \eqref{pairlimit} and
\eqref{kernel} therefore give
\eqref{restartwave} with $\sigma=\ep\omega_N$,
$e=B_{m,2}(0)\int_0^\infty e^{-2x}\dd x=B_{m,2}(0)/2$,
as required in \eqref{fastpair}.

\partlabel{3}
For the slow pair we return to $H_N=e^{\theta\Delta}h_N$ and
now assume $\ep M^d\to0$ with $d=1,2$. The $vv$ terms vanish
at zero parameter on this initial interval, so we need a sharper
estimate of $p$ than \eqref{gain1}. We first bound the coupled
differences, then identify the elliptic response, and finally
evaluate the terms of index $d$ in the Taylor expansion.

\step{1}{Two derivatives in the time integral}
Write $|y|_j$ for the $L^2$ norm in slow time with values in $X^j$
on $[0,B_0]$ or on a specified initial subinterval. Denote
the averaged $f_u,f_v,g_u,g_v$ by $a_1,b_1,c_1,c_2$ here.
Since the common fast input is smooth, both fast fields are
uniformly bounded in $X^2$ up to and including the initial time,
by one smoothing step in the fast equation.
The multipliers $b_1,c_2$ split into bounded $X^2$ terms and
$O_X(\ep)$ errors, by affinity in $v$ at zero parameter.
For the fast difference $p$, which satisfies $p(0)=0$, we claim
\begin{equation}\label{two}
 |p|_0\le C(|z|_{-2}+\ep|z|_0).
\end{equation}
For $\ep y_\theta=(\Delta-\gamma_b)y+F_0$ with zero initial
data, where $\gamma_b=-f_u(u_b,b_0,0)>0$, the kernel for
frequency $j$ has $L^1$ norm at most $(\mu_j+\gamma_b)^{-1}$.
The scalar $L^2$ convolution estimate gives, after summation,
\begin{equation*}\tag{9.19a}\label{forcedbound}
 |y|_0^2\le\sum_{j\ge0}\frac{\int|\av{F_0 e_j}|^2\dd\theta}
                                     {(\mu_j+\gamma_b)^2}
           \le C|F_0|_{-2}^2 .
\end{equation*}
For $y=p$ we have $F_0=(a_1+\gamma_b)p+b_1 z$.
By our choice of $B_0$ and the radii, $a_1+\gamma_b$ is small
in supremum norm, so we can absorb the term containing $p$.
The $X^2$ part of $b_1$ acts boundedly on $X^{-2}$, while the
$O_X(\ep)$ part contributes at most $C\ep|z|_0$ in the
integrated norm. This proves \eqref{two}.

On $[0,s]$, $s\le B_0$, the slow integral gives
\[
 |z-H_N|_{-2}\le Cs\big(|p|_0+|z|_{-2}+\ep|z|_0\big).
\]
By \eqref{gain1}, $|z|_0\le C\sqrt{\omega_N}$, and
$|H_N|_{-2}\le C\sqrt{\omega_N}/M$. Since $\ep M\to0$,
absorption for small $B_0$ yields
\[
 |z|_{-2}+|p|_0\le C\sqrt{\omega_N}/M,\qquad
 |z-H_N|_{-2,[0,s]}\le Cs\sqrt{\omega_N}/M .
\]
The two PDE inputs $(u_i,w+h_N)$ and $(u_i,w)$ give the same
initial data $(P_Nu_i,P_Nw)$ in \eqref{rank}, since $P_Nh_N=0$
by \eqref{pair}. By uniqueness they give a single rank-$N$
Galerkin trajectory. Fix $0<s<B_0$. On $[s,B_0]$ we apply
Lemma~\ref{lem:restart} to each PDE solution and this common
trajectory. The triangle inequality gives
\[
 \sup_{s\le\theta\le B_0}(\nm p_h+\nm z_h)\le C_s R_{N,\ep}.
\]
Since $\ep M^d\to0$, we have
$R_{N,\ep}=O(M^{-h-d-1})=o(\sqrt{\omega_N}/M)$ for $h,d\ge1$.
The free tail is exponentially small on this late interval.
Letting $s\downarrow0$ after $N\to\infty$ proves
\begin{equation}\label{repl}
 |z-H_N|_{-2}=o(\sqrt{\omega_N}/M).
\end{equation}

\step{2}{Comparison with the stationary fast response}
Put $b_i=f_v(U(w),w,0)$, $a_b=f_u(U(w),w,0)$ and
$p_i=-\lin_b^{-1}(b_i H_N)$. By selfadjointness and
\eqref{DU} at index zero, $\lin_b^{-1}:X^{-2}\to X^0$ is
bounded, also for $h=1$. Since $b_i$ is smooth, this gives
\[
 \nm{p_i}_0\le C \alpha_N M^{-1}e^{-M\theta},\qquad
 \nm{(p_i)_\theta}_0\le C \alpha_N e^{-M\theta}.
\]
The equation for $p-p_i$ has linear part $\Delta+a_1$ and
source
\begin{equation}\label{ellsource}
 b_1(z-H_N)+(b_1-b_i)H_N+(a_1-a_b)p_i-\ep(p_i)_\theta .
\end{equation}
By \eqref{repl} and the multiplier decomposition in Step~1,
the first term is $o(\sqrt{\omega_N}/M)$ in $L^2_\theta X^{-2}$.
For the $O_X(\ep)$ part of the multiplier we use the $X^0$ bound
and $\ep M\to0$. The last term has $L^2_\theta X^0$ norm
$O(\ep\sqrt{\omega_N})=o(\sqrt{\omega_N}/M)$.

For the middle terms, at each fixed $x=M\theta>0$ the
unperturbed fast field tends to $U(w)$ in $X^2$ since
$t=x/(\ep M)\to\infty$, by \eqref{strip} and smooth interpolation.
The perturbed fast field has the same limit. In fact both
field differences tend uniformly to zero in $X^0$ by
\eqref{waveactual} and stable convolution. They are bounded in
$X$, so their reaction differences tend to zero in $X^{1/2}$
by interpolation. The initial fast difference is zero.
Convolution on the mean-zero space from $X^{1/2}$ to $X^2$
has integrable singularity $t^{-3/4}$ in \eqref{heat}. This
gives convergence of $p$ to zero in $X^2$, since the mean is
already controlled. The two slow fields tend to $w$ uniformly
in space at each such $x$. Thus the smooth part of $b_1-b_i$
tends to zero in $X^2$, and $a_1-a_b$ tends to zero in
supremum norm. Since
$\nm{H_N}_{-2}+\nm{p_i}_0\le C\alpha_N M^{-1}e^{-x}$, dominated
convergence in $x$ shows that both middle terms of
\eqref{ellsource} are $o(\sqrt{\omega_N}/M)$ in
$L^2_\theta X^{-2}$. Indeed the $O_X(\ep)$ part of $b_1-b_i$
costs at most $C\ep |H_N|_0=O(\ep\sqrt{\omega_N})$, which
suffices since $\ep M\to0$.

We split off the homogeneous evolution of $-p_i(0)$ under
$\Delta+a_1$. Its $L^2_\theta X^0$ norm is bounded by
$C\sqrt\ep\,\alpha_N/M=o(\sqrt{\omega_N}/M)$ by
\eqref{fastdecay} and $\ep M\to0$. For the remaining solution
$y$ with zero initial data we apply \eqref{forcedbound}
with $F_0$ equal to the source \eqref{ellsource} plus
$(a_1+\gamma_b)y$. Absorbing the latter term as in Step~1
gives $|p-p_i|_0=o(\sqrt{\omega_N}/M)$. We next replace the elliptic
inverse on the two high modes by its leading multiplier,
obtaining
\begin{equation}\label{ellwave}
 |p-M^{-1}b_i H_N|_0=o(\sqrt{\omega_N}/M).
\end{equation}
To justify the last replacement, the resolvent identity
shows that $-\lin_b^{-1}-(1-\Delta)^{-1}$ maps $X^{-4}$
to $X^0$ on this smooth background. Acting on $b_i H_N$
and multiplying by $M$ therefore gives a term of norm
$O(\alpha_N M^{-1}e^{-M\theta})$ in $X^0$.
On $b_i e_N$ or $b_i e_{N+m}$ the multiplier
$M/(1+\mu_j)$ of the remaining operator tends to one for each
fixed shift of frequency. Shifts of size below $N/2$ have
bounded multipliers. The other shifts have negligible $X^0$
contribution even after multiplication by $M$, by the rapid
Fourier decay of $b_i$. This proves \eqref{ellwave} after
integration.

\step{3}{The quadratic terms of index $d$}
In \eqref{pairsource} all second derivatives of index less
than $d$ vanish at zero parameter on the entire segment.
By \eqref{gain1} their contribution in $L^1_\theta X^{-1}$ is
$O(\ep\omega_N)=o(\omega_N M^{-d})$. Terms of higher index
are negligible since $|p|_0\le C\sqrt{\omega_N}/M$. For
index $d$ we use \eqref{ellwave} and
$|z-H_N|_0=o(\sqrt{\omega_N})$. By Step~2 the derivatives on
the segment converge to their stationary values at each $x>0$.
With the weight $e^{-2x}$ from the heat evolution, we thus
obtain the leading source on the early interval,
\[
 \frac{\binom{2}{d}}{2M^d}
 \big((\partial_d f)b_i^d H_N^2,\ Q((\partial_d g)b_i^d H_N^2)\big)
\]
up to $o(\omega_N M^{-d})$ in $L^1_\theta X^{-1}$.
The late quadratic source is $O_{X^h}(R_{N,\ep}^2)$ by
Lemma~\ref{lem:restart}. This is $o_{X^h}(\omega_N M^{-d})$.
Since $\ep M\to0$, we now apply \eqref{pairlimit} with
$\cI(\infty)$ in \eqref{kernel}. This gives \eqref{restartwave}
with $\sigma=\omega_N M^{-d}$ and $e=I_m^{(d)}(w)$, proving
\eqref{higherpair}.
\end{proof}

It is essential to retain the constant term of $d_m$ in
these formulas. In \eqref{Im} we multiply by spatially varying
coefficients and, in the second term, apply $\lin_b^{-1}$
before projecting with $Q$. A constant input to these operations
can therefore contribute to the nonconstant output.
\section{Optimal resolution at arbitrary accuracy}\label{optimal}

In Theorem~\ref{thm:waves} we add $h_N$ either to $w$ or to
$u_i$. In each comparison the two PDE inputs have the same
projections $(P_N u_i,P_N w)$. To obtain a lower bound for
time prediction when $d<\infty$, we must find a smooth slow
background $w$ and a frequency difference $m\ge1$ for which the
time response in \eqref{slowdetect} is nonzero. Since
$D\mathfrak T(b_0)=0$, the constant background cannot serve
this purpose.

\subsection{Detection of a low frequency}
The direct contribution to \eqref{Im} and the contribution
through the elliptic inverse could cancel in the time derivative.
We first determine what such cancellation for every nearby
smooth $w$ and every $m$ would imply about the reactions.

\begin{lemma}\label{lem:detect}
Fix $i\in\{0,1,2\}$. If $i>0$, assume that $g_{vv}$ is locally
zero.
If
\[
 D\mathfrak T(w)[I_m^{(i)}(w)]=0
\]
for all $m\ge1$ and all smooth $w$ of mean $b_0$ in some
$X^h$ neighborhood of $b_0$, then $\partial_i g$ is locally
zero and at least one of $\partial_i f,g_u$ is locally zero.
The assertion remains valid on omitting both factors $f_v^i$
from \eqref{Im}.
\end{lemma}

In Appendix~\ref{app:detect} we represent $D\mathfrak T(w)$
on mean-zero directions by a mean-zero density $A_w$.
Varying $m$ gives \eqref{polid}, a pointwise identity
$(\partial_i g)A_w=(\partial_i f)B_w$ with
$B_w=\lin_b^{-1}(g_u A_w)$. Using \eqref{curv} and \eqref{mult},
we vary the four traces in \eqref{traces} independently at one
endpoint and deduce local vanishing of $\partial_i g$.
Then \eqref{obs} specifies where $B_w$ must vanish.
By varying an equilibrium on an interior interval, we test
the source $g_u A_w$ separately. This allows $\partial_i f$
and $g_u$ to be flat at the entrance and to have disjoint
nonzero sets.

\subsection{Two inputs with identical projections}
For a lower bound we add a pair of slow modes to an input
$(U(w),w)$ that is stationary for the frozen fast equation.
If $d>0$, we also need a pair of fast modes. The two pairs
may require different backgrounds.

In Figure~\ref{fig:projection}(a) we take $(p,z)=(0,h_N)$
or $(h_N,0)$ with $h_N$ from \eqref{pair}. Thus both inputs
give the same data to any rule in \eqref{minimax}.
If their PDE exit times are $\theta_0,\theta_1$, the common
prediction $\widehat\theta$ satisfies
$\max_{i=0,1}|\widehat\theta-\theta_i|\ge|\theta_1-\theta_0|/2$,
regardless of their order. For $d=1,2$, panel~(b) compares
the two terms of the worst-case scale \eqref{rates}.
When $\ep q_N^d\to0$ we use the slow pair. We use the fast
pair along subsequences on which $\ep q_N^d$ has a positive
or infinite limit.
For $d=0$ the slow pair suffices throughout.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,
    axis/.style={draw=black!75,thin},guide/.style={black!55,densely dotted}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,112,103}
 \node[anchor=west] at (-.56,4.04) {\textbf{(a)}\quad One prediction for two PDE inputs};
 \node (L) at (1,3.26) {$(U(w),w)$};
 \node (R) at (9.95,3.26) {$(U(w),w)+(p,z)$};
 \node (C) at (4.40,2.08) {$(P_N U(w),P_N w)$};
 \draw[->,pine,line width=.68pt] (L.east) -- (C.north west);
 \draw[->,pine,line width=.68pt] (R.west) -- (C.north east);
 \node[pine] at (4.78,3.23) {Project};
 \draw[->,pine,dashed,line width=.85pt] (C.south) -- (4.40,.74)
       node[midway,right] {Predict};
 \draw[->,river,line width=.78pt] (L.south) -- (1,.61) node[midway,right] {PDE};
 \draw[->,river,line width=.78pt] (R.south) -- (9.95,.61) node[midway,left] {PDE};
 \draw[axis,->] (.22,0) -- (11.12,0) node[right,black] {$\theta$};
 \fill[river] (1,0) circle (.078);
 \fill[river] (9.95,0) circle (.078);
 \node[above,river] at (1,.05) {$\theta_0$};
 \node[above,river] at (9.95,.05) {$\theta_1$};
 \draw[pine,fill=white,line width=.95pt] (4.33,-.07) rectangle (4.47,.07);
 \node[above,pine] at (4.40,.05) {$\widehat\theta$};
 \draw[guide] (1,-.11) -- (1,-.63);
 \draw[guide] (9.95,-.11) -- (9.95,-.63);
 \draw[<->] (1,-.41) -- (9.95,-.41)
       node[midway,fill=white,inner sep=2pt] {$|\theta_1-\theta_0|$};
 \node[anchor=west] at (-.56,-1.13) {\textbf{(b)}\quad Fractions of $R_{N,\varepsilon}$ for $d=1,2$};
 \begin{scope}[shift={(.87,-4.17)}]
   \draw[axis] (0,2.51) -- (0,0) -- (9.44,0);
   \foreach \y/\s in {0/0,1.215/{\tfrac12},2.43/1}{
      \draw[axis] (0,\y) -- ++(-.07,0) node[left] {$\s$};
   }
   \foreach \x/\s in {0/{10^{-2}},2.36/{10^{-1}},4.72/1,7.08/{10},9.44/{10^2}}{
      \draw[axis] (\x,0) -- ++(0,-.07) node[below] {$\s$};
   }
   \draw[guide] (0,1.215) -- (4.72,1.215) -- (4.72,0);
   \draw[river,line width=1.06pt] plot coordinates {
   (0.00000,2.40594) (0.09440,2.40364) (0.18880,2.40113) (0.28320,2.39838)
   (0.37760,2.39538) (0.47200,2.39209) (0.56640,2.38849) (0.66080,2.38456)
   (0.75520,2.38027) (0.84960,2.37558) (0.94400,2.37046) (1.03840,2.36487)
   (1.13280,2.35877) (1.22720,2.35211) (1.32160,2.34486) (1.41600,2.33696)
   (1.51040,2.32836) (1.60480,2.31901) (1.69920,2.30883) (1.79360,2.29778)
   (1.88800,2.28578) (1.98240,2.27276) (2.07680,2.25866) (2.17120,2.24340)
   (2.26560,2.22690) (2.36000,2.20909) (2.45440,2.18988) (2.54880,2.16920)
   (2.64320,2.14697) (2.73760,2.12312) (2.83200,2.09756) (2.92640,2.07023)
   (3.02080,2.04108) (3.11520,2.01004) (3.20960,1.97708) (3.30400,1.94215)
   (3.39840,1.90525) (3.49280,1.86637) (3.58720,1.82552) (3.68160,1.78273)
   (3.77600,1.73806) (3.87040,1.69159) (3.96480,1.64341) (4.05920,1.59364)
   (4.15360,1.54243) (4.24800,1.48992) (4.34240,1.43631) (4.43680,1.38180)
   (4.53120,1.32659) (4.62560,1.27091) (4.72000,1.21500) (4.81440,1.15909)
   (4.90880,1.10341) (5.00320,1.04820) (5.09760,0.99369) (5.19200,0.94008)
   (5.28640,0.88757) (5.38080,0.83636) (5.47520,0.78659) (5.56960,0.73841)
   (5.66400,0.69194) (5.75840,0.64727) (5.85280,0.60448) (5.94720,0.56363)
   (6.04160,0.52475) (6.13600,0.48785) (6.23040,0.45292) (6.32480,0.41996)
   (6.41920,0.38892) (6.51360,0.35977) (6.60800,0.33244) (6.70240,0.30688)
   (6.79680,0.28303) (6.89120,0.26080) (6.98560,0.24012) (7.08000,0.22091)
   (7.17440,0.20310) (7.26880,0.18660) (7.36320,0.17134) (7.45760,0.15724)
   (7.55200,0.14422) (7.64640,0.13222) (7.74080,0.12117) (7.83520,0.11099)
   (7.92960,0.10164) (8.02400,0.09304) (8.11840,0.08514) (8.21280,0.07789)
   (8.30720,0.07123) (8.40160,0.06513) (8.49600,0.05954) (8.59040,0.05442)
   (8.68480,0.04973) (8.77920,0.04544) (8.87360,0.04151) (8.96800,0.03791)
   (9.06240,0.03462) (9.15680,0.03162) (9.25120,0.02887) (9.34560,0.02636)
   (9.44000,0.02406)};
   \draw[clay,dashed,line width=1.06pt] plot coordinates {
   (0.00000,0.02406) (0.09440,0.02636) (0.18880,0.02887) (0.28320,0.03162)
   (0.37760,0.03462) (0.47200,0.03791) (0.56640,0.04151) (0.66080,0.04544)
   (0.75520,0.04973) (0.84960,0.05442) (0.94400,0.05954) (1.03840,0.06513)
   (1.13280,0.07123) (1.22720,0.07789) (1.32160,0.08514) (1.41600,0.09304)
   (1.51040,0.10164) (1.60480,0.11099) (1.69920,0.12117) (1.79360,0.13222)
   (1.88800,0.14422) (1.98240,0.15724) (2.07680,0.17134) (2.17120,0.18660)
   (2.26560,0.20310) (2.36000,0.22091) (2.45440,0.24012) (2.54880,0.26080)
   (2.64320,0.28303) (2.73760,0.30688) (2.83200,0.33244) (2.92640,0.35977)
   (3.02080,0.38892) (3.11520,0.41996) (3.20960,0.45292) (3.30400,0.48785)
   (3.39840,0.52475) (3.49280,0.56363) (3.58720,0.60448) (3.68160,0.64727)
   (3.77600,0.69194) (3.87040,0.73841) (3.96480,0.78659) (4.05920,0.83636)
   (4.15360,0.88757) (4.24800,0.94008) (4.34240,0.99369) (4.43680,1.04820)
   (4.53120,1.10341) (4.62560,1.15909) (4.72000,1.21500) (4.81440,1.27091)
   (4.90880,1.32659) (5.00320,1.38180) (5.09760,1.43631) (5.19200,1.48992)
   (5.28640,1.54243) (5.38080,1.59364) (5.47520,1.64341) (5.56960,1.69159)
   (5.66400,1.73806) (5.75840,1.78273) (5.85280,1.82552) (5.94720,1.86637)
   (6.04160,1.90525) (6.13600,1.94215) (6.23040,1.97708) (6.32480,2.01004)
   (6.41920,2.04108) (6.51360,2.07023) (6.60800,2.09756) (6.70240,2.12312)
   (6.79680,2.14697) (6.89120,2.16920) (6.98560,2.18988) (7.08000,2.20909)
   (7.17440,2.22690) (7.26880,2.24340) (7.36320,2.25866) (7.45760,2.27276)
   (7.55200,2.28578) (7.64640,2.29778) (7.74080,2.30883) (7.83520,2.31901)
   (7.92960,2.32836) (8.02400,2.33696) (8.11840,2.34486) (8.21280,2.35211)
   (8.30720,2.35877) (8.40160,2.36487) (8.49600,2.37046) (8.59040,2.37558)
   (8.68480,2.38027) (8.77920,2.38456) (8.87360,2.38849) (8.96800,2.39209)
   (9.06240,2.39538) (9.15680,2.39838) (9.25120,2.40113) (9.34560,2.40364)
   (9.44000,2.40594)};
   \draw[black,fill=white,line width=.86pt] (4.72,1.215) circle (.071);
   \node[river] at (1.96,1.75) {$r_{N,d}/R_{N,\varepsilon}$};
   \node[clay] at (7.62,1.75) {$\varepsilon q_N^{-h-1}/R_{N,\varepsilon}$};
   \node at (4.72,-.80) {Ratio $\varepsilon q_N^d$};
 \end{scope}
\end{tikzpicture}
 \caption{Two inputs with the same projection. (a) One
 possible ordering of the prediction and the two PDE exits,
 schematically. (b) The two terms of \eqref{rates} divided by
 their sum, plotted against the ratio of fast to slow.}
 \label{fig:projection}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
The upper bounds follow from Proposition~\ref{prop:propagation},
\eqref{early} and \eqref{contactcomp}. The Galerkin time itself
is an admissible rule in \eqref{minimax}. For the lower bounds
we construct pairs of indistinguishable inputs, select a pair
according to the relative rates of the limits and then compare
the simultaneous trajectories.

\step{1}{Nonzero time changes}
In every sufficiently small neighborhood of $b_0$ we can find
a smooth $w$ of mean $b_0$ and an integer $m\ge1$ such that
\begin{equation}\label{slowdetect}
 D\mathfrak T(w)[I_m^{(d)}(w)]\ne0 .
\end{equation}
Indeed, otherwise Lemma~\ref{lem:detect} would contradict
\eqref{test} at $i=d$. When $d>0$, the hypothesis on $g_{vv}$
in that lemma follows from the failure of \eqref{test} at $i=0$.
We choose $w$ close enough that $(U(w),w)$ is interior to
$\cA_h$ relative to the prescribed mean. With this $m$ fixed,
we compare $(U(w),w)$ and $(U(w),w+h_N)$ for a sufficiently
small fixed $\alpha$ in \eqref{pair}.
The fast inputs agree, and $P_N h_N=0$.

Write $M=\mu_N$ as in \eqref{pair}. For $d=0$, \eqref{slowpair}
gives a nonzero limit for the time separation divided by $\omega_N$
along every joint sequence on this stationary background.
Indeed, every subsequence has a
further subsequence along which $\ep M$ converges in $[0,\infty]$,
and the limit is independent of this choice because
$\mathcal J_m(\lambda)=I_m^{(0)}(w)$ for every $\lambda$.
For $d=1,2$, \eqref{higherpair} gives a nonzero limit for the
time separation divided by $\omega_N M^{-d}$ when $\ep M^d\to0$.

If $d=1,2$, then $g_{vv}$ is locally zero, $g_u$ is not locally
zero, and $f_{uu}>0$. We apply Lemma~\ref{lem:detect} with
$i=2$, omitting both factors $f_v^i$ in \eqref{Im}.
There is a smooth stationary background, possibly with a
different $w$ and $m$, for which
\begin{equation}\label{fastdetect}
 D\mathfrak T(w)\left[\tfrac12 Q\left(
   g_{uu}d_m-g_u\lin_b^{-1}(f_{uu}d_m)\right)\right]\ne0 .
\end{equation}
At this background the direction is $B_{m,2}(0)/2$.
For the inputs $(U(w),w)$ and $(U(w)+h_N,w)$, \eqref{fastpair}
gives a nonzero limiting time separation in units of
$\ep\omega_N$ along every joint sequence.

\step{2}{A lower bound independent of the relative rate}
Every rule based on the two projections returns the same number
on both inputs of a pair. By the triangle inequality at least
one error is half the time separation or larger. For $d=0$ this
gives the order $R_{N,\ep}\asymp\omega_N$.

For $d=1,2$ suppose that the lower bound fails with constants
independent of $N,\ep$. We could then find a joint sequence
along which the optimized error divided by $R_{N,\ep}$ tends
to zero. Passing to a subsequence, we may assume that $\ep M^d$
has a limit in $[0,\infty]$. If the limit is zero, then
$R_{N,\ep}\asymp\omega_N M^{-d}$ and the slow pair from
\eqref{slowdetect} gives a contradiction. If the limit is
positive or infinite, then $R_{N,\ep}\asymp\ep\omega_N$ and
the fast pair from \eqref{fastdetect} gives a contradiction.

This proves \eqref{minimax}, hence the lower bound for the
Galerkin time. The bounds for the slow field and the triple
follow from \eqref{clock}. For fixed sufficiently large $N$,
$\theta_{e,N}\to T_N$ and $\theta_{e,\infty}\to T_\infty$
uniformly on the ball by \eqref{expansion}. Letting $\ep\downarrow0$
in the uniform time bounds therefore gives the two-sided
estimate for $T_N-T_\infty$ in supremum norm.

\step{3}{Simultaneous trajectories}
At the initial time a single omitted fast mode with a fixed
small $X^h$ norm gives the lower bound $c q_N^{(j-h)/2}$.
At the earlier hit, consider the mean of the other trajectory.
If it is below $\rho/2$, the gap is at least $\rho/2$. Otherwise
the trajectory is already on its final increasing segment,
since the mean stays below $\rho/2$ before this segment by
our choice of radii, \eqref{track} and \eqref{inner}. On
$[\rho/2,\rho]$ its fast-time speed has a positive lower bound
by \eqref{increasing} and $|a_*|<\rho/4$. Integrating up to
the later hit gives, in either case,
\begin{equation}\label{earlier}
 \cD_{N,j}^\ep\ge c\min\{1,|\theta_{e,N}-\theta_{e,\infty}|/\ep\}.
\end{equation}
Taking the supremum and combining the two bounds proves
\eqref{sharp}.
\end{proof}

\subsection{Uniform accuracy and fixed inputs}
The perturbation $h_N$ in Step~1 of the proof of
Theorem~\ref{thm:sharp} varies with $N$. We now ask when a
single input can violate a prescribed tolerance along a
subsequence. Two facts are essential. The response remains
nonzero in a neighborhood of the chosen background, and the
tail estimates improve on compact sets.

\begin{proof}[Proof of Theorem~\ref{thm:targets}]
We establish the uniform criterion first. For the fixed-input
criterion we prove sufficiency on compact sets and necessity by
a category argument.

\par\noindent\textbf{Uniform criterion \eqref{uniform}.}
For exit errors the equivalence follows from \eqref{sharp}.
For simultaneous errors we also use the fact that, as
$\tau\to0$, $\min(1,R_{N,\ep}/\ep)=o(\tau)$ is equivalent to
$R_{N,\ep}/\ep=o(\tau)$.

\par\noindent\textbf{Sufficiency in \eqref{fixed}.}
For exit errors the assertion follows from \eqref{compact}.
For simultaneous errors suppose
$q_N^{(j-h)/2}+R_{N,\ep}/\ep=O(\tau)$. On a compact set
\eqref{earlycompact} gives $o(\tau)$ up to $\theta_b$.
After $\theta_b$, Proposition~\ref{prop:propagation} with
\eqref{sigsmall} gives $O(\sigma/\ep)=o(\tau)$. This includes
every fixed input, since a singleton is compact.

\par\noindent\textbf{Necessity in \eqref{fixed}.}
Suppose first that $R_{N,\ep}/\tau$ is unbounded. We pass
to a subsequence along which this ratio tends to infinity.
With $M=\mu_N$, we may also assume that the following limit
exists in $[0,\infty]$,
\[
 \lambda=
 \begin{cases}
  \lim\ep M,&d=0,\\
  \lim\ep M^d,&d=1,2.
 \end{cases}
\]
We claim that there is a nonempty open set of admissible inputs
in which every smaller open ball $B$ has the following property.
For all sufficiently large indices of the subsequence, $B$
contains two inputs with identical projections whose slow exit
times differ by at least $c_B R_{N,\ep}$ for some $c_B>0$
independent of the index.

As in Step~1 of the proof of Theorem~\ref{thm:sharp}, we start
at a background $(U(w),w)$. For $d=0$ we choose $w,m$ by
\eqref{slowdetect} and apply \eqref{slowpair} at the selected
limit $\lambda$. For $d=1,2$ and $\lambda=0$ we choose
$w,m$ by \eqref{slowdetect} and apply \eqref{higherpair}.
In both cases we perturb the slow field.
For $d=1,2$ and $\lambda\in(0,\infty]$ we
choose $w,m$ by \eqref{fastdetect} and perturb the fast field
as in \eqref{fastpair}.

With $m$ fixed, the limiting time response in each case is
continuous in both inputs in $X^h$. Indeed, the integrals
\eqref{inject} and \eqref{Jm} have uniformly exponentially
decaying tails by \eqref{fastdecay} and the weight $e^{-2x}$,
respectively. Continuous dependence of the frozen flow, the
inverses in \eqref{DU} and \eqref{stationaryI}, and the
expressions \eqref{Bms} and \eqref{Im} give continuity of the
directions. We then apply Lemma~\ref{lem:stop}.

The response therefore stays nonzero in an open neighborhood
of $(U(w),w)$. By density each smaller ball $B$ contains a smooth
input $(\tilde u_i,\tilde w)$. We add $h_N$ to the chosen component,
fixing $\alpha>0$ small enough that the perturbed input remains
in $B$. Theorem~\ref{thm:waves} applies even when
$\tilde u_i\ne U(\tilde w)$, which proves the claim.

Index the subsequence by $n$ and denote the absolute Galerkin
time error and the tolerance by $e_n$ and $\tau_n$. In this
neighborhood the sets
\[
 \bigcup_{n\ge J}\{(u_i,w): e_n>K\tau_n\},
                    \qquad J,K\in\N,\quad J,K\ge1,
\]
are open by continuous dependence at transverse hits. They are
also dense. Indeed, in any such $B$ the two inputs have the same
Galerkin prediction, so at least one error is at least
$c_B R_{N,\ep}/2$. Along the subsequence this exceeds $K\tau_n$
for all sufficiently large $n$. The neighborhood is open in
the affine Hilbert space of inputs of prescribed mean, hence
is a Baire space. The intersection over $J,K$ is dense and
residual there, and every input in the intersection satisfies
$\limsup e_n/\tau_n=\infty$. The conclusion for the slow
field and the triple follows from \eqref{clock}.

For simultaneous errors the scale in \eqref{fixed} is
$\mathfrak s=q_N^{(j-h)/2}+R_{N,\ep}/\ep$.
If $R_{N,\ep}/(\ep\tau)$ is unbounded,
we repeat the time argument with tolerance $\ep\tau$ and use
\eqref{earlier}. If $q_N^{(j-h)/2}/\tau$ is unbounded, we
choose a pair of cosine polynomials in each smaller ball and
add a single omitted fast mode of fixed small $X^h$ norm.
At all sufficiently large ranks the initial error is a positive
multiple of $q_N^{(j-h)/2}$, so the same open dense set argument
applies at time zero. These alternatives exhaust the ways
$\mathfrak s/\tau$ can be unbounded in \eqref{fixed}.
\end{proof}

Figure~\ref{fig:resolution} shows what happens for the single
smooth entrance of Figure~\ref{fig:fields} at fixed $\ep$.
Rank 3 retains all of $w$, yet it misses the third slow
coefficient generated during the passage
(Figure~\ref{fig:amplitudes}). Relative to rank 24 the slow
exit times differ by about $6.54\cdot10^{-9}$ and the slow
exit fields by $1.87\cdot10^{-4}$ in $H^1$.
By \eqref{clock} only the mean of their difference is determined
by the time shift. Panel (c) displays the spatial variation
that remains. The distances for these particular data do not
measure the worst case in \eqref{sharp}.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  axis/.style={black!80,line width=.43pt},
  guide/.style={black!33,line width=.33pt},
  uline/.style={ocean,line width=1.10pt,line join=round},
  vline/.style={rust,line width=1.12pt,dash pattern=on 4pt off 2pt,line join=round},
  other/.style={forest,line width=1.04pt,dash pattern=on 5pt off 1.7pt on 1pt off 1.7pt},
  still/.style={black!75,line width=.84pt,densely dotted}]
 \definecolor{ocean}{RGB}{19,86,159}
 \definecolor{rust}{RGB}{191,65,17}
 \definecolor{forest}{RGB}{0,119,99}
 \draw[axis] (0,0) -- (5.42,0);
 \draw[axis] (0,0) -- (0,3.48);
 \draw[axis] (0.6775,0) -- (0.6775,-0.065);
 \node[inner sep=1pt,anchor=north] at (0.6775,-0.105) {$1$};
 \draw[axis] (2.0325,0) -- (2.0325,-0.065);
 \node[inner sep=1pt,anchor=north] at (2.0325,-0.105) {$2$};
 \draw[axis] (3.3875,0) -- (3.3875,-0.065);
 \node[inner sep=1pt,anchor=north] at (3.3875,-0.105) {$3$};
 \draw[axis] (4.7425,0) -- (4.7425,-0.065);
 \node[inner sep=1pt,anchor=north] at (4.7425,-0.105) {$4$};
 \draw[axis] (-0.065,0) -- (0,0);
 \node[inner sep=1pt,anchor=east] at (-0.09,0) {$10^{-11}$};
 \draw[axis] (-0.065,0.773333) -- (0,0.773333);
 \node[inner sep=1pt,anchor=east] at (-0.09,0.773333) {$10^{-9}$};
 \draw[axis] (-0.065,1.546667) -- (0,1.546667);
 \node[inner sep=1pt,anchor=east] at (-0.09,1.546667) {$10^{-7}$};
 \draw[axis] (-0.065,2.32) -- (0,2.32);
 \node[inner sep=1pt,anchor=east] at (-0.09,2.32) {$10^{-5}$};
 \draw[axis] (-0.065,3.093333) -- (0,3.093333);
 \node[inner sep=1pt,anchor=east] at (-0.09,3.093333) {$10^{-3}$};
 \draw[guide] (0,0.773333) -- (5.42,0.773333);
 \draw[guide] (0,1.546667) -- (5.42,1.546667);
 \draw[guide] (0,2.32) -- (5.42,2.32);
 \draw[guide] (0,3.093333) -- (5.42,3.093333);
 \node[inner sep=1pt] at (2.71,-0.72) {Rank $n$};
 \node[inner sep=1pt] at (2.71,3.92) {(a) $|\theta_{e,n}-\theta_{e,24}|$};
 \draw[black!48,line width=.6pt] (0.6775,0) -- (0.6775,2.965389);
 \fill[forest] (0.6775,2.965389) circle (0.071cm);
 \node[inner sep=1pt] at (0.6775,3.255389) {$+$};
 \draw[black!48,line width=.6pt] (2.0325,0) -- (2.0325,2.154444);
 \fill[forest] (2.0325,2.154444) circle (0.071cm);
 \node[inner sep=1pt] at (2.0325,2.444444) {$-$};
 \draw[black!48,line width=.6pt] (3.3875,0) -- (3.3875,1.088609);
 \fill[forest] (3.3875,1.088609) circle (0.071cm);
 \node[inner sep=1pt] at (3.3875,1.378609) {$+$};
 \draw[black!48,line width=.6pt] (4.7425,0) -- (4.7425,0.320663);
 \fill[forest] (4.7425,0.320663) circle (0.071cm);
 \node[inner sep=1pt] at (4.7425,0.610663) {$+$};
 \draw[axis] (7.25,0) -- (12.67,0);
 \draw[axis] (7.25,0) -- (7.25,3.48);
 \draw[axis] (7.637143,0) -- (7.637143,-0.065);
 \node[inner sep=1pt,anchor=north] at (7.637143,-0.105) {$1$};
 \draw[axis] (8.411429,0) -- (8.411429,-0.065);
 \node[inner sep=1pt,anchor=north] at (8.411429,-0.105) {$2$};
 \draw[axis] (9.185714,0) -- (9.185714,-0.065);
 \node[inner sep=1pt,anchor=north] at (9.185714,-0.105) {$3$};
 \draw[axis] (9.96,0) -- (9.96,-0.065);
 \node[inner sep=1pt,anchor=north] at (9.96,-0.105) {$4$};
 \draw[axis] (10.734286,0) -- (10.734286,-0.065);
 \node[inner sep=1pt,anchor=north] at (10.734286,-0.105) {$5$};
 \draw[axis] (11.508571,0) -- (11.508571,-0.065);
 \node[inner sep=1pt,anchor=north] at (11.508571,-0.105) {$6$};
 \draw[axis] (12.282857,0) -- (12.282857,-0.065);
 \node[inner sep=1pt,anchor=north] at (12.282857,-0.105) {$7$};
 \draw[axis] (7.185,0) -- (7.25,0);
 \node[inner sep=1pt,anchor=east] at (7.16,0) {$10^{-10}$};
 \draw[axis] (7.185,0.696) -- (7.25,0.696);
 \node[inner sep=1pt,anchor=east] at (7.16,0.696) {$10^{-8}$};
 \draw[axis] (7.185,1.392) -- (7.25,1.392);
 \node[inner sep=1pt,anchor=east] at (7.16,1.392) {$10^{-6}$};
 \draw[axis] (7.185,2.088) -- (7.25,2.088);
 \node[inner sep=1pt,anchor=east] at (7.16,2.088) {$10^{-4}$};
 \draw[axis] (7.185,2.784) -- (7.25,2.784);
 \node[inner sep=1pt,anchor=east] at (7.16,2.784) {$10^{-2}$};
 \draw[axis] (7.185,3.48) -- (7.25,3.48);
 \node[inner sep=1pt,anchor=east] at (7.16,3.48) {$10^{0}$};
 \draw[guide] (7.25,0.696) -- (12.67,0.696);
 \draw[guide] (7.25,1.392) -- (12.67,1.392);
 \draw[guide] (7.25,2.088) -- (12.67,2.088);
 \draw[guide] (7.25,2.784) -- (12.67,2.784);
 \draw[guide] (7.25,3.48) -- (12.67,3.48);
 \node[inner sep=1pt] at (9.96,-0.72) {Rank $n$};
 \node[inner sep=1pt] at (9.96,3.92) {(b) $H^1$ distance at the two hits};
 \fill[ocean] (7.552143,2.993281) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (7.803143,2.962214) -- (7.722143,3.043214) -- (7.641143,2.962214) -- (7.722143,2.881214) -- cycle;
 \fill[ocean] (8.326429,2.575733) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (8.577429,2.797751) -- (8.496429,2.878751) -- (8.415429,2.797751) -- (8.496429,2.716751) -- cycle;
 \fill[ocean] (9.100714,1.944117) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (9.351714,2.182576) -- (9.270714,2.263576) -- (9.189714,2.182576) -- (9.270714,2.101576) -- cycle;
 \fill[ocean] (9.875,1.507294) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (10.126,1.933626) -- (10.045,2.014626) -- (9.964,1.933626) -- (10.045,1.852626) -- cycle;
 \fill[ocean] (10.649286,1.021403) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (10.900286,1.53347) -- (10.819286,1.61447) -- (10.738286,1.53347) -- (10.819286,1.45247) -- cycle;
 \fill[ocean] (11.423571,0.191547) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (11.674571,0.795442) -- (11.593571,0.876442) -- (11.512571,0.795442) -- (11.593571,0.714442) -- cycle;
 \fill[ocean] (12.197857,0.138064) circle (0.059cm);
 \draw[rust,line width=.9pt,fill=white] (12.448857,0.72929) -- (12.367857,0.81029) -- (12.286857,0.72929) -- (12.367857,0.64829) -- cycle;
 \fill[ocean] (10.7,2.91) circle (0.059cm);
 \node[inner sep=1pt] at (10.97,2.91) {$u$};
 \draw[rust,line width=.9pt,fill=white] (11.701,2.91) -- (11.62,2.991) -- (11.539,2.91) -- (11.62,2.829) -- cycle;
 \node[inner sep=1pt] at (11.9,2.91) {$v$};
 \draw[axis] (0.9,-4.81) -- (11.82,-4.81);
 \draw[axis] (0.9,-4.81) -- (0.9,-2.05);
 \draw[axis] (0.9,-4.81) -- (0.9,-4.875);
 \node[inner sep=1pt,anchor=north] at (0.9,-4.915) {$-\tfrac12$};
 \draw[axis] (3.63,-4.81) -- (3.63,-4.875);
 \node[inner sep=1pt,anchor=north] at (3.63,-4.915) {$-\tfrac14$};
 \draw[axis] (6.36,-4.81) -- (6.36,-4.875);
 \node[inner sep=1pt,anchor=north] at (6.36,-4.915) {$0$};
 \draw[axis] (9.09,-4.81) -- (9.09,-4.875);
 \node[inner sep=1pt,anchor=north] at (9.09,-4.915) {$\tfrac14$};
 \draw[axis] (11.82,-4.81) -- (11.82,-4.875);
 \node[inner sep=1pt,anchor=north] at (11.82,-4.915) {$\tfrac12$};
 \draw[axis] (0.835,-4.731887) -- (0.9,-4.731887);
 \node[inner sep=1pt,anchor=east] at (0.81,-4.731887) {$-10$};
 \draw[axis] (0.835,-4.080943) -- (0.9,-4.080943);
 \node[inner sep=1pt,anchor=east] at (0.81,-4.080943) {$-5$};
 \draw[axis] (0.835,-3.43) -- (0.9,-3.43);
 \node[inner sep=1pt,anchor=east] at (0.81,-3.43) {$0$};
 \draw[axis] (0.835,-2.779057) -- (0.9,-2.779057);
 \node[inner sep=1pt,anchor=east] at (0.81,-2.779057) {$5$};
 \draw[axis] (0.835,-2.128113) -- (0.9,-2.128113);
 \node[inner sep=1pt,anchor=east] at (0.81,-2.128113) {$10$};
 \node[inner sep=1pt] at (6.36,-1.72) {(c) Rank $3$ minus rank $24$ at first exit, multiplied by $10^5$};
 \node[inner sep=1pt] at (6.36,-5.59) {$x/\pi$};
 \draw[guide] (0.9,-3.43) -- (11.82,-3.43);
 \draw[uline] plot coordinates {
   (0.9,-3.213138) (0.991,-3.213785) (1.082,-3.215723) (1.173,-3.218941) (1.264,-3.223419)
   (1.355,-3.229132) (1.446,-3.236047) (1.537,-3.244124) (1.628,-3.253315) (1.719,-3.263567)
   (1.81,-3.274822) (1.901,-3.287012) (1.992,-3.300068) (2.083,-3.313913) (2.174,-3.328466)
   (2.265,-3.343642) (2.356,-3.359353) (2.447,-3.375507) (2.538,-3.392008) (2.629,-3.408761)
   (2.72,-3.425665) (2.811,-3.442622) (2.902,-3.459531) (2.993,-3.476293) (3.084,-3.492807)
   (3.175,-3.508976) (3.266,-3.524703) (3.357,-3.539894) (3.448,-3.554457) (3.539,-3.568305)
   (3.63,-3.581354) (3.721,-3.593524) (3.812,-3.604742) (3.903,-3.614938) (3.994,-3.624049)
   (4.085,-3.632018) (4.176,-3.638794) (4.267,-3.644335) (4.358,-3.648604) (4.449,-3.651571)
   (4.54,-3.653217) (4.631,-3.653527) (4.722,-3.652496) (4.813,-3.650126) (4.904,-3.646429)
   (4.995,-3.641422) (5.086,-3.635133) (5.177,-3.627595) (5.268,-3.61885) (5.359,-3.608948)
   (5.45,-3.597946) (5.541,-3.585907) (5.632,-3.572901) (5.723,-3.559005) (5.814,-3.544299)
   (5.905,-3.528872) (5.996,-3.512816) (6.087,-3.496226) (6.178,-3.479203) (6.269,-3.46185)
   (6.36,-3.444271) (6.451,-3.426575) (6.542,-3.408869) (6.633,-3.391264) (6.724,-3.373867)
   (6.815,-3.356786) (6.906,-3.340129) (6.997,-3.323999) (7.088,-3.308498) (7.179,-3.293723)
   (7.27,-3.27977) (7.361,-3.266726) (7.452,-3.254676) (7.543,-3.243697) (7.634,-3.233861)
   (7.725,-3.225233) (7.816,-3.217869) (7.907,-3.211819) (7.998,-3.207124) (8.089,-3.203817)
   (8.18,-3.201923) (8.271,-3.201455) (8.362,-3.202422) (8.453,-3.204819) (8.544,-3.208635)
   (8.635,-3.213848) (8.726,-3.220429) (8.817,-3.228337) (8.908,-3.237526) (8.999,-3.247939)
   (9.09,-3.259512) (9.181,-3.272173) (9.272,-3.285843) (9.363,-3.300436) (9.454,-3.31586)
   (9.545,-3.332017) (9.636,-3.348804) (9.727,-3.366114) (9.818,-3.383837) (9.909,-3.401858)
   (10,-3.420062) (10.091,-3.438331) (10.182,-3.456547) (10.273,-3.474592) (10.364,-3.492349)
   (10.455,-3.509703) (10.546,-3.526541) (10.637,-3.542752) (10.728,-3.558232) (10.819,-3.572879)
   (10.91,-3.586597) (11.001,-3.599296) (11.092,-3.610893) (11.183,-3.621312) (11.274,-3.630485)
   (11.365,-3.638351) (11.456,-3.644858) (11.547,-3.649965) (11.638,-3.653636) (11.729,-3.655849)
   (11.82,-3.656588)
 };
 \draw[vline] plot coordinates {
   (0.9,-4.351292) (0.991,-4.348792) (1.082,-4.341304) (1.173,-4.328863) (1.264,-4.31153)
   (1.355,-4.289389) (1.446,-4.262546) (1.537,-4.23113) (1.628,-4.195295) (1.719,-4.155215)
   (1.81,-4.111086) (1.901,-4.063123) (1.992,-4.011563) (2.083,-3.956661) (2.174,-3.898691)
   (2.265,-3.837942) (2.356,-3.77472) (2.447,-3.709345) (2.538,-3.642152) (2.629,-3.573486)
   (2.72,-3.503703) (2.811,-3.433168) (2.902,-3.362254) (2.993,-3.291339) (3.084,-3.220805)
   (3.175,-3.151036) (3.266,-3.082418) (3.357,-3.015333) (3.448,-2.950162) (3.539,-2.887278)
   (3.63,-2.82705) (3.721,-2.769834) (3.812,-2.715977) (3.903,-2.665813) (3.994,-2.619658)
   (4.085,-2.577813) (4.176,-2.540558) (4.267,-2.508154) (4.358,-2.480836) (4.449,-2.458816)
   (4.54,-2.442279) (4.631,-2.431381) (4.722,-2.42625) (4.813,-2.426982) (4.904,-2.433641)
   (4.995,-2.446255) (5.086,-2.464823) (5.177,-2.489303) (5.268,-2.519622) (5.359,-2.555669)
   (5.45,-2.597297) (5.541,-2.644323) (5.632,-2.696528) (5.723,-2.753659) (5.814,-2.815427)
   (5.905,-2.881511) (5.996,-2.951556) (6.087,-3.025179) (6.178,-3.101967) (6.269,-3.181479)
   (6.36,-3.263251) (6.451,-3.346798) (6.542,-3.431612) (6.633,-3.517173) (6.724,-3.602945)
   (6.815,-3.688382) (6.906,-3.772935) (6.997,-3.856047) (7.088,-3.937166) (7.179,-4.015743)
   (7.27,-4.091238) (7.361,-4.163123) (7.452,-4.230887) (7.543,-4.294038) (7.634,-4.352111)
   (7.725,-4.404665) (7.816,-4.451294) (7.907,-4.491624) (7.998,-4.525322) (8.089,-4.552095)
   (8.18,-4.571692) (8.271,-4.583914) (8.362,-4.588604) (8.453,-4.585662) (8.544,-4.575036)
   (8.635,-4.55673) (8.726,-4.5308) (8.817,-4.497359) (8.908,-4.456572) (8.999,-4.408659)
   (9.09,-4.353894) (9.181,-4.292602) (9.272,-4.225158) (9.363,-4.151983) (9.454,-4.073546)
   (9.545,-3.990356) (9.636,-3.902962) (9.727,-3.811945) (9.818,-3.717921) (9.909,-3.621531)
   (10,-3.523435) (10.091,-3.424314) (10.182,-3.324859) (10.273,-3.225768) (10.364,-3.127741)
   (10.455,-3.031473) (10.546,-2.937652) (10.637,-2.846949) (10.728,-2.760017) (10.819,-2.677483)
   (10.91,-2.599946) (11.001,-2.527968) (11.092,-2.462074) (11.183,-2.402746) (11.274,-2.350416)
   (11.365,-2.305469) (11.456,-2.268235) (11.547,-2.238987) (11.638,-2.21794) (11.729,-2.205249)
   (11.82,-2.201009)
 };
 \node[inner sep=1pt,ocean] at (1.537,-2.935283) {$u$};
 \node[inner sep=1pt,rust] at (4.722,-2.811604) {$v$};
\end{tikzpicture}
 \caption{Computed differences from rank 24 at each solution's
 own exit. In (a) the signs refer to $\theta_{e,n}-\theta_{e,24}$.
 In (b) the two symbols at each rank are offset for clarity.
 Panel (c) shows signed field differences.}
 \label{fig:resolution}
\end{figure}

\section{Noncommuting limits of the normalized error}\label{limits}

The worst-case scale $R_{N,\ep}$ can be much larger than the
truncation error for a fixed smooth input. When we normalize
by the input's own tail energy as in \eqref{omega}, the leading
error can depend on how long the fast field has had to relax.
Throughout this section we take
\begin{equation}\label{example}
 f=u^2-v,\qquad g=uv^2,\qquad u_i=a_i,\qquad
 a_i\ne u_b=-\sqrt{b_0},
\end{equation}
with $a_i$ sufficiently close to $u_b$. In this section
$E^\ep=E_\infty^\ep$ and $E^0=E_\infty^0$ denote the PDE exits.
To display the dependence on the slow input $w$ near $b_0$,
we write \eqref{Jm} as
\begin{equation}\label{Jexample}
 \mathcal J_1(w,\lambda)=Q\left(2d_1\int_0^\infty
               e^{-2x}u^{\fr}(x/\lambda)\dd x\right).
\end{equation}
Here $d_1=1+e_1/\sqrt2$. The frozen fast solution starts at
$a_i$ with fixed slow field $w$. Formula \eqref{Jexample} is
\eqref{Jm} for $m=1$, since $f_{vv}=0$ and $g_{vv}=2u$.
In particular
\begin{equation}\label{Jends}
 \mathcal J_1(w,0)=Q(d_1 U(w)),\qquad \mathcal J_1(w,\infty)=a_i e_1/\sqrt2 .
\end{equation}

\subsection{Adding a single pair to a smooth background}
For both the actual and the reduced PDE exit, define the
response to $\mathcal J_1$ by
\begin{equation*}\tag{11.3a}\label{fullresponse}
 \mathcal F(\ep,w,\lambda)=
 \begin{cases}
 D_z E^\ep(a_i,w)[\mathcal J_1(w,\lambda)],&\ep>0,\\
 D_z E^0(w)[\mathcal J_1(w,\lambda)],&\ep=0.
 \end{cases}
\end{equation*}
For fixed $0<\ep_*<\ep_0$ the map in \eqref{fullresponse}
is continuous on
$[0,\ep_*]\times\mathcal W\times[0,\infty]$, where $\mathcal W$
is a sufficiently small open ball about $b_0$ in $b_0+QX^h$.
The frozen paths converge to their respective
equilibria at a common exponential rate, so $\mathcal J_1$
is continuous by dominated convergence. At $\ep=0$, continuity
of the derivative of the exit follows from \eqref{derivative}
with $p=0$ and Lemma~\ref{lem:stop}. For $\ep>0$ we use continuous
dependence of the mild solution and its variation in the specified
direction, with positive-time smoothing at the transverse hit.

To construct a single input for both orders of limits, we must
choose each rank uniformly for $0\le\ep\le\ep_*$. The next
lemma gives the approximation needed for this choice. At
$\ep=0$ we set $E_N^0(a_i,w)=E_N^0(w)$ at every rank, including
the PDE.

\begin{lemma}\label{lem:uniformpair}
Fix a cosine polynomial $w\in\mathcal W$. For fixed
$H\ge h$ and sufficiently small $\alpha>0$, put
$h_N=\alpha q_N^{-H/2}(e_N+e_{N+1})$ and
$\omega_N=\alpha^2 q_N^{-H}/\mu_N$. Then
\begin{equation}\label{uniformpair}
 \sup_{0\le\ep\le\ep_*}
 \left\|\frac{E^\ep(a_i,w+h_N)-E_N^\ep(a_i,w)}{\omega_N}
        -\mathcal F(\ep,w,\ep\mu_N)\right\|\longrightarrow0 .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{positive} on smooth inputs and \eqref{coeflow} at
zero, the error for the background $w$ alone is $O_k(q_N^{-k})$
for every $k$, uniformly on the stated interval. For $k>H+1$
this is $o(\omega_N)$. It remains to consider the response to
the added pair. By compactness it suffices to consider convergent
subsequences of parameters, with two possible types of limit.

\par\noindent\textbf{Case 1. The parameter tends to zero.}
Along a further subsequence we may assume $\ep\mu_N\to\lambda$
in $[0,\infty]$. For positive $\ep$ the assertion follows from
\eqref{slowpair} and continuity of $\mathcal F$. To include
$\ep=0$, we use continuity at each fixed $N$ from \eqref{expansion}.
We may choose positive parameters tending to zero with
$\ep\mu_N\to0$ so that the change in the numerator at rank
$N$ is smaller than $\omega_N/N$. The change after normalization
then tends to zero.

\par\noindent\textbf{Case 2. The parameter tends to $\ep'>0$.}
As $s\to0$ and $\ep\to\ep'$, we have
$\cP_\ep(B_0,s)\to\cP_{\ep'}(B_0,0)$ in operator norm from
$X^0$ pairs to $X$ pairs. For smooth directions this follows
from the mild equations for \eqref{var} and continuous dependence
on bounded time intervals. The uniform smoothing from $X^{-1}$
in Lemma~\ref{lem:kernel} extends convergence by finite projection.
The expansion \eqref{source0} holds with the same error as
$N\to\infty$ on any such positive parameter interval.
Its fast component vanishes to leading order and the slow
coefficient tends to $2a_i$ at $x=\mu_N\theta$ fixed.
Thus \eqref{pairlimit} and \eqref{duhamel}, now keeping both
components of the propagator, give the normalized restart limit
\[
 \cP_{\ep'}(B_0,0)(0,a_i e_1/\sqrt2).
\]
By the chain rule up to the hit, the exit limit is
\[
 D_z E^{\ep'}(a_i,w)[a_i e_1/\sqrt2]=\mathcal F(\ep',w,\infty).
\]
Every sequence thus has a subsequence along which the error
in \eqref{uniformpair} tends to zero. This proves uniformity.
\end{proof}

For $w=b_0$ let $a^{\fr}$ solve
$\dot a^{\fr}=(a^{\fr})^2-b_0$, $a^{\fr}(0)=a_i$.
The frozen solution is constant in space. By \eqref{Dmult}
and \eqref{fullresponse}, the $e_1$ coefficient of the slow
field in $\mathcal F(0,b_0,\lambda)$ is $l_1\mathfrak a(\lambda)$,
where
\begin{equation}\label{transition}
 \mathfrak a(\lambda)=\sqrt2\int_0^\infty e^{-2x}
          a^{\fr}(x/\lambda)\dd x,\quad
 \mathfrak a(0)=u_b/\sqrt2,\quad
 \mathfrak a(\infty)=a_i/\sqrt2 .
\end{equation}
Since $P_N h_N=0$, \eqref{uniformpair} applies to the actual
truncation error for input $w+h_N$. Sending $\ep$ to zero
first gives $l_1u_b/\sqrt2$ for this normalized coefficient,
whereas sending $N$ to infinity first gives $l_1a_i/\sqrt2$.

To distinguish the two limits in time as well, we perturb the
constant background to $w_0=b_0+\sigma e_1$. For the time
component, \eqref{DT}, \eqref{curv} and \eqref{Dmult} give
\begin{equation}\label{timesplit}
 [\mathcal F(0,w_0,\lambda)]_\theta
   =-2\sigma k_1 l_1^2\,\mathfrak a(\lambda)+o(\sigma)
        \qquad(\sigma\to0).
\end{equation}
Indeed, $\mathfrak z(w_0)=\sigma l_1 e_1+o_X(\sigma)$ and
$D\mathfrak z(w_0)[\mathcal J_1(w_0,\lambda)]\to l_1\mathfrak a(\lambda)e_1$.
Since $k_1=\mu_1^{-2}>0$ and $a_i\ne u_b$, \eqref{timesplit}
separates the time components of $\mathcal F(0,w_0,0)$ and
$\mathcal F(0,w_0,\infty)$ for all sufficiently small nonzero
$\sigma$. Their slow fields also have distinct $e_1$ coefficients
by \eqref{transition} and continuity at $b_0$. Both differences
persist in a neighborhood of $w_0$ in $\mathcal W$.

\subsection{One input for a sequence of ranks}\label{fixedconstruction}
To retain the differences in \eqref{transition} and
\eqref{timesplit} for a single input, we need the tail after
each selected pair to have $X^h$ norm $o(\omega_k)$, where
$\omega_k$ is the scale of that pair.

In Figure~\ref{fig:sampling}(a), $w_k=w_{k-1}+p_k$ with
$p_k$ supported at $N_k,N_k+1$. The first omitted pair at
rank $N_k$ is retained at rank $N_{k+1}$. Thus successive
projections select different pairs from the same input.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=stealth,axis/.style={black!75,thin}]
 \definecolor{river}{RGB}{16,86,141}
 \definecolor{clay}{RGB}{182,68,20}
 \definecolor{pine}{RGB}{0,112,103}
 \definecolor{tint}{RGB}{222,239,236}
 \node[anchor=west] at (-.52,3.51) {\textbf{(a)}\quad One slow input at the cut $N_k$};
 \fill[tint] (0,1.23) rectangle (4.55,2.72);
 \draw[axis,->] (0,1.32) -- (11.07,1.32) node[right,black] {$j$};
 \draw[densely dashed,black!80] (4.55,.88) -- (4.55,2.89);
 \foreach \x in {.28,.58,2.78,3.08}{
    \fill[black!75] (\x,1.32) circle (.066);
 }
 \foreach \x in {5.16,5.46}{
    \draw[fill=river,river] (\x,1.32) circle (.072);
 }
 \foreach \x in {8.47,8.77}{
    \draw[black!80,fill=white,line width=.8pt] (\x,1.32) circle (.070);
 }
 \node at (1.70,1.61) {$\cdots$};
 \node at (6.90,1.61) {$\cdots$};
 \node at (10.03,1.61) {$\cdots$};
 \node at (2.21,2.31) {$P_{N_k}w=w_{k-1}$};
 \node[river] at (5.66,2.31) {$p_k$};
 \node at (8.83,2.31) {Tail $w-w_k$};
 \node[below] at (.43,1.21) {$0,1$};
 \node[below] at (2.93,1.21) {$N_{k-1},N_{k-1}+1$};
 \node[below,river] at (5.50,1.21) {$N_k,N_k+1$};
 \node[below] at (8.62,1.21) {$N_{k+1},N_{k+1}+1$};
 \node[anchor=west] at (-.52,.02) {\textbf{(b)}\quad Weight per unit of $\log t$};
 \begin{scope}[shift={(.41,-3.95)}]
   \draw[axis] (0,2.85) -- (0,0) -- (10.35,0);
   \foreach \x/\s in {0/-8,1.38/-6,2.76/-4,4.14/-2,5.52/0,6.90/2,8.28/4,9.66/6}{
     \draw[axis] (\x,0) -- ++(0,-.064) node[below] {$\s$};
   }
   \foreach \y/\s in {0/0,.68/{0.1},1.36/{0.2},2.04/{0.3}}{
     \draw[axis] (0,\y) -- ++(-.068,0) node[left] {$\s$};
   }
   \draw[clay,line width=1.06pt] plot coordinates {
   (0.00000,0.24013) (0.04312,0.25502) (0.08625,0.27078) (0.12937,0.28748)
   (0.17250,0.30515) (0.21562,0.32384) (0.25875,0.34362) (0.30188,0.36452)
   (0.34500,0.38662) (0.38812,0.40995) (0.43125,0.43458) (0.47437,0.46057)
   (0.51750,0.48798) (0.56062,0.51686) (0.60375,0.54727) (0.64687,0.57928)
   (0.69000,0.61293) (0.73312,0.64828) (0.77625,0.68539) (0.81937,0.72431)
   (0.86250,0.76507) (0.90562,0.80773) (0.94875,0.85231) (0.99187,0.89884)
   (1.03500,0.94734) (1.07812,0.99781) (1.12125,1.05026) (1.16437,1.10467)
   (1.20750,1.16099) (1.25062,1.21918) (1.29375,1.27916) (1.33687,1.34084)
   (1.38000,1.40410) (1.42312,1.46880) (1.46625,1.53474) (1.50937,1.60172)
   (1.55250,1.66950) (1.59562,1.73778) (1.63875,1.80624) (1.68187,1.87451)
   (1.72500,1.94218) (1.76812,2.00878) (1.81125,2.07382) (1.85437,2.13673)
   (1.89750,2.19693) (1.94062,2.25377) (1.98375,2.30658) (2.02687,2.35464)
   (2.07000,2.39722) (2.11312,2.43357) (2.15625,2.46292) (2.19937,2.48451)
   (2.24250,2.49762) (2.28173,2.50158) (2.28563,2.50154) (2.32875,2.49564)
   (2.37187,2.47937) (2.41500,2.45226) (2.45812,2.41397) (2.50125,2.36432)
   (2.54437,2.30329) (2.58750,2.23104) (2.63062,2.14794) (2.67375,2.05459)
   (2.71687,1.95178) (2.76000,1.84056) (2.80312,1.72216) (2.84625,1.59803)
   (2.88937,1.46977) (2.93250,1.33913) (2.97562,1.20791) (3.01875,1.07798)
   (3.06187,0.95114) (3.10500,0.82913) (3.14812,0.71352) (3.19125,0.60567)
   (3.23437,0.50667) (3.27750,0.41731) (3.32062,0.33807) (3.36375,0.26910)
   (3.40687,0.21022) (3.45000,0.16098) (3.49312,0.12068) (3.53625,0.08845)
   (3.57937,0.06328) (3.62250,0.04413) (3.66562,0.02995) (3.70875,0.01974)
   (3.75187,0.01262) (3.79500,0.00780) (3.83812,0.00466) (3.88125,0.00268)
   (3.92437,0.00148) (3.96750,0.00079) (4.01063,0.00040) (4.05375,0.00019)
   (4.09687,0.00009) (4.14000,0.00004) (4.18312,0.00002) (4.22625,0.00001)
   (4.26937,0.00000) (4.31250,0.00000) (4.35562,0.00000) (4.39875,0.00000)
   (4.44187,0.00000) (4.48500,0.00000) (4.52812,0.00000) (4.57125,0.00000)
   (4.61437,0.00000) (4.65750,0.00000) (4.70062,0.00000) (4.74375,0.00000)
   (4.78687,0.00000) (4.83000,0.00000) (4.87312,0.00000) (4.91625,0.00000)
   (4.95937,0.00000) (5.00250,0.00000) (5.04562,0.00000) (5.08875,0.00000)
   (5.13187,0.00000) (5.17500,0.00000) (5.21812,0.00000) (5.26125,0.00000)
   (5.30437,0.00000) (5.34750,0.00000) (5.39062,0.00000) (5.43375,0.00000)
   (5.47687,0.00000) (5.52000,0.00000) (5.56312,0.00000) (5.60625,0.00000)
   (5.64937,0.00000) (5.69250,0.00000) (5.73562,0.00000) (5.77875,0.00000)
   (5.82187,0.00000) (5.86500,0.00000) (5.90812,0.00000) (5.95125,0.00000)
   (5.99437,0.00000) (6.03750,0.00000) (6.08062,0.00000) (6.12375,0.00000)
   (6.16687,0.00000) (6.21000,0.00000) (6.25312,0.00000) (6.29625,0.00000)
   (6.33937,0.00000) (6.38250,0.00000) (6.42562,0.00000) (6.46875,0.00000)
   (6.51187,0.00000) (6.55500,0.00000) (6.59812,0.00000) (6.64125,0.00000)
   (6.68437,0.00000) (6.72750,0.00000) (6.77062,0.00000) (6.81375,0.00000)
   (6.85687,0.00000) (6.90000,0.00000) (6.94312,0.00000) (6.98625,0.00000)
   (7.02937,0.00000) (7.07250,0.00000) (7.11562,0.00000) (7.15875,0.00000)
   (7.20187,0.00000) (7.24500,0.00000) (7.28812,0.00000) (7.33125,0.00000)
   (7.37437,0.00000) (7.41750,0.00000) (7.46062,0.00000) (7.50375,0.00000)
   (7.54687,0.00000) (7.59000,0.00000) (7.63312,0.00000) (7.67625,0.00000)
   (7.71937,0.00000) (7.76250,0.00000) (7.80562,0.00000) (7.84875,0.00000)
   (7.89187,0.00000) (7.93500,0.00000) (7.97812,0.00000) (8.02125,0.00000)
   (8.06438,0.00000) (8.10750,0.00000) (8.15062,0.00000) (8.19375,0.00000)
   (8.23687,0.00000) (8.28000,0.00000) (8.32312,0.00000) (8.36625,0.00000)
   (8.40937,0.00000) (8.45250,0.00000) (8.49562,0.00000) (8.53875,0.00000)
   (8.58188,0.00000) (8.62500,0.00000) (8.66812,0.00000) (8.71125,0.00000)
   (8.75437,0.00000) (8.79750,0.00000) (8.84062,0.00000) (8.88375,0.00000)
   (8.92687,0.00000) (8.97000,0.00000) (9.01312,0.00000) (9.05625,0.00000)
   (9.09937,0.00000) (9.14250,0.00000) (9.18562,0.00000) (9.22875,0.00000)
   (9.27187,0.00000) (9.31500,0.00000) (9.35812,0.00000) (9.40125,0.00000)
   (9.44437,0.00000) (9.48750,0.00000) (9.53062,0.00000) (9.57375,0.00000)
   (9.61687,0.00000) (9.66000,0.00000) (9.70312,0.00000) (9.74625,0.00000)
   (9.78937,0.00000) (9.83250,0.00000) (9.87562,0.00000) (9.91875,0.00000)
   (9.96187,0.00000) (10.00500,0.00000) (10.04812,0.00000) (10.09125,0.00000)
   (10.13437,0.00000) (10.17750,0.00000) (10.22063,0.00000) (10.26375,0.00000)
   (10.30687,0.00000) (10.35000,0.00000)};
   \draw[black!80,dash pattern=on 1.2pt off 1.45pt,line width=.92pt] plot coordinates {
   (0.00000,0.00456) (0.04312,0.00485) (0.08625,0.00517) (0.12937,0.00550)
   (0.17250,0.00585) (0.21562,0.00623) (0.25875,0.00663) (0.30188,0.00706)
   (0.34500,0.00751) (0.38812,0.00800) (0.43125,0.00851) (0.47437,0.00906)
   (0.51750,0.00964) (0.56062,0.01027) (0.60375,0.01093) (0.64687,0.01163)
   (0.69000,0.01238) (0.73312,0.01318) (0.77625,0.01402) (0.81937,0.01493)
   (0.86250,0.01589) (0.90562,0.01691) (0.94875,0.01800) (0.99187,0.01915)
   (1.03500,0.02039) (1.07812,0.02170) (1.12125,0.02309) (1.16437,0.02457)
   (1.20750,0.02615) (1.25062,0.02783) (1.29375,0.02962) (1.33687,0.03152)
   (1.38000,0.03354) (1.42312,0.03570) (1.46625,0.03799) (1.50937,0.04042)
   (1.55250,0.04301) (1.59562,0.04577) (1.63875,0.04870) (1.68187,0.05181)
   (1.72500,0.05513) (1.76812,0.05865) (1.81125,0.06240) (1.85437,0.06638)
   (1.89750,0.07062) (1.94062,0.07512) (1.98375,0.07991) (2.02687,0.08500)
   (2.07000,0.09041) (2.11312,0.09616) (2.15625,0.10226) (2.19937,0.10875)
   (2.24250,0.11564) (2.28563,0.12297) (2.32875,0.13074) (2.37187,0.13900)
   (2.41500,0.14776) (2.45812,0.15707) (2.50125,0.16694) (2.54437,0.17742)
   (2.58750,0.18854) (2.63062,0.20033) (2.67375,0.21283) (2.71687,0.22609)
   (2.76000,0.24013) (2.80312,0.25502) (2.84625,0.27078) (2.88937,0.28748)
   (2.93250,0.30515) (2.97562,0.32384) (3.01875,0.34362) (3.06187,0.36452)
   (3.10500,0.38662) (3.14812,0.40995) (3.19125,0.43458) (3.23437,0.46057)
   (3.27750,0.48798) (3.32062,0.51686) (3.36375,0.54727) (3.40687,0.57928)
   (3.45000,0.61293) (3.49312,0.64828) (3.53625,0.68539) (3.57937,0.72431)
   (3.62250,0.76507) (3.66562,0.80773) (3.70875,0.85231) (3.75187,0.89884)
   (3.79500,0.94734) (3.83812,0.99781) (3.88125,1.05026) (3.92437,1.10467)
   (3.96750,1.16099) (4.01063,1.21918) (4.05375,1.27916) (4.09687,1.34084)
   (4.14000,1.40410) (4.18312,1.46880) (4.22625,1.53474) (4.26937,1.60172)
   (4.31250,1.66950) (4.35562,1.73778) (4.39875,1.80624) (4.44187,1.87451)
   (4.48500,1.94218) (4.52812,2.00878) (4.57125,2.07382) (4.61437,2.13673)
   (4.65750,2.19693) (4.70062,2.25377) (4.74375,2.30658) (4.78687,2.35464)
   (4.83000,2.39722) (4.87312,2.43357) (4.91625,2.46292) (4.95937,2.48451)
   (5.00250,2.49762) (5.04173,2.50158) (5.04562,2.50154) (5.08875,2.49564)
   (5.13187,2.47937) (5.17500,2.45226) (5.21812,2.41397) (5.26125,2.36432)
   (5.30437,2.30329) (5.34750,2.23104) (5.39062,2.14794) (5.43375,2.05459)
   (5.47687,1.95178) (5.52000,1.84056) (5.56312,1.72216) (5.60625,1.59803)
   (5.64937,1.46977) (5.69250,1.33913) (5.73562,1.20791) (5.77875,1.07798)
   (5.82187,0.95114) (5.86500,0.82913) (5.90812,0.71352) (5.95125,0.60567)
   (5.99437,0.50667) (6.03750,0.41731) (6.08062,0.33807) (6.12375,0.26910)
   (6.16687,0.21022) (6.21000,0.16098) (6.25312,0.12068) (6.29625,0.08845)
   (6.33937,0.06328) (6.38250,0.04413) (6.42562,0.02995) (6.46875,0.01974)
   (6.51187,0.01262) (6.55500,0.00780) (6.59812,0.00466) (6.64125,0.00268)
   (6.68437,0.00148) (6.72750,0.00079) (6.77062,0.00040) (6.81375,0.00019)
   (6.85687,0.00009) (6.90000,0.00004) (6.94312,0.00002) (6.98625,0.00001)
   (7.02937,0.00000) (7.07250,0.00000) (7.11562,0.00000) (7.15875,0.00000)
   (7.20187,0.00000) (7.24500,0.00000) (7.28812,0.00000) (7.33125,0.00000)
   (7.37437,0.00000) (7.41750,0.00000) (7.46062,0.00000) (7.50375,0.00000)
   (7.54687,0.00000) (7.59000,0.00000) (7.63312,0.00000) (7.67625,0.00000)
   (7.71937,0.00000) (7.76250,0.00000) (7.80562,0.00000) (7.84875,0.00000)
   (7.89187,0.00000) (7.93500,0.00000) (7.97812,0.00000) (8.02125,0.00000)
   (8.06438,0.00000) (8.10750,0.00000) (8.15062,0.00000) (8.19375,0.00000)
   (8.23687,0.00000) (8.28000,0.00000) (8.32312,0.00000) (8.36625,0.00000)
   (8.40937,0.00000) (8.45250,0.00000) (8.49562,0.00000) (8.53875,0.00000)
   (8.58188,0.00000) (8.62500,0.00000) (8.66812,0.00000) (8.71125,0.00000)
   (8.75437,0.00000) (8.79750,0.00000) (8.84062,0.00000) (8.88375,0.00000)
   (8.92687,0.00000) (8.97000,0.00000) (9.01312,0.00000) (9.05625,0.00000)
   (9.09937,0.00000) (9.14250,0.00000) (9.18562,0.00000) (9.22875,0.00000)
   (9.27187,0.00000) (9.31500,0.00000) (9.35812,0.00000) (9.40125,0.00000)
   (9.44437,0.00000) (9.48750,0.00000) (9.53062,0.00000) (9.57375,0.00000)
   (9.61687,0.00000) (9.66000,0.00000) (9.70312,0.00000) (9.74625,0.00000)
   (9.78937,0.00000) (9.83250,0.00000) (9.87562,0.00000) (9.91875,0.00000)
   (9.96187,0.00000) (10.00500,0.00000) (10.04812,0.00000) (10.09125,0.00000)
   (10.13437,0.00000) (10.17750,0.00000) (10.22063,0.00000) (10.26375,0.00000)
   (10.30687,0.00000) (10.35000,0.00000)};
   \draw[river,dash pattern=on 4pt off 2pt,line width=1.06pt] plot coordinates {
   (0.00000,0.00008) (0.04312,0.00009) (0.08625,0.00009) (0.12937,0.00010)
   (0.17250,0.00011) (0.21562,0.00011) (0.25875,0.00012) (0.30188,0.00013)
   (0.34500,0.00014) (0.38812,0.00015) (0.43125,0.00016) (0.47437,0.00017)
   (0.51750,0.00018) (0.56062,0.00019) (0.60375,0.00020) (0.64687,0.00021)
   (0.69000,0.00023) (0.73312,0.00024) (0.77625,0.00026) (0.81937,0.00027)
   (0.86250,0.00029) (0.90562,0.00031) (0.94875,0.00033) (0.99187,0.00035)
   (1.03500,0.00037) (1.07812,0.00040) (1.12125,0.00042) (1.16437,0.00045)
   (1.20750,0.00048) (1.25062,0.00051) (1.29375,0.00054) (1.33687,0.00058)
   (1.38000,0.00062) (1.42312,0.00066) (1.46625,0.00070) (1.50937,0.00074)
   (1.55250,0.00079) (1.59562,0.00084) (1.63875,0.00090) (1.68187,0.00096)
   (1.72500,0.00102) (1.76812,0.00108) (1.81125,0.00115) (1.85437,0.00123)
   (1.89750,0.00131) (1.94062,0.00139) (1.98375,0.00148) (2.02687,0.00158)
   (2.07000,0.00168) (2.11312,0.00179) (2.15625,0.00190) (2.19937,0.00202)
   (2.24250,0.00215) (2.28563,0.00229) (2.32875,0.00244) (2.37187,0.00260)
   (2.41500,0.00277) (2.45812,0.00294) (2.50125,0.00313) (2.54437,0.00334)
   (2.58750,0.00355) (2.63062,0.00378) (2.67375,0.00402) (2.71687,0.00428)
   (2.76000,0.00456) (2.80312,0.00485) (2.84625,0.00517) (2.88937,0.00550)
   (2.93250,0.00585) (2.97562,0.00623) (3.01875,0.00663) (3.06187,0.00706)
   (3.10500,0.00751) (3.14812,0.00800) (3.19125,0.00851) (3.23437,0.00906)
   (3.27750,0.00964) (3.32062,0.01027) (3.36375,0.01093) (3.40687,0.01163)
   (3.45000,0.01238) (3.49312,0.01318) (3.53625,0.01402) (3.57937,0.01493)
   (3.62250,0.01589) (3.66562,0.01691) (3.70875,0.01800) (3.75187,0.01915)
   (3.79500,0.02039) (3.83812,0.02170) (3.88125,0.02309) (3.92437,0.02457)
   (3.96750,0.02615) (4.01063,0.02783) (4.05375,0.02962) (4.09687,0.03152)
   (4.14000,0.03354) (4.18312,0.03570) (4.22625,0.03799) (4.26937,0.04042)
   (4.31250,0.04301) (4.35562,0.04577) (4.39875,0.04870) (4.44187,0.05181)
   (4.48500,0.05513) (4.52812,0.05865) (4.57125,0.06240) (4.61437,0.06638)
   (4.65750,0.07062) (4.70062,0.07512) (4.74375,0.07991) (4.78687,0.08500)
   (4.83000,0.09041) (4.87312,0.09616) (4.91625,0.10226) (4.95937,0.10875)
   (5.00250,0.11564) (5.04562,0.12297) (5.08875,0.13074) (5.13187,0.13900)
   (5.17500,0.14776) (5.21812,0.15707) (5.26125,0.16694) (5.30437,0.17742)
   (5.34750,0.18854) (5.39062,0.20033) (5.43375,0.21283) (5.47687,0.22609)
   (5.52000,0.24013) (5.56312,0.25502) (5.60625,0.27078) (5.64937,0.28748)
   (5.69250,0.30515) (5.73562,0.32384) (5.77875,0.34362) (5.82187,0.36452)
   (5.86500,0.38662) (5.90812,0.40995) (5.95125,0.43458) (5.99437,0.46057)
   (6.03750,0.48798) (6.08062,0.51686) (6.12375,0.54727) (6.16687,0.57928)
   (6.21000,0.61293) (6.25312,0.64828) (6.29625,0.68539) (6.33937,0.72431)
   (6.38250,0.76507) (6.42562,0.80773) (6.46875,0.85231) (6.51187,0.89884)
   (6.55500,0.94734) (6.59812,0.99781) (6.64125,1.05026) (6.68437,1.10467)
   (6.72750,1.16099) (6.77062,1.21918) (6.81375,1.27916) (6.85687,1.34084)
   (6.90000,1.40410) (6.94312,1.46880) (6.98625,1.53474) (7.02937,1.60172)
   (7.07250,1.66950) (7.11562,1.73778) (7.15875,1.80624) (7.20187,1.87451)
   (7.24500,1.94218) (7.28812,2.00878) (7.33125,2.07382) (7.37437,2.13673)
   (7.41750,2.19693) (7.46062,2.25377) (7.50375,2.30658) (7.54687,2.35464)
   (7.59000,2.39722) (7.63312,2.43357) (7.67625,2.46292) (7.71937,2.48451)
   (7.76250,2.49762) (7.80173,2.50158) (7.80562,2.50154) (7.84875,2.49564)
   (7.89187,2.47937) (7.93500,2.45226) (7.97812,2.41397) (8.02125,2.36432)
   (8.06438,2.30329) (8.10750,2.23104) (8.15062,2.14794) (8.19375,2.05459)
   (8.23687,1.95178) (8.28000,1.84056) (8.32312,1.72216) (8.36625,1.59803)
   (8.40937,1.46977) (8.45250,1.33913) (8.49562,1.20791) (8.53875,1.07798)
   (8.58188,0.95114) (8.62500,0.82913) (8.66812,0.71352) (8.71125,0.60567)
   (8.75437,0.50667) (8.79750,0.41731) (8.84062,0.33807) (8.88375,0.26910)
   (8.92687,0.21022) (8.97000,0.16098) (9.01312,0.12068) (9.05625,0.08845)
   (9.09937,0.06328) (9.14250,0.04413) (9.18562,0.02995) (9.22875,0.01974)
   (9.27187,0.01262) (9.31500,0.00780) (9.35812,0.00466) (9.40125,0.00268)
   (9.44437,0.00148) (9.48750,0.00079) (9.53062,0.00040) (9.57375,0.00019)
   (9.61687,0.00009) (9.66000,0.00004) (9.70312,0.00002) (9.74625,0.00001)
   (9.78937,0.00000) (9.83250,0.00000) (9.87562,0.00000) (9.91875,0.00000)
   (9.96187,0.00000) (10.00500,0.00000) (10.04812,0.00000) (10.09125,0.00000)
   (10.13437,0.00000) (10.17750,0.00000) (10.22063,0.00000) (10.26375,0.00000)
   (10.30687,0.00000) (10.35000,0.00000)};
   \node[above,clay] at (2.28173,2.50158) {$\lambda=e^4$};
   \node[above] at (5.04173,2.50158) {$\lambda=1$};
   \node[above,river] at (7.80173,2.50158) {$\lambda=e^{-4}$};
   \node at (5.18,-.80) {$\log t$ in frozen fast time};
 \end{scope}
\end{tikzpicture}
 \caption{Fixed input and varying rate in \eqref{limitformula}.
 (a) The shaded region contains the modes retained at rank
 $N_k$ for $k\ge2$. Dots indicate frequencies only, with
 schematic spacing. (b) Weight per unit of $\log t$ in
 \eqref{Jexample} for three values of $\lambda$.}
 \label{fig:sampling}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:limits}]
We choose ranks recursively to achieve this separation and
then use it to compute both orders of limits.

\step{1}{Choice of the ranks}
We fix $\sigma\ne0$ as above and choose a closed ball of radius
$\delta'>0$ about $w_0$ inside the neighborhood just found.
At step $k\ge1$ we apply Lemma~\ref{lem:uniformpair} with the
polynomial background $w_{k-1}$ and $H=h+k$. One sufficiently
small $\alpha>0$ works throughout, since $\nm{h_N}_h\le C_h\alpha$
for $H\ge h$ and the closed ball lies strictly inside the
entrance set. We choose $N_k>2^k$ beyond
all previous frequencies so that the error in \eqref{uniformpair}
is below $2^{-k}$ and, with $p_k=h_{N_k}$ and
$\omega_k=\alpha^2 q_{N_k}^{-h-k}/\mu_{N_k}$,
\[
 \nm{p_k}_h\le 2^{-k}\min(\delta',\omega_1,\ldots,\omega_{k-1}).
\]
For $k=1$ the minimum is $\delta'$. Since $H>h$, we can meet
both requirements by increasing $N_k$. We set $w_k=w_{k-1}+p_k$.

\step{2}{Control of the tail}
The series $w=w_0+\sum_{k\ge1}p_k$ converges in every fixed
$X^j$ because $H=h+k$ and $N_k>2^k$. The mean is $b_0$, and
we can make $\nm{w-b_0}_h$ arbitrarily small by choosing
$\sigma,\delta'$ small. At the selected ranks $P_{N_k}w=w_{k-1}$.
Summing $\nm{p_j}_h\le 2^{-j}\omega_k$ over $j>k$ gives
$\nm{w-w_k}_h\le 2^{-k}\omega_k$. By orthogonality,
\[
 \Omega_{N_k}(w)=\omega_k+
       \frac{\nm{w-w_k}_0^2}{2\mu_{N_k}}
           =\omega_k(1+o(1)).
\]

\step{3}{The joint and iterated limits}
By \eqref{lip} the full exits for $w,w_k$ differ by
$O(2^{-k}\omega_k)$ uniformly, including at $\ep=0$ by continuity.
The set $\{w_0,w_1,\ldots,w\}$ is compact in $X^h$.
On its product with the compact parameter and rate intervals,
$\mathcal F$ in \eqref{fullresponse} is uniformly continuous.
In \eqref{uniformpair} we can therefore replace $w_{k-1}$ by
$w$ in the response and, by Step~2, $\omega_k$ by
$\Omega_{N_k}(w)$ in the normalization. We obtain
\[
 \sup_{0\le\ep\le\ep_*}
   \nm{Z_k^\ep-\mathcal F(\ep,w,\ep\mu_{N_k})}\longrightarrow0 .
\]
In particular along every joint sequence in the theorem
\begin{equation}\label{limitformula}
 Z_k^\ep\longrightarrow D_z E^0(w)[\mathcal J_1(w,\lambda)] .
\end{equation}
At fixed positive $\ep$ the limit in $k$ is
$\mathcal F(\ep,w,\infty)$. At fixed $k$ the limit as $\ep$ decreases
to zero is the quotient of reduced exit differences. Thus
\[
 \lim_{k\to\infty}\lim_{\ep\downarrow0}Z_k^\ep=\mathcal F(0,w,0),
 \qquad
 \lim_{\ep\downarrow0}\lim_{k\to\infty}Z_k^\ep=\mathcal F(0,w,\infty).
\]
The choice of the neighborhood ensures distinct time components
and distinct first nonconstant slow coefficients.
\end{proof}

The free heat factors at frequency $N$ are $e^{-Mt}$ and
$e^{-\ep Mt}$ for $M=\mu_N$ (Figure~\ref{fig:modes} and
\eqref{early}). On the slow diffusion scale $x=M\theta$ in
\eqref{pairlimit} we have $t=x/(\ep M)$.

For $\lambda=\lim\ep M\in(0,\infty)$ we set $x=\lambda t$
in \eqref{Jexample}. Then
$2e^{-2x}\dd x=2\lambda t e^{-2\lambda t}\dd(\log t)$.
The density in Figure~\ref{fig:sampling}(b) peaks at
$t=1/(2\lambda)$ and shifts to earlier times as $\lambda$
increases. In \eqref{Jends} the sampled field is $U(w)$ at
$\lambda=0$ and $a_i$ at $\lambda=\infty$.
For $w=b_0$ this dependence appears as
$a^{\fr}(x/\lambda)$ in \eqref{transition}.

In the worst-case estimate \eqref{sharp}, the fast input can
itself contain an omitted pair. Its free decay takes fast time
of order $1/M$. For $d=1,2$ the ratio of the fast to the slow
term in \eqref{rates} is $\ep q_N^d\sim\ep M^d$.
For $d=2$ the terms balance when $\ep M^2\sim1$, even though
$\ep M\to0$.
\appendix
\section{The bounded correction and the case of analytic fast reactions}\label{app:coeff}

The first three coefficients in \eqref{expansion} depend on
spatially smooth contact data. Two features of the fourth
coefficient complicate the comparison between ranks. In
\eqref{memory} the slow field is frozen at its original, possibly
rough value. In \eqref{pstar} the singularity whose finite part
we need occurs at a different time at each rank. We compare
the frozen transients and then align the two contact times
before evaluating the outgoing integrals. Finally, when the
reduced slow fluctuation diffuses freely, we estimate the
additional error at positive $\ep$.

\begin{proof}[Proof of Proposition~\ref{prop:coeff}]
The bounds for $E^0,E^2,E^\ell$ follow from \eqref{coeflow},
and \eqref{positive} gives the actual exit bound in
\eqref{exception}. We prove the remaining estimates in five
steps. Write $\delta_N$ for the rank-$N$ quantity minus the
corresponding PDE quantity, and set $\Pi=\id-P_N$,
$\sigma_N=q_N^{-h}$ and $r_N=q_N^{-h-1}$. In comparing $E^3$
we need only the rate $r_N$ for the reduced data, whatever
the value of $d$.

\step{1}{The frozen transient}
On the initial interval $0\le\theta\le\theta_b$, let
$v=\bar v_\infty(\theta)$ and $v_N=\bar v_N(\theta)$.
For $j=-h,2-h$ the stationary solutions satisfy
\begin{equation}\label{weakU}
 \nm{U_N(v_N)-U_\infty(v)}_j
 \le C\big(\nm{v_N-v}_j+q_N^{(j-h-2)/2}\big).
\end{equation}
In fact the tail of $U_\infty(v)$ has this size by its
$X^{h+2}$ bound. For the projected difference we average the
derivatives along the segment from $(U_\infty(v),v)$ to
$(U_N(v_N),v_N)$. The average of $f_u$ is close to $m(b)$ in
$X^h$, so \eqref{shiftinverse} applies at $j=-h,2-h$ with
$P=P_N$. The remaining terms are bounded by \eqref{product}.

At each rank put $y=u^{\fr}-U(Pw)$. Its equation is
\[
 y_t=\Delta y+P(a(t)y),\qquad
 a(t)=\int_0^1 f_u(U(Pw)+s y(t),Pw,0)\dd s .
\]
With $b=b_0$ fixed, \eqref{fastdecay} at $j=h$ gives
$\nm{y(t)}_h\le Ce^{-ct}$, and at $j=-h$ it gives exponential
decay of the homogeneous evolution in $X^{-h}$. Initially
$\nm{\delta_N y(0)}_{-h}\le C\sigma_N$ by \eqref{weakU}.
Averaging derivatives along the segment and using \eqref{product},
we obtain
\[
 \nm{\delta_N a}_{-h}\le C(\sigma_N+\nm{\delta_N y}_{-h}),\qquad
 \nm{\Pi y_\infty}_{-h}\le C\sigma_N e^{-ct}.
\]
In the equation for $P_N\delta_N y$ the source
$P_N((\delta_N a)y_\infty-a_N\Pi y_\infty)$ has norm at most
$Ce^{-ct}(\sigma_N+\nm{P_N\delta_N y}_{-h})$ in $X^{-h}$.
We multiply the integral inequality by $e^{c't}$, choosing
$c'>0$ smaller than the decay rates. Gronwall's inequality then
gives $\nm{\delta_N y}_{-h}\le C\sigma_N e^{-c't}$. We can
also write the integrand of \eqref{memory} as the projection of
an averaged derivative times $y$. Its omitted tail is bounded
by $C\sigma_N e^{-ct}$ in $X^{-h}$. Integration gives
\begin{equation}\label{weakI}
 \nm{I_0}_h\le C,\qquad \nm{\delta_N I_0}_{-h}\le C\sigma_N .
\end{equation}

\step{2}{The first variation on $[0,\theta_b]$}
To handle the Laplacian in \eqref{r1} we estimate the slow
difference two indices higher and integrate its norm in slow
time. More precisely, we claim
\begin{equation}\label{oneweaker}
 \begin{aligned}
 \nm{\delta_N\bar v(\theta)}_{2-h}
     &\le C(q_N^{1-h}e^{-\mu_N\theta}+\sigma_N),\\
 \int_0^{\theta_b}\nm{\delta_N\bar v}_{2-h}\dd\theta
     &\le C\sigma_N .
 \end{aligned}
\end{equation}
Both the initial tail and the omitted forcing have $X^{2-h}$
norm bounded by $C q_N^{1-h}$. For the forcing the heat integral
gives an extra factor $\mu_N^{-1}$. In the retained equation
we use \eqref{weakU} at $j=2-h$. Writing
$D(\theta)=\nm{\delta_N\bar v(\theta)}_{2-h}$ temporarily, we obtain
\[
 D(\theta)\le C\left(q_N^{1-h}e^{-\mu_N\theta}
             +\sigma_N+\int_0^\theta D(s)\dd s\right).
\]
Since $q_N^{1-h}/\mu_N\le C\sigma_N$, Gronwall proves
\eqref{oneweaker}, including $h=1$.

On $[0,\theta_b]$ abbreviate $V_-(\bar v)$ in \eqref{velocities}
by $V$ and write $Y_0=DU(\bar v)[V]$.
By \eqref{DU} and \eqref{r1},
\[
 \lin Y_0=-F_v V,\qquad
 \nm V_{h-2}+\nm{Y_0}_h+\nm{R_1}_{h+2}+\nm K_h\le C.
\]
To compare the sources for $Y_0$ we use
\[
 \nm{\Delta\delta_N\bar v}_{-h}\le\nm{\delta_N\bar v}_{2-h},
 \qquad \nm{zw}_{-h}\le C\nm z_{2-h}\nm w_{h-2}.
\]
For the product bound we test against a function in $X^h$.
Its product with $w$ belongs to $X^{h-2}$, which pairs with
$z\in X^{2-h}$. Together with \eqref{weakU} these inequalities
bound the change of $f_v V$ before projection in $X^{-h}$ by
$C(\nm{\delta_N\bar v}_{2-h}+\sigma_N)$. The change of potential
times $Y_{0,\infty}$ satisfies the same bound. We project the
full elliptic equation and compare the retained parts using
\eqref{shiftinverse} at $j=-h$ and
$\nm{\Pi Y_{0,\infty}}_{-h}\le C\sigma_N$. Repeating this
comparison for $R_1$ gives
\[
 \nm{\delta_N K}_{-h}
       \le C(\nm{\delta_N\bar v}_{2-h}+\sigma_N),
\]
including the omitted tail of $K$.

By \eqref{p} and \eqref{weakI}, $\nm p_h\le C$. Replacing $V$
by $p$ in the comparison for $Y_0$ gives the estimate for
$DU(\bar v)[p]$. Applying the product and tail bounds to
both terms of
\[
 DS_-(\bar v)p=G_u(U(\bar v),\bar v)DU(\bar v)[p]+G_v(U(\bar v),\bar v)p
\]
bounds $\nm{\delta_N(DS_-p)}_{-h}$ by
$C(\nm{\delta_N p}_{-h}+\nm{\delta_N\bar v}_{-h}+\sigma_N)$.
Gronwall with \eqref{weakI} and \eqref{oneweaker} yields
$\sup_{[0,\theta_b]}\nm{\delta_N p}_{-h}\le C\sigma_N$.
On closed subintervals of $(0,\theta_b]$,
\begin{equation}\label{pstrip}
 \nm{\delta_N p}_j\le C_j\sigma_N\qquad(j\ge1).
\end{equation}
Indeed \eqref{redrestart} gives the reduced estimate in all
required spatial norms. The elliptic comparison for $K$ now
has smooth coefficients and tails of arbitrary order. In the
difference equation for $p$ we gain one index at a time by
\eqref{heat} on successively shorter intervals.

\step{3}{Equal fractions of the contact time}
To compare the singularities we evaluate each reduced solution
at the same fraction $s$ of its own contact time $T$. We write
$\theta=sT$, $1/8\le s<1$, $d_s=1-s$ and $L_s=1+|\log d_s|$.
Since $T<2b_0$, we have $T/8<\theta_b$. By \eqref{p} and
smoothing, the velocity of $p$ is bounded there. Thus the time
shift of order $r_N$ changes $p$ by $O_j(r_N)$ in
\eqref{pstrip}. By \eqref{redrestart}, \eqref{comred},
\eqref{contactcomp} and boundedness of the velocities, we have
$\nm{\delta_N\bar v(sT)}_j\le C_j r_N$ through $s=1$.
For the height we obtain the stronger estimate
\begin{equation}\label{relH}
 |\delta_N H(\bar v(sT))|\le C r_N d_s .
\end{equation}
In fact $H\asymp d_s$. Differentiating in $s$ and comparing
$T DH[V_-]$ by \eqref{smoothZ} and \eqref{root} gives
\[
 \left|\frac{\dd}{\dd s}\delta_N H\right|
      \le C(r_N+|\delta_N H|/\sqrt{d_s}).
\]
Both heights vanish at $s=1$. Integrating backwards and applying
Gronwall's inequality gives \eqref{relH}. Since $H\asymp d_s$,
the relative error in $\sqrt H$ is $O(r_N)$.

To compare the singular inverses let $D_0$ be the restriction
of $Q\lin$ to the mean-zero space. With $z=D_0^{-1}Qw'$,
the solution for a source $w'$ along the branch is
\begin{equation}\label{split}
 \lin^{-1}w'=z+(1+Z_a)
       \frac{\mean w'-\mean(F_u z)}{R_a}.
\end{equation}
Indeed, differentiating \eqref{stationary} gives
$\lin(1+Z_a)=R_a$. By \eqref{minimumfactor} and the inversion
in Step~1 of Lemma~\ref{lem:elliptic}, $R_a/\sqrt H$ is smooth
in $(\sqrt H,Q\bar v)$ and bounded away from zero.
Since $R_a$ vanishes at the fold, we can compare the quotients
by integrating its derivative in $\sqrt H$ from zero and using
\eqref{smoothZ}. The same projected elliptic equation gives
the comparison for $D_0^{-1}$ on smooth sources. Consequently
$\sqrt H\,\lin^{-1}$ is regular in these variables, with error
$O_j(r_N)$ on common smooth sources and their projections.
By \eqref{DU} and \eqref{r1} this also holds for
$\sqrt H\,DS_-$ and $H K$.

From \eqref{pstar} we have $\nm p_j\le C_j L_s$ for each fixed
$j\ge1$. Using the smooth bounds on $p_\infty/L_s$ to compare
the linear terms and \eqref{relH} to compare the denominators
gives
\[
 \begin{aligned}
 \nm{\delta_N K}_j&\le C_j r_N/d_s,\\
 \nm{\delta_N(DS_-p)}_j
    &\le C_j d_s^{-1/2}(\nm{\delta_N p}_j+r_N L_s).
 \end{aligned}
\]
The heat operators over a fraction $x>0$ differ on $X^j$ by
$O(r_N)$, since $\sup_{\lambda\ge0}x\lambda e^{-T x\lambda}\le C$.
Here we use the full heat operators on the included fields.
In the variable $s$ the two mild equations carry their respective
factors $T$. We subtract these equations and apply Gronwall's
inequality with the integrable linear coefficient to obtain
\[
 \nm{\delta_N p}_j\le C_j(\sigma_N+r_N L_s).
\]
We now choose $d_s=r_N^2$. At this fraction $T-\theta=Td_s$,
so by Lemma~\ref{lem:finite} the subtracted expression in
\eqref{pstar} differs from $p_*$ by $O_j(r_N L_s)$. The two
logarithmic subtractions also differ by $O_j(r_N L_s)$ because
$T$ and $\psi/\kappa$ have errors $O_j(r_N)$. Since
$r_N L_s\le C\sigma_N$ at the chosen fraction, we conclude that
\begin{equation}\label{pstarcomp}
 \nm{\delta_N p_*}_j\le C_j\sigma_N .
\end{equation}

\step{4}{The bounded exit coefficients}
In \eqref{correction}, $\kappa,\nu,\beta,c,\psi$ and
$A_{av,*}[V_*]$ have errors of order $r_N$ by
\eqref{contactcomp} and Lemma~\ref{lem:smoothgraph}.
To compare $A_{v,*}$ we apply it to a common smooth direction
and its projection, with error $O(r_N)$. Thus $A_{v,*}[\psi]$
has error $O(r_N)$, whereas $A_{v,*}[p_*]$ has error
$O(\sigma_N)$ by \eqref{pstarcomp} and the uniform bound on
$A_{v,*}$. For $\chi_*$ in \eqref{chi} we project the smooth
elliptic solution and use \eqref{stableinverse} on the
mean-zero subspace, again obtaining an $O(r_N)$ error.
To see the local Lipschitz dependence of $C_A$, we set
$s'=\beta s$ and $x'=\kappa x/\beta$ in \eqref{correction}
and \eqref{ct}. The pole is now at $s'=\zeta$. In terms of
$w_A=\Ai'(-s')/\Ai(-s')$, the four scalar sources are
\[
 w_A^3,\qquad s'w_A,\qquad 1,\qquad \log\Ai(-s').
\]
Only the cube needs logarithmic subtraction, by \eqref{lA}.
After subtraction each limiting integral is a fixed constant
times a smooth coefficient, with the extra constant from
$\log x=\log x'+\log(\beta/\kappa)$. This and \eqref{pstarcomp}
give $|\delta_N C_A|\le C\sigma_N$.

For $A_o,S_o$ in \eqref{outvel} we expand $A_o(z)/z^2$ and
$S_o(z)-S_o(0)$ to first order with integral remainders.
After subtraction both integrands are bounded. By
Lemma~\ref{lem:smoothgraph} through order four, the scalar
integrand in \eqref{ct} has error $O(r_N)$ and the field
integrand in \eqref{cv} has error $O_X(r_N)$.
The upper endpoint $p_\rho$ stays away from zero and varies
by $O(r_N)$.

In \eqref{cu} the histories $z_o$ differ by $O(r_N(1+|t|))$
since $A_o$ is nondecreasing and its change at equal arguments
is $O(r_N)$. By \eqref{heat} and induction, the bounded
solution of the stable inhomogeneous equation along this
history has bounds in every fixed spatial norm. Its projection
satisfies the finite equation with residual $O_X(r_N(1+|t|))$
by Lemma~\ref{lem:smoothgraph}. We integrate against the
exponential bound of Lemma~\ref{lem:graph} and add the smooth
tail. The resulting error at time zero is $O_X(r_N)$, which
completes the estimate for $E^3$.

Subtracting \eqref{expansion} at the two ranks and using
$\ep\ell=O(\eta^2)$ gives the first inequality in
\eqref{quantjoint}. The second follows from
$\sigma_N=r_{N,d}^{h/(h+d+1)}$ with $h/(h+d+1)\ge1/4$.

\step{5}{Analyticity at zero parameter}
Suppose $g(u,v,0)=0$ and $f(u,v,0)$ is analytic as in the
proposition. Then $Q\bar v=e^{\theta\Delta}Pz_i$.
At $\theta\ge\theta_b$ this fluctuation and $\Delta\bar v$
are small in the norm $\sum_{j\in\mathbb Z}|\widehat v_j|e^{r|j|}$
of the reflected Fourier series, for some fixed $r>0$.
This follows from the heat multipliers. The norm is an algebra
norm by convolution. The convergent power series of the reaction
on a sufficiently small neighborhood gives a contraction for
\eqref{stationary} there since $f_u(0,0,0)=0$. The stationary
solutions and derivatives in $a,b$ have tails $O(e^{-rN/2})$
in $X$. Comparison as in \eqref{smoothZ} and
\eqref{heightdrift} gives exponential accuracy in contact times
and terminal slow fields, with any fixed number of spatial
derivatives after decreasing the exponent.

Take a solution of \eqref{history}. In its second equation
prescribe the two functions of time given by $\alpha(t)$ and
the value of the cutoff along that solution. Wherever the
cutoff is nonzero, $|\alpha(t)|\le 2R$. The map for $y$
alone contracts a small ball of bounded histories in the
Fourier algebra, by the integrable factor $e^{-\mu_1(t-s)}$
and the small derivative of $f$ in $u$. Its solution is small
in $X$ and agrees with the original $y$ by uniqueness for the
prescribed functions. Hence the full history forcing has
exponentially small spatial tails in $X$. Contraction for the
coupled histories gives the exponential comparison of values.
We then use the difference quotients of Lemma~\ref{lem:smoothgraph}
with exponentially small steps, decreasing the exponent to allow
for the denominators. This applies to every required direction,
including $V_*=\Delta v_*-1$. Since $\psi=0$, substitution in
\eqref{coef} and \eqref{vectors} completes the proof.
\end{proof}

\subsection{Positive parameters without reduced feedback}
Suppose that near the local passage $g(u,v,0)=0$ and
$f(u,v,0)$ is analytic. Proposition~\ref{prop:coeff}
gives exponential accuracy in $N$ for $E^0,E^2,E^\ell$
and an $O(q_N^{-h})$ bound for $E^3$. We now estimate the
actual exit under these assumptions. For $g=0$ and $f$
uniformly analytic in the fields at all small $\ep\ge0$,
we obtain a stronger bound. The quadratic example below
shows that even then the fast input can leave a trace at exit.

\begin{proposition}\label{prop:analytic}
Under the analytic assumptions at the end of
Proposition~\ref{prop:coeff}, with $g(u,v,0)=0$ throughout the
local neighborhood, there are $c,C>0$ such that
\begin{equation}\label{analytic}
 \sup_{\cA_h}\nm{E_N^\ep-E_\infty^\ep}
 \le C\big(e^{-cN}+\ep q_N^{-h-1}\big).
\end{equation}
If $g=0$ for all small $\ep\ge0$ and $f$ is uniformly analytic
in the fields on the local neighborhood, then
\begin{equation}\label{analyticstrong}
 \sup_{\cA_h}\nm{E_N^\ep-E_\infty^\ep}
 \le C\big(e^{-cN}+e^{-c/\ep}q_N^{-h-1}\big).
\end{equation}
Uniform analyticity means a common radius of convergence and
common bounds for the series on a smaller neighborhood.
For $f=u^2-v$, $g=0$ and fixed positive entrance radii,
\begin{equation}\label{fastremnant}
 \sup_{\cA_h}|\theta_{e,N}-\theta_{e,\infty}|
        \ge c_1 e^{-C_1/\ep}q_N^{-h-1}.
\end{equation}
These estimates hold for all sufficiently large $N$ and
sufficiently small $\ep>0$ independently.
\end{proposition}

\begin{proof}
We first estimate the spatial tails away from the entrance,
then use the adjoint and passage comparisons of
Section~\ref{spectral}. A single fast mode gives
\eqref{fastremnant}.

\step{1}{Analytic smoothing}
At any fixed positive slow distance from the entrance through
exit, each $y\in\{u,v,f(u,v,\ep),g(u,v,\ep)\}$ at either rank satisfies
\begin{equation}\label{analytic-tail}
 \nm{(\id-P_N)y}_j\le C_{j,m}(e^{-aN}+\ep q_N^{-m})
 \qquad(j\ge1,\ m>0).
\end{equation}
Under the hypotheses of \eqref{analyticstrong} we can omit $\ep q_N^{-m}$.
To prove \eqref{analytic-tail}, we compare the slow field on
a given orbit with $v^0=b_0-\theta+e^{\theta\Delta}Qv(0)$.
Writing $g=\ep\widetilde g$ with $\widetilde g$ smooth, we
obtain $\nm{v-v^0}_j\le C_j\ep$ from the slow integral equation.
For the early part of the integral we use a fixed positive heat
lag, and for the later part we use \eqref{smoothing}. For some
fixed small $r>0$, $v^0$ is uniformly small in
$\nm{e^{r|D|}v^0}_1$, where $|D|$ has multiplier $|k|$ on
Fourier mode $k$.

On $[t-1,t]$ we solve the fast equation with reaction
$f(u,v^0,0)$ at the given rank, starting from the actual fast
state at $t-1$. Smooth bounds and Gronwall's inequality give
an $O_j(\ep)$ difference in $X^j$ from the actual fast solution
on this interval. For the auxiliary equation we use the norm
$\nm{e^{rs|D|}\cdot}_1$ at elapsed fast time $s\in[0,1]$.
Over a lag $x$ the heat operator between the weighted spaces
has norm at most $\sup_k e^{(r|k|-\mu_{|k|})x}\le C$.
Subadditivity of $|k|$ and convolution give the algebra
estimate uniformly in $s$. By analyticity the reaction has
weighted norm at most $C(\nm u_{r,s}^2+\nm{v^0}_{r,s})$ for
small arguments, with $\nm{\cdot}_{r,s}$ the current norm.
Since the initial fast state and the prescribed slow field are
small, the integral estimate holds up to $s=1$. To justify
the weighted estimate we may first truncate the weights to
$\min(|k|,K)$, which are still subadditive, and let $K\to\infty$.
At $s=1$ the tails of the auxiliary field and its reaction in
$X^j$ are bounded by $C_j e^{-rN/2}$. We estimate the differences
from the actual solution and reaction at index $j+2\lceil m\rceil$
to obtain the factor $q_N^{-m}$ in \eqref{analytic-tail}.
Under the hypotheses of
\eqref{analyticstrong}, $v=v^0$ and we use $f(u,v^0,\ep)$ directly,
with just an additional $C\ep$ in the analytic norm estimate.

\step{2}{From the entrance to the section}
On $[0,B_0/4]$ we use the $d=\infty$ estimate in Step~3 of
the proof of Lemma~\ref{lem:restart}. It bounds the integral
of \eqref{dualpair} over this interval by $C\ep q_N^{-h-1}$.
When $g=0$ for all parameters, $c_1=e=0$ in \eqref{dual}, so
$\nm p_h\le C\ep^{-1}e^{-c_2/\ep}$ there by \eqref{fastdecay}.
By \eqref{tails} the integral is now bounded by
$Ce^{-c_3/\ep}q_N^{-h-1}$ with $0<c_3<c_2$.

For the rest of the integral and the smoothing after $B_0/2$
we use \eqref{analytic-tail} with $m\ge h+1$. Thus the restart
error is $O(\sigma)$, where, decreasing $c$ as necessary, we take
\[
 \sigma=
 \begin{cases}
 e^{-cN}+\ep q_N^{-h-1}&\text{for \eqref{analytic}},\\
 e^{-cN}+e^{-c/\ep}q_N^{-h-1}&\text{for \eqref{analyticstrong}}.
 \end{cases}
\]
The reduced comparison at positive slow times and \eqref{coeflow}
hold with the same $\sigma$ by Step~5 of the proof of
Proposition~\ref{prop:coeff}.

If $\sigma\ge\ep$, the conclusion follows from \eqref{expansion}
and boundedness of $E^3$. Suppose now that $\sigma<\ep$.
Set $\Pi=\id-P_N$. To write the finite equations in the
common graph coordinates of Proposition~\ref{prop:propagation}
we add to the full equations the sources
$-\Pi f(u_N,v_N,\ep)$ in fast time and
$-\Pi g(u_N,v_N,\ep)$ in slow time. Both are $O(\sigma)$
by \eqref{analytic-tail}.
To obtain \eqref{ystrong} for the finite solution on the full
graph, we start at $\theta_b/2$ with $y_N=O_X(\ep)$ by the
restart estimate and \eqref{strip}. Since the extra sources
are $O_j(\ep)$, the same stability and smoothing estimates
apply from $\theta_b$ onwards. In \eqref{vw} and \eqref{amean} the sources
add at most $C\sigma$ to the bounds. Since $\sigma<\ep=o(\eta^2)$,
the inner intervals overlap. In \eqref{reparam} the contribution
of these sources to the difference in slow time is bounded by
$C\sigma\int\ep z^{-2}\dd t\le C'\sigma$.
This proves \eqref{analytic} and \eqref{analyticstrong}.

\step{3}{The square of a fast input}
For $f=u^2-v$ and $g=0$ take $w=b_0$ and
$u_i=u_b+A q_N^{-h/2}e_N$ with a small fixed $A>0$.
The rank-$N$ solution is homogeneous. In the PDE write
$u=a_\infty+\sum_{j\ge1}y_j e_j$. The coefficients $y_j$ stay
nonnegative, since after inclusion of $2a_\infty-\mu_j$ in
the integrating factor the remaining products have nonnegative
coefficients by the cosine product rule. More explicitly,
successive approximation for the fluctuation with prescribed
$a_\infty(t)$ preserves this cone on each local existence
interval in $X$. Hence
$y_N(t)\ge A q_N^{-h/2}e^{-(\mu_N+C)t}$.
The mean difference $D_1=a_\infty-a_N$ satisfies
\[
 (D_1)_t=(a_\infty+a_N)D_1+\sum_{j\ge1}y_j^2,\qquad D_1(0)=0 .
\]
Since $y_N(t)>0$, variation of constants gives $D_1(t)>0$
for $t>0$ up to the earlier exit. Thus the PDE exits first.
Keeping just the forcing $y_N^2$ on $[0,1/\mu_N]$ gives
$D_1(t_{e,\infty})\ge c e^{-C/\ep}q_N^{-h-1}$. Indeed, the
integral of $y_N^2$ there is at least $c q_N^{-h}/\mu_N$ and
$t_{e,\infty}\le C/\ep$. The rank-$N$ mean has bounded velocity
in fast time, so
\[
 \theta_{e,N}-\theta_{e,\infty}\ge c\ep D_1(t_{e,\infty}).
\]
Absorbing the factor $\ep$ into the exponential gives
\eqref{fastremnant}.
\end{proof}

In particular, when $g=0$ and $f$ is uniformly analytic, a
sufficiently large multiple of $\log(1/\ep)$ resolves any given
algebraic accuracy in $\ep$. For fixed positive $\ep$,
\eqref{fastremnant} precludes a uniform exponential bound in
$N$ alone for the quadratic example.

\section{Nonvanishing of the first time response}\label{app:detect}

To prove Lemma~\ref{lem:detect} for the reduced PDE, we study
how the spatial density of the contact-time derivative varies
with the slow input. First we establish enough regularity to
prescribe two boundary traces of this density. We then vary
a stationary profile in the interior to test the elliptic
inverse in \eqref{Im}.

\subsection{The spatial density of \texorpdfstring{$D\mathfrak T(w)$}{the contact-time differential}}
The derivative of the contact time with respect to the slow
input, bounded on $QX$, initially defines only a distribution.
Heat smoothing on $0\le\theta\le T/2$ in \eqref{varred}
allows us to take two spatial derivatives of its density at
the boundary.

\begin{lemma}\label{lem:sens}
For smooth $w$ of mean $b_0$ near the constant profile there is
a unique $A_w\in QX^4$ such that
$D\mathfrak T(w)e=\av{A_w e}$ for $e\in QX$.
On finite-dimensional families depending smoothly on parameters
into every $X^j$, $A_w$ is locally Lipschitz in $X^4$.
For $w=b_0+y$ on such a family through the constant profile,
as the parameters approach that point,
\begin{equation}\label{grad}
 A_w=-2\mathcal K y+o_{X^4}(\nm y_h),\qquad
 \mathcal K e_j=k_j l_j^2 e_j\quad(j\ge1).
\end{equation}
\end{lemma}

\begin{proof}
We first compare linear evolutions on smooth data, then extend
the comparison to distributions. For two parameter values at
distance $l$ we write $\delta$ for the difference and parametrize
each path by $v(s)=\bar v(sT)$, $0\le s\le1$, using its own
contact time.

\step{1}{The coefficient near contact}
By Lemma~\ref{lem:stop}, $|\delta T|\le Cl$.
For every fixed $j\ge1$, $\sup_s\nm{\delta v(s)}_j\le C_j l$.
Indeed, for $s<1$ the derivative at fixed $s$ is the fixed-time
solution of \eqref{varred} plus $s\bar v_\theta$ times the
derivative of $T$. The linear coefficient has integrable norm
by \eqref{Ksing}, and the smooth family has bounded velocities
even at the initial time. We integrate in the parameters and
use continuity at $s=1$. As in \eqref{relH}, we now integrate
the difference of $T DH[V_-]$ backwards to obtain
\[
 |\delta H(s)|\le C(1-s)l+
         C\int_s^1\frac{|\delta H(x)|}{\sqrt{1-x}}\dd x .
\]
It follows that $|\delta H(s)|\le C(1-s)l$.
The height is comparable to $1-s$, so the difference of
$1/\sqrt H$ is bounded by $Cl/\sqrt{1-s}$. Since this singular
factor occurs only once in the derivative of the root,
\begin{equation}\label{DLip}
 \nm{\delta(DS_-(v(s)))}_{X^j\to X^j}
      \le C_j l/\sqrt{1-s}.
\end{equation}
Here the other coefficients are smooth in $(\sqrt H,Qv)$
by \eqref{root} and \eqref{split}.

\step{2}{Negative initial regularity}
For $0<x\le1$, differentiation of the heat multipliers in $T$
gives
\[
 \nm{\delta(e^{Tx\Delta})}_{X^j\to X^{j+i}}
       \le C l x^{-i/2},\qquad i=0,1.
\]
On $0\le s\le1/2$ the coefficient of \eqref{varred} is Lipschitz
also on the indices $-4\le j\le0$. For $\lin(v)^{-1}$ in
\eqref{DU} this follows by elliptic regularity on the positive
indices, duality and the resolvent identity, since all multiplier
norms needed here are bounded on the smooth family.
Subtracting the mild equations and applying Gronwall's inequality
gives an $O(l)$ difference in operator norm on $X^{-4}$. With
$i=1$ we gain one index at a time on shorter intervals away
from zero. At $s=1/2$ we thus have an $O(l)$ difference from
$X^{-4}$ to $X$. On the remaining interval it suffices to take
$i=0$ and use the integrable bound \eqref{DLip}. Hence the map
from the parameters to $\cE(T,0)$ is locally Lipschitz in
operator norm from $X^{-4}$ to $X$.

The formula \eqref{stop}, equivalently
\[
 D\mathfrak T(w)e=
   -\frac{DH(v_*)[\cE(T,0)e]}{DH(v_*)[V_*]},
\]
is therefore locally Lipschitz in the dual norm of $QX^{-4}$.
Indeed $V_*$ varies by $O_X(l)$ since the terminal root is
$a_f(Qv_*)$. Duality gives the unique density $A_w$.
Applying $Q$ to the second component in \eqref{stop} gives
\[
 D\mathfrak z(w)e=Q\big(\cE(T,0)e+(D\mathfrak T(w)e)V_*\big).
\]
This formula extends from $QX$ by density and depends
continuously on the parameters in operator norm from $QX^{-4}$
to $X$.
To find the linear term of the density we expand $\mathfrak z$
in $X$ at $b_0$. In \eqref{DT} the derivative of \eqref{curv}
acts on the variation in \eqref{Dmult}. Pairing with $e$ gives
\[
 D\mathfrak T(w)e=-2\sum_{j\ge1} k_j l_j^2 y_j\av{e e_j}
                     +o(\nm y_h)\nm e_{-4}.
\]
This proves \eqref{grad}.
\end{proof}

\subsection{Boundary traces and local changes of the source}
We can now evaluate the density and its second derivative at
one endpoint. These traces distinguish the direct contribution
in \eqref{Im}. To identify the source of the elliptic
contribution we will also use two tests in the interior.

\begin{proof}[Proof of Lemma~\ref{lem:detect}]
Fix $i$ as in Lemma~\ref{lem:detect}, with $g_{vv}$ locally
zero if $i>0$. Assume that
$D\mathfrak T(w)[I_m^{(i)}(w)]=0$ for every $m\ge1$ and every
smooth $w$ of mean $b_0$ in an $X^h$ neighborhood of $b_0$.
For the alternative version we assume the same vanishing with
both factors $f_v^i$ omitted from \eqref{Im}.

\step{1}{The identity from all frequencies}
Put $B_w=\lin_b^{-1}(g_u A_w)$, using the notation of
\eqref{stationaryI}. By \eqref{Im} and selfadjointness,
\[
 \av{d_m f_v^i\big((\partial_i g)A_w-(\partial_i f)B_w\big)}
       =0\qquad(m\ge1).
\]
The same argument applies with $1$ in place of $f_v^i$.
As $m\to\infty$, the $m$th cosine coefficient of the factor
multiplying $d_m$ tends to zero. Since $d_m=1+e_m/\sqrt2$,
the mean of this factor is therefore zero. Returning to each
fixed $m$ shows that all its cosine coefficients vanish.
Since $f_v<0$ throughout the neighborhood, we conclude that
\begin{equation}\label{polid}
 (\partial_i g)A_w=(\partial_i f)B_w,\qquad
 B_w''+f_u B_w=g_u A_w .
\end{equation}
All functions in the first identity are $C^2$ up to the boundary
and have zero normal derivative by Lemma~\ref{lem:sens} and
elliptic inversion.

\step{2}{Four independent boundary values}
Consider the map on smooth $w$ with prescribed mean
\begin{equation}\label{traces}
 w\longmapsto (U(w),w,A_w,A_w'')(-L/2).
\end{equation}
By \eqref{DU} and \eqref{grad} its linearization at $b_0$
on $e_j$, up to fixed nonzero row factors, is the column
\[
 (m_j,1,k_j l_j^2,\mu_j k_j l_j^2)^{\mathsf T},\qquad
 m_j=-\frac{f_v(u_b,b_0,0)}{f_u(u_b,b_0,0)-\mu_j}.
\]
The last two rows decay exponentially in $j^2$ by \eqref{mult}.
In any linear relation, letting $j\to\infty$ first shows that
the coefficient of the constant row is zero. Multiplying by
$j^2$ and passing to the limit again eliminates the first row,
since $m_j$ has a nonzero leading term of order $j^{-2}$.
By \eqref{curv}, $k_j\ne0$ for all sufficiently large $j$.
The last two rows are independent because the $\mu_j$ are
distinct and $l_j>0$.

We can therefore choose four modes $e_{j_k}$ giving an invertible
matrix. On the family $w=b_0+\sum_{k=1}^4 x_k e_{j_k}$ the map
\eqref{traces} is continuous for small $|x|$. Its image contains
a neighborhood of $(u_b,b_0,0,0)$. Indeed, after translation
and multiplication by the inverse matrix, the map has the form
$x\mapsto x+R(x)$ with $R(x)=o(|x|)$ by \eqref{grad}. For
small $r>0$ and $|z|\le r/2$, $x\mapsto z-R(x)$ maps the closed
$r$-ball into itself. Brouwer's fixed point theorem gives a
preimage of $z$.

Fix $(u_0,v_0)$ sufficiently close to $(u_b,b_0)$ and prescribe
these values as the first two traces in \eqref{traces}.
If $\partial_i f(u_0,v_0,0)=0$, we choose $A_w(-L/2)\ne0$.
Then $\partial_i g(u_0,v_0,0)=0$ by \eqref{polid}.
If $\partial_i f(u_0,v_0,0)\ne0$, we prescribe
\[
 A_w(-L/2)=0,\qquad A_w''(-L/2)\ne0 .
\]
In this case \eqref{polid} gives first $B_w=0$ and then
$B_w''=0$ at $-L/2$. The first spatial derivatives vanish there
by the Neumann conditions. Differentiating the first identity
in \eqref{polid} twice in space therefore gives
\[
 \partial_i g(u_0,v_0,0)A_w''(-L/2)=0 .
\]
Thus $\partial_i g$ vanishes throughout a neighborhood of $(u_b,b_0)$.

For $i=0$ we have just proved that $g_{vv}$ vanishes locally,
and for $i>0$ this is a hypothesis. We shrink the ball so that
at zero parameter $g$ is affine in $v$ and
\begin{equation}\label{obs}
 (\partial_i f)B_w=0.
\end{equation}
If $\partial_i f$ is locally zero we are done. Suppose that
it is nonzero arbitrarily close to $(u_b,b_0)$.

\step{3}{Local changes of stationary profiles}
To vary the stationary pair locally we prescribe $u$ and
solve for $w=\cV(u,u'')$, where
\[
 \xi+f(u,\cV(u,\xi),0)=0,\qquad \cV_\xi=-1/f_v.
\]
The function exists near $(u_b,0)$ by the implicit function
theorem. For $u$ close to $u_b$ in $X^{h+2}$ and $\av w=b_0$
we have $u=U(w)$ by local uniqueness on the attracting branch.
We use smooth perturbations supported in the interior and
compensate for any change of mean by a bump with disjoint
support. At $u_b$ the derivative of the mean in a bump direction
$p$ is $-f_u\av p/f_v$, since $\av{p''}=0$. Choosing $\av p\ne0$
gives a nonzero derivative, so the compensating amplitude depends
smoothly on the finite parameters used below.

At every interior point where $(u,w)=(u_b,b_0)$ we claim
\begin{equation}\label{zerodata}
 B_w=B_w'=0 .
\end{equation}
Indeed, two local bumps allow us to vary the value and second
derivative of $u$ independently at that point. Since
$\cV_\xi\ne0$, we can approximate the constant pair there by
pairs with $\partial_i f\ne0$ while compensating for the mean
elsewhere. For each such profile, $B_w$ vanishes in a
neighborhood of the point by \eqref{obs}. Along this
finite-dimensional family Lemma~\ref{lem:sens} and elliptic
inversion give convergence of $B_w$ in $C^1$. Hence both
vanishings in \eqref{zerodata} hold for the original profile.

We next need a profile equal to the constant pair on a closed
interior interval $J$, yet with $A_w A_w'\ne0$ at some
$x_0$ inside $J$. We choose $J$ with room for perturbations
outside it and start with $u=u_b+\tau p$. Here $p$ is smooth,
has mean zero, is supported in the interior outside $J$ and has
a nonzero coefficient at some $j$ with $k_j\ne0$. We can take
the difference of two bumps of equal integral near points where
$e_j$ has different values. Since $\av p=0$, the compensating
change outside $J$ is $O(\tau^2)$.

The slow variation at the constant pair is
$y=-(p''+f_u p)/f_v$. Its $j$th coefficient is nonzero, since
$f_u-\mu_j\ne0$. Thus $\mathcal K y$ is nonconstant, and it
is analytic in space by \eqref{mult}. Its product with its
spatial derivative cannot vanish throughout $J$, since then
$(\mathcal K y)^2$ would be constant there. We choose $x_0$
where the product is nonzero. By \eqref{grad} in $C^2$, a
sufficiently small fixed nonzero $\tau$ gives the required
profile.

\step{4}{Two tests of the elliptic source}
Starting with this profile, we replace $u_b$ on $J$ by
$u_b+s\chi+t\varphi$. Here $0\le\chi\le1$ is a smooth bump
in the interior of $J$, equal to one near $x_0$, and $\varphi$
is supported in the interior of this plateau. We adjust the
mean outside $J$. By \eqref{zerodata}, $B_w=B_w'=0$ at both
ends of $J$. Let $h_1,h_2$ solve $h_n''+f_u h_n=0$ on $J$
with data $(h_n,h_n')$ at $x_0$ equal to $(1,0),(0,1)$,
respectively. The boundary terms thus vanish when we integrate
the elliptic equation in \eqref{polid} against $h_n$ twice
by parts, giving
\begin{equation}\label{twotests}
 \int_J h_n A_w\,g_u(u,\cV(u,u''),0)\dd x=0
                          \qquad(n=1,2).
\end{equation}
By Lemma~\ref{lem:sens} and the linear equation, the map from
$(s,t)$ to $h_n A_w$ is locally Lipschitz in $C^2(J)$.

To separate variations of $u$ and $u''$ in the source, we set
\[
 F_0(u)=g_u(u,\cV(u,0),0),\qquad
 M_0(u)=g_{uv}(u,\cV(u,0),0)\cV_\xi(u,0).
\]
Since $g_u$ is affine in $v$ and $|\cV_\xi|$ is bounded above
and below,
\[
 |g_u(u,\cV(u,\xi),0)|\le |F_0(u)|+C|\xi|\,|M_0(u)|.
\]
For $s=t=0$, $B_w=0$ throughout $J$ by \eqref{zerodata}.
Equation \eqref{polid} at $x_0$ implies $F_0(u_b)=0$.

Fix $|s|\le a$ with $a$ small. We subtract \eqref{twotests}
at $t=0$ from the identity at $t$ and divide by $t$. In the
source factor the difference quotient converges on the plateau
to $F_0'(u_b+s)\varphi+M_0(u_b+s)\varphi''$ and vanishes
outside it. For the difference quotient of $h_n A_w$ we need
only a bound, supplied by Lipschitz continuity. Writing
$P_n=h_n A_w$ at $t=0$ and integrating the $\varphi''$ term
twice by parts, we obtain
\begin{equation}\label{localtest}
 \begin{aligned}
 &\left|F_0'(u_b+s)\int_J P_n\varphi\dd x
         +M_0(u_b+s)\int_J P_n''\varphi\dd x\right|\\
 &\hspace{2em}\le C_\varphi(\sup|F_0|+a\sup|M_0|),
 \end{aligned}
\end{equation}
where both suprema are over $|u-u_b|\le a$. Here we used
$|u''|\le a\nm{\chi''}_{L^\infty}$ at $t=0$ to bound the
undifferentiated source.

We choose a nonnegative $\varphi$ of integral one supported
sufficiently close to $x_0$. At $s=0$ the two rows in
\eqref{localtest} are then arbitrarily close to
$(P_n(x_0),P_n''(x_0))$. At $x_0$ the prescribed data give
$P_1=A_w$, $P_2=0$ and $P_2''=2A_w'$, so the limiting determinant
is $2A_w(x_0)A_w'(x_0)\ne0$. With $\varphi$ fixed, uniform
invertibility persists for small $s$. Since $F_0(u_b)=0$,
we have $\sup|F_0|\le a\sup|F_0'|$. It follows that
\[
 \sup|F_0'|+\sup|M_0|\le C_\varphi a(\sup|F_0'|+\sup|M_0|).
\]
For $C_\varphi a<1$ this implies $F_0=M_0=0$ near $u_b$.
Since $\cV_\xi\ne0$ and $g_u$ is affine in $v$ at zero
parameter, $g_u=0$ near $(u_b,b_0)$, as required.
\end{proof}

\section{Computing the exit and its response to omitted modes}\label{numbers}

We first compare \eqref{expansion} with a numerical solution of
a coupled system. We then examine the effects of omitted slow
and fast modes separately and illustrate the two limits in
\eqref{transition}. All computations use floating-point
arithmetic at finite ranks or solve specific variational
equations. They give no enclosures for the PDE or its smallness
constants.

Throughout this appendix $L=\pi$, $b_0=0.04$ and $\rho=0.12$.
We prescribe $b$ by \eqref{clock} and stop the actual equations
at the first upward crossing of $a=\rho$. At computational
rank $n$ we project polynomial products using $3n+1$ equally
spaced midpoints on the translated interval $[0,\pi]$. We
also use a grid of $4n$ points to test sensitivity.
The largest frequency including a test cosine is $4(n-1)$.
For $k$ midpoints the first positive frequency with nonzero
discrete average is $2k$, so both rules are exact for these
products in exact arithmetic.

\subsection{The logarithmic and bounded coefficients}
Both terms in $J$ contribute in the following example.
\begin{equation}\label{coupled}
 \begin{gathered}
 f=u^2+0.8u^3-v,\qquad g=(1+60u)v^2,\\
 w=b_0-0.023e_1+0.006e_2,\qquad u_i=U_N(w).
 \end{gathered}
\end{equation}
We compute the expansion coefficients independently of the
measured exit times. In \eqref{coupled}, $Q(-b)=0$ removes
the unknown slow mean from the first equation in
\eqref{stationary}. Given $a,z$, we solve for $Z$ by Newton
iteration until the maximum absolute residual in the retained
nonconstant modes is below $10^{-16}$. We then set
$b=\cB(a,z)=\av{(a+Z)^2+0.8(a+Z)^3}$.
For the reduced path in Figure~\ref{fig:passage} we use the
mean $a$ as independent variable and integrate
\[
 \frac{\dd\theta}{\dd a}=-\frac{\cB_a}{1+\cB_z[QV]},
 \qquad \frac{\dd z}{\dd a}=\frac{\dd\theta}{\dd a}QV
\]
along the equilibrium branch up to $\cB_a=0$ by DOP853
with relative and absolute tolerances $5\cdot10^{-14}$ and
$1.5\cdot10^{-17}$. At contact we differentiate \eqref{inv}
and pair with $\phi$ to determine
the scalar derivatives. For instance,
$\lin_*\U_{aa,*}=2\kappa\phi-F_{uu,*}[\phi,\phi]$ with
$\mean\U_{aa,*}=0$. The maximum absolute coefficient residual
of the equilibrium and kernel equations is below $10^{-14}$.

Here $I_0=0$ because the fast input is the equilibrium at entry.
For the incoming correction we integrate \eqref{p} in $\log d$,
where $d=a_*-a$ here denotes distance in the fast mean.
DOP853 uses relative and absolute tolerances $3\cdot10^{-11}$
and $6\cdot10^{-13}$. We subtract
$\psi\log(\kappa d^2/\nu)/(4\kappa)$ as in \eqref{pstar}
and extrapolate in the basis $1,d,d\log d,d^2$ at
$d=10^{-7}(1,2,4,8)$.

We compute $C_A$ by quadrature in $r=D-s$. In the weighted integrand
$\kappa y_A(s)^2 R_A(s)/y_A'(D)^2$ we subtract $c/(\kappa^2r)$
for $2\cdot10^{-5}\le r\le1$ and integrate without subtraction
for $1\le r\le D+16/\beta$. Denoting these two integrals by
$I_1,I_2$ in order, we use
\[
 C_A\simeq-(I_1+I_2)-\frac{c}{\kappa^2}\log\kappa ,
\]
since $\log x=-\log(\kappa r)+o(1)$ in \eqref{pole}.
Both quadrature tolerances are $10^{-10}$ for $I_1$ and
$10^{-11}$ for $I_2$.

For the outgoing integrals we start the frozen fast flow with
the second-order approximation to $\U$ at $a_*+0.0005$.
We use Radau with relative and absolute tolerances
$4\cdot10^{-12}$ and $4\cdot10^{-16}$. We evaluate the
regularized integrals in \eqref{ct} and \eqref{cv} at distances
$0.001,0.0015,0.002,0.003,0.005$ from $a_*$ and extrapolate to
zero by cubic least squares.

Over the final 43 units of fast time we integrate two equations
from zero data along the frozen orbit. For $B_v^\rho$ we
differentiate the fluctuation equation in \eqref{inv} with
respect to $v$. For the integral in \eqref{cu} we solve
$\dot y=\lin_{\st}y+B_1$, with $B_1=-B_v[V]$ by
\eqref{source} and \eqref{coupled}. We use DOP853 with
relative and absolute tolerances $1.6\cdot10^{-11}$ and
$8\cdot10^{-13}$. At rank 12 we find
\[
 \begin{gathered}
 T\simeq0.03953335403,\qquad D\simeq2.33506605,\qquad
 J_-\simeq0.00017802,\\
 J\simeq-0.81374821,\qquad C_T\simeq-5.5606111 .
 \end{gathered}
\]

For the actual solutions in Figure~\ref{fig:passage} and
Table~\ref{tab:dynamic} we integrate \eqref{rank} by Radau
in fast time with origin at $T/\ep$. The relative and absolute
tolerances are $3\cdot10^{-12}$ and $3\cdot10^{-16}$,
respectively. For Figure~\ref{fig:clocks} we keep the same
tolerances and use $T_{12}/\ep$ as origin at both ranks.
At rank one we start at $a(0)=\av{U_{12}(w)}$ and solve
$a_t=a^2+0.8a^3-b$ with $T_1=b_0$. We invert the dense
output on each increasing branch for $-0.02\le a\le0.12$.

\par\noindent\textbf{Spatial profiles and rank comparisons.}
For Figures~\ref{fig:fields}, \ref{fig:amplitudes},
\ref{fig:profiles} and \ref{fig:resolution} we take $\eta=0.02$
and keep $u_i=U_{12}(w)$ fixed before projection, including
when $n\ne12$. We integrate \eqref{rank} with Radau in $t-T_{24}/\ep$, with relative and
absolute tolerances $6\cdot10^{-13}$ and $6\cdot10^{-17}$ and
maximum step 40. We check the first crossing on the cubic
interpolants. At $\theta_H$ we solve
$\cB_a(a,Qv)=0$ and $\cB(a,Qv)=b$ with $v=v(\theta_H/\ep)$.
The colour plots use 420 spatial midpoints and 1440 and 960
time midpoints in the full and enlarged intervals, respectively.
We locate the zero curves separately by root finding.

We compare rank 24 with ranks 16 and 32 and repeat ranks 24
and 32 with both tolerances divided by four and maximum
step 12. The changes in slow exit time are below $10^{-14}$.
An independent BDF integration uses Fourier convolution,
evolves $b$ and takes $(\theta-0.0395)/\eta^2$ as time.
Its relative and absolute tolerances are $2\cdot10^{-13}$ and
$2\cdot10^{-17}$. At rank 24 the change in slow exit time is
below $4\cdot10^{-14}$, and the largest $H^1$ difference
for either field at the sampled times is below $7\cdot10^{-11}$.
For this check we locate $\theta_H$ by solving the stationary
equation together with its normalized nullvector equation.
We use rank 24 as a numerical reference. The two integrations
agree to within $0.03\%$ on the four absolute time differences plotted
in Figure~\ref{fig:resolution}(a).

Table~\ref{tab:dynamic} reports the delay and the residuals
\[
 (R_T,R_v,R_u)=
 \frac{E_N^\ep-E_N^0-\eta^2 E_N^2-\ep\ell E_N^\ell-\ep E_N^3}{\ep}.
\]
In particular $R_T$ is a signed error in physical time.

\begin{table}
 \centering
 \caption{Delay and residuals from direct Radau integration of \eqref{coupled} at rank 12.}
 \label{tab:dynamic}
 \begin{tabular}{@{}rrrrr@{}}
 \toprule
 $\eta$ & $\eta(t_e-T/\ep)$ & $R_T$ & $\nm{R_v}$ & $\nm{R_u}$\\
 \midrule
 $0.0200$ & $2.16163$ & $0.07234$ & $0.07344$ & $0.06262$ \\
 $0.0100$ & $2.24206$ & $0.00725$ & $0.01042$ & $0.03999$ \\
 $0.0050$ & $2.28568$ & $-0.00431$ & $0.00599$ & $0.02252$ \\
 $0.0020$ & $2.31382$ & $-0.00372$ & $0.00413$ & $0.00969$ \\
 $0.0010$ & $2.32388$ & $-0.00220$ & $0.00239$ & $0.0050$ \\
 $0.0005$ & $2.32919$ & $-0.00119$ & $0.00128$ & $0.0026$ \\
 \bottomrule
 \end{tabular}
\end{table}

We repeat the integration of the actual orbit at rank 16
with Radau tolerances $1.8\cdot10^{-13}$ and $1.8\cdot10^{-17}$.
Changing both rank and tolerance in this way changes $R_T$ by less than $10^{-7}$
at $\eta=0.01,0.002,0.001,0.0005$. At $\eta=0.000125$ the two
values of $\nm{R_u}$ are about $0.0073$ and $0.0042$.

Even at fixed rank, division by $\ep$ amplifies errors in the
fast fields at the actual and frozen hits. For instance, at
$\eta=0.0005$ we have $10^{-14}/\ep=8\cdot10^{-5}$. We test
rank 12 on both grids with Radau relative tolerances
$3\cdot10^{-12}$ and $2\cdot10^{-13}$ for the actual orbit
and $4\cdot10^{-12}$ for the frozen orbit.
In a second evaluation Radau stops at $a=0.04$ on each orbit.
We then use $a$ as independent variable on $[0.04,0.12]$
with DOP853 at relative tolerance $5\cdot10^{-14}$.
For both orbits the absolute tolerance on each segment is
$10^{-4}$ times the relative tolerance. Within each grid we
recompute the actual event $(t_e,v_e,u_e)$ and the frozen
endpoint $\U(\rho,v_*)$. We keep $T,v_*$ and all the
coefficients $E_N^2,E_N^\ell,E_N^3$ fixed, including
$B_v^\rho$ and $C_u$ in the fast residual.

At $\eta=0.001$ we obtain $\nm{R_u}$ near $0.00498$ by direct
integration and $0.00497$ after the switch. At $\eta=0.0005$
the respective ranges are approximately $0.00256$--$0.00262$
and $0.00252$--$0.00253$. At $\eta=0.000125$ they widen to
$0.0073$--$0.0159$ and $0.00068$--$0.00088$. The last column
of Table~\ref{tab:dynamic} thus depends on how we integrate the
orbits and locate the events. We infer no remainder exponent
from these data.

To test the dependence on the fast input in \eqref{fastmemory},
we take $f=u^2-v$, $g=uv^2$, $w=b_0$ and $u_i=a_i+0.01e_1$.
We increase $a_i$ from $-0.22$ to $-0.18$. At rank 8, evaluating
$I_0$ up to fast time 80 gives a predicted change of
$4.88347\cdot10^{-7}$ in $\av{v_e e_1}/\ep$ after multiplication
by $l_1$. For comparison we integrate the full equations in
$u,Qv/\ep$. We use Radau at relative tolerance $6\cdot10^{-11}$
for both computations. The absolute tolerance is $10^{-7}$
times the relative tolerance for the frozen calculation and
for $Qv/\ep$, and $10^{-4}$ times it for $u$ on the actual orbit.
The measured change is $4.84890\cdot10^{-7}$ at $\eta=0.04$
and $4.88345\cdot10^{-7}$ at $\eta=0.001$. At the latter value
a rank-12 run with relative tolerance $4\cdot10^{-12}$ and
the same absolute tolerance factors gives the same digits.

\subsection{Contact time and three orders of slow response}
We first measure the effect of the omitted pair on contact time
in \eqref{slowdetect}. We take $f=u^2-v$, $g=v^2$,
$w=0.04+0.012e_1$ and \eqref{pair} with
$h=2$, $\alpha=0.06$, $m=1$. For these choices
$I_1^{(0)}=e_1/\sqrt2$. Write
$c_{\rm ref}=D_z T_{24}(w)[e_1/\sqrt2]\simeq-0.01570979$.
For $\Delta T_n=T_n(w+h_N)-T_n(w)$ at a reference rank
$n>N+1$ we compute
\[
 \frac{\Delta T_n}{\omega_N}
   =\frac1{\omega_N}\int_0^1 D_z T_n(w+s h_N)[h_N]\dd s
\]
using \eqref{varred} and the transverse event derivative
\eqref{stop}. Integration along the segment avoids subtracting
nearby times. At $N=8,12,16,20,24,32,48,64$ we use three Gauss
nodes and $n=2N+6$. The ratio
$\Delta T_n/(\omega_N c_{\rm ref})$ increases from $0.89383$
to $0.98463$.

We repeat the computation with four nodes, $n=2N+15$ and the
relative tolerance for DOP853 decreased from $3\cdot10^{-12}$
to $4\cdot10^{-13}$. The maximum absolute change in
$\Delta T_n/\omega_N$ is about $5.34\cdot10^{-14}$ at $N=48$,
below $10^{-12}$. For the ratio to the same $c_{\rm ref}$ the
maximum absolute change is about $3.40\cdot10^{-12}$.

To isolate the powers of $N$ in the slow response, we use
the three reactions in \eqref{three} with
\[
 \chi(v)=\frac{p(x)}{p(x)+p(1-x)},\quad x=100(v-0.02),
 \qquad p(x)=
 \begin{cases}e^{-1/x}&x>0,\\0&x\le0.\end{cases}
\]
Let $M_N$ be the mixed derivative of $\av{\mathfrak z(w)e_1}$
at $w=b_0$ in directions $e_N,e_{N+1}$. In each example the
slow equation is independent of $u$ near contact. The slow
flow is smooth through this region, so transversality of the
height condition gives the second derivative. The first
variations of contact time vanish, and the homogeneous slow
fluctuation is identically zero. For $j\ge1$ and
$0\le\theta\le b_0$ we set
\[
 m_j(\theta)=-\frac1{j^2+2\sqrt{b_0-\theta}},\qquad
 L_j(\theta)=\exp\!\int_0^\theta
         \big[-j^2+g_v+g_u m_j(s)\big]\dd s ,
\]
where $g_v,g_u$ in the integral are evaluated at
$(-\sqrt{b_0-s},b_0-s,0)$. Thus $L_j(b_0)=l_j$ in \eqref{mult}.
The mixed elliptic variation solves the linearized fast equation
with source $-2$ times the product of the two first variations.
Since $e_N e_{N+1}=(e_1+e_{2N+1})/\sqrt2$ and $g_{uu}=0$,
\begin{equation}\label{numM}
 M_N=\frac{l_1}{\sqrt2}\int_0^{b_0}\frac{L_N L_{N+1}}{L_1}
 \big(g_{vv}+g_{uv}(m_N+m_{N+1})-2g_u m_1 m_N m_{N+1}\big)\dd\theta .
\end{equation}
We evaluate the derivatives in \eqref{numM} on the same
homogeneous branch at slow time $\theta$. To resolve the
short initial interval we set $x=(N^2+(N+1)^2-1)\theta$
and factor the positive ratio as
\[
 \begin{aligned}
 \frac{L_N(\theta)L_{N+1}(\theta)}{L_1(\theta)}
       &=e^{-x}\mathfrak r_N(x),\\
 \log\mathfrak r_N(x)&=\int_0^\theta
      [g_v+g_u(m_N+m_{N+1}-m_1)]\dd s .
 \end{aligned}
\]
Only the positive ratio enters the logarithm. We retain the
signed factor containing $g_{vv}$ in \eqref{numM} separately.
The integrand defining $\log\mathfrak r_N$ is uniformly bounded,
so $\mathfrak r_N$ stays bounded and tends to one at fixed $x$.
The cutoff is constant for $\theta\le0.01$, and the remaining
interval contributes exponentially little. At fixed $x$,
$N^2m_N,N^2m_{N+1}\to-1$ and $m_1\to-1/1.4$. Since
$N^2\dd\theta/\dd x\to1/2$, integration against $e^{-x}$ gives
\begin{equation}\label{numlimits}
 \lim_{N\to\infty}\frac{N^{2d+2}M_N}{l_1}=
 \begin{cases}
 1/\sqrt2 & d=0,\\
 -1/\sqrt2 & d=1,\\
 1/(1.4\sqrt2)& d=2 .
 \end{cases}
\end{equation}
We integrate $\log\mathfrak r_N$ and the scaled integral together
for $N=2^k$, $3\le k\le10$. Dividing $N^{2d+2}M_N/l_1$ by its
limit in \eqref{numlimits} gives, at $N=1024$, the ratios
$0.99902,0.99805,0.99708$ for $d=0,1,2$, respectively.
At $N=16$ the ratio for $d=1$ is about $-60.415$ and that for
$d=2$ exceeds $9\cdot10^5$. The cutoff derivatives
away from entry can still have a large effect at these
frequencies. For $N=8,16,32,64$ we also evaluate
$N^{2d+2}M_N/l_1$ by nested quadrature in $\theta$.
The absolute difference divided by the absolute value from
the scaled integration is below $10^{-10}$ in all twelve cases.

\subsection{Fast and slow perturbations at positive parameter}
We now compare the two terms of \eqref{rates} by differentiating
the actual equations at homogeneous data with $f=u^2-v$.
For $j=N,N+1$ let $(U_j,V_j)$ denote the coefficients of the
first variations in mode $j$, and let $(U,V)$ denote those of
the mixed variation in mode one. Along the homogeneous solution
$(a,b)$ we evaluate the derivatives in the matrix
\[
 \mathcal L_j(t)=\begin{pmatrix}
  2a-j^2 & -1\\ \ep g_u &\ep(g_v-j^2)
 \end{pmatrix}.
\]
Then in fast time
\begin{equation}\label{mixed}
 \begin{aligned}
 \binom{U_j}{V_j}'&=\mathcal L_j(t)\binom{U_j}{V_j},\\
 \binom UV'&=\mathcal L_1(t)\binom UV+
    \frac1{\sqrt2}\binom{2U_N U_{N+1}}{
      \ep\,D^2g[(U_N,V_N),(U_{N+1},V_{N+1})]} .
 \end{aligned}
\end{equation}
The mixed variation starts at zero. Since the first variations
of the hitting time and the homogeneous velocity in mode one
vanish, the mixed derivative of the first nonconstant slow exit
coefficient is $V(t_e)$.

For $g=u\chi(v)$ and $a_i=-0.2$, let $V^F$ and $V^S$ denote
the responses to initial first variations $(1,0)$ and $(0,1)$,
respectively. Write $M=N^2$. The fast inputs act for a fast
time of order $1/M$. For slow inputs the diffusion time in
fast units is $1/(\ep M)$, and each fast response has an
additional factor of order $1/M$. The normalizations suggested
by \eqref{fastpair} and \eqref{higherpair} are therefore
$M V^F(t_e)/\ep$ and $M^3 V^S(t_e)$.
At entry $g_u=1$ and the fast field in mode $j=1$ relaxes
at rate $1+2\sqrt{b_0}=1.4$. The stationary coefficient for comparison
in both normalizations is $l_1/(1.4\sqrt2)\simeq0.4097885$
by \eqref{Im} and \eqref{stationaryI}.

We integrate \eqref{mixed} at $N=64,128,256$ and
$\ep M^2=0.04,1,25$, factoring $e^{-j^2\theta}$ out of each
high variation. Table~\ref{tab:fast} shows the resulting change
in the ratio of unscaled responses at the largest frequency.
Changing from Radau at relative tolerance $4\cdot10^{-9}$ to
a backward differentiation formula (BDF) at $5\cdot10^{-10}$
changes the normalized results by less than $9\cdot10^{-9}$ over
the nine runs. Absolute tolerances are $10^{-4}$ times the
relative ones. These samples probe fixed positive values of
$\ep M^2$, outside the hypothesis $\ep M^2\to0$ of
\eqref{higherpair} for $d=2$.

\begin{table}
 \centering
 \caption{Mixed exit derivatives for $g=u\chi(v)$ at $N=256$.}
 \label{tab:fast}
 \begin{tabular}{@{}rrrr@{}}
 \toprule
 $\ep N^4$ & $M V^F(t_e)/\ep$ & $M^3 V^S(t_e)$ & $V^F(t_e)/V^S(t_e)$\\
 \midrule
 $0.04$ & $0.408188$ & $0.405032$ & $0.040312$ \\
 $1$ & $0.408188$ & $0.405031$ & $1.007793$ \\
 $25$ & $0.408185$ & $0.405029$ & $25.194836$ \\
 \bottomrule
 \end{tabular}
\end{table}

\subsection{Dependence on the relative rate of the limits}
We compare the response in \eqref{transition} with a mixed
derivative and a finite-amplitude difference. For both
computations we take $a_i=-0.18$ and $w=b_0$ in
\eqref{example} as the background. Here $l_1\simeq0.9605282$,
and $l_1\mathfrak a(\lambda)$ in \eqref{transition} ranges
between $-0.1358392$ and $-0.1222553$ to the precision shown.
We evaluate the integral by quadrature using
\[
 \frac{a^{\fr}(t)+\sqrt{b_0}}{a^{\fr}(t)-\sqrt{b_0}}
 =\frac{a_i+\sqrt{b_0}}{a_i-\sqrt{b_0}}\,e^{-2\sqrt{b_0}t}.
\]
For the reference curve in Figure~\ref{fig:transition} we
evaluate \eqref{transition} at 161 logarithmically spaced rates
from $0.001$ to $50$. For the symbols we compute the mixed
derivative in \eqref{mixed} at zero amplitude with slow inputs
and $\ep=\lambda/N^2$. Diamonds correspond to $N=128$ and
disks to $N=2048$. Lemma~\ref{lem:uniformpair} concerns
exit differences at prescribed nonzero amplitudes. The figure
compares the two calculations without differentiating
\eqref{uniformpair} in the amplitude.

\begin{figure}
 \centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \definecolor{asymptote}{RGB}{95,103,114}
 \definecolor{response}{RGB}{0,111,117}
 \definecolor{bluepoint}{RGB}{70,76,167}
 \definecolor{redpoint}{RGB}{188,64,19}
 \draw (0,0.72000) -- ++(-.09,0) node[left] {$-0.136$};
 \draw (0,1.68000) -- ++(-.09,0) node[left] {$-0.132$};
 \draw (0,2.64000) -- ++(-.09,0) node[left] {$-0.128$};
 \draw (0,3.60000) -- ++(-.09,0) node[left] {$-0.124$};
 \draw (0,4.56000) -- ++(-.09,0) node[left] {$-0.120$};
 \draw (0.00000,0) -- ++(0,-.09) node[below] {$10^{-3}$};
 \draw (2.00000,0) -- ++(0,-.09) node[below] {$10^{-2}$};
 \draw (4.00000,0) -- ++(0,-.09) node[below] {$10^{-1}$};
 \draw (6.00000,0) -- ++(0,-.09) node[below] {$1$};
 \draw (8.00000,0) -- ++(0,-.09) node[below] {$10$};
 \draw (9.39794,0) -- ++(0,-.09) node[below] {$50$};
 \draw (0,5.28) -- (0,0) -- (9.39794,0);
 \node[rotate=90] at (-1.6,2.64) {Slow response in mode $j=1$};
 \node at (4.699,-.87) {$\lambda=\ep N^2$};
 \draw[asymptote,dashed] (0,4.01873) -- (9.39794,4.01873);
 \draw[asymptote,dashed] (0,0.75859) -- (9.39794,0.75859);
 \node[anchor=west] at (.2,4.44) {Reference at $\lambda=\infty$};
 \node[anchor=east] at (9.32,.38) {Reference at $\lambda=0$};
 \draw[response,line width=1.15pt,line join=round] plot coordinates {
   (0.00000,0.77523) (0.05874,0.77639) (0.11747,0.77762) (0.17621,0.77895)
   (0.23495,0.78036) (0.29369,0.78188) (0.35242,0.78349) (0.41116,0.78522)
   (0.46990,0.78707) (0.52863,0.78904) (0.58737,0.79115) (0.64611,0.79340)
   (0.70485,0.79581) (0.76358,0.79839) (0.82232,0.80113) (0.88106,0.80407)
   (0.93979,0.80720) (0.99853,0.81055) (1.05727,0.81413) (1.11601,0.81794)
   (1.17474,0.82201) (1.23348,0.82636) (1.29222,0.83100) (1.35095,0.83594)
   (1.40969,0.84122) (1.46843,0.84685) (1.52717,0.85284) (1.58590,0.85924)
   (1.64464,0.86605) (1.70338,0.87331) (1.76211,0.88104) (1.82085,0.88926)
   (1.87959,0.89802) (1.93833,0.90733) (1.99706,0.91724) (2.05580,0.92777)
   (2.11454,0.93896) (2.17327,0.95084) (2.23201,0.96346) (2.29075,0.97684)
   (2.34949,0.99104) (2.40822,1.00608) (2.46696,1.02201) (2.52570,1.03887)
   (2.58443,1.05671) (2.64317,1.07556) (2.70191,1.09547) (2.76064,1.11649)
   (2.81938,1.13864) (2.87812,1.16197) (2.93686,1.18653) (2.99559,1.21235)
   (3.05433,1.23946) (3.11307,1.26791) (3.17180,1.29771) (3.23054,1.32890)
   (3.28928,1.36150) (3.34802,1.39552) (3.40675,1.43098) (3.46549,1.46789)
   (3.52423,1.50625) (3.58296,1.54604) (3.64170,1.58726) (3.70044,1.62988)
   (3.75918,1.67388) (3.81791,1.71922) (3.87665,1.76584) (3.93539,1.81369)
   (3.99412,1.86272) (4.05286,1.91283) (4.11160,1.96396) (4.17034,2.01601)
   (4.22907,2.06888) (4.28781,2.12247) (4.34655,2.17667) (4.40528,2.23136)
   (4.46402,2.28641) (4.52276,2.34171) (4.58150,2.39712) (4.64023,2.45253)
   (4.69897,2.50779) (4.75771,2.56278) (4.81644,2.61738) (4.87518,2.67147)
   (4.93392,2.72493) (4.99266,2.77764) (5.05139,2.82951) (5.11013,2.88044)
   (5.16887,2.93033) (5.22760,2.97911) (5.28634,3.02670) (5.34508,3.07303)
   (5.40382,3.11806) (5.46255,3.16174) (5.52129,3.20403) (5.58003,3.24490)
   (5.63876,3.28433) (5.69750,3.32231) (5.75624,3.35884) (5.81498,3.39391)
   (5.87371,3.42754) (5.93245,3.45974) (5.99119,3.49053) (6.04992,3.51993)
   (6.10866,3.54797) (6.16740,3.57468) (6.22614,3.60011) (6.28487,3.62427)
   (6.34361,3.64722) (6.40235,3.66900) (6.46108,3.68964) (6.51982,3.70918)
   (6.57856,3.72768) (6.63730,3.74518) (6.69603,3.76171) (6.75477,3.77732)
   (6.81351,3.79205) (6.87224,3.80594) (6.93098,3.81904) (6.98972,3.83138)
   (7.04846,3.84299) (7.10719,3.85393) (7.16593,3.86422) (7.22467,3.87389)
   (7.28340,3.88298) (7.34214,3.89153) (7.40088,3.89956) (7.45961,3.90710)
   (7.51835,3.91417) (7.57709,3.92081) (7.63583,3.92704) (7.69456,3.93289)
   (7.75330,3.93837) (7.81204,3.94351) (7.87077,3.94833) (7.92951,3.95284)
   (7.98825,3.95707) (8.04699,3.96104) (8.10572,3.96475) (8.16446,3.96823)
   (8.22320,3.97148) (8.28193,3.97453) (8.34067,3.97739) (8.39941,3.98006)
   (8.45815,3.98256) (8.51688,3.98491) (8.57562,3.98710) (8.63436,3.98915)
   (8.69309,3.99107) (8.75183,3.99286) (8.81057,3.99454) (8.86931,3.99611)
   (8.92804,3.99758) (8.98678,3.99896) (9.04552,4.00024) (9.10425,4.00145)
   (9.16299,4.00257) (9.22173,4.00362) (9.28047,4.00461) (9.33920,4.00553)
   (9.39794,4.00639)
 };
 \foreach \xx/\yy in {0.60206/1.05761,
                      2.00000/1.18656,
                      3.39794/1.70106,
                      4.60206/2.70310,
                      6.00000/3.82443,
                      7.39794/4.37417,
                      8.79588/4.85739}{
   \draw[bluepoint,line width=.9pt,fill=white]
      (\xx,\yy) ++(0,.12) -- ++(.12,-.12) -- ++(-.12,-.12) -- ++(-.12,.12) -- cycle;
 }
 \foreach \xx/\yy in {0.60206/0.80770,
                      2.00000/0.93384,
                      3.39794/1.44184,
                      4.60206/2.43299,
                      6.00000/3.51245,
                      7.39794/3.92105,
                      8.79588/4.02959}{
   \filldraw[fill=redpoint,draw=white,line width=.55pt] (\xx,\yy) circle (.096);
 }
 \draw[response,line width=1.15pt] (6.20,2.69) -- (6.76,2.69);
 \node[anchor=west] at (6.87,2.69) {$l_1\mathfrak a(\lambda)$};
 \draw[bluepoint,line width=.9pt,fill=white] (6.48,2.19)
   -- ++(.12,-.12) -- ++(-.12,-.12) -- ++(-.12,.12) -- cycle;
 \node[anchor=west] at (6.87,2.07) {$N=128$};
 \filldraw[fill=redpoint,draw=white,line width=.55pt] (6.48,1.45) circle (.096);
 \node[anchor=west] at (6.87,1.45) {$N=2048$};
\end{tikzpicture}
 \caption{Reference \eqref{transition} (solid, with dashed
 endpoint levels) and $N^2 V(t_e)$ from \eqref{mixed}
 (symbols) for $g=uv^2$ and $a_i=-0.18$.}
 \label{fig:transition}
\end{figure}

In the variational calculation $N$ is a frequency in a
seven-dimensional system. We take $N=128,512,2048$ and
$\lambda=0.002,0.01,0.05,0.2,1,5,25$. At $b=b_0/2$ we shift
the fast time origin to $b=0$. We integrate the variables
$a,j^2 U_j,V_j,N^2 U,N^2 V$.
The relative tolerances are $2\cdot10^{-9}$ for Radau and
$3\cdot10^{-10}$ for BDF, with absolute tolerances again
$10^{-4}$ times as large. The change in $N^2 V(t_e)$ between
methods is below $2\cdot10^{-9}$. At $N=2048$ the relative
discrepancies from the curve are below $0.0013$ at the seven
rates.

For the nonlinear comparison we keep $\ep=\lambda/N^2$
and use the input $w=b_0+\alpha_N(e_N+e_{N+1})$ with
$\alpha_N=0.03/\sqrt{q_N}$. The rank-$N$ prediction of the
$e_1$ coefficient of $v_e$ is zero. At a higher rank we
evolve $a,(Qu,Qv)/\alpha_N$ and measure
$N^2\av{v_e e_1}/\alpha_N^2$. For $(N,\lambda)=(32,0.01)$,
$(32,0.2)$, $(32,1)$ and $(64,0.2)$ we use Radau with the
following pairs of rank and relative tolerance,
\[
 (N+6,2\cdot10^{-9}),\qquad (2N+4,3\cdot10^{-10}).
\]
The absolute tolerance for the first nonconstant modes is the
relative tolerance times $\alpha_N/N^2$, and for the other
variables it is the relative tolerance times $10^{-5}$.
For each pair $(N,\lambda)$ the measured values at the two
ranks differ by less than $10^{-10}$. The value at rank $2N+4$
also differs by less than $10^{-10}$ from $N^2 V(t_e)$ in
\eqref{mixed}. The largest nonlinear rank is 132.
These experiments use one moving pair at a time.
Theorem~\ref{thm:limits} uses a single input
$w\in\bigcap_{j\ge1} X^j$ constructed recursively in
Section~\ref{fixedconstruction}.

\section*{Acknowledgments and AI tool disclosure}

OpenAI's ChatGPT and Codex (GPT-6.3 Astra) were used during the development and preparation
of this work. These tools assisted with exploring proof strategies,
developing and checking mathematical arguments, preparing verification
scripts, and revising the exposition and LaTeX source. They were also used
to help identify relevant literature and potential gaps in intermediate
drafts. The author is responsible for the mathematical claims, references,
and final presentation of the paper.

\end{document}